\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.03in,top=1.00in,bottom=1.00in,headheight=14pt,headsep=18pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage{array,booktabs,microtype,xcolor,fancyhdr,titlesec}
\usepackage{tikz}
\definecolor{ink}{HTML}{153243}
\definecolor{accent}{HTML}{046862}
\definecolor{muted}{HTML}{496373}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={The exact Frankl-complete threshold for four-sets and all extremal families},
  pdfauthor={Elijah Faviel},pdfsubject={Extremal set theory, Systems Theology Research Division}]{hyperref}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.68em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{13pt plus 2pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt minus 1pt}{4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\G}{\mathcal G}

\newcommand{\C}{\mathcal C}

\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\files}[1]{\texttt{\small #1}}
\newcommand{\thdr}[1]{\textcolor{ink}{\textbf{#1}}}
\newcommand{\A}{\mathcal A}
\newcommand{\T}{\mathcal T}
\newcommand{\E}{\mathcal E}
\newcommand{\U}{\mathcal U}
\newcommand{\pp}{\mathcal P}
\newcommand{\abs}[1]{\lvert#1\rvert}
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{.45em \@plus\p@}%
    \setlength\@tempdima{1.95em}%
    \begingroup
      \parindent\z@ \rightskip\@pnumwidth \parfillskip-\@pnumwidth
      \leavevmode\bfseries\advance\leftskip\@tempdima
      \hskip -\leftskip #1\nobreak\hfil\nobreak
      \hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother
\title{The exact Frankl-complete threshold for four-sets and all extremal families}
\author{Elijah Faviel}
\date{31 December 2026}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\makeatletter
\renewcommand{\maketitle}{%
\thispagestyle{opening}
\noindent{\sffamily\bfseries\color{accent}Extremal set theory}\hfill
{\small\color{muted}\@date}\par
\vspace{5pt}
{\color{accent}\hrule height 1pt}
\vspace{13pt}
\noindent{\fontsize{24}{28}\selectfont\bfseries\color{ink}The exact Frankl-complete threshold\\[1pt]
for four-sets and all extremal families\par}
\vspace{9pt}
\noindent{\large\bfseries\@author}\hspace{1em}%
{\small\href{https://orcid.org/0009-0003-0554-5958}{ORCID 0009-0003-0554-5958}}\par
\vspace{2pt}
\noindent{\color{muted}Systems Theology Research Division}\hfill
{\small\href{https://github.com/efaviel/systems-theology/issues}{Correspondence and corrections}}\par
\vspace{11pt}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
How many distinct four-sets on $n$ labels ensure that every finite union-closed family containing them has a point of their support in at least half its members? For $n\ge5$ we prove that the threshold is
\[
   F(n)=\frac{n(n-3)+\Delta_{n\bmod4}}4,\qquad
   (\Delta_0,\Delta_1,\Delta_2,\Delta_3)=(8,10,10,12).
\]
Our computer-assisted proof classifies all families of $F(n)-1$ four-sets that fail to force such a point. From nine labels onward, repeatedly removing a uniquely determined group of four labels reduces every example to one of nine seeds. The number of sets containing each labeled pair determines the entire family. We also determine every possible combination of triple and four-set counts in a family that fails to force abundance. To witness failure for a maximum family, seventeen extra labels always suffice. One six-label seed needs all seventeen. Projecting any witness for this seed onto the six labels and at most sixteen others loses at least $12\,840$ distinct sets.
\end{abstract}
\smallskip
\noindent{\footnotesize\textit{2020 Mathematics Subject Classification.} 05D05, 05B05, 68V15.\\
\textit{Keywords.} Union-closed families, Frankl-completeness, extremal set theory, computer-assisted proof.}

\section{When do four-sets force an abundant point?}\label{sec:intro}

A finite family of finite sets is \emph{union-closed} if the union of any two members is a member. A point is \emph{abundant} if it occurs in at least half the members. Frankl's conjecture asks whether every finite union-closed family containing a nonempty set has an abundant point. We study what a prescribed part of the family can force on its own support.

Call $\G$ \emph{Frankl-complete} (FC) if every finite union-closed family $\A$ containing $\G$ has an abundant point in $\bigcup\G$. The point can depend on $\A$. An extension witnessing failure may have abundant points outside $\bigcup\G$, so these examples leave Frankl's conjecture open.

How many four-sets suffice regardless of their arrangement? Put
\[
 F(n)=1+\max\{|\G|:\G\subseteq \tbinom{[n]}4,\ \G\text{ is non-FC}\}.
\]
Unused labels are allowed. The empty family is non-FC. Adding generators
preserves FC, since it enlarges the permitted support and restricts the
extensions. Write $X+x=X\cup\{x\}$ and $X-x=X\setminus\{x\}$.

Adding four labels to an example on $t$ labels gives room for
$2t+1$ new four-sets. For the reverse inequality we ask how
many four-sets disappear when we delete a small set of labels.
If the formula failed first at an order $n\ge13$, every choice of
four labels would meet at least $2n-6$ four-sets in the offending family.
Along with the counts for one, two and three labels, this forces FC.
At one set below the threshold, $2n-7$ is possible. The classification identifies a group of four labels meeting
exactly that many sets.
\clearpage
\section{The threshold and the families just below it}\label{sec:main}

Call a non-FC family of $F(n)-1$ four-sets a \emph{maximum family}.
A block is one of its four-sets.
Set
\[
  (\Delta_0,\Delta_1,\Delta_2,\Delta_3)=(8,10,10,12),\qquad
  M(t)=\frac{t(t-3)+\Delta_{t\bmod4}}4 .
\]

\begin{theorem}[Computer-assisted]\label{thm:exact}
For every integer $n\ge5$ we have $F(n)=M(n)$.
In residue classes $0,1,2,3$ the first orders from which
the formula always holds are $8,5,6,7$, respectively.
\end{theorem}
\[
\begin{array}{c|rrrr|rrrr|rrrr}
n&5&6&7&8&9&10&11&12&13&14&15&16\\ \hline
F(n)&5&7&10&12&16&20&25&29&35&41&48&54
\end{array}
\]

\subsection*{A construction that adds four labels}
Write $abx$ for $\{a,b,x\}$, and similarly for other sets.
Start with $t$ old labels. Choose four new ones $a,b,x,c$ and keep the
old blocks. Add $abxc$ and, for every old label $j$, add $abxj$ and
$abcj$. The two triples $abx,abc$ describe these blocks.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[accent!9] (-2.6,0) -- (-1.45,.86) -- (-1.45,-.86) -- cycle;
\fill[ink!9] (-.3,0) -- (-1.45,.86) -- (-1.45,-.86) -- cycle;
\draw[accent,thick] (-1.45,.86)--(-2.6,0)--(-1.45,-.86);
\draw[ink,thick] (-1.45,.86)--(-.3,0)--(-1.45,-.86);
\draw[accent,line width=1.4pt] (-1.45,.86)--(-1.45,-.86);
\foreach \i/\j/\pos/\letter in {-1.45/.86/above/a,-1.45/-.86/below/b,-2.6/0/left/x,-.3/0/right/c}{
   \fill[ink] (\i,\j) circle(2.1pt) node[\pos] {$\letter$};
}
\node[anchor=east,text=muted] at (-3.8,0) {shared pair $ab$};
\draw[->,muted] (-3.66,-.25) -- (-2.8,-.69) -- (-1.52,-.22);
\draw[->,muted,thick] (.48,0)--(1.43,0);
\node[text=accent,anchor=west] at (1.75,.5) {$abxj\quad(j=1,\ldots,t)$};
\node[text=ink,anchor=west] at (1.75,0) {$abcj\quad(j=1,\ldots,t)$};
\node[text=ink,anchor=west] at (1.75,-.5) {$abxc$};
\end{tikzpicture}
\end{center}
Call $a,b,x,c$ a \emph{first block} if the displayed sets are
exactly the members meeting these four labels. The \emph{anchors}
$a,b$ and the \emph{tips} $x,c$ are unordered within their respective
pairs. The construction adds $2t+1$ sets. At equality the
construction is forced.

\begin{theorem}\label{thm:classification}
Every maximum non-FC family of four-sets on $n\ge9$ labels has a
unique first block, including its partition into anchors and tips.
Its deletion leaves a maximum family on $n-4$ labels. Conversely,
every maximum at $n-4$ gives a maximum at $n$ by the four-point
construction. Thus every maximum on at least five labels is obtained
from exactly one of the nine seeds on five through eight labels in
Theorem~\ref{thm:smallmaxima}, up to relabeling.
\end{theorem}

The numbers of types up to relabeling on $5,6,7,8$ labels are
$1,4,1,3$. These counts repeat every four labels. For example,
the $29\,937\,600$ maximum families on a fixed set of twelve
labels fall into just three types (Corollary~\ref{cor:labeled}).
The proofs of the two theorems are on
pages~\pageref{sec:exact} and~\pageref{sec:class-proof}.
\clearpage
\section*{Reading the construction backwards}

\noindent Consider fifteen labels. The threshold is 48. Suppose we
are given 47 four-sets that fail to force an abundant point.
How much of the family can we recover from this information alone?

Find a triple with every possible fourth point. There must be
exactly two such triples. Their intersection is the shared pair
in the picture, and their union gives the first four labels.
Delete all sets touching them. Theorem~\ref{thm:classification}
lets us do the same again.
\[
\begin{array}{r@{\qquad}r@{\qquad}l}
\thdr{labels}&\thdr{sets}&\thdr{next step}\\ \midrule
15&47&\text{remove }2\cdot11+1=23\text{ sets}\\
11&24&\text{remove }2\cdot7+1=15\text{ sets}\\
7&9&\text{read the unique seven-label family}
\end{array}
\]
The seven-label family consists of all four-sets through a
fixed pair except one. Thus there is only one possible answer up
to relabeling. At sixteen labels the process ends at eight,
where there are three choices. Even if the sets have been lost,
knowing how often each pair occurs recovers the labeled family
(Corollary~\ref{cor:lift-pairs}).

\subsection*{The argument}
\newcommand{\route}[2]{\noindent\hyperref[#1]{#2}\nobreak\hfill
   \textcolor{muted}{\pageref{#1}}\par}
\route{sec:main-lift}{Constructing larger families that still fail to force abundance}
\route{sec:pay-main}{Allocating the cost of a missing triple}
\route{sec:main-small}{The four starting orders and the deletion count}
\route{sec:main-dense}{The local incidence criterion}
\route{sec:exact}{Proof of the threshold formula}
\route{sec:main-first}{Equality, classification and recovery from pair counts}
\route{sec:main-witness}{The six-label family that needs seventeen extra labels}
\route{sec:main-mixed}{The exact tradeoff between triples and four-sets}
\route{sec:verification}{Verification and further questions}

\subsection*{Technical appendices}
\route{app:local}{Triple replacement, sharpness and pair degrees}
\route{sec:stabilization}{Stabilization without the small catalogues}
\route{sec:counts}{Finite searches on nine through twelve labels}
\route{sec:thirteen-inputs}{A separate check on thirteen labels}
\route{sec:all}{Simultaneous allocations from thirteen labels onward}
\route{sec:exactprefix}{The first block and the remaining equality cases}
\route{sec:witness}{Witness constructions, certificates and projection losses}
\route{sec:mixed-max}{Mixed families and their extremal counts}
\route{sec:refs}{References}
\clearpage

\section{Why the construction preserves failure}\label{sec:main-lift}

A witness to non-completeness is a finite union-closed extension
in which each label of the prescribed support occurs in strictly
fewer than half the sets. We construct one for a larger family
from one for a smaller family. Call an individual set a row.
For counting purposes put
\[
 B(n)=\frac{n(n-3)}4,\qquad X(n)=F(n)-1-B(n).
\]
The difference $B(t+4)-B(t)=2t+1$ is exactly the number of
new blocks in Section~\ref{sec:main}. This is why the four-label
step preserves the excess $X$ as a lower bound. We give two related
constructions at the same time. The six-label step will show
how far a near-maximum can lie from every maximum.

\begin{lemma}\label{lem:stablifts}
For \(t\ge0\) we have
\[
\begin{aligned}
 X(t+4)&\ge X(t),& X(t+6)&\ge X(t)-5/2,\\
 X(t+1)&\ge X(t)-(t-1)/2,& X(t+3)&\ge X(t)-t/2 .
\end{aligned}
\]
\end{lemma}

\begin{proof}
The one-point comparison uses an unused label. For the other three
we give a common proof of the ordered construction, including the
four-point step of \cite[Lemma~2.2]{faviel}.
A test on a ground set is a union-closed family stable under adjoining
any generator. Its balance at a point is the number of rows
containing that point minus the number omitting it. Non-completeness
is equivalent to having a multiset of tests with strictly negative
total balance at each label. Indeed, relabel auxiliary points away
from the unused labels and slice a witness by the exact trace on
the auxiliary points. Conversely, give each test a distinct marker.
At empty marker trace take the family generated under unions,
including the empty row. At each singleton trace take the indicated
test and at every larger trace take the full cube. This is
union-closed by stability. Repeating the multiset sufficiently
often, always with fresh markers, makes all original balances
strictly negative.

Take any non-FC family on the old \(t\) labels. For each
row of the table add \(b\) new points and the indicated internal
members. Also add the extensions of every listed triple by each
old label.
\[
\begin{array}{c|l|l|l|r}
 b&\text{triples}&\text{internal members}&
 \text{multiplicities}&\text{balance}\\ \hline
 3&123&\varnothing&(1,1,1)&-1\\
 4&123,124&1234&(5,5,2,2)&-2\\
 6&123,124,356&1234,3456&(156,156,136,60,63,63)&-12
\end{array}
\]
For each old test use the full old cube above each new trace
containing a listed triple and the old test elsewhere. This is
stable under all generators since every new member contains a
listed triple. Union closure holds since the full-cube traces
form an up-set. The old balances are multiplied by the positive
number of other traces.

At each new point \(i\) take the traces omitting \(i\) together
with those containing some listed triple or internal member
through \(i\). This is a test on the new points, and taking the
full old cube above it gives a test of the enlarged family.
Using these tests with the indicated multiplicities gives the
last column at every new point, before the factor \(2^t\).
The column follows by summing \(2\mathbf1_{i\in S}-1\) over
the indicated traces \(S\), at most 64 per test. The old
balances of these tests are zero, so sufficiently many copies
complete the construction. Starting with a maximum, the three
rows add $t,2t+1,3t+2$ blocks respectively. Subtracting the
corresponding increments of $B$ proves the comparisons.
\end{proof}

\section{How a missing triple can still be used}\label{sec:pay-main}

A triple $T$ need not be present in the union-closed extension.
Suppose, however, that several four-sets $T+y$ are prescribed.
Whenever adjoining $T$ to an actual set gives a missing row $Y$,
each $Y+y$ is present. These distinct rows can pay for using $T$.
The point of the following extension of Long's allocation
argument~\cite{longallocation} is to do this simultaneously,
without spending an incidence twice.

Consider a nonempty generator family $\G$ with support $W$. A \emph{pattern} $\E$ consists of subsets of $W$ of size at least two. Each $e\in\E$ either belongs to $\G$ or has a specified set of leaves $S_e\subseteq W\setminus e$ such that $e+y\in\G$ for each $y\in S_e$. For every incidence $v\in e$ choose $a_{ve}\ge0$. Put
\[
 w_v=\sum_{e\ni v}a_{ve},\qquad w(S)=\sum_{v\in S}w_v,\qquad w(W)>0.
\]
A set $S\subseteq W\setminus\{v\}$ is admissible at $v$ if no $e-v$ with $v\in e\in\E$ is a \emph{proper} subset of $S$.

\begin{lemma}[Payment for missing unions]\label{lem:pay}
Suppose that for every $v$ and every admissible $S$ at $v$,
\begin{equation}\label{eq:alloc}
  \sum_{e\ni v}(2^{\abs{S\cap e}}-1)a_{ve}\le w(S),
\end{equation}
and for every $e\in\E\setminus\G$,
\begin{equation}\label{eq:price}
  w(e)\le \sum_{y\in S_e}w_y.
\end{equation}
Then $\G$ is FC.
\end{lemma}

\begin{proof}
Suppose $\A$ witnesses failure. Call its members actual rows. For $v\in W$, a lower endpoint is a row $X$ with $v\notin X$ and $X+v\notin\A$. An upper endpoint is a row $Y$ with $v\in Y$ and $Y-v\notin\A$. Denote the two counts by $\ell_v,h_v$. Cancelling paired rows $X,X+v$ shows that $\ell_v>h_v$ at every $v\in W$. Points of the extension outside $W$ remain in the rows throughout.

Enlarge the possible receiving rows to
\[
 \U=\A\cup\{X\cup e:X\in\A,\ e\in\E\}.
\]
Call rows of $\U\setminus\A$ missing. For each lower endpoint $(X,v)$ send $a_{vt}$ separately for every incident $t$, to an inclusion-minimal $Y\in\U$ with
\[
 X+v\subseteq Y\subseteq X\cup t.
\]
The upper limit is a candidate, so a choice exists. Ignore payments of zero. We show that the total sent, $\sum_v w_v\ell_v$, is at most $\sum_v w_vh_v$.

\smallskip\noindent\textbf{Grouping arrivals.}
Fix a receiving row $Y$. An arrival from $(X,v,t)$ has center $v$ and difference $D=Y\setminus X$, with $v\in D\subseteq t$. Every actual subrow $Z\subseteq Y$ containing $v$ contains $D$, since otherwise $X\cup Z$ would be a smaller candidate. Every pattern edge $e\subseteq Y$ containing $v$ also contains $D$, by the same argument using $X\cup e\in\U$.

Group the arrivals by equality of the collections of actual subrows of $Y$ containing their centers. If two differences meet at $j$, the source of each omits $j$ and therefore omits the other center. Thus each difference contains both centers. The preceding implication now shows that the two collections coincide. Consequently the unions of differences of distinct groups are disjoint.

In one group let $L$ be the set of centers, $b=\abs L$, and $R$ the union of differences. Each difference contains $L$, since its source omits its own center and thus all equivalent centers. For $v\in L$, the set $R-v$ is admissible. Indeed, any pattern edge $e\subseteq R$ through $v$ contains the difference of an arrival at $v$, hence all of $L$. Applying the pattern-edge implication to every arrival in the group gives $R\subseteq e$.

\smallskip\noindent\textbf{A bound for one group.}
For fixed $v,t$, the difference determines the source. It lies between $L$ and $R\cap t$, so at most $2^{\abs{R\cap t}-b}$ choices occur when $t$ contains $L$, and none otherwise. Adding the identity for $w_v$ to \eqref{eq:alloc} at $R-v$ gives
\[
 \sum_{t\ni v} 2^{\abs{R\cap t}-1}a_{vt}\le w(R).
\]
The group therefore receives at most $b\,2^{1-b}w(R)\le w(R)$.

If $Y$ is actual, every $j\in R\setminus L$ is an upper endpoint there. Otherwise $Y-j$ would be an actual subrow containing a center whose difference includes $j$. The same holds for $j\in L$ when $b\ge2$, using a different center. For $L=\{v\}$ the difference $\{v\}$ cannot occur since $X+v$ is missing. We can subtract one choice at every $t\ni v$, leaving exactly the bound $w(R-v)$ from \eqref{eq:alloc}. Thus actual groups are paid by upper endpoints, with the sole center of a one-center group left unused.

\smallskip\noindent\textbf{Missing rows and their leaves.}
Let $Y=X'\cup e$ be missing, with $X'$ actual and $e\in\E$. Necessarily $e\notin\G$ by union closure. Every actual subrow of $Y$ omits every arriving center, since its union with the source would otherwise be an actual candidate contained in the missing $Y$. All arrivals thus form at most one group. Its centers lie in $e$ since $X'$ omits them. The pattern-edge implication gives $R\subseteq e$, so $w(e)$ bounds the total received.

Choose one such representation per missing $Y$. For each $y\in S_e$, the row $Y+y=X'\cup(e+y)$ is actual. Thus $y\notin Y$ and $(Y+y,y)$ is an upper endpoint. It has not been spent. If an arrival to $Y+y$ with center $v\ne y$ had a difference containing $y$, its source $X$ would be contained in $Y$. Then $Y\in\U$ would be a strictly smaller candidate containing $X+v$. Hence any group using $y$ in its union of differences has sole center $y$, which the actual-row bound leaves unused.

The endpoint determines $Y$ by deleting $y$. Therefore no two missing rows have claimed the same endpoint. Inequality~\eqref{eq:price} pays the entire cost at each missing row. Summation gives $\sum_v w_v\ell_v\le\sum_v w_vh_v$, contrary to strict rarity and $w(W)>0$.
\end{proof}

\subsection{Simultaneous extension of a local certificate}

In applications the masses may already support many four-sets, while other points have too little weight to pay for missing triples. The next lemma removes this difficulty at seven leaves.

\begin{lemma}[Closing the weights]\label{lem:closure}
Let $\G$ consist of four-sets. Let $\E$ consist of some members of $\G$ and some triples $T$, each with at least seven distinct $y$ for which $T+y\in\G$. If nonnegative incidence masses of positive total weight satisfy \eqref{eq:alloc} on $\E$, then $\G$ is FC.
\end{lemma}
\begin{proof}
Adjoin all members of $\G$ to $\E$ with zero initial masses. This can only remove admissible tests. The feasible weight vectors for \eqref{eq:alloc} with $0\le w_i\le1$ have a greatest member. Indeed the feasible incidence arrays form a compact set, and weights are closed under coordinatewise maxima. At each point take the incidence row attaining its larger weight. Every right hand side weakly increases. Thus any maximizer of $\sum_i w_i$ is greatest, and its total is positive by rescaling the initial masses.

Take this greatest vector. On each designated triple $T=\{i,j,l\}$ we have $w_i,w_j\ge w_l/2$. Otherwise raise each smaller coordinate among $i,j$ to $w_l/2$, leaving the others unchanged. At a raised point put all its mass on $T$. Either mate has weight at least $w_l/2$, and together they have at least $3w_l/2$. These are all the required tests, contradicting maximality.

Consequently the weights on $T$ are within a factor of two. Its smallest weight is at least $w(T)/5$ and every pair has weight at least $w(T)/2$. If an actual leaf $y$ had weight below $w(T)/7$, we could raise its weight to $w(T)/7\le 3/7$ and put all its mass on $T+y$. The preceding inequalities and $7w_y=w(T)$ then verify \eqref{eq:alloc} for every size of $S\cap T$. Again this contradicts maximality. Now seven leaves pay for $T$, and Lemma~\ref{lem:pay} applies.
\end{proof}

\section{The four starting orders}\label{sec:main-small}

We prove
\[
       (F(9),F(10),F(11),F(12))=(16,20,25,29).
\]
Lifting the maximum sizes $4,6,9,11$ on five through eight
labels~\cite{morris,mvz,wood,liu} gives $15,19,24,28$ blocks by
Lemma~\ref{lem:stablifts}. It remains to exclude one more in each case.

\subsection*{What we need from the lists}

Deleting a block removes just that block. Deleting a point removes every block containing it.
A list on a fixed number of labels \emph{covers} a size
if every non-FC family of that size occurs up to relabeling.
Extra entries do no harm. Every subfamily of a non-FC family is
non-FC on its support, since the same extension witnesses failure.
Thus absence from a covering list rules out even a partial
construction, provided we use the list for its current size.

Starting from Liu's seven-label catalogue and the eight-label
catalogue from size nine~\cite{liu,release}, Lemma~\ref{lem:eleven-bases}
gives the following numbers of representatives.
\[
\begin{array}{c|c|r}
\text{labels}&\text{blocks}&\text{entries, respectively}\\ \hline
9&12,13,14,15,16&260,\ 40,\ 5,\ 14,\ 0\\
10&18,19&31,\ 4
\end{array}
\]
In particular the empty list at sixteen proves the upper bound on
nine labels. Here is why the eight-label catalogue suffices for
this step. Sixteen blocks on nine labels have total degree \(64\),
so some point has degree \(d\le\lfloor64/9\rfloor=7\). Deleting
a point of minimum degree \(d\) leaves at least nine blocks.
For each possible remainder, try every link of the deleted point,
that is, every choice of \(d\) triples to which it can be added
while maintaining minimum degree \(d\).

For smaller remainders the search grows. When the minimum degree
is at least four, Lemma~\ref{lem:eleven-weak} allows us to mark a point
whose link has one of a few forms. Section~\ref{sec:eleven-bases}
gives the enumeration. It tests \eqref{eq:alloc} on actual
generators, then uses a refinement in which masses can depend
on the source row.

\subsection*{One block short on ten and eleven labels}

Suppose every non-FC family of \(m-1\) blocks on the given labels
has exactly \(b\) points of degree \(d\). In a hypothetical non-FC
family of \(m\) blocks write \(a_j\) for the number of points of
degree \(j\). Count pairs consisting of a deleted block and a
point of degree \(d\) after the deletion. Each of the \(m\)
deletions gives \(b\) choices. A point of degree \(d\) contributes
once for each block avoiding it, and a point of degree \(d+1\)
once for each block containing it. No other point contributes.
Hence, as in Lemma~\ref{lem:deleteone},
\[
                mb=(m-d)a_d+(d+1)a_{d+1}.
\]

On ten labels all four entries at size nineteen have two points
of degree thirteen. At size twenty the identity would give
\(40=7a_{13}+14a_{14}\), impossible modulo seven. This is the
upper bound in Theorem~\ref{ten:thm:main}.

On eleven labels we need the following fact from the proof of
Theorem~\ref{thm:unique-eleven}. Up to relabeling the only non-FC
family of size twenty-four is the four-point construction over the
nine-block example on seven labels. Its two new points outside the
common pair have degree eight, and no other point does. At size
twenty-five the identity would therefore give
\[
                50=17a_8+9a_9.
\]
It follows that \(a_8\equiv4\pmod9\), whereas \(17a_8\le50\).

Here is how the uniqueness check avoids a search through all
twenty-four-block families. The ten-label bound forces minimum
degree at least five. At degree five or six, deleting a minimum
point leaves one of the four or the thirty-one entries above.
Restoration and restriction tests leave one orbit at degree five
and \(760\) at degree six. The single orbit is the displayed
construction of Section~\ref{sec:unique-eleven}. All \(760\)
others have FC certificates.

If the minimum degree is at least seven, some point must fail the
fixed-mass test at unit weights. By Lemma~\ref{lem:eleven-rigid}
all but at most one of its link triples contain a common pair
\(a,b\), the anchors. Any exception meets this pair once.
Deleting the point and either anchor lets us use the
nine-label lists whenever at least thirteen blocks remain.
No such placement extends. Thus the point and either anchor meet
at least twelve blocks together. At most one of these misses that
anchor, so it has degree at least eleven. Neither anchor can fail
the unit test, since a failing point has degree at most nine.

Try supporting each failing point by raising its anchors and
supporting them too. If this succeeds everywhere, take the
coordinatewise maximum of the offers, as in Lemma~\ref{lem:closure}.
Thus some failing point must admit no such choice. Completing its
two anchor links under this restriction leaves $344$ marked
possibilities. None can be completed on the eight remaining labels.

\subsection*{Deleting a pair on twelve labels}

Suppose that \(29\) blocks on twelve labels are non-FC. Choose
two labels whose deletion leaves as many blocks as possible,
say \(s\). We claim \(s\le17\). Otherwise \(s=18\) or \(19\),
so the same ten-label lists apply. Restore the labels separately
first. If one restored label brings back \(r\) blocks, each old
point must now have degree at least \(r\). Indeed, deleting that
old point instead of the restored label must leave at most \(s\)
blocks. This holds even partway through the restoration.

Each block using both restored labels is specified by a pair of
old points. Among the \(45\) possible pairs discard any that
already force FC with the base, whenever a certificate is
available. Join two surviving pairs unless their joint addition
to the base is certified FC. The required pairs form a clique.
Lemma~\ref{lem:twelve-pair} checks the separate restorations
and the possible cliques. All \(28\) complete families left by
the search have FC certificates. This proves the claim.

Every pair therefore meets at least twelve blocks. If a point
had degree at most five, its deletion would leave at least
twenty-four blocks, hence the unique family at that size.
Deleting one of its degree-five points would leave nineteen blocks,
contrary to \(s\le17\).

The resulting degree and pair bounds let us pay for virtual
triples simultaneously. For example, if all but at most one block at $x$
contain $ab$, at least five blocks have the form $xabj$.
The five leaves have total weight at least $5\cdot12=60$ against
a cost of at most $15+2\cdot20=55$ for $xab$.
Section~\ref{sec:twelve} proves that these allocations can be
made consistently. The next section explains the mechanism at
general orders.

\section{A local test for the upper bound}\label{sec:main-dense}

Deleting a set of labels removes every block that meets it. This
makes the following form of the upper bound particularly useful.
For a family \(\G\) of distinct four-sets on \(n\ge13\) labels put
\[
 d(S)=|\{A\in\G:A\cap S\ne\varnothing\}|.
\]
Then \(\G\) is FC whenever, for every \(S\) of size one through four,
\[
 d(S)\ge D_{|S|},\qquad
 (D_1,D_2,D_3,D_4)=(7,n-2,n+3,2n-6).
\]
In particular the pair condition counts blocks through \emph{either}
point, counting a block through both just once. The criterion places
no further restriction on \(|\G|\). Theorem~\ref{thm:density} in Appendix~\ref{sec:all} gives the
full proof.

\head{Where equal weights fail}
The link at \(x\) consists of the triples \(A\setminus\{x\}\) for
blocks \(A\) through \(x\). At first give every label weight one.
If at every \(x\) we can distribute one unit of mass over its link
subject to \eqref{eq:alloc}, Lemma~\ref{lem:pay} proves the claim.
An obstruction occurs when all triples in a link contain
the same pair \(ab\). Testing on \(ab\) costs three times the entire
mass, while the pair has weight two.

Lemma~\ref{lem:eleven-rigid} shows how close this example comes to
describing every failure. Since each degree is at least seven, any
point where the unit test fails is a \emph{tip}. Its incident blocks
are \(k\) arms \(xabj\), with the possible addition of one block
containing exactly one of \(a,b\). We call \(a,b\) the anchors and
call the tip pure if there is no exception. In particular \(k\ge6\).
Thus every non-FC family satisfying the bounds has a tip.

The arms suggest a way to pay for the pair. Use the triple \(xab\)
virtually, so that at \(x\) we can put mass directly on the link
pair \(ab\). At a pure tip of weight 12 with anchors of weight 18
each, putting all 12 there costs 12 on either singleton and 36 on
the pair. These are all the tests on this support. The triple
itself costs \(12+18+18=48\), easily covered by its leaves \(j\)
if each has weight at least 12. We must also support weight 18 at each anchor.

\head{What the deletion bounds supply}
Fix a tip \(x\) of degree \(d\) and order its anchors \(a,b\).
Let \(s\) count the blocks through \(a\) avoiding \(x\), and let
\(r\) count those through \(b\) avoiding both \(x,a\). The three
successive counts of blocks meeting \(x,xa,xab\) give
\[
  d\ge7,\qquad d+s\ge n-2,\qquad d+s+r\ge n+3.
\]
If \(s\le1\), then \(d\ge n-3\), so at most one of the \(n-3\)
possible arms is missing. Also \(r\ge4\), since \(d\le n-2\).
Thus almost every other point has an arm to use, and \(b\) has
at least four link triples disjoint from \(ax\).
Lemmas~\ref{lem:all-zero} and~\ref{lem:all-one} turn these facts
into allocations for the entire family. Hence in a putative
counterexample \(s\ge2\) at either anchor. This separates the
roles of tip and anchor. If \(a\) were a tip, at least five arms
\(xabj\) would contain its defining triple. That triple would
have to be \(xab\), leaving at most one block through \(a\)
avoiding \(x\).

We can now start pure and exceptional tips at 12 and 15,
respectively, anchors at 18 and all remaining points at 16.
Some links require transferring weight from $18,18$
to $16,20$ at the anchors. This preserves the sum for a pure tip.
An anchor used by an exception always gets at least 18.

\head{Two stars on the same anchors}
Here is the case that explains the fourth incidence bound.
Suppose all blocks meeting \(a\) or \(b\) extend \(abx\) or \(abc\),
where \(x\) is pure. There are at most \(2(n-3)-1\) such blocks,
since the two full stars share \(abxc\). If \(\ell\) of these
blocks are missing, at least \(1+\ell\) further blocks through
\(c\) must avoid \(a,b,x\), by the bound on \(d(abcx)\).
Let \(H\) consist of all blocks avoiding \(a,b,x\).
Lemma~\ref{lem:small-hubs} gives explicit allocations when at most
three of its blocks contain \(c\). Otherwise choose four.
The bound on \(d(abx)\) also gives at least \((n+3)-(n-3)=6\)
blocks extending \(abc\) but not \(abx\), and likewise with
\(c,x\) interchanged, using \(d(abc)\) for the second bound. Both triples can be used virtually.

Suppose \(c\) is not an anchor. Offer it weight 24, putting 12
on the virtual link \(ab\) and 3 on each of four distinct
\(H\)-link triples. The two supports are disjoint. At $a$ put
masses 6 and 12 on \(bx,bc\). The two pairs cost \(30,42\),
respectively, exactly their weights. At \(b\) interchange the
anchors. On the four triples at \(c\) each singleton costs at
most 12. A chosen triple costs
at most \(3(7+3\cdot3)=48\), and any other admissible set of size
at least three costs at most 36. Each chosen triple weighs at
least 48. Indeed a tip appearing on an arm brings both anchors
with it, and a tip appearing in its exception brings an anchor
of weight at least 18 and a third point of weight at least 15.
Without tips the three weights are at least 16 each.

A pair in \(j\) chosen triples costs at most
\(3(3j+4-j)=12+6j\). A pair containing a tip occurs at most twice,
since \(c\) is not an anchor. Every other pair weighs at least
32. Thus only a pair common to all four triples can fail.
If the entire link in \(H\) has no common pair, start with one
triple and for each of its nonuniversal points choose a triple
omitting it. Padding to four gives the required choice.

Otherwise let \(yz\) be the common pair. If its weight falls
short of 36, offer 18 to both points and use \(cyz\) virtually
to support them. No leaf of \(cyz\) can be a pure tip, since
then \(y,z\) would already be its anchors of total weight at
least 36. Four leaves therefore guarantee \(4\cdot15=60\), exactly
the cost \(24+18+18\).

\head{One assignment for all centers}
A point may receive several offers. Lemma~\ref{lem:all-double}
keeps the largest and uses its accompanying allocation. Increasing
neighbor weights only helps \eqref{eq:alloc}. The separate check
is \eqref{eq:price}, since an increase on a virtual triple makes
that triple more expensive. In this stage all weights stay between
12 and 24, so six leaves always suffice. The four-leaf calculation
above illustrates why shorter lists need individual attention.
Section~\ref{sec:all} completes the anchor cases and verifies the
payments at the final weights. Lemma~\ref{lem:pay} then gives FC.

\section{From four finite bounds to every order}\label{sec:exact}

The lower bound lifts orders five through eight. The upper bound
propagates orders nine through twelve. The two arguments use
the same difference $M(t+4)-M(t)=2t+1$.

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
For $n=5,6,7,8,9$ the values $5,7,10,12,16$ are
known~\cite{morris,mvz,wood,liu}. Lemma~\ref{lem:stablifts} therefore gives
$F(t)\ge M(t)$ for every $t\ge5$. Section~\ref{sec:main-small} supplies the
upper bounds at ten through twelve. The argument below also
settles thirteen independently of Section~\ref{sec:thirteen}. Suppose the upper bound first fails at $n$ and choose
\begin{equation}\label{eq:first-failure}
   n\ge13,\qquad
   \G\subseteq \binom{[n]}4\ \text{non-FC},\qquad
   |\G|=M(n).
\end{equation}
We may take exactly this many members because the property of being
non-FC passes to subfamilies. Below, deleting labels always removes
every block containing at least one of them.

Any specified $i$ labels meet at least $M(n)-M(n-i)+1$ blocks
for $1\le i\le4$. Indeed the surviving family on $n-i$ labels
is non-FC and contains at most $M(n-i)-1$ blocks.
For $n=13,14,15,16$ these four differences with the added one
are the rows of
\[
\begin{pmatrix}
 7&11&16&20\\
 7&13&17&22\\
 8&14&20&24\\
 7&14&20&26
\end{pmatrix}.
\]
Increasing $n$ by four adds $2i$ in column $i$. Thus all four
hypotheses of Theorem~\ref{thm:density} hold, a contradiction.

The immediately preceding orders, in residue order, are $4,1,2,3$.
We have $F(n)=1$ for $n<4$ and $F(4)=2$ because a single four-set is non-FC by heredity
from a five-label maximum.
Their corrections $4F(n)-n(n-3)$ are $4,6,6,4$, respectively,
strictly smaller in every case. This proves minimality.
\end{proof}

\begin{corollary}
For every $n\ge9$ we have $F(n)=F(n-4)+2n-7$.
The recurrence fails at $n=8$. For every $t\ge5$,
\[
             \sum_{i=0}^3 F(t+i)=t^2+9.
\]
\end{corollary}
\begin{proof}
The recurrence follows by subtracting the two formulas.
At eight labels the right side is $2+9=11$, whereas $F(8)=12$.
For the sum, the four corrections total $40$, and the four
quadratic numerators total $4t^2-4$.
\end{proof}

The fourth incidence requirement in Theorem~\ref{thm:density}
is sharp. Even with the other three bounds unchanged,
$2n-7$ in place of $2n-6$ allows a maximum non-FC family at
every $n\ge13$ (Corollary~\ref{cor:fourthfloor}). This is precisely
the cost of deleting the four labels in the construction.

\section{Why equality forces two full triples}\label{sec:main-first}

In a first block the triples $abx$ and $abc$ each have
$n-3$ extensions. Their only common block is $abxc$, so the four labels
meet exactly $2n-7$ members. Could we keep this count by
substituting a different four-set for one extension?

\subsection*{What one fewer block changes}

For $n\ge13$ retain the notation $d(S)$ for the number of blocks
meeting $S$, and write $i=|S|$.
For a hypothetical failure at the threshold the proof used $d(S)\ge F(n)-F(n-i)+1$.
A maximum family has one fewer member. The same deletion gives
\[
 d(S)\ge F(n)-F(n-i),\qquad 1\le i\le4.
\]
For example, at thirteen labels the four bounds fall from
$(7,11,16,20)$ to $(6,10,15,19)$. In general the fourth
bound falls to exactly $2n-7$. Equality in any of the four
bounds tells us something more. The family avoiding $S$ is
itself maximum. In particular, if four labels meet just
$2n-7$ blocks, every remaining label occurs in at least
$F(n-4)-F(n-5)\ge4$ blocks avoiding those four.

The proof in Appendix~\ref{sec:exactprefix} follows the local
criterion of Theorem~\ref{thm:density}. If all points admit
the ordinary allocations, the family is FC. Choose a tip $x$ whose blocks all contain the same pair
$a,b$, with at most one exception meeting just one anchor.
Call the blocks $xabj$ its arms. There are two places where
equality in the deletion bound becomes decisive.

First suppose at most one block through $a$ avoids $x$.
The pair bound is at least $n-3$. If $x,a$ meet just
$n-3$ blocks, at least $n-5$ are arms. With exactly $n-5$ arms
the exception must be present. This pair count is possible only for
$n\equiv0,1\pmod4$, and deleting the pair leaves a maximum
on $n-2$ labels. Its first block is already known by induction,
starting with the eleven-label family for $n=13$.
Lemma~\ref{lem:paired-lift} combines its two full triples with
the nearly full triple $xab$ to force FC. This rules out
the smaller pair count precisely where the anchor argument
needs the stronger bound.

\subsection*{Why a missing arm matters}

The second place is the two-star case of the density proof.
Every block through $a$ contains $abx$ or $abc$. There is at
most one further block through $b$, and it must meet $x$ or
$c$. All remaining blocks avoid $a,b,x$. If $\ell$ of the
$2n-7$ star blocks are missing and $p$ other blocks meet
$\{a,b,x,c\}$, the four-label count gives
\[
               2n-7-\ell+p\ge2n-7,\qquad p\ge\ell.
\]
The threshold bound would require $p\ge\ell+1$.
Now $p=\ell=0$ gives a first block. The local tests must
still exclude exchanges with $p=\ell>0$.

Here is one substitution in full. Suppose $p=\ell=1$,
the missing arm is at an exterior label $y$, and the new
block is $cuvw$ with $u,v,w$ exterior. Let $W$ be the
exterior labels. The restriction to $W$ is maximum by
equality, so each of its points has at least four internal
incidences. We show how the extra block lets us support $c$,
and how to compensate $y$ for the missing arm.

Use Lemma~\ref{lem:pay} with prices
\[
 (w_a,w_b,w_x,w_c)=(54,54,36,72),\qquad
 w_y=78,\qquad w_j=87\quad(j\in W-\{y\}).
\]
Both virtual triples are paid by their exterior leaves alone.
At each anchor put masses $18,36$ on $abx,abc$ respectively.
At $a$ the link pairs $bx,bc$ cost $90,126$, exactly their
prices. The pair $xc$ costs 54 and the singleton tests hold. At $x,c$ put
36 on the virtual pair $ab$. This leaves 36 to place at $c$
on $uvw$. Its full cost is
\[
                       7\cdot36=252=78+87+87,
\]
so even a triple containing $y$ can pay it.

Each exterior point with both arms puts masses $12,20$
on $abx,abc$ in its link. The triple costs are
$7\cdot12+3\cdot20=144$ and $3\cdot12+7\cdot20=176$,
within $144,180$ respectively. At $y$ put 20 on the
surviving arm. In both cases the largest pair cost is at
most 96 on $ab$, and the other pairs cost at most 72.

The remaining mass $P$ is 58 at $y$ and 55 elsewhere in
$W$. Divide it equally among three distinct internal links.
Their union is disjoint from the arm support. At a
point other than $y$ the pair cost is at most
$3P=165=78+87$. At $y$ it is at most $3P=174=87+87$.
Singletons cost at most $P\le58$. A selected triple costs
at most $13P/3<252$, since each of the other two links
meets it in at most two points. All other admissible tests
on the internal support cost at most $3P$. This proves FC,
so the substitution is impossible in a maximum family.

The remaining placements also admit simultaneous allocations
unless a first block occurs. Theorem~\ref{thm:exactprefix} covers odd
orders from 15 and even orders from 18. Corollary~\ref{cor:shortprefix}
checks the weaker degree and triple bounds at 13, 14 and 16.

\subsection*{The four remaining transitions}

At nine labels deleting one block from each of fourteen
candidates leaves just one possible class
(Theorem~\ref{thm:smallmaxima}). At ten the four distinct
lifts from six exhaust the list
(Corollary~\ref{thm:ordered19}). The unique eleven-label
maximum already displays its first block
(Theorem~\ref{thm:unique-eleven}).

At twelve we must recognize the genuine examples among
families of 28 blocks. Lemma~\ref{lem:twelve-equality-pair}
handles a pair meeting at most ten blocks. In the remaining
case each anchor has at least two blocks avoiding its tip
(Lemma~\ref{lem:equal-twelve-one}). Lemma~\ref{lem:equality-double-twelve}
settles the two-star configurations, and Lemma~\ref{lem:eight-arm}
rules out eight arms when at least thirteen blocks avoid
$x,a,b$. Proposition~\ref{prop:first-twelve} uses these exclusions to
complete the simultaneous allocation argument.

\subsection{Recovering the first block}\label{sec:class-proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Existence follows at nine through twelve from
Theorem~\ref{thm:smallmaxima}, Corollary~\ref{thm:ordered19},
Theorem~\ref{thm:unique-eleven} and Proposition~\ref{prop:first-twelve},
respectively. Corollary~\ref{cor:shortprefix} covers all larger orders.
Only the two triples $abx,abc$ have all $n-3$ possible fourth points.
Indeed a triple entirely outside the first block cannot extend into
it, a mixed triple has at most two extensions, and either remaining
internal triple has one. The union of the two full triples recovers
the four labels and their intersection recovers the anchors.
Deleting these four labels costs exactly $2n-7=F(n)-F(n-4)$
blocks. Conversely Lemma~\ref{lem:stablifts} gives a non-FC lift of
the required size. Isomorphisms respect the two pairs and restrict
to isomorphisms on the tail, and every tail isomorphism extends.
\end{proof}

\begin{corollary}\label{cor:labeled}
Write $n=h+4k$ with $5\le h\le8$ and $k\ge0$. In order of increasing
$h$, the numbers of isomorphism types are $1,4,1,3$. The number
$A(n)$ of maximum families on a fixed labeled ground set is
\[
 A(n)=\frac{n!}{4^k h!}A(h),\qquad
 (A(5),A(6),A(7),A(8))=(5,795,210,10\,080).
\]
For a family $\G$ with terminal seed $\G_h$,
\[
 \operatorname{Aut}(\G)\cong
 (S_2\times S_2)^k\times\operatorname{Aut}(\G_h).
\]
\end{corollary}
\begin{proof}
At each step choose the four labels and then which two are anchors.
Uniqueness makes the multiplier exactly $6\binom n4$.
Both swaps within the pairs act independently of every permutation
preserving the tail. Iterate and use Theorem~\ref{thm:smallmaxima}.
\end{proof}

For example, eleven labels give $415\,800$ families in one class,
while twelve give $29\,937\,600$ in three classes. Equivalently,
\[
 \sum_{n\ge5}A(n)\frac{z^n}{n!}
  =\frac{z^5/24+53z^6/48+z^7/24+z^8/4}{1-z^4/4}.
\]

\subsection{What pair counts remember}

\begin{corollary}[Reconstruction from pairs]\label{cor:lift-pairs}
Let \(\G\) be any maximum non-FC family on \(n\ge5\) labels. For each
unordered pair \(\{i,j\}\) let \(c_{ij}\) count the blocks
containing both labels. Then \((c_{ij})_{i<j}\) determines \(\mathcal G\) among all
simple four-uniform families on the same labeled set.
Among maxima, at fixed order, even the single number
\(p_2=\#\{\{i,j\}:c_{ij}=2\}\) determines the isomorphism type.
\end{corollary}

\begin{proof}
The degrees are \(d_i=\tfrac13\sum_{j\ne i}c_{ij}\).
If all blocks through \(x\) contain \(a,b\), this is forced by
\(d_x=c_{xa}=c_{xb}\). The blocks through \(x\) are now read
off from \(c_{xi}\) for \(i\notin\{x,a,b\}\).
Subtract their contributions and delete \(x\).

In the prefix \(ABXY,ABXi,ABYi\), delete \(X\) this way using
\(A,B\), then \(A\) using \(B,Y\). The other two prefix points
are now isolated. Repeat on the tail.
The seven-point seed and two of the eight-point seeds have
a pair in every block, so the same rule applies to any other
point. With labels numbered from one, seed $8a$ consists of
\(5678,\,i578,\,i678\) for \(1\le i\le4\), together with
\(1234,2346\). Delete \(5\) using \(7,8\), then \(7\) using \(6,8\).
Six labels remain.
On six points the block omitting \(i,j\) has indicator
\(\lvert\mathcal G\rvert-d_i-d_j+c_{ij}\) in the current
family, whose size is \(\sum_i d_i/4\). Pad a smaller set
with isolated points if needed.

A lift from \(n-4\) to \(n\) preserves all old pair counts.
The new pairs of count two are precisely an anchor with an old
point. Hence \(4p_2-n(n-4)\) is unchanged. In the seed order of
Theorem~\ref{thm:smallmaxima} the values are
\[
\begin{array}{c|rrrr}
\text{order}&5&6&7&8\\ \hline
p_2&6&9,6,4,0&0&14,2,0\\
4p_2-n(n-4)&19&24,12,4,-12&-21&24,-24,-32 .
\end{array}
\]
The seed order is fixed by the residue, and the values within
each column are distinct. This proves the second assertion.
\end{proof}

\noindent
The reconstruction also works for arbitrary nonnegative real
weights supported on any subfamily of \(\mathcal G\), among all
nonnegative weights on four-sets with the same pair totals.
The degree equalities force any excluded incidence to have
weight zero, and the same subtractions recover the weights.

Even two bits suffice to identify the type at a fixed order.
Count pairs with $c_{ij}\equiv1\pmod4$ and take the answer modulo
four. On $6a,6b,6c,6d$ the results are $0,3,1,2$, and on $8a,8b,8c$
they are $2,3,1$. A lift from an even order $v$ adds $2v$ tip-to-old
pairs and the tip pair, all with count one. The anchor pair has
count $2v+1$, and the four anchor-to-tip counts are equal.
The anchor-to-old counts are two. The statistic therefore increases
by two modulo four. At odd orders there is only one type.
The seed calculations are in \texttt{pair\_count.py}.

\subsection{How far from a maximum can a near-maximum family be?}

A family one block short need not sit inside a maximum. On six
labels take masks $15,53,54,57,58$. There is no common point,
whereas each six-label maximum has one. With the tests of
Theorem~\ref{thm:smallmaxima} and multiplicities
$(7,7,7,7,11,11)$, the balances including the union closure
are $(-1,-1,-1,-1,-7,-7)$, as checked in \texttt{pair\_count.py}.
This example lifts to every larger order congruent to two modulo
four. The proof of Lemma~\ref{lem:stablifts} uses only the negative
balances of the old family. The two full triples in each lift would
also be full in a containing maximum, forcing the same first block
and eventually a containing maximum on six labels.

\begin{proposition}\label{prop:far}
For each $n\ge13$, put $d=2$ for $n\equiv0,1\pmod4$ and $d=3$
otherwise. There is a non-FC family $\G$ of size $F(n)-1-d$ with
\[
       |\G\mathbin{\triangle}\mathcal H|\ge 2(n-8)+d
\]
for every maximum family $\mathcal H$ on the same labels.
\end{proposition}

\begin{proof}
Start with a maximum on $n-6$ labels. Apply the six-point step
of Lemma~\ref{lem:stablifts}, using internal sets $1234,3456$
and the three triples $123,124,356$ extended by every old label.
The deficit is $(10+\Delta_{n\bmod4}-\Delta_{(n-6)\bmod4})/4=d$.

In the decomposition of $\mathcal H$, mark the two defining triples
of each first block. An unmarked triple meeting any such block has
at most two extensions. To see this, consider the first block it
meets in deletion order. No earlier block can supply a fourth
point, and the mixed and internal bounds in the proof of
Theorem~\ref{thm:classification} apply. An unmarked triple confined
to the seed has at most five extensions.

The three displayed triples cannot all be marked, since $123,356$
meet in one point and marked triples meet in zero or two.
If at least one is marked, connectivity by intersection gives an
unmarked one meeting a marked one. At least $n-6-2=n-8$ of its
extensions in $\G$ are absent from $\mathcal H$. If none is
marked, at least $3(n-11)\ge n-8$ extensions are absent, since
the three lists of extensions by old labels are disjoint.
Now $|\mathcal H|-|\G|=d$ gives the asserted bound.
\end{proof}

\section{The cost of witnessing failure}\label{sec:main-witness}

All six sets in the following family contain the point $5$.
We write a set by listing its elements.
\[
       \G=\{0125,0235,1245,0345,1345,2345\}.
\]
Yet there is a finite union-closed extension in which $5$ and
each of the other five points occur in strictly fewer than half
the sets. We call such an extension a \emph{witness}. How many
new labels does it take to produce one?

This is family $6b$ of Theorem~\ref{thm:smallmaxima}. It needs
exactly \textbf{seventeen auxiliary labels}. Every other maximum
non-FC family on $n\ge5$ labels needs at most sixteen, including
the first four-point lift of $6b$ and all its subsequent lifts.
Theorem~\ref{thm:witness}
and Proposition~\ref{prop:sixteen} give the constructions.
The key to a uniform bound is that lifts can reuse the same
auxiliary labels. Two tests on a common cube can be imposed
together by intersection. If the sets they omit are disjoint,
their balances add exactly, since the cube itself is balanced.

\head{Six compulsory families}
Let $V=\{0,\ldots,5\}$. Slice a witness $\mathcal W$ by its exact
auxiliary traces $T$ as in Lemma~\ref{lem:stablifts}, writing
$B_T=\{X\subseteq V:X\cup T\in\mathcal W\}$. Each slice is a test.
For each $i\in V$ consider the family
\[
 C_i=\{X\subseteq V:i\notin X\text{ or } i\in g\subseteq X
                         \text{ for some }g\in\G\}.
\]
The finite calculation in Theorem~\ref{thm:seventeen-lower}
finds, for each $i$, positive weights on $V$ for which $C_i$
is the \emph{only} possible slice of negative weighted balance.
Since the balances of the slices sum to a strictly negative
vector, all six types must occur. Each contains the empty set,
so $B_{\varnothing}$ lies in their intersection, the union
closure $E$ of $\G$ including the empty union. All nonempty
unions are compulsory. The weights now give explicit lower
bounds on the number of traces of each type. In order from
$0$ to $5$ these bounds are
\[
             m=(3520,3520,5248,5392,5392,10031).
\]

\head{Why sixteen labels fall short}
Traces carrying different types are incomparable. Otherwise
union with the empty set in the larger slice forces it to
contain the smaller slice, which a singleton rules out.
Select $m_i$ traces of type $C_i$. Group types $2,3,4$ in
$\mathcal A$ and $0,1,5$ in $\mathcal B$, giving sizes
$a=16\,032$ and $b=17\,071$.

On $q$ auxiliary labels let $u,d$ be the uniform measures of
the upward and downward closures of $\mathcal A$. Their
intersection contains $\mathcal A$, while $\mathcal B$ avoids
both. Harris's inequality for oppositely monotone events gives
$a/2^q\le ud$ and $b/2^q\le(1-u)(1-d)$. Thus by Cauchy--Schwarz,
\[
 \frac{\sqrt a+\sqrt b}{2^{q/2}}
 \le \sqrt{ud}+\sqrt{(1-u)(1-d)}\le1.
\]
The numerator exceeds $256$, forcing $q\ge17$. Conversely,
the required copies fit in eighteen batches of at most $2^{11}$
each. Six labels distinguish the batches by distinct triples,
and eleven distinguish the copies within a batch. Unions
between batches then use at least four of the first six labels,
where we can put full cubes without changing the balances.

\head{Minimizing the number of sets}
There is another cost to having traces $S,T$ of different
types $C_i,C_j$. Their union carries the entire six-cube,
since every $X\subseteq V$ is the union of
$X\setminus\{i\}\in C_i$ and $X\cap\{i\}\in C_j$.
The smallest witness has just one such full slice, in addition
to the prescribed copies and $E$. Its size is
\[
             13+64+\sum_i m_i|C_i|=1\,380\,353 .
\]
If $U$ is the unique full trace, every pair of different types
must unite to $U$. The complements of their traces within $U$
are therefore disjoint across types. Type $i$ needs $m_i$
distinct nonempty complements, requiring at least
$\lceil\log_2(m_i+1)\rceil$ labels of its own. These six
requirements sum to \textbf{77}. Corollary~\ref{cor:seventeen-rows}
shows that this second bound is attained as well.

\head{What a projection loses}
The loss counts in the projection argument of~\cite{erasure}
suggest a quantitative question. If we erase auxiliary labels
until at most sixteen remain, how many sets of $\mathcal W$
must coalesce?

The same two groups give an answer for \emph{every} witness.
If two selected traces of different types become comparable,
their union projects to the larger image. Its full slice
duplicates every selected slice there. Discard all selections
at such images, making the comparisons before any discards.
At each other image of a selection keep one copy of its type. Removing the discarded slices leaves the
projection unchanged.

The surviving groups again satisfy the square-root inequality,
so the sum of the square roots of their sizes is at most
$2^{16/2}=256$. Even $320$ discards cannot suffice. By concavity
the smallest sum comes from discarding all $320$ from the
smaller group, and
\[
                 \sqrt{15\,712}+\sqrt{17\,071}>256.
\]
At least $321$ slices are therefore redundant after projection.
Each contains at least $40$ sets, so the loss is at least $321\cdot40=12\,840$
distinct sets, as stated in Corollary~\ref{cor:erase321}.

\section{The price of prescribing triples}\label{sec:main-mixed}

On ten labels, a non-FC family can contain nineteen four-sets
and four triples. Ask for a fifth triple and the maximum number
of four-sets falls to fifteen. On twelve labels the change is
smaller and comes earlier. Four triples can coexist with all
twenty-eight four-sets, a fifth costs one four-set, and a sixth
costs nothing more.

We prescribe the number of triples and may choose their positions.
A triple counts only when it is itself a generator.

\subsection*{The exact counts}
Let \(n\ge5\), and write
\[
       m_n=F(n)-1,\qquad T_n=\lfloor n/2\rfloor .
\]
These are the separate maxima for four-sets and triples,
respectively. For each possible number \(t\) of triples,
the table gives the largest number of four-sets in a non-FC
family on the same \(n\) labels. All sets of each size are
distinct.
\[
\begin{array}{c|ccc}
 n\bmod 4 & 0\le t\le T_n-2 & t=T_n-1 & t=T_n\\
 \hline
 0 & m_n & m_n-1 & m_n-1\\
 1 & m_n & m_n   & m_n-1\\
 2 & m_n & m_n   & m_n-4\\
 3 & m_n & m_n   & m_n-2
\end{array}
\]
Every entry is attained. Deleting four-sets preserves failure
of FC, so every smaller nonnegative count is attained too.
Thus only the last two columns can affect the four-set bound.
Theorem~\ref{thm:mixed-profile} in the appendix proves the table
and gives the maximum of \(q+\lambda t\) for any weight
\(\lambda\ge0\) on triples, where \(q\) counts the four-sets.

\subsection*{How many triples fit for free?}
Start with all \(m_n\) four-sets. The classification in
Theorem~\ref{thm:classification} tells us exactly where to
look for triples. At each first block \(a,b,x,c\), we can
include either or both of the triples \(abx,abc\) used to
construct the block. Every other triple meeting those four
labels would force abundance. The choices at successive
blocks are independent.

This reduces the question to the nine seeds on five through
eight labels. The largest numbers of compatible triples at
these four orders are \(1,2,2,2\), respectively. The choice
of seed matters. Of the four six-label seeds, one permits
two triples and the other three permit none.
Theorem~\ref{thm:mixed-max-triples} gives the allowed
collections on each seed and the finite checks that exclude
all other choices.

Each step back up adds four labels and room for two more
triples. Consequently the largest number of triples that can
coexist with \(m_n\) four-sets is \(T_n-1\) unless four divides
\(n\). In that case the eight-label seeds leave us two triples
short of \(T_n\).

\subsection*{One new label explains a loss of two four-sets}
Consider eleven labels. The separate maxima are twenty-four
four-sets and five triples. The preceding argument rules out
attaining both together. Could twenty-three four-sets coexist
with five triples?

Take a union-closed extension witnessing failure, with the
empty set included. Keep every member and make a second copy
of each nonempty member with a fresh label \(z\) adjoined.
The resulting family is union-closed. If there were \(h\)
nonempty members, every point of the original support occurred
in at most \(h/2\) of them. After copying, every such point
and \(z\) occur at most \(h\) times among \(2h+1\) members.

We can now prescribe all five new four-sets \(A+z\), one for
each triple \(A\), \emph{and keep the five triples}. This would
give twenty-eight four-sets and five triples on twelve labels.
We have just seen that twenty-eight leave room for only four
triples. So on eleven labels the maximum with five triples
is at most twenty-two.

Whenever $n\equiv3\pmod4$ the same argument costs two four-sets.
Copying adds $T_n$ four-sets while the maximum grows by only
$T_n-1$. Keeping the triples costs one further set. For equality,
start with a triple on three labels and repeatedly add a first
block with both its triples (Theorem~\ref{thm:mixed-profile}).

The even orders have a different constraint. By Long's
classification~\cite{longtriples}, a connected component of
\(j\) triples in a non-FC triple system uses either \(2j\)
or \(2j+1\) labels. With \(n/2\) triples there is no room
for the extra label. The component bound of
Lemma~\ref{lem:double} then favors pairs of triples on four
labels. When \(n\equiv2\pmod4\), the number of triples is
odd, so at least one component must use three triples on six
labels. This is the source of the largest loss in the table.
Corollary~\ref{cor:mixed-even} describes and counts all
families attaining the last column at even orders.

\clearpage
\section{Verification and further questions}\label{sec:verification}

The exact formula refines the leading term $n^2/4$ for four-sets~\cite{liu,faviel,longnote,longuniform}.
The two main theorems use the following inputs and checks.

\paragraph{Catalogue and triple inputs.}
We use Long's classification of non-FC triples~\cite[Theorem~1]{longtriples}
and Liu's catalogues~\cite{liu,release}. For the latter we use the
seven-label list and the eight-label list from nine blocks onward.
The supplement compares the $309$ and $68$ input rows with Liu's
published index. This checks transcription. Completeness of these
lists is an input to the proof.

\paragraph{Finite computations.}
The \href{https://github.com/efaviel/systems-theology/tree/main/research/papers/frankl-four-sets}{public supplement}
contains the inputs, proofs, source files and replay instructions.
Run \texttt{pwsh -NoProfile -File checks/run.ps1} in the paper
directory. Python and C++ programs check the local inequalities
and finite searches using integer or rational arithmetic.
For instance, the twelve-label pair search at equality reaches
$3\,586$ completions. Of these, $22$ have a first block and the
other $3\,564$ fall into $124$ certified FC classes.
The last step in the mixed calculation excludes $98$ minimal
forbidden orbits over ten small families. The reductions explaining
why these computations suffice are given in the technical appendices.

\paragraph{Formalization.}
The \href{https://github.com/efaviel/systems-theology/tree/main/research/papers/frankl-four-sets/lean}{34 Lean modules}
use Lean 4.36.0 with the dependencies pinned in the repository.
After building the three dependencies listed in the supplement, run
\texttt{pwsh -NoProfile -File replay-lean.ps1}. The declaration
\texttt{seeds13} in \texttt{CriticalThreshold.lean}
proves the induction and the least permanent indices from the local
criterion of Theorem~\ref{thm:density} and four numerical upper bounds.
Those five hypotheses are established outside Lean.
Other modules verify selected local estimates, counting identities,
transport of isomorphism classes given a first-block decomposition,
and weighted pair recovery for ordered lifts. The finite catalogues, allocation
searches and full classification require the separate evidence above.

\paragraph{Research and writing.}
Elijah Faviel directed the research. OpenAI Codex generated much
of the manuscript and contributed to the mathematical arguments,
literature searches, counterexample searches, certificate generation,
Lean proofs and revision. Separate review passes checked the
twelve-label search, the witness construction and the exposition.

\paragraph{Further questions.}
Which features of an extremal family persist in every family one
block below maximum? Proposition~\ref{prop:far} shows why the answer can change
within just a few blocks. For the seed $6b$, we know the two
minima for the size of a witness, but they require different
constructions. How few sets are possible with exactly
seventeen extra labels? How much must one lose when projecting such
a witness to sixteen? Corollary~\ref{cor:erase321} gives a lower
bound, and the sharp value is still to be determined.

\clearpage
\appendix
\fancyhead[R]{\small\sffamily\color{accent}Technical appendices}
\let\paperbody\normalsize
\let\normalsize\small
\normalsize
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\section{Replacing triples by four-sets}\label{app:local}
\begin{theorem}\label{thm:main}
Let $\T$ be a nonempty finite triple system on its support $V$. Give each $T\in\T$ a finite set $S_T$ of points outside $T$, and form
\[
   \G=\{T+y:T\in\T,\ y\in S_T\}.
\]
If $\T$ is FC and $\abs{S_T}\ge7$ for every $T$, then $\G$ is FC. The integer seven is best possible. If all $S_T$ are disjoint from $V$ and have size at least seven, then $\G$ is FC if and only if $\T$ is FC.
\end{theorem}

For example, the triples $123,124,125$ are FC. Even if the three triples use 21 different new points, the resulting 21 four-sets force an abundant point on their support. With six private points for each triple, the resulting 18 four-sets admit an extension in which every original point is rare.

The proof uses Long's classification of triple systems~\cite{longtriples} and the allocation inequality of Lemma~\ref{lem:pay}.

\section{From triples to four-sets}

Long's classification \cite[Theorem~1 and Tables~1, 2]{longtriples} implies that every FC triple system contains a copy of one of the seventeen systems in Table~\ref{tab:charges}. We use his names for the systems. The table gives integer incidence masses chosen for the additional constraints below. These masses have no prescribed normalization across rows.

\begin{lemma}\label{lem:tables}
For each pattern $\pp$ in Table~\ref{tab:charges} on its own support $V_0$, the masses have positive vertex sums, satisfy \eqref{eq:alloc} on triples, and obey
\begin{equation}\label{eq:seven}
 7w(J)\ge(2^{\abs J}-1)w(T)\quad(J\subseteq T\in\pp),
 \qquad
 7w_v\ge w(T)\quad(v\in V_0,\ T\in\pp).
\end{equation}
\end{lemma}

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}l>{\ttfamily}l>{\ttfamily}l@{}}
\toprule
ID & \normalfont Triples & \normalfont Masses in displayed point order\\
\midrule
M1 & 123 124 134 & 0,1,1 / 1,1,1 / 1,1,1 \\
M2 & 123 124 125 & 1,1,2 / 1,1,2 / 1,1,2 \\
M3 & 123 134 145 & 3,5,3 / 3,4,4 / 2,3,5 \\
M4 & 123 134 156 & 19,32,22 / 17,20,28 / 18,27,27 \\
M5 & 123 145 167 & 2,3,3 / 2,3,3 / 2,3,3 \\
T1 & 123 124 345 & 6,9,10 / 9,6,8 / 8,10,12 \\
T2 & 123 345 156 & 4,6,5 / 4,6,4 / 5,5,6 \\
X & 127 348 569 789 & 3,3,2 / 3,3,2 / 3,3,2 / 4,4,4 \\
D & 125 346 578 678 & 3,3,2 / 3,3,2 / 4,3,3 / 4,3,3 \\
E & 123 124 356 567 & 2,2,2 / 1,1,2 / 2,2,2 / 1,1,2 \\
4 & 135 237 458 678 & 6,5,5 / 6,4,4 / 6,4,4 / 6,5,5 \\
E1 & 123 124 356 467 & 9,9,10 / 6,6,8 / 8,12,10 / 10,8,12 \\
E2 & 123 124 356 456 & 3,3,4 / 3,3,2 / 2,3,3 / 4,3,3 \\
P & 123 345 567 789 9ab & 6,6,4 / 8,9,7 / 8,9,8 / 7,9,8 / 4,6,6 \\
Z & 123 124 356 678 79a & 24,24,24 / 12,12,24 / 33,39,32 / 28,32,36 / 16,24,24 \\
Y & 124 346 578 678 129 & 2,2,2 / 2,2,2 / 2,1,1 / 2,2,2 / 1,1,2 \\
C & 123 345 567 789 19a & 4,6,5 / 4,6,4 / 5,6,4 / 5,6,4 / 5,5,6 \\
\bottomrule
\end{tabular}
\caption{The patterns of \cite[Table~2]{longtriples} with incidence certificates for seven leaves. The letters \texttt{a} and \texttt{b} stand for 10 and 11. Each group of three integers is read from left to right on the corresponding triple.}
\label{tab:charges}
\end{table}

\begin{proof}
For triples, \eqref{eq:alloc} reduces to two kinds of tests. If $S$ contains the two mates of $v$ on an incident triple, admissibility forces $S$ to equal that pair. In every other case the left side is additive over the points of $S$, so singleton tests suffice. Write $p(v,x)=\sum_{T\supseteq\{v,x\}}a_{vT}$ for $v\ne x$. Perform the following checks on each row.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Sum at each point and check $w_v>0$ and $p(v,x)\le w_x$ for every $x\ne v$.
\item For each $T=\{v,x,z\}$ and each choice of $v$, check
\[
 p(v,x)+p(v,z)+a_{vT}\le w_x+w_z .
\]
\item Check $7\min_v w_v\ge\max_T w(T)$ and $7(w_x+w_z)\ge3w(T)$ for all pairs in every $T$.
\end{enumerate}
All tests pass by substitution. For example, M2 has vertex weights $3,3,2,2,2$. At point $1$ on $123$ the pair test reads $3+1+1\le3+2$, and at point $3$ it reads $2+2+2\le3+3$. The empty and full cases of the first inequality in \eqref{eq:seven} are identities. The accompanying checker also runs the unreduced admissible-set tests.
\end{proof}

\section{How much does a shared leaf save?}

A common leaf belongs to every $S_T$. It necessarily lies outside $V$. We give one such leaf enough weight to do more work than a private leaf.

\begin{theorem}[Sharp tradeoff]\label{thm:mixed}
Fix integers $k\ge1$ and $0\le c\le k$. Consider all FC triple systems $\T$ and all extensions as in Theorem~\ref{thm:main} with at least $k$ leaves per triple, at least $c$ of them common to every triple. The extended family is guaranteed to be FC if and only if
\begin{equation}\label{eq:mixed}
 3k+2c\ge21.
\end{equation}
\end{theorem}

The minimal sufficient pairs $(k,c)$ are $(7,0),(6,2),(5,3)$. Thus five common leaves suffice, and even five leaves per triple with just three shared by all suffice. A failure of \eqref{eq:mixed} means that some extension fails, with no assertion about every extension.

\begin{proof}[Proof of sufficiency]
Choose $\pp\subseteq\T$ from Table~\ref{tab:charges}. It suffices to treat the four-sets arising from $\pp$, since FC is inherited by superfamilies. Write $V_0=\bigcup\pp$, $m=\abs\pp$ and $M=\max_{T\in\pp}w(T)$. Take those four-sets together with $\pp$ as the pattern $\E$ in the proof of Lemma~\ref{lem:pay}. Use the table masses on $V_0$, giving zero mass at these points to every four-set. Admissible tests there restrict to admissible tests on $V_0$ with unchanged left side and weakly smaller right side.

Select $c$ common leaves. For each other point $y$ outside $V_0$ in the support choose $T_y$ maximizing $w(T)$ over $T\in\pp$ with $y\in S_T$. Assign mass $w(T_y)/7$ only on $T_y+y$. The first part of \eqref{eq:seven} at $S\cap T_y$ proves \eqref{eq:alloc} there.

At each selected $y$, assign mass $u=5M/(21m)$ on each $T+y$ for $T\in\pp$. Its weight is $5M/21$. Every other leaf of $T$ has weight at least $w(T)/7$, even inside $V_0$ by \eqref{eq:seven}. Thus
\[
 \sum_{y\in S_T}w_y\ \ge\
 \left(\frac{k-c}{7}+\frac{5c}{21}\right)w(T)
 =\frac{3k+2c}{21}w(T)\ \ge\ w(T).
\]
The missing rows are paid. For $c=0$, Lemma~\ref{lem:pay} already proves the assertion. For $c>0$ we replace only the actual-row bound for arrivals centered at a selected $y$. We combine the payments at rows having the same trace outside $V_0\cup\{y\}$.

\smallskip\noindent\textbf{Available endpoints.}
Use the enlarged family and minimal receiving rows of the lemma. An arrival centered at $y$ cannot go to a missing row, since every cause of a missing row is a triple in $\pp$ and must contain every arriving center. At an actual row $Y$ containing $y$, put $R=Y\setminus(V_0\cup\{y\})$. Let $S(Y,y)$ consist of the $i\in V_0\cap Y$ satisfying both conditions below.
\begin{enumerate}
\item Every actual subrow of $Y$ containing $y$ contains $i$.
\item Some actual $X$ with $R\subseteq X\subseteq Y$ omits $i$.
\end{enumerate}

Every such $i$ gives an upper endpoint at $Y$. It cannot be reserved for a missing row $Y-i=X'\cup T$, since the actual $X'$ would contain $y$ but omit $i$. An arrival with a different center cannot have $i$ in its difference, since its difference excludes $y$ and its source would then contain $y$ without $i$. Here we used that every positive incidence at any other center is supported on $V_0$ together with at most that center. Nor can two distinct selected leaves $y,z$ claim the same endpoint. The witness $X$ in condition 2 for $y$ contains $z$, contradicting condition 1 for $z$.

Write $S=S(Y,y)$. For an arrival at $Y$ centered at $y$, its difference with $y$ removed is a nonempty subset of $S$, by minimality and the source itself. It lies in the sending triple. Moreover, if a pattern triple $T$ lies in $Y$, then $T+y$ is an actual subrow and $S\subseteq T$. Thus no triple is properly contained in $S$. The available weight less the amount sent from $y$ is at least
\[
 L(S)=w(S)-u\sum_{T\in\pp}(2^{\abs{S\cap T}}-1).
\]

\smallskip\noindent\textbf{The exceptional rows.}
For each table entry, inspect every nonempty $S\subseteq V_0$ that does not properly contain a pattern triple. Evaluate $21m L(S)$ in integers by multiplying $w(S)$ by $21m$ and subtracting $5M$ times the indicated sum. The 3,754 tests give just the negative cases below. Write $I=\bigcap_{T\in\pp}T$. The last column minimizes $63L(S)$ over the tested $S$ missing at least one point of $I$.
\begin{center}
\begin{tabular}{@{}lclrrrr@{}}
\toprule
ID & $I$ & $S$ with $L(S)<0$ & $63u$ & $-63L(S)$ & $63L(I)$ & Minimum\\
\midrule
M1 & $1$ & $123,124,134$ & 30 & 12 & 36 & 66\\
M2 & $12$ & $123,124,125$ & 40 & 16 & 18 & 69\\
M3 & $1$ & $134$ & 110 & 44 & 174 & 205\\
\bottomrule
\end{tabular}
\end{center}

Fix $y,R$ and write $Y_A=R\cup A\cup\{y\}$ for $A\subseteq V_0$. Suppose an actual row receives more from $y$ than its available weight. Then $S$ is an exceptional triple $T$ as in the table, and the row is exactly $Y_T$. Indeed, any additional point of $V_0$ would complete another pattern triple, forcing $S$ into the intersection of two distinct triples. The excess is less than $u$. Since every payment is one unit $u$, every possible difference counted in the bound must occur. In particular, for each $i\in I$ there is an actual source $X_i=R\cup(T-i)$ with $X_i+y$ absent. Also $Y_{V_0}$ is actual by adjoining the generators $T'+y$ for all $T'\in\pp$.

If condition 1 fails for some $i\in I$ at $Y_{V_0}$, unite the offending subrow with $X_i$. This gives a choice of $D\subseteq V_0\setminus T$ with $Z=X_i\cup D\cup\{y\}$ actual. Choose $D$ inclusion-minimal. It is nonempty. Each $j\in D$ satisfies condition 1 at $Z$ since otherwise union with $X_i$ contradicts minimality. Condition 2 follows from $X_i$. Hence $S(Z,y)$ is nonempty and misses $i$. The last column provides enough weight for every excess in the group combined, since their scaled sum is at most $36,48,44$ respectively.

Otherwise condition 1 holds on $I$ at $Y_{V_0}$. Condition 2 follows from the $X_i$, and the rows $T'+y$ force $S(Y_{V_0},y)\subseteq I$. Hence $S(Y_{V_0},y)=I$. For M1 and M3 this row alone pays all excesses. For M2 consider also the two rows obtained from $Y_T$ by adjoining either of the other two points of $V_0\setminus T$. Each is actual by union with a generator. Condition 1 passes to these subrows, the $X_i$ still supply condition 2, and the two triples in each have intersection $I$. All three rows therefore give $S=I$, with scaled slack $3\cdot18>48$.

In each case the selected center's charges are covered over fixed $y,R$, without reusing an endpoint. Summing as in Lemma~\ref{lem:pay} proves sufficiency.
\end{proof}

\begin{proof}[Converse for external leaves]
Suppose that $\T$ is non-FC. Choose a witnessing extension $\A$, adjoining the empty set if needed. Relabel auxiliary points so that no point of $L=\bigcup_T S_T$ occurs in $\A$. This is possible because $V\cap L=\varnothing$. Use the extension
\[
 \{\varnothing\}\ \cup\
 \{X\cup J:X\in\A,\ X\ne\varnothing,\ J\subseteq L\}.
\]
It is union-closed and contains $\G$. Write $\abs\A=m+1$. Every original point occurs in at most $m/2$ nonempty rows of $\A$. In the displayed family it thus occurs in at most $m2^{\abs L}/2$ rows, and each new point occurs in exactly that many. The total is $1+m2^{\abs L}$, so all these points are rare. The construction works for any nonempty leaf sets outside $V$, regardless of their sizes.
\end{proof}

\begin{corollary}\label{cor:forest}
Let $\G$ be a non-FC family of four-sets. Connect two triples when they intersect. Among the triples $T$ with at least seven distinct $y$ such that $T+y\in\G$, each connected component is isomorphic to one of the following seven shapes.
\[
\begin{aligned}
 P_j &: \text{the first }j\text{ triples of }123,345,567,789 &&(1\le j\le4),\\
 D_j &: \text{the first }j\text{ triples of }123,124,356,678 &&(2\le j\le4).
\end{aligned}
\]
In particular on $n$ labels there are at most $\lfloor n/2\rfloor$ such triples.
\end{corollary}
\begin{proof}
If nonempty, this triple system is non-FC by the sufficient part of Theorem~\ref{thm:main}. Apply Long's classification \cite{longtriples}. The two displayed types use $2j+1$ and $2j$ points respectively, and different components have disjoint supports.
\end{proof}

\section{Why six private leaves and four common leaves can fail}

We give a single calculation covering both bounds. Take the FC system M2 on centers $1,2$ and tips $3,4,5$. Give each triple $c$ common leaves and $d$ further private leaves unique to that triple, all outside the original support. Put $k=c+d\ge1$. This produces $3k$ four-sets, with support $W$ of size $n=5+c+3d$.

\begin{lemma}\label{lem:sharp}
The resulting four-sets are non-FC whenever
\begin{equation}\label{eq:negative}
  d/7+6c/25<1.
\end{equation}
\end{lemma}

\begin{proof}
For a point $v$ let $I_v$ consist of the three triples when $v$ is a center, and all incident four-sets otherwise. Form
\[
 \mathcal B_v=\{S\subseteq W:v\notin S\ \text{or}\ (\exists e\in I_v)\ e\subseteq S\}.
\]
Each family contains all the four-sets. It is union-closed because a union containing $v$ inherits a member of $I_v$ from one of its inputs.

The balance at a point is the number of rows containing it minus the number omitting it. Work first on $\bigcup I_v$ of size $s_v$. The local balances are as follows, with unmentioned entries zero.
\begin{center}
\small
\begin{tabular}{@{}lcll@{}}
\toprule
Point $v$ & $s_v$ & At $v$ & At each indicated other point \\
\midrule
Center & $5$ & $-9$ & Other center $7$, tips $1$ \\
Tip & $3+k$ & $-(3\cdot 2^k+1)$ & Centers $2^k-1$, incident leaves $1$ \\
Private leaf & $4$ & $-7$ & Its two centers and tip $1$ \\
Common leaf & $6$ & $-25$ & Centers $7$, tips $1$ \\
\bottomrule
\end{tabular}
\end{center}

For example, a tip test has $4\cdot 2^k$ local rows missing that tip. The rows containing it must contain both centers and a nonempty set of its leaves, giving $2^k-1$ choices. The center and common-leaf tests similarly use the seven nonempty subsets of the tips. Points outside the local support are free, multiplying the listed balances by $2^{n-s_v}$.

Choose positive rationals $p>1/7$ and $q>3/25$ so close to these endpoints that $dp+2cq<1$. Choose a positive rational $a$ satisfying
\[
 3(2^k-1)+3dp+7cq < 2a < 3\cdot 2^k+1-dp-cq .
\]
The interval has length $4(1-dp-2cq)>0$. Give centers, tips, private leaves and common leaves coefficients $a,1,p,q$, respectively. For each point use its coefficient times $2^{s_v}$ copies of $\mathcal B_v$, clearing denominators by a common multiplier. After dividing the total balances by this multiplier and by $2^n$, we obtain
\[
\begin{array}{ll}
 \text{center}&-2a+3(2^k-1)+3dp+7cq,\\
 \text{tip}&2a-(3\cdot 2^k+1)+dp+cq,\\
 \text{private leaf}&1-7p,\\
 \text{common leaf}&3-25q.
\end{array}
\]
All are negative whenever the corresponding points occur.

To realize an ordinary extension, take the union closure of the generators, including the empty set, as the untagged layer. Repeat the whole list of copies enough times that the untagged balances cannot cancel the strict deficits. Assign each copy a distinct tag of the same positive size on a disjoint auxiliary set, enlarging the latter as needed. Include each row of a copy joined with its tag. For every larger tag include the entire cube on $W$ joined with that tag. The untagged layer lies in every test. Distinct tags of the chosen size have a strictly larger union. These facts and closure of each test prove union closure. The larger tags have zero balance on $W$, proving the claim.
\end{proof}

To finish necessity in Theorem~\ref{thm:mixed}, suppose $3k+2c<21$ and put $d=k-c$. Then $3d+5c\le20$ and $c\le4$. Therefore
\[
 21(d/7+6c/25)=3d+5c+c/25\le20+4/25<21.
\]
Lemma~\ref{lem:sharp} supplies a failing extension. In particular $(d,c)=(6,0)$ and $(0,4)$ prove both endpoint claims.

\paragraph{A concrete witness.}
For six private leaves per triple, use 1,247 copies per center, 208 per tip and one per leaf. The combined balances in units of $2^{18}$ are $-1,-3,-1$ respectively. There are $3,136$ copies, so seven-point tags on fourteen new points suffice. The untagged layer has $2^{18}$ members because each private leaf identifies its generating four-set. Its balance is strictly below $2^{18}$ at every point. The resulting extension has $72{,}708{,}259{,}840$ distinct rows on $37$ points. The largest balance on the original $23$ points is $-2$.

\section{Average overlap with the other triples}

The choices shared by one pair of triples may be quite different from those
shared by another pair. We can count these overlaps separately.

\begin{theorem}\label{thm:pairaverage}
Suppose $\T$ contains a pattern $\pp$ in Table~\ref{tab:charges}.
Put $V_0=\bigcup\pp$ and $m=\abs\pp$. For each $T\in\pp$ define
\[
 d_T=\abs{S_T},\qquad
 b_T=\frac{1}{m-1}\sum_{U\in\pp\setminus\{T\}}
       \abs{(S_T\cap S_U)\setminus V_0}.
\]
If $3d_T+2b_T\ge21$ at every $T\in\pp$, then $\G$ is FC.
\end{theorem}

\begin{proof}
Use the weights of Lemma~\ref{lem:tables}. As in the proof of
Theorem~\ref{thm:mixed}, it suffices to consider the generators arising
from $\pp$. A leaf $y$ outside $V_0$ has profile
$P=\{T\in\pp:y\in S_T\}$. We will give it a single price $p(P)$ such that
\begin{equation}\label{eq:profilebound}
 21(m-1)p(P)\ \ge\
 \big(3(m-1)+2(\abs P-1)\big)\max_{T\in P}w(T).
\end{equation}
The case $P=\pp$ uses exactly the pooling argument of
Theorem~\ref{thm:mixed}, at price $5\max_T w(T)/21$.
That argument is valid for every such leaf concurrently.
The other centers still have all positive incidences supported on $V_0$
together with at most the center itself.

For a nonempty proper profile take the largest of the following prices,
using just the corresponding incidence masses at $y$.
Each $T\in P$ offers $w(T)/7$ on $T+y$ by \eqref{eq:seven}.
For each distinct pair $T,U\in P$ put $h=2^{\abs{T\cap U}}-1$ and take
\[
 x_T=\frac{7w(T)-h w(U)}{49-h^2},\qquad
 x_U=\frac{7w(U)-h w(T)}{49-h^2}.
\]
Assign these masses to $T+y,U+y$ respectively. The pair price is
\[
 x_T+x_U=\frac{w(T)+w(U)}{7+h}.
\]
The two equations $7x_T+h x_U=w(T)$ and
$h x_T+7x_U=w(U)$ give equality on the two triple tests.

Here are the remaining finite checks by substitution from
Table~\ref{tab:charges}. Each $x_T,x_U$ is nonnegative. For each nonempty
$J\subseteq T\cup U$ with neither $T$ nor $U$ a proper subset of $J$, check
\[
 (2^{\abs{J\cap T}}-1)x_T+(2^{\abs{J\cap U}}-1)x_U\le w(J).
\]
This gives \eqref{eq:alloc} at $y$ by intersecting its test set with
$T\cup U$. Other incident generators can only remove tests.
For each nonempty proper profile take the maximum of the singleton and pair
prices above and check \eqref{eq:profilebound}.
The accompanying integer checker performs both loops.
No optimization over incidence masses is needed.

Each interior leaf of $T$ contributes at least $w(T)/7$ by
\eqref{eq:seven}. Each exterior leaf contributes at least this amount
plus $2(\abs P-1)w(T)/(21(m-1))$. Summing the latter bonuses counts
each overlap with $T$ once. Thus the leaves of $T$ pay at least
$(3d_T+2b_T)w(T)/21\ge w(T)$, as required in Lemma~\ref{lem:pay}.
\end{proof}

\begin{corollary}\label{cor:pairoverlap}
Fix integers $k\ge1$ and $0\le c\le k$.
For all FC triple systems, require at least $k$ choices per triple
and at least $c$ choices outside the original triple support in common
to each pair of triples. The exact condition for a
universal FC guarantee is $3k+2c\ge21$.
\end{corollary}

\begin{proof}
Choose a pattern by Long's classification. Every $b_T$ in
Theorem~\ref{thm:pairaverage} is at least $c$.
The examples for necessity in Theorem~\ref{thm:mixed} have $c$ choices
common to the whole system, hence to each pair.
\end{proof}

\section{The first support on which replacement can fail}\label{sec:joint}

Count only points used by the prescribed four-sets. An extension witnessing failure may still use any finite number of auxiliary points. This distinction allows a precise answer even when the leaves of different triples overlap or are themselves points of other triples.

\begin{theorem}[Minimum support, computer-assisted]\label{thm:joint}
Let $k\ge1$ and $0\le c\le k$ be integers. Among all replacements of an FC triple system with at least $k$ distinct leaves at each triple and at least $c$ leaves common to the whole system, let $N(k,c)$ be the least support size for which the resulting four-sets can be non-FC. Then
\[
\begin{array}{c|rrrrrrr}
 &\multicolumn{7}{c}{c}\\
 k&0&1&2&3&4&5&6\\ \hline
1&4&5\\
2&5&5&6\\
3&6&6&7&8\\
4&7&7&7&8&9\\
5&11&11&12&\infty&\infty&\infty\\
6&15&15&\infty&\infty&\infty&\infty&\infty
\end{array}
\]
For $k\ge7$ every entry is infinite. In particular the guarantee holds on at most $n$ points exactly when $n<N(k,c)$.
\end{theorem}

Five extensions always suffice through ten points, and six always suffice through fourteen. The first failure with six leaves occurs on fifteen points even with one common leaf. Take $123,124,125$, include $1245$, extend $123$ by each of $6,\ldots,11$ and both other triples by each of $11,\ldots,15$. The common leaf is $11$. The verification below gives a strict deficit at all fifteen points.

\subsection{The finite tests}

It suffices to consider each of the seventeen patterns $\pp$ in Table~\ref{tab:charges}. Indeed, restricting to such a pattern preserves the lower bounds on all leaf counts and cannot increase support. Conversely each pattern is FC. We may use every available leaf $y$ with $T+y\in\G$, since including an additional incidence creates no new generator in this case.

Write $V_0=\bigcup\pp$, $m=\abs{V_0}$, and $u=n-m$. Call extensions inside $V_0$ interior. For a branch of the computation specify disjoint lists $A,B$ of interior four-sets required to be present and absent, respectively, in the generator family. An absence says nothing about the containing union-closed family. Assign incidence masses to $\pp\cup A$ and verify \eqref{eq:alloc} for every admissible subset of $V_0$. At those points all other incidences have mass zero. Adjoining the remaining actual generators then preserves each test.

The proof of Lemma~\ref{lem:pay} lets us replace the cost $w(T)$ of a missing row caused by $T$ by
\[
 C_T=\max_{v\in T}\sum_{\substack{t\in\pp\cup A\\v\in t}}
          2^{\abs{t\cap T}-1}a_{vt}\le w(T).
\]
Indeed, all differences lie in $T$ and contain the same $b\ge1$ centers. The multiplicity bound gives $b2^{1-b}C_T\le C_T$. The last inequality in the display uses admissibility of $T-v$ at $v$.

An exterior point has profile $P\subseteq\pp$ consisting of the triples it extends. For every nonempty $Q\subseteq P$, give it masses $b_t$ on $t+y$, $t\in Q$, and no others. Check
\[
 \sum_{t\in Q}(2^{\abs{S\cap t}}-1)b_t\le w(S)
\]
on all $S\subseteq\bigcup Q$ containing no member of $Q$ properly. This suffices by restriction of any admissible test. The checker uses the largest feasible equal masses and, where given, a second rational allocation. Write $p(P)$ for the largest total mass obtained over all these choices. The point can attain this price independently of the other exterior points. In particular $p$ is nondecreasing under inclusion.

For a target $T$ let $I_T$ be the interior leaves required by $A$ and $J_T$ those allowed by $B$. We select $k$ leaves including $I_T$ in the tested cases, where $\abs{I_T}\le k$. For each possible exterior count
\[
 \max(0,k-\abs{J_T})\le r\le\min(u,k-\abs{I_T})
\]
the interior weight is at least $w(I_T)$ plus the sum of the $k-r-\abs{I_T}$ smallest weights in $J_T\setminus I_T$. At least
\[
 d_U=\max(0,r+k-u-\abs{J_U})
\]
of the selected exterior leaves must also extend $U$ for each $U\in\pp\setminus\{T\}$. Indeed at most $u-r$ exterior points lie outside the selection.

By monotonicity we can discard surplus incidences for this estimate. The least price for the remaining demands is $D_T(r,d)$, computed by
\[
 D_T(0,0)=0,\qquad D_T(r,d)=\min_L
   \bigl[p(\{T\}\cup L)+D_T(r-1,d-\mathbf 1_L)\bigr].
\]
Here $L$ ranges over subsets of the other triples such that $0\le d-\mathbf1_L\le r-1$ coordinatewise. The recurrence simply chooses the profile of the first remaining point. For every $T$ and $r$ the sum of this minimum and the interior bound must reach $C_T$. The price is chosen once per point. Minimizing over possible profiles in the proof does not require assigning different weights to the same point.

\subsection{Five leaves on ten points and six on fourteen}

We record the complete test for coverage, since a successful allocation in each listed case would be insufficient if the list omitted a possible pattern of interior leaves. The variables are the distinct interior four-sets extending any triple in $\pp$. The same variable is used whenever two triples give the same set. A valid assignment must give each triple at least $k-u$ interior leaves. A checked allocation covers any assignment containing its required sets and avoiding its excluded sets.

Starting with the empty assignment, stop a branch when some triple has too few possible leaves or an allocation already covers the whole branch. Otherwise split on a remaining variable in an uncontradicted allocation and try both values. An uncovered feasible assignment would cause failure. This gives a finite check independent of the method used to find the allocations.

At $(n,k)=(10,5)$ the pattern P has eleven points and is absent. At $(14,6)$, for M1 through M5, T1 and T2 we first enumerate every assignment of the interior variables, at most twelve binary choices per pattern. With $r_T$ equal to six minus the number of interior leaves of $T$, the preceding demand from $U$ is $(r_T+r_U-u)_+$, where $x_+=\max(0,x)$. The original masses settle all but 34 of 4,922 assignments. We supply separate allocations for the remaining 34. The following totals include these allocations. The first-pass enumeration for the seven small patterns is separate.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$(n,k)$ & Allocations & Interior tests & Exterior tests & Price bounds & Tree nodes\\
\midrule
$(10,5)$ & 52 & 34,413 & 40,439 & 475 & 214\\
$(14,6)$ & 219 & 329,508 & 415,530 & 4,283 & 3,006\\
\bottomrule
\end{tabular}
\end{center}
Every branch is covered. For example, in X on fourteen points the triple $789$ must have a leaf in its nine-point pattern. The unique arm containing that leaf must also have an interior leaf. The six choices in each step give 36 cases. The computation checks coverage without requiring this particular order.

\subsection{The extra constraint of two common leaves}

For $(k,c)=(5,2)$ it remains to exclude failure on eleven points. Use the original table and allow the price $5\max_T w(T)/21$ for a full profile by the pooling proof of Theorem~\ref{thm:mixed}. Whenever this improves the price, as it does on M1, M2 and M3, use it at \emph{every} point of full profile. Pooling still works because an arrival at any other exterior center has difference supported inside $V_0$ together with that other center. At interior centers only the original triple masses are used.

Three patterns have fewer than two exterior points available. Nine others pass the price test on every $T$ using two full profiles and three further leaves at $w(T)/7$ each. For M1, M2, M3, M4 and T1 there are respectively $2,8,16,256,32$ interior assignments. Let $r_T$ now denote five minus the number of interior leaves. All $r_T$ are at least two. Use all these interior leaves and two common exterior leaves. Among the other $r_T-2$ exterior choices for $T$, the demand from $U$ is at least $(r_T+r_U-u-2)_+$. Apply the same recurrence with these demands.

Of these 314 cases, only five for M3 and one for T1 require separate incidence masses. They pass the general test above without using the common leaves. Thus $N(5,2)\ge12$.

\subsection{The two small flow certificates}\label{sec:flows}

Every example needs at least $\max(k+3,4+c)$ points. Attaining $4+c$ requires M1, the only pattern on four points. At $(3,2)$ on six points this forces both common leaves and $1234$. At $(3,3),(4,3),(4,4)$ on $4+c$ points it gives at least three common leaves. To rule out these cases it suffices to prove FC for M1 with two common leaves and $1234$, and for M1 with three common leaves. In increasing label order on the original pattern followed by its exterior leaves, the weights are respectively
\[
 (19,15,15,16,8,14),\qquad (15,12,12,12,8,8,8).
\]
These weights come from Liu's positive records~\cite{release}. We verify them directly.

Fix the trace on auxiliary points. The resulting rows on the $n$ original points form a union-closed family stable under adjoining any generator. We prove their total cost is nonnegative for row costs $2w(X)-w([n])$. Summing over traces then excludes simultaneous strict deficits. For each negative cost insert a source arc of capacity its absolute value. For each positive cost insert a sink arc of that capacity. Let $M$ be the sum of the source capacities. Use capacity $M$ for every constraint forcing a row in or out, and for implications $X\to X\cup g$ for every generator or forced-in row $g$.

A valid selection of negative total cost would give a cut of capacity below $M$, with selected rows on the source side. An integral flow of value $M$ therefore closes the branch. Otherwise the source-reachable residual cut selects a negative-cost family satisfying the current implications. If two selected rows have missing union, branch on including or excluding one of the two rows. It is undecided since a forced-in row would already imply this union. These branches exhaust all possibilities. Every terminal node closes by flow in the two trees, which have respectively 143 and 1,687 nodes.

\subsection{Attaining every finite entry}

Use the following twelve systems. For M1 take $123,124,134$ and for M2 take $123,124,125$, always in the given order. Each of the last three leaf columns lists exterior leaves, with $a,b,c,d,e,f$ denoting $10,\ldots,15$. In the interior column $I=1234$, $J=1235$, $K=1245$. A dot means an empty list. A listed interior set serves every triple it contains. In each case $s$ is the maximum signed balance $2\deg(v)-|\A|$ on the original points of the extension.
\begin{center}
\small
\begin{tabular}{@{}rrrllcccr@{}}
\toprule
$k$&$c$&$n$&Pattern&Interior&First&Second&Third&$s$\\
\midrule
1&0&4&M1&$I$&.&.&.&$-4$\\
2&0&5&M2&$I,J,K$&.&.&.&$-2$\\
2&1&5&M1&$I$&5&5&5&$-4$\\
2&2&6&M1&.&56&56&56&$-5$\\
3&1&6&M2&$I,J,K$&6&6&6&$-10$\\
4&2&7&M2&$I,J,K$&67&67&67&$-5$\\
4&3&8&M2&$J,K$&678&678&678&$-13$\\
4&4&9&M2&.&6789&6789&6789&$-4$\\
5&0&11&M2&$I,J,K$&678&$9ab$&$9ab$&$-56$\\
5&1&11&M2&$I,J$&$89b$&$67ab$&$89ab$&$-123$\\
5&2&12&M2&$K$&$6789a$&$9abc$&$9abc$&$-260$\\
6&1&15&M2&$K$&$6789ab$&$bcdef$&$bcdef$&$-3342$\\
\bottomrule
\end{tabular}
\end{center}

For each point $v$ form a test consisting of all sets missing $v$ and all supersets of one of a list of actions containing $v$. Include every incident generator as an action. The file \files{checks/support/examples.py} supplies the additional actions and integer multiplicities. Every test contains all generators and is union-closed. Enumerate its cube directly and add the resulting signed balances with the given multiplicities. They are all negative. Scale the multiplicities to dominate the balances of the generator unions, then apply the equal-rank tag construction of Lemma~\ref{lem:sharp}. This gives the final column. The last example has $40,734,522,288$ rows, counted by slices.

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
The infinite entries follow from Theorem~\ref{thm:mixed}. The elementary support bounds and the two flow certificates settle necessity through $k=4$. The three larger computations prove the remaining necessary bounds. Each example also applies to any smaller requirements on $k,c$. Reading down the list gives all nineteen finite minima.
\end{proof}

\section{An exact criterion for three triples with a fixed pair}

For $123,124,125$ one can decide FC even when the numbers of choices
are unrelated. A shortfall at one triple cannot be repaired by giving
the other two arbitrarily many private choices.

\begin{theorem}\label{thm:paircover}
Fix two points $A,B$ and a simple graph $H$ on other points with a
vertex cover $U$ of size three. Write $Y=V(H)\setminus U$ and put
$\G=\{\{A,B,i,j\}:ij\in E(H)\}$. For $i\in U$ let
$h_i=\abs{N(i)\cap U}$. Define
\[
 q_r=\frac{3(2^r-1)+r}{3\cdot2^r+1},\qquad
 (q_1,q_2,q_3)=\left(\frac47,\frac{11}{13},\frac{24}{25}\right).
\]
Then $\G$ is FC if and only if
\[
             h_i+\sum_{y\in N(i)\cap Y} q_{\deg(y)}
                        \ \ge\ 4\qquad(i\in U).
\]
\end{theorem}

\begin{proof}
Discard isolated points of $Y$. Write $T_i=\{A,B,i\}$ and call
$A,B$ the centers and the three points of $U$ the tips.
The choices at $T_i$ are precisely its tip's neighbors.

\smallskip\noindent\textbf{Sufficiency.}
Use half the M2 masses in Table~\ref{tab:charges}, with weights
$3/2$ at the centers and $1$ at each tip.
Each missing row costs at most $4$ by Lemma~\ref{lem:pay}.
An interior choice pays $1$. At a leaf $y\in Y$ of degree $r$ assign
mass $q_r/r$ to each incident four-set at $y$.
We verify this price by pooling.

In the proof of Theorem~\ref{thm:mixed}, for each fixed $y$ use
$V_y=\{A,B\}\cup N(y)$ in place of $V_0$.
At an actual receiving row $Z$ put $R=Z\setminus(V_y\cup\{y\})$.
Use the points in $V_y\cap Z$ forced by $y$ in actual subrows of $Z$
and omitted by some actual $X$ between $R$ and $Z$. Call this set $S$.
The same disjointness proof applies since $R$ still contains every
other exterior leaf of $Z$, and sources at $y$ contain $R$.
Every incident $T_i\subseteq Z$ contains $S$.

Write $a=\abs{S\cap\{A,B\}}$ and $b=\abs{S\cap N(y)}$.
Counting possible differences, the available weight less the amount
charged at $y$ is at least
\[
 L_r(a,b)=\frac32a+b-\frac{q_r}{r}
            \big((r-b)(2^a-1)+b(2^{a+1}-1)\big).
\]
If $a=2$ then $b\le1$. Otherwise $0\le b\le r$.
For $r=1$ all values are nonnegative. The remaining values are bounded
by direct substitution as follows.
\[
\begin{array}{c|cccc}
 r&q_r/r&-L_r(2,1)& L_r(2,0)&
 \min_{a<2,\ a+b>0}L_r(a,b)\\
 2&11/26&3/13&6/13&15/26\\
 3&8/25&4/25&3/25&27/50
\end{array}
\]

An over-budget row at fixed $y,R$ must be $R\cup T_i+y$.
An additional tip of $N(y)$ would force $S$ into the intersection
of two triples. The excess is less than one incidence payment.
All possible differences counted at the row must therefore occur,
including $T_i+y$ itself. Its source is $R$, so $R$ is actual and
$R+y$ is absent.

The family of $D\subseteq V_y$ with $R\cup D+y$ actual now contains
all incident triples, is union-closed and omits the empty set.
At each such row, $S$ is the intersection of the subrows in this
family, since $R$ witnesses omission and can be united with any
actual subrow containing $y$.
If a member misses a center, a minimal such member is its own
nonempty $S$. The last column of the table pays the excess at all
$r$ possible triples. Otherwise the $2^r-r-1$ unions of at least
two incident triples have $S=\{A,B\}$. Their combined slack is
exactly $r(-L_r(2,1))$. This pays all excess in either case.
The three assumed inequalities now pay for every missing row.

\smallskip\noindent\textbf{Necessity.}
Suppose the inequality fails at tip $i$. The following tests single
out just this tip. As in Lemma~\ref{lem:sharp}, a test at a point
contains the half cube missing it and all supersets of its designated
actions. Normalize local balances by dropping the free cube factor.
Each center uses the three triples as actions, with coefficient $a$
per center. Each tip $j\ne i$ uses just $T_j$, with coefficient $b_j$.
Its local balance at $j$ is $-3$ and it contributes $1$ to each center.

Tip $i$ and all exterior leaves use their incident four-sets.
For such a vertex $v$ of degree $d$, its own balance is
$-(3\cdot2^d+1)$, each center gains $2^d-1$ and each neighbor gains
one. Indeed the half containing $v$ requires both centers and a
nonempty set of neighbors. This calculation also works at degree
zero by using only the absent half.
Write $D=\deg(i)$, $r_y=\deg(y)$ and $e_y=\mathbf1_{\{y\in N(i)\}}$.
Give tip $i$ coefficient one. For a sufficiently small positive
rational $\epsilon$ take
\[
 z_y=\frac{e_y+\epsilon}{3\cdot2^{r_y}+1},\qquad
 3b_j=2a+\mathbf1_{\{j\in N(i)\}}+
          \sum_{y\in N(j)\cap Y}z_y+\epsilon ,
\]
where $z_y$ is the coefficient of the test at $y$.
All these exterior and other tip balances are $-\epsilon$.

The remaining balances at a center and at tip $i$ are respectively
\[
\begin{aligned}
 &-2a+2^D-1+\sum_{j\ne i} b_j+\sum_{y\in Y}(2^{r_y}-1)z_y ,\\
 &2a-(3\cdot2^D+1)+\sum_{y\in Y}e_y z_y .
\end{aligned}
\]
After substitution both are negative precisely when
\[
\begin{aligned}
 2a &> 3(2^D-1)+h_i+2\epsilon
             +\sum_{y\in Y}\big(3(2^{r_y}-1)+r_y-e_y\big)z_y ,\\
 2a &< 3\cdot2^D+1-\sum_{y\in Y}e_y z_y .
\end{aligned}
\]
As $\epsilon$ decreases to zero, the length of this interval tends to
$4-h_i-\sum_{y\in N(i)\cap Y}q_{r_y}>0$.
A positive rational $a$ therefore exists. Restore the free cube factors,
clear denominators and use the equal-size tags of Lemma~\ref{lem:sharp}.
The resulting witness has strict deficits at all generator points.
\end{proof}

\begin{corollary}\label{cor:privatepair}
With only exterior choices on M2, a private leaf counts $1/7$, a leaf
shared by two triples counts $11/52$, and a common leaf counts $6/25$
at each of its incident triples. The extended system is FC exactly
when every triple earns at least one.
\end{corollary}

\section{Exterior choices on bounded support}

Write $L=\bigcup_{T\in\T} S_T$. In this section $L\cap V=\varnothing$,
where $V=\bigcup\T$. The number of original points is $\abs{V\cup L}$.
The points a witnessing extension may add are unrestricted.
For a pattern on at least five points, Corollary~\ref{cor:pairoverlap}
will suffice. The four-point pattern admits a stronger calculation.

\begin{lemma}[A bound on each trace]\label{lem:trace}
Fix a triple system $\pp$ on $V_0$ with exterior choices and give
each core point $i\in V_0$ weight $w_i\ge0$, with positive total weight.
For every exterior leaf $y$ choose nonnegative numbers $x_{yT}$ on its
incident triples, put $p_y=\sum_T x_{yT}$, and assume
\[
 \sum_{T:y\in S_T}(2^{\abs{J\cap T}}-1)x_{yT}\le w(J)
\]
for $J\subseteq V_0$ containing no incident triple as a proper subset.

For every union-closed $B\subseteq 2^{V_0}$ put
\[
 I_B(X)=\bigcap_{\substack{Z\in B\\Z\subseteq X}} Z\quad(X\in B),\qquad
 D(B)=\sum_{X\in B}\big(w(V_0)-2w(X)+w(I_B(X))\big).
\]
For each $Y\subseteq V_0$ outside $B$, let
$C_B(Y)=\{T\in\pp:Y=X\cup T\text{ for some }X\in B\}$.
If every such $B$ satisfies
\begin{equation}\label{eq:tracepayment}
 D(B)\le\sum_{Y\notin B}\ \sum_{y\in\bigcup_{T\in C_B(Y)}S_T}p_y ,
\end{equation}
then the four-sets obtained from $\pp$ are FC.
\end{lemma}

\begin{proof}
Fix a union-closed extension $\A$. For a trace $R$ outside $V_0$
take $B=\{X\subseteq V_0:R\cup X\in\A\}$. This family is union-closed.
At $R\cup X$ reserve the upper endpoints in $I_B(X)$.
They are upper endpoints since deleting one of those points produces
a smaller row with the same trace that cannot be actual.

From a lower endpoint $(Z,y)$ of positive price send $x_{yT}$ to a
minimal actual row between $Z+y$ and $Z\cup T+y$.
At the receiving row $R\cup X$ the difference with $y$ removed is a
nonempty subset of $T$. Every actual subrow containing $y$ must contain
this difference, by taking its union with $Z$. Thus every point in the
difference belongs to $I_B(X)$.
Differences at distinct exterior centers are disjoint after removing
their centers. Indeed a source at the other center contains $y$ and
would omit a point forced by $y$.
At a fixed center let $J$ be the union of these differences with $y$
removed. If an incident triple lies in $J$, the corresponding generator
is an actual subrow containing $y$, forcing $J$ into that triple.
For fixed $T$ at most $2^{\abs{J\cap T}}-1$ arrivals are possible,
since the difference determines the source. The assumed inequality
therefore pays all exterior lower endpoints out of the reservations.

For every term on the right of \eqref{eq:tracepayment},
$R\cup Y$ is absent while $R\cup Y+y$ is actual by a generating
four-set. Hence $y\notin R$. The resulting upper endpoint determines
$y,R,Y$, so it is counted only once. Summing \eqref{eq:tracepayment}
over traces and using the reservations gives
\[
 \sum_{i\in V_0} w_i(\ell_i-h_i)+\sum_{y\in L}p_y\ell_y
 \le \sum_{y\in L}p_y h_y .
\]
This rules out strict rarity of every point of the generators.
\end{proof}

\begin{lemma}\label{lem:fourcore}
Five exterior choices per triple suffice for M1, on any number of points.
\end{lemma}

\begin{proof}
Use core weights one on $123,124,134$.
Price a private leaf at $3/7$ and a leaf shared by two or three triples
at $4/7$. For the latter choose any two incident triples and send $2/7$
on each. This is allowed by the pair tests in
Theorem~\ref{thm:pairaverage} after rescaling the M1 weights to one,
since the equal split there gives $3/10\ge2/7$ per incidence.

For the trace calculation label the three triples by $1,2,3$.
Record the nonempty cause sets $C_B(Y)$ with multiplicity.
Call a list exceptional if it is $\{i\},\{j\},\{i,j\}$ for distinct
$i,j$ in any order. The following is a direct count on a four-point cube.
\[
\begin{array}{c|rrrrrr}
 \text{number of nonempty cause sets} &0&1&2&3\text{ ordinary}&3\text{ exceptional}&4\\
 \text{number of traces} &1593&1879&972&181&228&107\\
 \max D(B)&0&2&4&6&8&8
\end{array}
\]
To reproduce the count, loop over all $2^{16}$ subfamilies $B$ of the
cube and discard each having $X,Z\in B$ with $X\cup Z\notin B$.
For each $X\in B$ add $4-2\abs X+\abs{I_B(X)}$ to the deficit,
intersecting all subrows of $X$ in $B$ to obtain $I_B(X)$.
For each of the three triples $T$ insert its index into the entry at
$X\cup T$ if this row is absent. Count the nonempty entries.

Each nonempty entry pays at least $15/7>2$.
In an exceptional list the three entries pay for $S_i,S_j,S_i\cup S_j$,
where $S_i,S_j$ are the two choice sets.
A point in just one set occurs twice at price at least $3/7$.
A point in both sets occurs three times at price $4/7$.
The combined payment is therefore at least
$6(\abs{S_i}+\abs{S_j})/7\ge60/7>8$.
This proves \eqref{eq:tracepayment}, and Lemma~\ref{lem:trace} applies.
\end{proof}

\begin{theorem}\label{thm:exteriorsupport}
Among FC triple systems extended using only exterior choices, let
$N_{\rm ext}(k,c)$ be the least original support size allowing a non-FC
extension by four-sets, with at least $k$ choices per triple and $c$
common to all triples, where $0\le c\le k$. The same answer holds if
only $c$ common choices per pair are required.
For $3k+2c\ge21$ the answer is infinity. Otherwise it is
\[
\begin{array}{c|rrrrrr}
 k&1&2&3&4&5&6\\
 N_{\rm ext}(k,c)&5&6&8&9&13&16 .
\end{array}
\]
\end{theorem}

\begin{proof}
The infinite entries follow from Corollary~\ref{cor:pairoverlap}.
Every FC system contains a pattern on at least four points, so the
support has size at least $4+k$. Equality requires the four-point
pattern M1 and $k$ choices common to all triples. Section~\ref{sec:flows} shows
that three common choices on M1 force FC. This gives the lower bounds
$8,9$ for $k=3,4$.

For $k=5,6$, M1 is excluded by Lemma~\ref{lem:fourcore}.
A system on at least five points with original support at most $12$
for $k=5$, or $15$ for $k=6$, has at most $7$ or $10$ exterior
points respectively. Every pair of choice sets therefore shares at
least $3$ or $2$ points respectively, so Corollary~\ref{cor:pairoverlap}
proves FC.

\smallskip\noindent\textbf{Realizations.}
For $k=1,2$ take M1 with $k$ common choices.
For each point use the test consisting of the half cube missing that
point and all supersets of its incident generators. The multiplicities
per point, in the order of the center $1$, each of $2,3,4$, and each
exterior point, are $(2,1,2)$ and $(143,75,52)$ respectively.
The resulting balances per point in the same order are
$(-7,-3,-7)$ and $(-3,-1,-1)$.
The equal-size tags of the sharpness construction realize these strict
balances in an ordinary union-closed extension after sufficient repetition.

For $k=3,4$ use M2 with $k$ common choices as in Lemma~\ref{lem:sharp}.
For $k=5,6$ take the three M2 choice sets
\[
 C\cup D,\quad C\cup E,\quad C\cup E ,
 \qquad C,D,E\text{ pairwise disjoint},\qquad
 (\abs C,\abs D,\abs E)=(2,3,3)\ \text{or}\ (1,5,5)
\]
respectively. These give original support sizes $13,16$.
At the first tip in Theorem~\ref{thm:paircover}, the score is
$2(24/25)+3(4/7)<4$ or $24/25+5(4/7)<4$, respectively. Hence both families are non-FC.
\end{proof}

\section{The sharp threshold for average overlap}

Take one of the $m$-triple patterns $\pp$ in Table~\ref{tab:charges}.
If a point extends $r$ of the triples, count it as $1+(r-1)/m$
choices at each of them. This rule also applies to a point belonging
to one of the other triples.

\begin{theorem}\label{thm:strongaverage}
Let $\pp\subseteq\T$ be such a pattern. If
\begin{equation}\label{eq:strongaverage}
  \abs{S_T}+\frac{1}{m}\sum_{U\in\pp\setminus\{T\}}
              \abs{S_T\cap S_U}\ge 7
            \qquad(T\in\pp),
\end{equation}
then $\G$ is FC.
\end{theorem}

The sum has $m-1$ terms and the divisor is $m$.
For three triples this recovers the coefficients of
Theorem~\ref{thm:pairaverage} and allows interior choices in the
overlaps. For four and five triples it increases the credit per overlap.

\begin{proof}
Restrict to the four-sets from $\pp$ and write $V_0=\bigcup\pp$.
Count each four-set already present for every pattern triple it
extends. This only increases the left sides of \eqref{eq:strongaverage}.
Put $d=7m$ and $u(r)=m+r-1$. If $r_y$ is the number of pattern
triples extended by $y$, the assumption gives
$\sum_{y\in S_T}u(r_y)\ge d$.

\smallskip\noindent\textbf{Exterior prices for the table weights.}
For a nonempty profile $P\subseteq\pp$ the desired price is
\[
                  p(P)=\frac{u(\abs P)}{d}\max_{T\in P}w(T).
\]
For 250 of the 263 profiles use the singleton and pair offers
in Theorem~\ref{thm:pairaverage}, which give at least this price.
For the seven full profiles with $m=3$, use exactly the common-leaf
proof of Theorem~\ref{thm:mixed}. In each of the six remaining cases,
use equal incidence masses $x=p(P)/\abs P$ on $P$.
Number the triples in their displayed order, writing the indices
of a profile together.
\[
\begin{array}{c|l|c}
\text{pattern}&P&x\\
\mathrm X&124,\ 134,\ 234&9/7\\
\mathrm X&1234&9/8\\
\mathrm D&1234&9/8\\
\mathrm Z&12345&1404/175
\end{array}
\]
For these rows one checks
$x\sum_{T\in P}(2^{\abs{J\cap T}}-1)\le w(J)$ on each nonempty
$J\subseteq\bigcup P$ containing no $T\in P$ as a proper subset.
All 1,346 tests pass. This proves the theorem for exterior choices.

\smallskip\noindent\textbf{Interior choices.}
A branch specifies two disjoint lists $A,B$ of four-sets on $V_0$.
Sets in $A$ are known generators and sets in $B$ are absent from the
specified generators. No absence from a witnessing extension is assumed.
Put
\[
 R_v=\abs{\{T\in\pp:v\notin T,\ T+v\notin B\}},\qquad
 F_T=\{v\in V_0\setminus T:T+v\in A\}.
\]
Every interior leaf $v$ has $r_v\le R_v$. Each $F_T$ consists of
available leaves of $T$.
For the original weights it suffices to have
\[
                 d w_v\ge u(R_v)w(T)
       \qquad(v\in V_0\setminus T,\ T+v\notin B).
\]
Indeed all leaves then contribute at least $w(T)/d$ per unit.
This handles eleven patterns at once.

For the other branches use nonnegative incidence masses on
$\E_0=\pp\cup A$ with positive vertex sums satisfying \eqref{eq:alloc}.
At a missing row caused by $T$, Lemma~\ref{lem:pay} permits the bound
\[
 c(T)=\max_{v\in T}
       \sum_{e\in\E_0:\ v\in e}2^{\abs{e\cap T}-1}a_{ve}.
\]
Every difference is contained in $T$ and contains all $b$ arriving
centers. If $b\ge1$, at most $2^{\abs{e\cap T}-b}$ choices occur for
an incidence on $e$ containing all centers, and none otherwise.
Thus the cost is at most $b2^{1-b}c(T)\le c(T)$. Rows without arrivals
cost zero. No edge of $A$ causes a missing row.

Choose nonnegative numbers $q_T$ per unit. For every nonempty
profile $P\subseteq\pp$ supply nonnegative incidence masses $x_{PT}$
for $T\in P$ satisfying
\[
\begin{aligned}
 \sum_{T\in P}x_{PT}&\ge u(\abs P)\max_{T\in P}q_T,\\
 \sum_{T\in P}(2^{\abs{J\cap T}}-1)x_{PT}&\le w(J)
 \quad\big(J\subseteq\textstyle\bigcup P,\quad
                  T\not\subsetneq J\ \text{for all }T\in P\big).
\end{aligned}
\]
Use these masses at every exterior leaf of profile $P$.
They satisfy \eqref{eq:alloc} there. Assign zero mass at core points
to every additional four-set, which can only remove admissibility tests.
For every $T$ require
\[
\begin{aligned}
 w_v&\ge q_T u(R_v)
 \quad(v\in V_0\setminus T,\ T+v\notin A\cup B),\\
 w(F_T)+q_T\max\left(0,d-\sum_{v\in F_T}u(R_v)\right)&\ge c(T).
\end{aligned}
\]
The first line prices every further interior leaf.
The known leaves pay $w(F_T)$ and provide at most
$\sum_{v\in F_T}u(R_v)$ units. All other leaves pay at least $q_T$
per unit. Thus the second line pays every missing row from any one
of its causes, as required.

\smallskip\noindent\textbf{Coverage.}
There are six binary trees, one in each \texttt{strong\_*.json}
file. Run \texttt{strong\_check.py} in \texttt{checks/local} to verify them. A node tests one interior
four-set and adds it to $A$ in the first child or to $B$ in the second.
Each tree has one leaf using the original weights with $A$ empty.
Every other leaf supplies a certificate of the preceding kind.
\[
\begin{array}{c|rrrrrr}
  \text{pattern}&\mathrm X&\mathrm D&\mathrm E&\mathrm P&\mathrm Z&\mathrm Y\\
  \text{additional certificates}&36&38&9&204&45&42
\end{array}
\]
Each integer certificate lists the incidence masses in displayed
triple order followed by the edges of $A$ in branch order, with
points increasing within each edge. Next come the $q_T$ in triple order,
then the $x_{PT}$ in increasing profile-mask order and increasing triple
index, with the first triple in the low bit. At a core point $v$ it
suffices to test subsets of the union of the incident edges with $v$
removed. Intersecting with that union preserves admissibility and
the left side of \eqref{eq:alloc}. The 374 certificates pass
62,896 core tests, 1,581,454 exterior tests, 9,607 further interior leaf
tests and 1,787 final revenue comparisons. This proves sufficiency on
every branch.
\end{proof}

\begin{corollary}\label{cor:sharpaverage}
Fix an integer $k\ge1$ and a real number $0\le b\le k$.
Over all seventeen patterns, require at least $k$ choices per triple
and, for each triple, average overlap at least $b$ with the other
triples of that pattern. The exact conditions for a universal FC
guarantee are
\[
\begin{array}{c|c}
 k&\text{condition}\\
 1\text{ through }4 &\text{none suffice}\\
 5 & b>5/2\\
 6 & b>1\\
 7\text{ or more}&\text{all suffice}.
\end{array}
\]
Both answers at $k=5,6$ are strict, even if all choices are exterior.
For an arbitrary FC triple system and integers $k\ge1$ and
$0\le c\le k$, it suffices to require at least $k$ choices per
triple and at least $c$ choices shared by each pair, including interior choices, whenever
$3k+2c\ge21$. This last condition is also necessary for a universal
guarantee at integral $0\le c\le k$.
\end{corollary}

\begin{proof}
At $k=5$ the sum in \eqref{eq:strongaverage} exceeds $5(m-1)/2$.
For $m=3,4,5$ this gives at least $6,8,11$ respectively, hence
at least $2m$. At $k=6$ the sum exceeds $m-1$ and so is at least $m$.
At $k\ge7$ no overlap is needed.

For sharpness use M2. Four common choices show failure for every
$k\le4$ and $b\le k$. At $k=6$ use one common and five private
choices per triple, as in Lemma~\ref{lem:sharp}.
At $k=5$ give the three triples two common choices, one further choice
shared by the first two, two different choices shared by the last two,
and $2,0,1$ further private choices respectively. The minimum average
is $5/2$. At the first tip the sum in Theorem~\ref{thm:paircover} is
\[
                 2\frac{24}{25}+\frac{11}{13}+2\frac47
                  =\frac{8893}{2275}<4,
\]
so this example fails.
For the pairwise statement choose a pattern by Long's classification.
The integer condition supplies the required averages within that pattern.
The examples for necessity in Theorem~\ref{thm:mixed} have $c$ choices
common to all triples, as required.
\end{proof}

\begin{corollary}\label{cor:averagesupport}
For exterior choices on the seventeen patterns, simultaneously impose
at least $k$ choices per triple, $c$ common choices and average overlap
at least $b$ at every triple, with $0\le b,c\le k$ and $c$ integral.
If either overlap requirement guarantees FC, no failure is possible.
Otherwise the exact least support for failure is unchanged from
Theorem~\ref{thm:exteriorsupport}, namely $5,6,8,9,13,16$ at
$k=1,\ldots,6$ respectively. The same holds when $c$ is required
separately at each pair.
\end{corollary}

\begin{proof}
The support lower bounds already hold with no overlap requirement.
For $k\le4$ the matching examples have every choice common.
The five-choice example just given uses eight exterior points, with
two common choices and minimum average $5/2$.
The six-choice example on sixteen points from
Theorem~\ref{thm:exteriorsupport} has one common choice and
minimum average one. Thus in each finite case a single example
attains both maximal insufficient overlap requirements.
\end{proof}

\section{Sharp pair degrees under a simultaneous triple bound}
\label{pair:section}

Fix a pair $A,B$ in an ambient set of $n=r+2$ points.
Its link is the graph $H$ on the other $r$ points in which $ij$ is an
edge precisely when $ABij$ is among the prescribed four-sets.
We allow isolates. Write $m=|E(H)|$ and $d_i=\deg_H(i)$.
Thus $m$ is the degree of the pair and $d_i$ is the degree of the
triple $ABi$. Call the graph non-FC if the four-sets $ABij$ alone are
non-FC. A witnessing extension for a family also witnesses non-FC for
every subfamily. Hence every upper bound below holds even in the
presence of arbitrary further four-sets.

\begin{theorem}\label{pair:bound}
For $r\ge5$ the maximum $m$ in a non-FC link is $2r-1=2n-5$.
More generally, impose $d_i\le D$ for every $i$, where
$D$ is an integer with $7\le D\le r-1$. Put $k=r-D$. The exact maximum is
\[
 M(r,D)=2D+\phi(k),\qquad
 \begin{array}{c|ccccc}
 k&1&2&3,4,5&6,7&\ge8\\ \hline
 \phi(k)&1&3&4&5&6 .
 \end{array}
\]
In particular the two bounds $2r-1$ and $2D+6$ taken separately
overestimate this maximum for $3\le k\le7$.
\end{theorem}

The equality cases also admit a short description. In a graph
covered by $X,Y,U$ write $j=\mathbf{1}_{XY\in E(H)}$, let $e$
count the neighbors of $U$ among $X,Y$, and call the other
neighbors of $U$ special. Let $a,b,c$ count special vertices of
degrees $1,2,3$, respectively, and set $s=a+b+c$. Thus
\[
 m=d_X+d_Y-j+s,\qquad
 Q_U=e+\frac{4a}{7}+\frac{11b}{13}+\frac{24c}{25}.
\]
By Theorem~\ref{thm:paircover} a link with this cover is non-FC
exactly when at least one of the three analogous scores is below four.

\begin{theorem}\label{pair:equality}
At $m=2r-1$ and $r\ge8$, the non-FC links are exactly the following
three graphs. Join $X,Y$ to one another and to all $r-3$ points
outside $X,Y,U$. Join $U$ to $s$ of these points and to $4-s$
of $X,Y$, where $s\in\{2,3,4\}$.

Under the degree bound of Theorem~\ref{pair:bound}, these three
graphs give equality for $k=1$, and only the graph with $s=4$
does so for $k=2$. For $k\ge3$, a graph of maximum degree at most
$D$ is a non-FC equality case exactly when it admits a cover
$X,Y,U$ with
\[
 4\le s\le6,\qquad Q_U<4,\qquad
 (D-d_X)+(D-d_Y)+j=s-\phi(k).
\]
All edges may be chosen arbitrarily subject to these conditions.
\end{theorem}

\subsection{A certificate for a pair link}

We give a specialization of the charging argument that allows some
triples to be used alongside the actual four-sets. Throughout a
certificate we discard isolated points. Let $P$ be a set of vertices designated for projection. Put $L=H-P$.

\begin{lemma}\label{pair:project}
Give each point $i$ of the link weight $1\le w_i\le2$.
For $i\in P$ require $w_i=2$ and
$\sum_{j\sim i} w_j\ge8$. For $i\notin P$ require
\begin{equation}\label{pair:tip}
  (3d_i+4)w_i\le 6d_i+\sum_{j\sim i}w_j .
\end{equation}
At each of $A,B$ allocate weight three in the same way, with
at most one unit to each $ABi$ for $i\in P$, and masses
$f_{ij}\ge0$ to the sets $ABij$ for $ij\in E(L)$.
Write $F_i=\sum_{j\sim_L i}f_{ij}$. Suppose
\begin{equation}\label{pair:mass}
  F_i\le w_i/2,\qquad
  F_i+F_j+f_{ij}\le(w_i+w_j)/2\quad(ij\in E(L)).
\end{equation}
Then the link is FC.
\end{lemma}

\begin{proof}
Use all actual four-sets of the link and the projected triples
$ABi$ in Lemma~\ref{lem:pay}. All points are internal.
At $i\in P$ send its whole weight to $ABi$. Either single common
point covers the singleton cost two and together they cover six.
At $i\notin P$ distribute $w_i$ among the actual incident sets,
with respective masses
\[
 0\le t_{ij}\le(6+w_j-3w_i)/4.
\]
The caps are nonnegative and their sum suffices by
\eqref{pair:tip}. Also $t_{ij}\le w_j$ since $w_i,w_j\ge1$.
In a test set containing neither common point, each included
neighbor thus pays for itself. With both common points, the cost
is $3w_i\le6$ plus $4t_{ij}$ for the only neighbor allowed by
admissibility, if any. This fits the cap above. With one common
point the needed inequality is
\[
 w_i+\sum_{j\sim i}(2t_{ij}-w_j)_+\le3.
\]
For $w_i\ge5/3$ all positive parts vanish. Otherwise a lone
positive part is at most $(5-3w_i)/2$, and two or more sum to
at most $2w_i-2$. Both estimates suffice.

At $A$, if $B$ is absent, each projected vertex pays at most
one. The cost at a subset $I$ of the remaining vertices is
$\sum_{i\in I}F_i+\sum_{ij\in E(L[I])} f_{ij}$,
at most $(3/2)\sum_{i\in I}F_i$. If $B$ is present, its weight
covers the base cost three. An included projected vertex must
be the only further point and costs at most two more.
Otherwise $I$ is independent in $L$ or consists of the ends of
one edge, since no incidence with $A$ removed can be a proper
subset of the test set. The additional cost is twice the sum of masses above, covered by \eqref{pair:mass}.
The check at $B$ is identical.

Only projected triples can cause a missing row. The cost is at most
eight, the sum of the three point weights. Every neighbor $j$ of
$i$ supplies an internal receipt of weight $w_j$ for the cause
$ABi$, so the assumed sum pays each such row. This proves FC.
\end{proof}

In using \eqref{pair:mass} we may give masses on a subgraph of
$L$ and zero on its other edges. The latter tests follow from the
point bounds. Any excess total mass on $L$ can be scaled down.
With at most three projections we always give each projected
triple one unit at both common points.

\subsection{The bound in terms of the order}

To exclude $m\ge2r$ it suffices to exclude $m=2r$ by heredity.
Use induction starting at $r=5$, where the only candidate is
$K_5$. For $r\ge6$ the minimum degree must be at least three,
since deleting a vertex of degree at most two would leave at
least $2(r-1)$ edges.

We run the argument a second time for equality, now assuming the
upper bound proved, with $r\ge8$ and $m=2r-1$. The minimum degree
is at least two, and the degree-two vertices are independent by
deleting an adjacent pair. A vertex of degree five has at most
three degree-two neighbors. Indeed, deleting four such neighbors
would leave $2(r-4)-1$ edges on $r-4$ vertices with a vertex of
degree at most one. This is impossible on four or five vertices
by counting, and on more by one further deletion.

In both arguments call a vertex high if its degree is at least five.
Project up to three high vertices, taking all if fewer than three.
Elsewhere use weights given by
\[
 \begin{array}{c|ccc}
 d_i&2&3&\ge4\\ \hline
 w_i&20/13&22/13&9/5 .
 \end{array}
\]
For degree two use neighbors of weight at least $22/13$ in
\eqref{pair:tip}. For larger degrees $20/13$ suffices. A projected
vertex of degree five receives at least $3(20/13)+2(22/13)=8$,
and higher degrees receive more than eight. Three projections
complete the certificate.

\smallskip\noindent\textbf{Two high vertices.}
One unit remains on $L$, which has at least two edges since
at most $2r-3$ meet a high vertex. If there are disjoint edges,
give each $1/2$. This satisfies \eqref{pair:mass} since $20/13>3/2$.
Otherwise the edges form a triangle or a star. In the triangle
case at most one edge touching a high vertex is missing.
Each vertex of the triangle thus has degree at least three.
Give each edge $1/3$, with edge cost $5/3\le22/13$.
In the star case let $s$ be the number of edges. The number of
missing edges touching a high vertex is $s-3$ for the upper bound
and $s-2$ for equality. The star center has degree at least
$s+2-(s-3)=5$ in the first case, a contradiction. For equality
its degree must be four and all missing edges must meet it.
This gives exactly the three asserted shapes.

\smallskip\noindent\textbf{One high vertex.}
Write $d$ for its degree and $p_i=\deg_L(i)$.
Give each edge of $L$ mass $f=2/(m-d)$.
Except for $r=6$ the following estimates cover both arguments.
The edge cost in \eqref{pair:mass} is $(p_i+p_j+1)f$.
\begin{itemize}
\item If $d\le r-3$, then $f\le1/5$.
The cost is at most $9/5$ for two residual degrees four,
$8/5$ for four and three, and $7/5$ otherwise.
\item If $d=r-2$, then $f\le2/9$ and at most one $p_i$ equals
four. For $p_i+p_j=7$ both full degrees are four, covering
$16/9$. At sum six at least one full degree is four, covering
$14/9$ together with the opposite endpoint. All lesser sums
cost at most $4/3$.
\item If $d=r-1$, then $f\le1/4$ and $p_i\le3$. Two residual
threes have full degrees four, covering $7/4$. Otherwise the
cost is at most $3/2$.
\end{itemize}
The point bounds $p_i f\le w_i/2$ follow in each case.

For $r=6$ the high vertex is universal and the five degrees in
$L$ are $2,3,3,3,3$. Give the vertex $x$ of residual degree two
weight $9/5$, and the others $39/20$.
Inequality~\eqref{pair:tip} holds with neighbor weights at least
$9/5$. Give the edges at $x$ mass $1/3$ each and the other five
$4/15$ each. The incident sums are $2/3$ at $x$, $13/15$ at
its neighbors, and $4/5$ elsewhere. Its neighbors are nonadjacent
since its two non-neighbors must see all three other points of
$L-x$. The edge costs are $28/15\le15/8$ at $x$ and at most
$29/15\le39/20$ elsewhere.

\smallskip\noindent\textbf{No high vertices.}
For the upper bound every degree is four. Project all vertices,
dividing the common mass equally among the $r$ triples. Every
projected vertex sees weight eight. For equality,
$3/(2r-1)\le1/5$ on each edge works as in the first item above.

The upper bound and the necessity of the three shapes follow.
Conversely, in each shape the score at $U$ is
$4-s+24s/25<4$, proving non-FC by Theorem~\ref{thm:paircover}.
The choice $s=2$ is possible from $r=5$.
The two conclusions for $k=1,2$ follow since the hubs have
degrees $r-2$ or $r-1$.

\subsection{When two vertices force a cover}

For the rest of the proof of Theorems~\ref{pair:bound}
and~\ref{pair:equality}, assume $\Delta(H)\le D$ with integer
$D\ge7$, $k=r-D\ge3$ and $m\ge M(r,D)$. We show that any non-FC link in this range
has a three-vertex cover with a deficient score at the third
vertex.

For any proposed projections give every other vertex $i$ of
degree $d$ at least
\begin{equation}\label{pair:base}
 x_d=\min\{2,7d/(3d+4)\}.
\end{equation}
This choice satisfies \eqref{pair:tip} since each neighbor has
weight at least one. When $i$ has $b$ projected neighbors we
can replace $7d$ in the numerator by $7d+b$. In particular
every neighbor of a projected vertex can receive at least $8/7$,
a non-leaf neighbor at least $3/2$, and a neighbor common to
two projections at least $8/5$.

\begin{lemma}\label{pair:four}
Suppose that $X,Y$ can both be projected with these weights.
If $H$ is non-FC and $H-\{X,Y\}$ has at least four edges,
all its edges meet a single vertex $U$.
\end{lemma}

\begin{proof}
If there is no such vertex, four edges can be chosen with no
common endpoint. Indeed, start with a disjoint pair or a triangle
and extend to four. Give each chosen edge mass $1/4$.
The degrees $p$ in this four-edge subgraph are at most three,
and adjacent degrees $p,q$ satisfy $p+q\le5$.
For $p=1,2,3$ the available weights are at least
$1,7/5,21/13$ respectively. Thus $p/4\le x_p/2$ and
\[
  (p+q+1)/4\le (x_p+x_q)/2 ,
\]
with the closest comparison $3/2\le(21/13+7/5)/2$.
Lemma~\ref{pair:project} would prove FC.
\end{proof}

Two vertices of degree at least seven always qualify, since
$7(8/7)=8$. A vertex $X$ of degree $d\ge7$ and a vertex $Y$ of
degree six qualify whenever $r\le d+5$. Indeed, if adjacent, they
have at least one common neighbor and $Y$ receives at least
$2+8/5+4(8/7)>8$. Otherwise they have at least three common
neighbors and $Y$ receives at least $3(8/5)+3(8/7)>8$.
In either situation both scores at $X,Y$ in any resulting
three-vertex cover are at least four. For $Y$ of degree six use
$1+11/13+4(4/7)>4$ or $3(11/13)+3(4/7)>4$ respectively.

\subsection{Allocating two or three units}

Here are the mass estimates needed to force the two projections.
The numerical comparisons are included to keep the small caps
independent of graph enumeration. In these estimates one may
select a subgraph of the unprojected graph. Its degrees give
lower bounds for full degrees, so $x_p$ at a selected degree
$p$ is always available. All terminating decimals are exact.

\begin{lemma}\label{pair:two}
Two units satisfying \eqref{pair:mass} are available on any of
the following graphs, using weights \eqref{pair:base}.
\begin{enumerate}
\item eleven edges and maximum degree at most five,
\item twelve edges and maximum degree at most six with at most
one vertex of degree six,
\item thirteen edges and maximum degree at most six.
\end{enumerate}
\end{lemma}

\begin{proof}
The weights at degrees one through six are
$1,7/5,21/13,7/4,35/19,21/11$.
With constant mass $f$, the point and edge costs for degrees
$p,q$ are $pf$ and $(p+q+1)f$.
For eleven edges with maximum degree four, use $2/11$.
For twelve with maximum degree five use $1/6$.
For thirteen use $2/13$ unless two vertices of degree six are
adjacent. These satisfy both tests by substitution.

For the remaining cases the table gives the masses. Let $u$ be a
vertex of maximum degree. If a second vertex $v$ is specified,
put the first mass on $uv$ when present, the next two on all
other edges at $u,v$ respectively, and the last on every
remaining edge. A dash denotes an unused entry.
\[
\begin{array}{c|l|cccc}
 |E| &\text{condition}&uv&u&v&\text{rest}\\ \hline
 11&\text{unique five }u&-&.17&-&23/120\\
 11&\text{nonadjacent fives }u,v&-&.18&.18&.20\\
 11&\text{adjacent fives }u,v&0&.205&.205&.18\\
 12&\text{six }u\text{ with no adjacent five}&-&.15&-&11/60\\
 12&\text{six }u\text{ adjacent to five }v&.10&.16&.185&.18\\
 13&\text{adjacent sixes }u,v&0&.17&.17&.15
\end{array}
\]
Three fives need at least twelve edges and three sixes at least
fifteen. A six with two adjacent fives would need at least
thirteen. Every row totals two.

For clarity, the tests away from $u,v$ use the following bounds.
In the first row use $23/120$ for degrees at most four.
In the second row those degrees are at most three and the
largest mass is $.20$. In the third row a vertex of degree $p$
has incident mass at most $.18p+.025\min(p,2)$, and edges away
from $u,v$ have mass $.18$. In the fourth row only six edges
avoid $u$. Among the remaining vertices, a five is not adjacent
to $u$, so it cannot meet a vertex of degree at least four
since this would require at least $5+3-1=7$ edges avoiding $u$.
Use $11/60$ on all remaining degree pairs. The last two rows use
$.185$ and $.17$ respectively for degrees at most four.
These bounds give both tests by substitution.

At a named vertex its incident sum follows from its degree
and the table. For a neighbor of degree $p$ other than a named
vertex, its incident sum is at most the mass of the joining
edge plus $(p-1)$ times the largest mass in the row.
In row three use the sharper bound just given.
At the largest possible such $p$ this gives the edge cost bounds
\[
 \begin{array}{c|c|c}
 \text{row}&p&\text{edge cost bound}\\ \hline
 1&4&.85+2(.17)+3(23/120)\\
 2&3&.90+2(.18)+2(.20)\\
 3&4&.82+.205+4(.18)+.05\\
 4&4&.90+2(.15)+3(11/60)\\
 5&4&\max\{.90+2(.16),.84+2(.185)\}+3(.185)\\
 6&4&.85+2(.17)+3(.17)
 \end{array}
\]
Each is at most $(x_p+x_q)/2$ for the relevant named degree $q$.
For smaller positive $p$ the same expressions with $p-1$
other edges suffice. In row three use the corresponding
$.18p+.025\min(p,2)$.
Finally the nonzero or zero masses on $uv$ itself give costs
$1.64,1.84,1.70$ in rows three, five, six respectively.
\end{proof}

\begin{lemma}\label{pair:three}
If $m\ge M(r,D)$, a non-FC link has a vertex of degree at least
seven.
\end{lemma}

\begin{proof}
Suppose all degrees are at most six.
For $m\ge20$ give each edge mass $3/m\le.15$. Use the weights
$x_d$, increasing the weight of a six adjacent to a six to
$39/20$. This is allowed by \eqref{pair:tip}, since
$22(39/20)\le36+5+21/11$. All point and edge costs fit,
the largest edge cost being $13(.15)=39/20$.

We are left with $D=7$, and either $m=18$, $r\le12$ or
$m=19$, $r\le14$. When $r\le12$ at most two vertices can have
degree six. To see this, retain just the edges through three
such vertices and use Theorem~\ref{thm:paircover}. At a deficient
vertex with $e$ neighbors inside the cover, $e\ge2$ is impossible
since $2+4(4/7)>4$. For $e=1$ the five remaining neighbors
must all be private. For $e=0$ there are at most two incidences
from the other cover vertices to its six neighbors, since
$3(4/7)+3(11/13)>4$ and $4(4/7)+11/13+24/25>4$.
In the former case the remaining $r-8$ points outside the
cover and the five neighbors must supply at least nine
incidences, and in the latter case the remaining $r-9$
must supply at least eight. Both are impossible.
If a six has at least four neighbors of degree at least two,
project it. It receives at least $4(3/2)+2(8/7)>8$.
The remaining graph has twelve edges with at most one six,
or thirteen edges, so Lemma~\ref{pair:two} applies.

Otherwise each six has at least three neighbors of degree one.
Let $t$ be the number of sixes. For $m=19$ we have $t\le2$
as well. Indeed $t\le3$ by counting vertices. Three such
vertices and their pendant neighbors would leave at most two
other vertices. At least one edge must avoid the three sixes,
forcing exactly two other vertices, exactly nine pendant
neighbors and no edges among the sixes. Each six would need
three neighbors among those two vertices.
For $t=2,m=18$, deleting the two sixes and their pendant
neighbors leaves at most four vertices and at least six edges.
This forces a complete graph on four vertices, with each six
having three neighbors there and three pendant neighbors.
Either six can then be projected since $3(7/4)+3(8/7)>8$,
and Lemma~\ref{pair:two} applies.

If $t=0$, use $3/m\le1/6$ on each edge.
For $t=1$, or $t=2,m=19$, use no projections.
Give an edge between two sixes mass zero, and an edge from a
six to a vertex of degree two through five mass $.10$.
At each six raise the incident sum to $.95$ by equal masses
on its pendant edges. Each such mass is at most $.25$, since
there are at least three pendant edges and at most one other
six. Give all edges avoiding the sixes equal shares of
$3-.95t$. This last mass is at most
$\max\{2.05/12,1.10/7\}<.171$.

Use the weights $x_d$, with one adjustment. A five adjacent to
a five receives weight $1.882$, for which
$19(1.882)\le30+4+35/19$. With this choice, the tests away
from the sixes follow from the uniform upper bound $.171$,
since $11(.171)\le1.882$. At a six, its incident sum is at
most $x_6/2$. An edge joining two sixes costs $1.90$ and
a pendant edge costs at most $1.45$. An edge to degree
$p\in\{2,3,4,5\}$ costs at most
$.95+2(.10)+(p-1)(.171)\le(x_6+x_p)/2$.
This proves FC in all cases.
\end{proof}

\subsection{Forcing the two projections}

\begin{proposition}\label{pair:cover}
Every non-FC link with $m\ge M(r,D)$ has a cover $X,Y,U$
with $4\le s\le6$ and $Q_U<4$.
\end{proposition}

\begin{proof}
Choose $X$ of maximum degree $d\ge7$ by Lemma~\ref{pair:three}.
If a second vertex has degree at least seven, or if one has
degree six and $r\le d+5$, use the two projections described
after Lemma~\ref{pair:four}. The graph left over has at least
$m-2D\ge4$ edges, so it is a star together with possible
isolates. The two projected vertices have scores at least four.
Thus the star center $U$ must have $Q_U<4$, giving $s\le6$.

In the remaining cases project only $X$. Put $\ell=m-d$.
We have $\ell\ge D+4\ge11$. By Lemma~\ref{pair:two}, a
contradiction follows unless $H-X$ has maximum degree six and
$\ell\le12$. Thus $r>d+5$. If $D=8$ then $\ell\le12$
requires $d=8$ and $k\le5$, impossible. Larger $D$ are
excluded by $\ell\ge D+4$. Hence $D=d=7$, $6\le k\le7$,
$\ell=12$, and $H-X$ must have at least two sixes $Y,Z$.
Neither sees $X$, since each has full degree at most six.

If $Y,Z$ are adjacent, retain the edges through $X,Y,Z$ and
apply Theorem~\ref{thm:paircover}. The deficient vertex must
be one of $Y,Z$. All five of its other neighbors must avoid
the other two cover vertices because
$1+4(4/7)+11/13>4$. This requires at least $3+7+5=15$
vertices. If $Y,Z$ are nonadjacent they cover the twelve
residual edges. Again one of them must have deficient score.
Of its six neighbors there are at most two incidences to
the other two cover vertices, by the count in
Lemma~\ref{pair:three}. The remaining $r-9\le5$ vertices
must therefore supply at least $7+6-2=11$ incidences, which
is impossible.
\end{proof}

\subsection{Counting and attaining the maximum}

Apply Proposition~\ref{pair:cover} and put $f=r-3-s$.
The edge count satisfies
\begin{equation}\label{pair:double}
 m\le 2D+s-j,\qquad
 m\le s+e+j+b+2c+2f=2r-6+j+e-a+c.
\end{equation}
For $s=4$ the first bound gives $m\le2D+4$.
For $s=5$ or $6$ the following is the full list of possible
$(a,b,c)$ at $U$, abbreviated by fixing $a$ and giving the
allowed $c$, with $b=s-a-c$.
\[
\begin{array}{c|c|c|c}
s&e&a&c\\ \hline
5&1&5&0\\
5&0&1&0\\
5&0&2,3&0,1,2\\
5&0&4,5&0,\ldots,5-a\\
6&0&4&0\\
6&0&5,6&0,\ldots,6-a
\end{array}
\]
Indeed $Q_U=e+11s/13-(25/91)a+(37/325)c<4$.
In particular $e-a+c\le0$ for $s=5$ and $e-a+c\le-4$
for $s=6$.
If $s=5$ and $k\le5$, then \eqref{pair:double} gives
$m\le2D+4$ by the first bound when $j=1$ and by the second
when $j=0$. For $s=6$ and $k\le5$ the second is even smaller.
For $s=6$, $k\le7$ it gives $m\le2D+5$.
The first bound handles all remaining cases. This proves the
upper bound. The equality criterion now follows from
$m=d_X+d_Y-j+s$ and Theorem~\ref{thm:paircover}.

For sharpness leave $X,Y,U$ pairwise nonadjacent. Give $X,Y$
the same $D$ neighbors outside these three vertices.
Join $U$ to $c$ of these and to $a$ further vertices according to the table
\[
 \begin{array}{c|ccc}
 k&3,4,5&6,7&\ge8\\ \hline
 (a,c)&(0,4)&(3,2)&(5,1).
 \end{array}
\]
There are enough vertices since $r\ge3+D+a$.
The scores at $U$ are respectively
$96/25$, $12/7+48/25$, $20/7+24/25$, all below four.
The degree cap holds and the edge count is $M(r,D)$.
This completes both theorems.

\begin{corollary}\label{pair:light}
Call a four-set \emph{light} if each of its triples has degree
less than $K$ in the original non-FC family. Fix a pair and
retain only light four-sets through it.
For $K\ge8$ and $n\ge K+2$ the exact maximum number retained
at this pair is
\[
 2K-2+\phi(n-K-1).
\]
In particular it reaches the unrestricted value $2K+4$
for the first time at $n=K+9$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{pair:bound} with $D=K-1$ to the retained link.
Conversely, in the links attaining the theorem, any triple that
does not contain $A,B$ occurs at most once. Thus every displayed
four-set is retained.
\end{proof}

\subsection{A light pair at cutoff seven}

\begin{theorem}\label{pair:six}
A non-FC link of maximum degree at most six has at most eighteen
edges. Equality holds precisely for links covered by three
pairwise nonadjacent vertices of degree six, one of whose
scores is below four. Thus at cutoff $K=7$ a light pair first
reaches $2K+4=18$ sets on sixteen original points.
\end{theorem}

\begin{proof}
It suffices to classify eighteen edges. Once this is done,
a graph with nineteen edges and maximum degree six cannot be
non-FC. Indeed, deleting any edge would leave the indicated
equality graph. The deleted edge avoids all three cover vertices,
whose degrees are already six. Deleting an edge at one of the
cover vertices instead leaves only two vertices of degree six,
since each point off the cover had degree at most three before
the extra edge.

Assume $m=18$. If a six has at least four non-leaf neighbors,
project it as in Lemma~\ref{pair:three}. There are twelve
residual edges. By Lemma~\ref{pair:two} only the case of two
residual sixes remains. Neither sees the projection.
If nonadjacent they cover the twelve edges and give the stated
structure, with a deficient score by Theorem~\ref{thm:paircover}.
If adjacent, put zero mass on their joining edge, $.17$ on each
of their ten other edges, and $.30$ on the one remaining edge.
Each six has incident sum $.85$. Elsewhere let $h$ count the
neighbors among the two sixes and let $b$ indicate membership
in the remaining edge. The incident sum is $.17h+.30b$.
Substituting these five nonzero pairs in \eqref{pair:mass} with
weight $x_{h+b}$ gives both tests. For the remaining edge with
$b=1$, the slack $x_{h+1}/2-(.17h+.30)$ is at least $.15$
at either endpoint. This proves FC.

Otherwise every six has at least three pendant neighbors.
Write $t$ for the number of sixes. The cases $t=0,1$ have
already been certified in the proof of Lemma~\ref{pair:three},
with no dependence on $r$. For $t\ge4$ select four sixes and
give three pendant edges at each mass $1/4$ each. The incident
sums are at most $.75$ at a six and $.25$ at a leaf, with edge
cost $1.25\le(x_6+x_1)/2$.

It remains to treat $t=2,3$. Give edges between sixes mass
zero and edges from a six to a vertex of degree two through
five mass $.10$. Bring the incident sum at each six to $B$
by distributing the balance equally among its pendant edges.
When $t=3$ and no edge avoids the sixes, all three sixes are
nonadjacent, since their degrees sum to eighteen. This is
again the stated cover case. Otherwise select $l$ edges
avoiding the sixes and give them mass $f$ each as follows.
\[
\begin{array}{c|ccc|c}
 t&B&l&f&\text{maximum pendant mass}\\\hline
 2&.95&6&11/60&1/4\\
 3&.90&1&.30&4/15
\end{array}
\]
These edges exist by counting and $tB+lf=3$.
The last column follows since each six has at least three pendant
neighbors and at most $t-1$ neighbors among the sixes. Both
pendant costs $B$ plus twice the displayed mass are below
$(x_6+1)/2$.

For detail on the remaining tests, use weights $x_d$,
raising a five adjacent to a six to $1.88$ since
$19(1.88)\le30+4+x_6$.
A vertex off the sixes adjacent to $h$ sixes and on $p$
selected edges has incident sum $R(h,p)=.10h+fp$. For a vertex
with only one incident edge to a six and no other edge, use the
pendant calculation instead. Write $w(h,p)=x_{h+p}$, increased
as just specified when $h+p=5$ and $h>0$.
Substitution gives the following minima for
$0\le h\le t$, $0\le p\le l$, $1\le h+p\le5$.
\[
\begin{array}{c|ccc}
 t&
 \min S(h,p)&
 \min_{h>0}\bigl(S(h,p)+x_6/2-B-.10\bigr)&
 \min\bigl(S(h,p)+S(h',p')-f\bigr)\\\hline
 2&1/228&37/3300&17/150\\
 3&1/5&101/440&1/10
\end{array}
\]
Here $S=w/2-R$, and the last minimum uses $p,p'\ge1$ and
$p+p'\le l+1$ since the two ends share the selected edge.
These are precisely the point and edge tests of
\eqref{pair:mass}. The certificate again proves FC.

Conversely the deficient score gives non-FC by
Theorem~\ref{thm:paircover}. Among the six neighbors of the
deficient vertex at most two incidences lead to the other
cover vertices, as counted in Lemma~\ref{pair:three}. Hence
at least five further vertices are needed for the remaining ten
incidences. This gives $r\ge3+6+5=14$. Equality is attained when
two cover vertices have the same six neighbors and the third sees
one of these and five new neighbors. Its score is
$24/25+20/7<4$. All eighteen sets are light at cutoff seven.
\end{proof}

\begin{corollary}\label{pair:allcaps}
The maximum $M(r,D)$ in Theorem~\ref{pair:bound} also holds
for $D=6$ and $r\ge7$. Consequently the formula in
Corollary~\ref{pair:light} holds for every $K\ge7$.
\end{corollary}

\begin{proof}
For $D=6$, the same constructions attain the formula.
The order bound suffices at $r=7,8$, and Theorem~\ref{pair:six}
gives the required upper bounds from $r=12$. It remains to rule
out seventeen edges on $r\le11$ vertices. We assume a non-FC
example and use Lemma~\ref{pair:project}.

If there are two sixes, project them. The neighbor counts after
Lemma~\ref{pair:four} apply in both directions since $r\le6+5$.
They both have score at least four in any resulting cover.
The remaining edges form a star by that lemma. For nonadjacent
sixes it has five edges, so the deficient score at the star center
forces $m\le2r-6$ by \eqref{pair:double} and the score table.
For adjacent sixes the star has six edges, giving $m\le2r-9$.
Both are impossible.

Suppose there is a unique six $X$. If $X$ can be projected,
Lemma~\ref{pair:two} supplies the two units on the other eleven
edges. Thus $X$ has at least three pendant neighbors. If exactly
three, any neighbor of degree at least three gives receipts
\[
 3(8/7)+2(3/2)+22/13>8.
\]
Otherwise the three non-pendant neighbors have degree two, so
after deleting $X$ and its pendant neighbors at most seven points
remain, three of degree one. They span at most
$\binom42+3=9$ edges. Thus $X$ has at least four pendant
neighbors. The eleven remaining edges need at least six points,
forcing exactly four pendant neighbors and a graph $R$ on six
points. Its minimum degree is at least two, since deleting a
vertex of degree at most one would contradict the order bound
on five points.

Use no projections for the moment. Give $X$ weight $x_6$,
its pendant neighbors weight one, and vertices of $R$ of full
degrees $2,3,4,5$ weights $3/2,3/2,15/8,75/38$ respectively.
Each of the latter sees weights at least $3/2$, which suffices
for \eqref{pair:tip}. If two vertices of degree five in $R$ are
adjacent, project both instead. Each receives $2+4(3/2)$ or more.
The eight remaining edges cannot all meet one vertex, so the
four-edge argument of Lemma~\ref{pair:four} proves FC.
Here one uses the available lower bounds $1$ at selected
degree one and $3/2$ at selected degree two or three.
The endpoint inequalities still hold. For the edge inequality
a degree-one endpoint has opposite degree at most three, and
when both degrees are at least two their sum is at most five.
Otherwise give the four pendant edges at $X$ mass $.95/4$
each, the eleven edges of $R$ mass $2.05/11$ each, and the
other two edges zero. At $X$ the incident sum is $.95$ and
each pendant edge costs $1.425$. In $R$, for adjacent degrees
$p,q$ measured in $R$, the costs $2.05p/11$ and
$2.05(p+q+1)/11$ satisfy \eqref{pair:mass} by substitution
for $2\le p,q\le5$ excluding $(5,5)$. This again proves FC.

Finally assume the maximum degree is at most five. Put
$f=3/17$ on each edge and start with weights $x_d$.
Only edges joining two fives can fail the mass tests.
If a five has at most one pendant neighbor and is adjacent to
another five, raise its weight to $11f=33/17$. This is allowed since
\[
 19(33/17)\le30+35/19+1+3(7/5).
\]
For each remaining five with at least two pendant neighbors,
move mass
\[
 \epsilon=\tfrac12(11f-35/19)=16/323
\]
from each of its edges to another five, dividing the removed
amount equally among its own pendant edges.
An edge can lose $2\epsilon<f$. No incident sum at a five
increases, and an edge between fives now costs at most the
average of their weights by the choice of $\epsilon$.
Each pendant edge has mass at most $f+3\epsilon/2=81/323$,
so its cost is at most $5f+162/323\le(35/19+1)/2$.
All other tests remain valid, giving the last contradiction.
\end{proof}

\section{Stabilization of the four-set threshold}\label{sec:stabilization}

Write
\[
 B(n)=\frac{n(n-3)}4,\qquad X(n)=F(n)-1-B(n),\qquad
 (e_0,e_1,e_2,e_3)=(1,3/2,3/2,2).
\]
Subscripts on \(e\) will be read modulo four. Recall that \(F(n)\)
allows unused labels, including at orders below four.

\begin{theorem}[Computer-assisted]\label{thm:stabilization}
For every \(n\ge48\),
\[
 X(n)=X(n-4),\qquad F(n)=F(n-4)+2n-7.
\]
In particular \(4F(n)-n(n-3)\) is eventually constant on each
residue class. The constants are its values at \(44,45,46,47\),
respectively, in residue order \(0,1,2,3\).
If \(X(n)\le e_n\) for \(0\le n\le30\), then \(X(n)\le e_n\)
for every \(n\).
\end{theorem}

The proof finds a small set of labels whose deletion has controlled
cost. The saving depends on the shape of one component. A path with
\(j\) triples has \(2j+1\) points, so even the full set of extensions
of its triples leaves room for about \(n/2\) other members in the
deletion budget. A component of type \(D_j\) has only \(2j\) points.
Here we need a separate count of the sets crossing between components.

\subsection{Interactions between double components}\label{sec:double}

Fix a non-FC family \(\G\) on \(n\ge9\) labels. Call a triple a
\emph{core} if it has at least seven leaves in \(\G\).
By Corollary~\ref{cor:forest} the core components are paths \(P_j\)
and components \(D_j\), which we call \emph{double components} for
their initial pair of triples sharing two points. Include as a path
\(P_0\) each individual label outside the cores. Write \(R\) for the
union of all the paths. We identify a component with its vertex set
when counting labels or taking intersections.

For these interactions we use Lemma~\ref{lem:closure}. It suffices
to exhibit nonnegative masses with a positive total satisfying
\eqref{eq:alloc} on the indicated cores and actual members. Indeed,
one can assign zero to all further incidences. Any admissible test
then restricts to an admissible test on the smaller pattern, with the
same left side. In particular, the leaves of the cores need not occur
in the small pattern.

\begin{lemma}\label{lem:double}
Let \(A=D_i\), \(a=2i\), and put
\((u_4,u_6,u_8)=(1,2,1)\).
If every member of \(\G\) meeting both \(A\) and \(R\) contains a
core of some double component, then at most
\[
                    a(n-a)/2+u_a
\]
members meet \(A\).
\end{lemma}

\begin{proof}
For two distinct double components \(A=D_i\) and \(D=D_j\),
a \emph{directed} set from \(A\) to \(D\) consists of a core of
\(A\) and one point of \(D\). Let \(z_{AD}\) be \(2ij\) minus the
number of directed sets present in both directions combined.
Each direction has \(2ij\) possible sets. We use three finite facts.
\begin{enumerate}
\item At most \(u_a\) members lie in \(A\).
\item If both directions occur, \(z_{AD}\ge2\). In particular
\(z_{AD}\) is always nonnegative.
\item Consider the members lying wholly on double components,
meeting at least two of them and containing no core. No two such
members meet the same pair of components. On each pair \(A,D\)
met by one such member we have \(z_{AD}\ge1\), with
\(z_{AD}\ge2\) if that member meets only \(A,D\).
\end{enumerate}
The third fact bounds the number of these last members meeting \(A\)
by \(\tfrac12\sum_{D\ne A}z_{AD}\). Indeed each uses a deficit of at
least two, either at one pair or over at least two different pairs
through \(A\). Under the hypothesis every member meeting \(A\)
and \(R\) is a core of \(A\) with a leaf in \(R\). There are at most
\(i\abs R\) of them. Adding the internal and directed bounds proves
the lemma.

The script \texttt{check\_components.py} verifies these three facts
by exact arithmetic using the data in \texttt{components.json}.
Within each edge the incidences are read in increasing vertex order.
At a vertex we need only test subsets of the union of its incident
edges, omitting the vertex itself. Intersecting with this neighborhood
preserves admissibility and the left side of \eqref{eq:alloc}.

For the second fact take \(i\le j\) and \(N=2ij\). If both directions
occur with at least \(N-1\) members, we can choose exactly \(N-1\)
still using both. The table gives the numbers of certified forbidden
subfamilies of directed sets, taken together with the cores of the two
components.
\[
\begin{array}{c|rrrrrr}
(i,j)&(2,2)&(2,3)&(3,3)&(2,4)&(3,4)&(4,4)\\ \hline
\text{certificates}&110&95&291&256&576&300\\
\text{choices left after opposite pairs}&1560&24&0&0&0&0
\end{array}
\]
For \(j<4\), choose any nonempty forward subset of size \(s\le N-2\).
Remove all reverse sets forbidden by a single chosen set and try
every \(N-1-s\) of the rest. Each surviving choice contains a larger
certified obstruction. For \(j=4\) every opposite pair is forbidden.
At \((4,4)\) each component has four choices of outgoing core and
six choices of incoming point up to exchanging \(1,2\) and \(7,8\).
Interchange of components gives \(\binom{25}{2}=300\) cases.

For the first fact, inside \(D_3\) exclude any two distinct
core-containing members other than \(1234\), and inside \(D_4\)
exclude each such member separately. This takes 39 checks.
To cover internal members without a core and the third fact, split
a four-set with no core according to its nonempty traces on double
components. Truncate each component to the shortest initial \(D_j\)
containing the trace. Use the two independent swaps of \(1,2\)
and the terminal pair, and order parts of equal size. The five
partitions \(4,31,22,211,1111\) give respectively
\(21,88,91,130,35\) cases. Of these, 355 have certificates.
The ten remaining possibilities and one further possibility
marked \(4_c\) are
\[
\begin{gathered}
134/3,\quad 12/3/3,\quad 12/3/5,\quad 13/3/3,\quad
56/3/3,\quad 56/3/5,\\
1/3/3/3,\quad 3/3/3/3,\quad 3/3/3/5,\quad
3/3/5/5,\quad 3/3/3/4_c .
\end{gathered}
\]
Slashes separate components. Each part is in \(D_2\) unless it
contains \(5\) or is \(4_c\), in which cases it is in \(D_3\).
To undo the truncation, extend one component through either terminal
point by a further triple. The only exception to exclusion is the
extension of \(3/3/3/3\) through an unused terminal point. Relabeling
gives the marked case. Testing that case too excludes all further
extensions, with 70 certificates in total.

For two different members from this list, identify any two or more
of their component positions in pairs of the same type. Leave the
remaining positions distinct. On each common component fix the first
trace and try both twin swaps independently on the second. Relabeling
both traces together, permuting components and exchanging members
gives 616 cases, all forbidden. Finally, in each listed shape and
for each ordered pair of its components, choose the first occupied
point of the target. The two initial cores of the source cannot
both extend to it. For the two-component shape each such extension
is individually forbidden. These 94 checks give the asserted
deficits when only one direction occurs. The second fact covers
the other case.
\end{proof}

\subsection{Allocations on paths}

\begin{lemma}[Path components]\label{lem:ordinary}
Suppose each double component meets a member of \(\G\) meeting
\(R\) and containing no core of a double component.
For each path \(C=P_j\) suppose we can choose \(m\) members
meeting \(C\) and containing no core of \(C\), where
\[
\begin{array}{c|ccccc}
 C & P_0 & P_1 & P_2 & P_3 & P_4 \\ \hline
 m & 13 & 16+\min(k,2) & m(r)&16&7
\end{array}
\]
Here \(k\) counts the missing extensions of the unique core of
\(P_1\), and \(r\) counts the internal members containing a core of
\(P_2\), with \((m(0),\ldots,m(4))=(16,15,14,12,12)\).
Then \(\G\) is FC.
\end{lemma}

\begin{proof}
Designate all the cores. We construct prices and masses satisfying
\eqref{eq:alloc}, so Lemma~\ref{lem:closure} suffices. At each
point take the maximum of its price offers and the masses of one
attaining offer. A check of any offer needs only lower bounds on
the other prices, since the right sides increase with these prices.
Our offers supporting higher prices use only already specified
lower bounds. We check the starting prices on the paths against
the full collection of offers at the end.

Call the \(m\) chosen members for each path its selected sets.
At an isolate \(v\) we first make a possible adjustment. Of the
13 traces \(E-v\), if one meets at least 11 others in two points,
discard that trace and use \(m=12\). In either case each remaining
trace meets at most \(m-3\) others in two points. To see this
after a discard, any two distinct traces have at most eight
traces meeting both in at least two points. For instance, for
\(abc,abd\) at most six traces contain \(ab\), since \(vab\)
is not a core, and only \(acd,bcd\) are left. With one common
point the bound is four, and with none it is zero. At least
12 traces met the discarded trace in at least two points, counting
that trace itself. Hence at most nine traces can meet any other
one in at least two points.

For a path \(C\) and \(v\in C\), let \(d_y\) count selected sets
through \(v,y\) for \(y\ne v\). Any triple through \(v\) occurs
in at most six selected sets. Indeed a seventh occurrence would
give a core of \(C\), excluding all its occurrences from selection.

\smallskip\noindent
\textit{Prices on double components.}
All points of \(R\) will have price at least three.
Call a member meeting both \(R\) and a double component and
containing no triple of a double component a crossing.
For each crossing take its actual set and the triples of the double
components touched. Using price three on its points in \(R\),
the first finite check gives prices at least one on these double
components and at least two on their points in the crossing.
It takes the one, two or three points outside \(R\), partitions
them by component, and tries each trace avoiding triples.
Within a component the two initial twins and the two terminal
twins may independently be swapped, and components of equal
trace size may be sorted by type and trace.
This gives 852 arrays. Maximum prices cover all double components
by hypothesis.

We next guarantee, for every \(v\in C\) and every \(y\ne v\),
\[
   w_y\ge b(d_y),\qquad
   b(d)=
   \begin{cases}
    1& d\le2,\\
    2& d=3,\\
    3& d\ge4 .
   \end{cases}
\]
Only \(y\) in a double component \(D\) needs attention.
Of its \(d_y\) incidences at most \(r\) are not crossings, where
\(r\le2\) is the number of triples of \(D\) through \(y\).
Indeed such an incidence consists of \(v\) and one of those triples.
This proves the middle bound. For the last one use \(4-r\) crossings
through \(v,y\), expressed as \(vyij\). Use price three on \(v\),
two on the other points outside \(D\), and allow assignments within
\(D\) on its triples and on these actual sets.
A second finite check always gives an offer of at least three at \(y\),
possibly using just a subset of the crossings.

Here are details of the enumeration for this check. Fix the type
of \(D\) and \(y\) up to the twin swaps. Starting from the empty
graph, adjoin a pair \(ij\) on old points or up to two new points,
excluding repetitions and sets \(vyij\) containing a triple of \(D\).
Fix \(D,v\) and canonically relabel the remaining points by trying
all permutations. Skip any graph having a one-edge deletion
already certified, since that offer still works. For all others
check the supplied candidate and carry every unsuccessful case
to the next size. No case remains at size \(4-r\). Including
additional unused checks with \(v\) inside the component, the
table contains \(257,22,2\) candidates at the three sizes.

\smallskip\noindent
\textit{Path prices.}
Use the cores of \(C\). For \(P_2\) also use \(\min(r,3)\)
of its \(r\) internal members containing cores. Up to relabeling,
the extra members are none, \(1234\), either \(1234,1235\) or
\(1234,1345\), or \(1234,1235,1345\).

For each selected set \(E\) put \(P=E\cap C\). The third check
supplies prices \(w_i^E\ge3\) on \(C\) and masses \(a^E\)
on the cores, extra members and trace \(P\). It takes every
nonempty trace of size at most four avoiding cores of \(C\).
The counts are \(1,6,24,83,227\) in path order, with a further
\(4\cdot24\) cases for the extra members.
For \(\abs P<4\) the test at \(i\) allows proper supersets of
\(P-i\) unless forbidden by a core or extra member. In this case
the mass \(\delta_{iP}=a^E_{iP}\) on the trace at \(i\in P\)
is at most four. At \(P_0\) it equals three, and for \(P_2\)
with one, two or three extra members it is at most
\(42/13,12/5,17/30\), respectively. Write \(\delta\) for the
applicable bound.

Transfer each trace mass to its actual member \(E\) and average
the \(m\) assignments. This gives the provisional path prices.
For an admissible test \(S\) at \(v\), put \(Y=S\cap C\),
\(Z=S\setminus C\). For \(E\) through \(v\) write
\(\ell=\abs{P\cap Y}\), \(h=\abs{E\cap Z}\). Compared to the
verified test on \(Y\), the extra cost before averaging is
\(\delta_{vP}2^\ell(2^h-1)\), zero when \(h=0\).
A full hit \(\ell+h=3\) requires \(S=E-v\), so occurs at most once.

\smallskip\noindent
\textit{Additional exterior offers.}
Suppose the provisional price of \(v\) is at least \(W\ge3\).
For \(x\in Z\) and \(d=d_x\ge4\) the \(d\) sets through \(v,x\)
give a simple graph on their other two points with maximum degree six.
A point of graph degree \(k\) has price at least \(b(k)\ge k/2\).
Define the available price at \(x\) by
\[
 Q_d(W)=\max\left(3,\min\left\{
 \frac d3,\ W,\ \frac{W+d/2}{3},\
 \frac{d(W+b(i)+b(j))}{d+2(i+j+1)}
   \ \bigg|\ 1\le i\le j\le6,\ i+j-1\le d
 \right\}\right).
\]
Here the index restriction applies to the last terms only.
If the price exceeds three, put the same mass \(Q_d(W)/d\)
on each of the \(d\) sets at \(x\).
Without \(v\), a test costs the sum of the selected graph degrees
plus the induced edge count, multiplied by this mass. The induced
count is at most half the degree sum, and the mass is at most
one third. With \(v\) and independent graph points of degree sum
\(r\le d\), the cost \(Q_d(W)(1+2r/d)\) is at most \(W+r/2\)
by the two endpoint comparisons. With \(v\) and a graph edge,
admissibility forces just these three points. The last terms
give exactly this check for endpoint degrees \(i,j\).

For the path \(P_1=T\), if \(T+x\) is present we may include
it in the graph at \(x\) to obtain \(Q_{d+1}(W)\).
The degrees of the two other points of \(T\) stay at most six,
since otherwise a different core through \(v\) would occur.
Both points have price at least three.

\smallskip\noindent
\textit{The two long paths.}
For \(P_3,P_4\) divide each extra cost equally among its
\(h>0\) tested exterior points. At \(x\in Z\) sum the resulting
fees \(c=\delta_{vP}2^\ell(2^h-1)/h\) over the \(d=d_x\)
incidences, giving \(L\), and put \(I=\sum (w_v^E-3)\) on
these incidences. The provisional price at \(v\) is at least
\(3+I/m\). If \(L\le m b(d)\), the point is paid.
Otherwise the check gives \(d\ge4\) and \(L-BI\le mA\)
for every affine term \(A+B(W-3)\) inside the minimum for
\(Q_d(W)\). Thus the offer pays \(L/m\).

For clarity, the finite comparisons maximize \(c-B(w_v^E-3)\)
over the projected arrays and intersection sizes. Without a full hit
take \(d\) times the maximum for \(\ell+h\le2\). With one, add the
maximum for \(\ell+h=3\), at most \(\min(10,d-1)\) copies of the
maximum for \(\ell+h\le2\), and fill the remaining slots using
\(\ell+h=1\). Indeed the two other points of the full hit each
occur at most six times with \(v,x\), using two slots in that hit.
The same calculation with \(B=0\) checks the first alternative.

\smallskip\noindent
\textit{Removing points of small degree.}
On \(P_0,P_1,P_2\) we have \(m\ge4\delta\). Remove first
from \(Z\) the points of degree \(d\le3\) and price at least
two. The decrease of the extra cost per removal is at most
\(2(d+1)\delta\le2m\) before averaging, since only in the full
hit can one incidence cost more than \(2\delta\).

A remaining point of degree below four has degree at most two,
and occurs with \(v\) only in sets consisting of \(v\) and a
double-component core. Without a full hit through it, removal
costs at most \(4\delta\le m\). A full hit through it means the
test is just such a core. If one core point has price at least
three, offer its other two points \(3/2\) simultaneously, entirely
on the core. These offers support each other, since the two other
prices sum to at least \(9/2\) and each is at least \(3/2\).
A first removal now costs at most \(6\delta\le3m/2\).
Otherwise remove all three points together. Besides the full hit
there are at most three further incidences, all on other cores of
that double component with leaf \(v\). At most one such core
meets the given core twice. The total cost is therefore at most
\((7+4)\delta\le3m\), as required.

Write \(Z\) for the remaining exterior points and \(s=\abs Z\).
All now have \(4\le d_x\le m\) and price at least three.
For \(s=0\) the internal checks suffice. For \(s\ge4\) no full hit
is possible and the extra cost per set is at most twelve.

At an isolate a single point costs at most \(3m\) and two cost
at most \(3(m+12)\le6m\), since they occur together at most six
times. Three without a full hit cost at most \(9m\).
With a full hit, at most \(m-3\) other traces meet the full trace
in two points. This gives cost at most \(3(m+6+2(m-3))=9m\).

\smallskip\noindent
\textit{Counting the remaining hits.}
We are left with \(P_1,P_2\) and \(1\le s\le3\).
Put \(\eta=\abs Y\), and count all selected sets through \(v\)
meeting \(Z\), according to
\[
\begin{array}{c|rrrr}
 \text{count} & f & a & b & t\\ \hline
 (\ell,h) & (\eta,s),\ \eta+s=3 & (1,1) & (0,2) & (0,1).
\end{array}
\]
Thus \(f\) counts full hits, allowed only when \(\eta+s=3\).
The bounds used are
\[
\begin{gathered}
 f\le1,\qquad a\le(6-f)\eta s,\qquad
 b\le(6-f)\binom{s}{2},\qquad f+a+b+t\le m,\\
 4s\le D=\sum_{x\in Z}d_x=sf+a+2b+t\le ms .
\end{gathered}
\]
The bounds on \(a,b\) use the six occurrences per pair with \(v\).
For \(P_1\) we have \(\eta\le1\) since \(s>0\).
If \(m=16,17\), use also \(a\le\eta(5s+m-16-2f)\).
Indeed for all but at most \(m-16\) points \(x\in Z\), the
extension \(T+x\) is present and consumes one of the six slots.

From each counted extra cost subtract the slack in its verified
internal test on \(Y\), replacing negative results by zero.
Let \(L\) be the sum of these fees, and \(W\) a lower bound
on the provisional price at \(v\). It suffices that
\[
 L\le m\min\left\{\sum_{i=1}^s Q_{d_i}(W)
         \ \bigg|\ 4\le d_i\le18,\quad \sum_i d_i=D'\right\}.
\]
Here \(D'=D\), except at \(P_1\) with \(m=16,17\) where we
include the additional extension at \(s-(m-16)\) eligible points,
giving \(D'=D+s-(m-16)\).
We give the finite calculation below. Every case requiring more
than this comparison has \(s=3\), or \(s=2,\eta=1\).

\smallskip\noindent
\textit{Offers from pairs.}
For \(s=3\) take the three exterior points as a triangle, and
for \(s=2,\eta=1\) use the two exterior points and the point of
\(Y\). On each triangle pair count the selected sets through \(v\)
meeting the triangle in just this pair. Exclude full hits.
Fix an exterior point \(x\) of the triangle, and call the other
two points \(p,q\), of prices at least \(A,B\), respectively.
Use the two lists of lengths \(u,r\) counted on \(xp,xq\).
The sets are \(vxpy\) and \(vxqy\), respectively, with \(y\)
outside the triangle and distinct within each list.
Each such last point has price at least two. This is automatic
on \(R\) and on crossings. Otherwise the three points besides
\(v\) form a double-component core. The two triangle points have
price at least three each and support price two on their core at
the last point.

Offer \(Q=uH+rK\) at \(x\) using mass \(H\) on each set of
the first list and \(K\) on each of the second. Put \(l=\min(u,r)\).
With \(0\le H,K\le1\), sufficient inequalities for \(i,j=0,1\) are
\[
\begin{aligned}
 i uH+j rK+l\big((1+i)H+(1+j)K-2\big)_+ &\le iA+jB,\\
 Q+2i uH+2j rK+\mathbf1_{i=j=0}l(2H+2K-2)_+ &\le W+iA+jB,\\
 Q+2(uH+2H+K)&\le W+A+2\quad(u>0),\\
 Q+2(rK+2K+H)&\le W+B+2\quad(r>0).
\end{aligned}
\]
Here \(z_+=\max(z,0)\), and \(i,j\) indicate tested partners.
Without \(v\) a last point in only one list costs at most two
and at most \(l\) last points occur in both lists. This gives
the first line. With \(v\) but no partner tested together with
its last point, a common last point can occur only if both
partners are absent, giving the second line. Otherwise the test
is exactly \(v\), one partner and one last point, giving the last
two lines.

If both lists occur take \(uH/Q\) successively equal to
\(1/4,1/2,3/4\) and maximize \(Q\) subject to these inequalities.
An empty list has mass zero and the other carries the whole offer.
For \(P_1\) where \(T+x\) is included in \(D'\), we can instead
use just the sublists meeting \(T\) only at \(v\), replace \(W\)
by \(W-1\) and add unit mass on \(T+x\). The two mates of \(v\)
in \(T\) are unused by these sublists. Their prices of at least
three each, together with the unit at \(v\), pay every test
on this additional set.

For \(s=3\) split \(b\) over the triangle pairs in sorted order.
For \(s=2\) use \(b\) on the exterior pair and split \(a\)
in sorted order over the other two pairs. Each pair count is
at most \(6-f\), reduced to \(5-f\) on mixed pairs with the
additional extension. Try each choice of the point skipped
for \(m=17\) on \(P_1\). Begin with price three on each
exterior point, using the internal bound \(V\) below if
\(s=2\). Make three passes through the exterior points in
order, taking the maximum with each new offer. We check that
their final sum covers \(L/m\). For \(P_1\) try the ordinary
lists first. When necessary also use the sublists, trying
every distribution of their prescribed total over the pairs.

\smallskip\noindent
\textit{Short-path arithmetic.}
For \(P_1\), a singleton trace gives masses \(4,2\) on the
trace and core at its point. A two-point trace gives masses
\(3,3/2\) at each of its points. Other points have mass
three on the core. Let \(j,k'\) be the numbers of singleton
traces among the \(b,t\) hits respectively. Substitution yields
\[
\begin{aligned}
 W &= 3+\frac{3}{2m}\big(a+b+t+f+j+k'+(1-\eta)f\big),
 & V &= 3+\frac{3}{2m}(a+f),\\
 L &=
 \begin{cases}
 28f+9b+3t+3j+k' &\eta=0,\\
 18f+6a+(15b+3t+7j+3k')/2 &\eta=1 .
 \end{cases}
\end{aligned}
\]
For example a singleton trace hitting twice outside when
\(\eta=1\) costs \(12-(3-2)=11\). Trying all the count choices
including \(0\le j\le b,\ 0\le k'\le t\) gives
\(51\,641,65\,409,81\,532\) comparisons at \(m=16,17,18\).

For \(P_2\) fix \(v,Y,s\). Discard \(Y\) containing a core
or extra member minus \(v\) incident at \(v\), since \(s>0\).
For each projected array with \(v\in P\) and each
\(1\le h\le\min(s,4-\abs P)\) record in the appropriate hit
class the pair
\[
 \left(
 \left(\delta_{vP}2^\ell(2^h-1)-w^E(Y)
      +\sum_{U\ni v}(2^{\abs{U\cap Y}}-1)a^E_{vU}\right)_+,
 \quad w_v^E-3\right).
\]
For each count choice add \(f,a,b,t\) pairs from the respective
classes, with repetition. At any stage discard a sum if another
has at least its first coordinate and at most its second.
Indeed for a total \((L,I)\) the price bound is \(W=3+I/m\)
and all available offers increase weakly with \(W\).
At \(s=2,\eta=1\) write \(Y=\{y\}\) and use
\[
 V=3+\frac{a M_1+f M_2}{m},\qquad
 M_h=\min\{w_y^E-3:\{v,y\}\subseteq P,\ \abs P+h\le4\},
\]
omitting unused terms. The retained sums suffice even if the
trace choices maximizing fees and minimizing this price differ.

The script \texttt{ordinary.py} checks these comparisons exactly
using \texttt{ordinary\_data.json}.
For \(P_2\), after skipping cases paid by the separate maximum
fees at price three, it checks \(326\,220\) sums with no extra
member and \(4\,786\) with one. With two or three extra members
the separate bounds suffice. This finishes the exterior tests
and hence verifies all provisional offers. Taking the attaining
masses at every point proves the lemma.
\end{proof}

\begin{lemma}\label{lem:m15}
In Lemma~\ref{lem:ordinary} it suffices on each \(P_1=T\) to take
\(m=15+\min(k,2)\), where \(k\) counts absent extensions of \(T\).
\end{lemma}
\begin{proof}
Use the same proof with the following changes only.
The upgrade arrays already give \(5/2\) at degree three.
Indeed when a point is on \(r\) double-component cores, check
the target at depth \(3-r\) in the same enumeration.
Thus the initial removal costs at most \(32\) at degree three
and \(24\) below it, paid at prices \(5/2,2\), respectively.
Call prices at least three high. The remaining low points of
price below two and degree below four occur only in double-component cores
extended by \(v\). If a full hit on such a core has one remaining
low point, its two companions have price three and support price
two on it using the core. The removal costs at most 24.
With two low points give both \(3/2\) on the core and remove both
at cost at most \(24+16=40\). Three cost at most 44 as before.
Without a full hit remove low points sharing a core with a high
point first, at cost at most 16 against price \(3/2\).
The rest now meet no tested high point. Remove them together,
since a hit of size \(h\le2\) on them costs at most
\(4(2^h-1)\le6h\), hence at most twelve per removed point.

At \(m=15,16\) include \(T+x\) at \(s-(m-15)\) exterior points,
trying every possible omitted point at 16. Modify the bounds
on \(a,D'\) accordingly, replacing \(m-16\) by \(m-15\).
At 17 use no extra extension.
In the uniform offer let \(d\) include this possible extra set.
At graph degree \(i=1,\ldots,6\) the respective price floors are
\((3/2,3/2,5/2,3,3,3)\). Indeed an inactive neighbor occurs
on a double-component core with \(x\), and a mate of \(v\)
already has price three.
Replace the cap \(Q\le d/3\) by
\[
 (Q/d)(r+\min(d,\tbinom j2,\lfloor r/2\rfloor))
       \le 3j/4+3r/8
 \quad(1\le j\le2d,\ j\le r\le\min(6j,d+\tbinom j2,2d)).
\]
This checks tests omitting \(v\), with \(j\) nonisolates of
degree sum \(r\), since each price is at least \(3/4+3i/8\).
Use the new floors in the graph-edge test. When \(\eta=1\)
and the graph degree \(g\) of the tested mate is known, edges
using that mate have its degree \(g\) and price at least \(V\).
Any edge avoiding it has endpoint degree sum at most \(d-g+3\)
by deleting the mate. Use this refinement for \(s=1\) and the
degree tuples at \(s=2\). The mate degree is its mixed pair
count plus \(f\) plus the possible extra extension.

After the original pair offers, for each unresolved triangle
distribute the remaining \(D-sf-2b-a\) exterior incidences if
\(s=2\), or \(D-sf-2b\) if \(s=3\), over the exterior points.
At each point add its two pair counts and \(f\) to this residual
to obtain \(d_x\), retaining \(4\le d_x\le m\).
Start at the resulting uniform offers, including the extra
extension where available. Use four passes of the pair offers,
trying the fourteen proportions listed in \texttt{m15.py} when
both lists occur.

For a point \(x\) with extra extension we can also add \(1/2\)
on \(T+x\) to the pair offer using the full lists. Decrease \(W\)
by \(1/2\), and if \(s=2\) take the internal partner first and
decrease \(A\) by one. Each other mate of \(v\) has a spare
unit even if used as a last label, budgeted at two.
These savings pay \(1/2,3/2\) for one or two tested points of
\(T\). Testing all of \(T\) forces the test to equal \(T\).
Its price is at least twelve by the projection arrays, so impose
\[
 \tfrac72+Q+2
 \begin{cases}
  uH+K,&s=2,\\
  \min(2,u)H+\min(2,r)K,&s=3
 \end{cases}
 \le12 .
\]
For \(s=2\) the other mate cannot be a last point in the first
list since no selected set contains \(T\). In each list each
mate occurs at most once as a last point.
The rational replay in \texttt{m15.py} checks
\(40\,442,52\,037,65\,739\) count profiles at \(15,16,17\),
respectively, including \(526,513,83\) residual degree tuples.
\end{proof}

\subsection{Deletion and comparison between orders}

\begin{proposition}\label{prop:deletion}
For every non-FC \(\G\) on \(n\ge9\) labels, some \(a\) labels
meet at most \(B(n)-B(n-a)-\lambda_a(n)/2\) members, where
\[
\begin{array}{c|c}
 a&\lambda_a(n)\\ \hline
 4,6,8&0,\ 5,\ 18\ \text{respectively}\\
 1,5,9& n-30\\
 3,7& n-31
\end{array}
\]
\end{proposition}

\begin{proof}
The upper bound in Lemma~\ref{lem:double} equals
\(B(n)-B(n-a)-(B(a)-u_a)\), giving
\(\lambda_a(n)=2(B(a)-u_a)\) in the even cases. Otherwise Lemma~\ref{lem:m15} forces
a path \(C=P_j\) with fewer than the required number \(m\) of
members meeting \(C\) and containing no core of \(C\).
Let \(z\) be a lower bound on the number of omitted extensions of
its cores. With \(a=2j+1\), deleting \(C\) costs at most
\[
          j(n-3)-z+m-1
       = B(n)-B(n-a)-(n-c)/2,\qquad
 c=\frac{a(a+3)}2-6j-2z+2(m-1).
\]
For \(P_3,P_4\) at most two of the twelve extensions of the
first three cores within their seven labels are present. Indeed
the last path check in \texttt{ordinary.py} verifies allocations
with the three cores and each of 45 pairs and ten triples of those
extensions. Every three of the twelve contain a certified pair or
triple, so Lemma~\ref{lem:closure} gives the assertion.

Using \(k,r\) as in Lemma~\ref{lem:ordinary} gives
\[
\begin{array}{c|ccccc}
 &P_0 &P_1 & P_2 &P_3 &P_4\\ \hline
m &13 & 15+\min(k,2)&m(r)&16&7\\
z &0 & k & 4-r &10&10\\
\text{upper bound on }c &26&31&30&27&22
\end{array}
\]
This proves the odd cases.
\end{proof}

The comparisons between orders are given by Lemma~\ref{lem:stablifts}.

\begin{proof}[Proof of Theorem~\ref{thm:stabilization}]
Put \(Y(t)=2X(t)\). Apply Proposition~\ref{prop:deletion} to a
largest non-FC family at order \(t\ge9\). The family left after
deletion is non-FC, so for some \(a\) in the table
\begin{equation}\label{eq:excessstep}
            Y(t)\le Y(t-a)-\lambda_a(t).
\end{equation}
For \(t\ge31\) every alternative satisfies
\(2e_{t-a}-\lambda_a(t)\le2e_t\).
It suffices to substitute \(31,32,33,34\) since the losses do not
decrease along a residue class. Induction gives the last assertion.

For the unconditional recurrence fix \(n\ge48\), let \(m=n-4\),
and put \((q_0,q_1,q_2,q_3)=(0,17,5,18)\).
Read the subscripts modulo four. We prove by induction on
\(0\le t\le n\) that
\begin{equation}\label{eq:stabbudget}
       Y(t)\le Y(m)+q_r,\qquad r=m-t\bmod4.
\end{equation}
At \(t=n\) this gives the desired upper bound. The four-point
construction gives the reverse inequality.

Use Lemma~\ref{lem:stablifts} directly whenever possible.
For \(r=0\) this covers \(t\le m\), and for \(r=2\) it covers
\(t\le m-6\) by adding six and then fours. For odd \(r\) it covers
\(t\le18\) by adding one or three and then fours.

In all remaining cases \(t\ge9\). Apply \eqref{eq:excessstep}
and the induction hypothesis at \(t-a\). It suffices to show
\(q_{r+a}-\lambda_a(t)\le q_r\).
This holds for even \(a\), since adding six changes the allowance
by at most five. For odd \(a\), substitution gives
\[
\begin{array}{c|c|c}
 r&\text{remaining orders}&
 \max_{a\ \mathrm{odd}}\bigl(q_{r+a}-\lambda_a(t)\bigr)\\ \hline
0 &t=n&49-t\\
2 &t\ge n-6&48-t\\
1 &t\ge19&35-t\\
3 &t\ge19&36-t
\end{array}
\]
At odd \(r\) the last column is at most \(q_r\).
At \(r=0,2\) it is at most \(q_r+1\), and
\(Y(t)-Y(m)\) has the same parity as \(q_r\) since
\(Y(t)\equiv t(t-3)/2\pmod2\).
Thus \(Y(t)-Y(m)\le q_r\) in every case, completing the induction.

In fact at \(n\ge50\) the first two rows are strict. Hence a
maximum family cannot admit the odd deletion at order \(n\),
or an odd deletion immediately after the six-point deletion.
In the latter case equality would be required at \(t=n-6\)
with allowance \(q_2=5\).
\end{proof}

In particular \(F(n)=n(n-3)/4+O(1)\). The theorem gives a finite
procedure for finding the four constants and the first index of
each permanent value. At each order through 47, enumerate the
four-set families and their tests. For a fixed family, the
existence of a negative multiset of tests is a rational feasibility
problem. Give each test a nonnegative variable and require total
balance at most \(-1\) at every label. Clearing denominators
recovers integer multiplicities. This decides \(F(n)\) by the
argument in Lemma~\ref{lem:stablifts}. Along each residue class
\(X(n)\) is nondecreasing, so the first occurrence of the last
tabulated value is the first permanent one. This procedure gives
a stopping rule independent of the small catalogues. Theorem~\ref{thm:exact} evaluates the four constants using the small-order results and a different local argument.

\subsection{An ordered prefix in every maximum family}
\label{sec:orderedprefix}

Here a maximum family on \(n\) labels means a non-FC family of
\(F(n)-1\) distinct four-sets. We retain the labels, including
any unused ones. Call a double component \emph{clean} if it meets
no crossing, in the terminology of Lemma~\ref{lem:ordinary}.
Thus the clean components are exactly those to which
Lemma~\ref{lem:double} applies. Write \(B\to A\) when every core
of \(B\) extends to every point of \(A\).

\begin{theorem}\label{thm:orderedprefix}
Every maximum family on \(n\ge50\) labels admits the following
reduction. While at least 50 labels remain, there is a unique
double component \(A\) such that the members meeting \(A\) are
precisely
\begin{enumerate}
\item the \(u_a\) internal members present on \(A\), and
\item all sets \(T\cup\{x\}\) with \(T\) a core of \(A\) and
\(x\) any remaining label outside \(A\).
\end{enumerate}
Here \(a=\abs A\) is four or six and \(u_4=1,\ u_6=2\).
Deleting \(A\) leaves a maximum family on the remaining labels.
At most one step has size six. The final family has between
44 and 49 labels.
\end{theorem}

\begin{proof}
By the strictness at the end of the proof of
Theorem~\ref{thm:stabilization}, the odd deletion in
Proposition~\ref{prop:deletion} is impossible in a maximum
family at these orders. Its proof therefore supplies a clean
component.

For every clean \(A\), Lemma~\ref{lem:double} bounds its incident
count by \(a(n-a)/2+u_a\). Its complement supports a non-FC
family. For \(a=8\), two successive four-point constructions in
Lemma~\ref{lem:stablifts} would add \(4(n-8)+10\) members to
a maximum on that complement, exceeding the bound. For \(a=4,6\)
the corresponding construction attains the bound. Hence equality
holds and the restriction to the complement is maximum.

In particular all internal and path counts in
Lemma~\ref{lem:double} are attained. Every core of \(A\) extends
to every point of \(R\). Moreover \(\sum_{D\ne A}z_{AD}=0\),
since the bound on additional members uses at most half this sum.
Thus each other double component \(D\) satisfies exactly one of
\(A\to D\) and \(D\to A\), and no further members meet \(A\).

We show that \(B\to A\) with \(A\) clean forces \(B\) clean.
The following local assignment will also exclude directed cycles.
Write \(123,124\) for the initial cores of \(A\) and \(abc,abd\)
for those of \(B\). Given prices at least one on \(a,b,c,d\),
offer prices
\[
                (27,27,21,21)/5
\]
on \(1,2,3,4\). At each of \(1,2\) put mass \(12/5\) on each
initial core of \(A\), and at \(3,4\) put \(18/5\) on the
respective core. At each of the four points \(x\) add \(3/10\)
on each of \(abc\cup\{x\}\) and \(abd\cup\{x\}\).

In \eqref{eq:alloc} the costs on \(A\) and \(B\) use disjoint
prices. At \(1\) the three singleton costs within \(A\) are
\(24/5,12/5,12/5\), and the pair costs are \(48/5,48/5,24/5\)
in lexicographic order. At \(3\) the two relevant singleton costs
are \(18/5\) each and the pair costs \(54/5\). Symmetry covers
\(2,4\). On \(B\) the maximum costs on one, two or three of the
four indicated labels are respectively \(3/5,9/5,3\).
All these costs are covered. Larger intersections with the
respective incident neighborhoods are inadmissible.

If \(B\) meets a crossing, take the assignment for that crossing
from the proof of Lemma~\ref{lem:ordinary}. It gives price at
least one throughout \(B\), uses no point of \(A\), and requires
prices three on the points of the crossing in \(R\). Use the
preceding assignment on the first four points of \(A\). At each
required \(y\in R\) put \(3/2\) on each of
\(123\cup\{y\},124\cup\{y\}\). The maximum singleton and pair
costs are three and nine. A triple equal to either core costs
fifteen, exactly its price, and another triple costs at most nine.
This supplies the required prices. Give zero to all remaining
points. Lemma~\ref{lem:closure} gives a contradiction, proving
the implication.

The clean components form a tournament. A directed cycle would
allow the same local assignment simultaneously at each component
on the cycle, using its predecessor. The four prices at every
step exceed one, so all the tests hold. Giving zero elsewhere
again contradicts Lemma~\ref{lem:closure}. This nonempty acyclic
tournament has a unique source. Every predecessor of a clean
component is clean, so the source sends a full direction to every
other double component. The incident count already proved gives
the two stated properties. Conversely any double component with
these properties is clean and must be that source.

Repeat on the restricted family, recomputing the components.
A four-point step preserves \(X\) and a six-point step raises
\(X\) by \(5/2\) on passage to the smaller family. Two sixes
with any intervening fours would therefore contradict
monotonicity of \(X\) along a residue class. The final size
bounds follow from the stopping rule.
\end{proof}

Under the value formula proved in Section~\ref{sec:exact}, the six-point
step disappears. Section~\ref{sec:classification} will give the full reduction.

\begin{corollary}\label{cor:orderedexact}
Suppose \(X(t)=e_t\) for every \(t\ge24\).
For \(n\ge33\), let \(h\in\{29,30,31,32\}\) be congruent to
\(n\) modulo four. Up to relabeling, the maximum families on
\(n\) labels correspond bijectively to those on \(h\) labels
by successive four-point constructions.
\end{corollary}

\begin{proof}
At \(n\ge33\) every odd loss in Proposition~\ref{prop:deletion}
exceeds \(2e_{n-a}-2e_n\). Indeed the difference is at most
two, and the only loss as small as two occurs at \(n=33\)
with \(a\equiv3\pmod4\), when the difference is zero.
The six-point loss of five is also strict. All comparisons use
orders at least 24. Hence the preceding proof applies down to
33 with only four-point steps. Conversely each four-point
construction preserves maximality by the assumed equality and
periodicity of \(e_t\). The two new core triples have all
\(n-3\) leaves. Other triples within the four labels have one,
mixed triples at most two, and old triples have no new leaves.
Thus the two cores recover the four labels and their common pair.
Isomorphisms restrict to the tail, and tail isomorphisms extend.
\end{proof}

\section{Small orders and a deletion identity}\label{sec:counts}

A four-set in the prescribed family will also be called a \emph{block}. The degree of a point is the number of blocks containing it. We first give a test for the situation in which an enumeration at one size makes the next size unnecessary.

\begin{lemma}[Deleting one block]\label{lem:deleteone}
Suppose every non-FC family of $m-1$ blocks on $n$ labels has exactly $b$ points of degree $d$. If there is a non-FC family of $m$ blocks on these labels then
\[
             mb=(m-d)a_d+(d+1)a_{d+1}
\]
for nonnegative integers $a_d,a_{d+1}$.
\end{lemma}
\begin{proof}
Let $a_j$ count the points of degree $j$ in the larger family. Each of its $m$ one-block deletions is non-FC. A degree-$d$ point survives at that degree on deleting any block avoiding it, and a degree-$(d+1)$ point drops to degree $d$ on deleting any incident block. These are the only possibilities.
\end{proof}

Both $F(10)$ and $F(11)$ will follow from this identity. The four candidates at size nineteen on ten labels have the same number of points of degree thirteen. On eleven labels we find a unique family at size twenty-four, and its points of degree eight suffice. Thus the computations stop at the examples just below the asserted thresholds. The key step is to prove that the smaller lists cover every way a family could fail to be FC.

\section{The covering lists on eight to ten labels}\label{sec:eleven-bases}

A list on \(s\) labels \emph{covers} a size if it includes a
relabeling of every non-FC family of that size on \(s\) labels.
Isolated labels are allowed. A subfamily of a non-FC family is
non-FC on its own support, witnessed by the same deficient extension.
Deleting a point retains exactly the sets avoiding it.

\subsection*{Two allocation tests}

Write \(L_i=\{G\setminus\{i\}:i\in G\in\mathcal G\}\) for the link
of \(i\) in a family of four-sets. Call \(Z\) admissible if it avoids
the center and contains no link member as a proper subset. The
following form of Long's allocation argument~\cite{longallocation} specifies exactly what
the integer certificates prove.

\begin{lemma}\label{lem:eleven-static}
Let \(\G\) be a nonempty family of four-sets. Put
\(V=\bigcup\mathcal G\) and let \(w_i>0\) for \(i\in V\), with
\(w(Z)=\sum_{i\in Z}w_i\). Suppose that at each \(i\) there are
nonnegative masses \(m_{iT}\) on \(T\in L_i\) of sum \(w_i\),
such that for every admissible \(Z\subseteq V\setminus\{i\}\),
\begin{equation}\label{eq:eleven-masses}
 \sum_{T\in L_i}(2^{|T\cap Z|}-1)m_{iT}\ \le\ w(Z).
\end{equation}
Then \(\mathcal G\) is FC.
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:pay} for actual generators alone, with $a_{i,T+i}=m_{iT}$.
\end{proof}

\begin{lemma}\label{lem:eleven-weak}
A non-FC family of minimum degree at least four has a point whose
link has a pair in all but at most one triple, with any exception
meeting the pair in exactly one point, or whose link is the cone
over a four-cycle or a path on five vertices. A cone adds the
same new point to every graph edge.
\end{lemma}

\begin{proof}
At each center choose a nonempty sublink \(J\) with union \(U\).
A subset \(x\subseteq U\) is eligible if it contains no triple
of \(J\). For each eligible \(x\) take a probability distribution
\(p(x,T)\) on \(J\). Require, for
\(\varnothing\ne S\subseteq y\subseteq U\) and \(B\subseteq S\)
such that every \(T\in J\) inside \(y\) contains \(S\),
\begin{equation}\label{eq:eleven-source}
 (|B|+1)\sum_{T\in J}
 \sum_{\substack{\varnothing\ne A\subseteq T\cap S,\ B\subseteq A\\
                   y\setminus A\ \text{eligible}}}
 p(y\setminus A,T)\ \le\ |S|+\mathbf 1_{\{B\ne\varnothing\}} .
\end{equation}
If these distributions exist at every center, send unit mass as in
Lemma~\ref{lem:eleven-static}, now with probabilities
\(p(X\cap U,T)\). The trace is eligible since otherwise adjoining
a generator gives \(X+i\). Use the grouping of Lemma~\ref{lem:pay}.
At a receiving row $Y$, every actual subrow containing the center
$i$ contains its difference $D$. Let $C$ be the centers of one group
and $R$ the union of its differences. For one center \(i\in C\) set
\(y=Y\cap U\), let \(S\) be the union of its own differences
with \(i\) removed, and take \(B=C\setminus\{i\}\).
Then \(B\subseteq S\subseteq y\). A generator \(T+i\) inside \(Y\)
contains every difference at \(i\) by forcing, so \(S\subseteq T\).
Each payment is counted in \eqref{eq:eleven-source} with
\(A=D\setminus\{i\}\). The resulting bound is at most
\(|R|-1\) for a singleton group and \(|R|/|C|\) otherwise.
The same contradiction follows.

The integer check in \texttt{bases/check.py} verifies
\(102\,214\) instances of \eqref{eq:eleven-source} for fifteen
sublinks. Starting with one triple, extend each link still missing
a certified sublink by a triple using old labels and up to three
fresh labels. Identify types by sorting incidence columns and
minimizing over permutations of the triples. This is complete since
an isomorphism permutes the columns and the triples.
Of 37 types reached at size four, the six uncovered types have
the stated forms. Of 84 reached at size five, the four uncovered
types have the pair property. A link lacking a certificate has
no certified sublink. Apply the five-triple conclusion to every
five-subset in a larger such link. Two five-subsets differing
by one triple share at least two triples containing both proposed
pairs. Distinct pairs coexist in at most one triple, so the pair
is constant by single replacements. Two exceptions would appear
in a common five-subset.
\end{proof}

\begin{lemma}\label{lem:eleven-bases}
Using Liu's seven-label classification~\cite{liu,release} and eight-label classification
from size nine, the following are upper lists for the indicated sizes.
The second column gives sizes and the third gives the respective
numbers of representatives.
\[
\begin{array}{c|c|r}
 \text{labels}&\text{sizes}&\text{representatives}\\ \hline
 8&7,8&9\,201,\ 4\,322\\
 9&12,13,14,15&260,\ 40,\ 5,\ 14\\
 10&18,19&31,\ 4
\end{array}
\]
There is no non-FC family of size sixteen on nine labels.
\end{lemma}

\begin{proof}
We give the exhaustive reduction for the external integer replay.
For a minimum degree \(d\) in \(m\) sets on \(n\) labels, delete a
point attaining \(d\), then add \(d\) distinct sets through the
point to a representative on the remaining labels. Every choice
reduces to one here by first identifying the old family with its
representative. Try the new triples in increasing order. With \(l\)
choices left, an old degree deficit below \(d\) is at most \(l\)
and the deficits sum to at most \(3l\). Each degree is at most
\(4m-(n-1)d\).

Throughout, reject any seven-label restriction outside Liu's list
and any eight-label restriction of size at least nine outside
the corresponding list. These tests apply at every partial step.
A prescribed link is placed in all possible ways, ordering only
points whose transposition preserves the link. For comparisons up
to isomorphism, sort the rows of the codegree matrix internally,
with degrees on the diagonal. Order points by these signatures
and minimize the sorted set of masks over permutations within ties.
In particular, two families identified in the count are related by
an actual permutation. In the cases below, a positive record gives
integer masses and weights. Normalize each link to its center's
weight and verify \eqref{eq:eleven-masses} after clearing the
denominator.

\paragraph{Eight labels.}
The sizes \(5,6,7,8\) give respectively \(610,4\,085,21\,444,63\,608\)
initial orbits by minimum-degree deletion from the seven-label
input. Positive records eliminate all but
$610$, $3\,843$, $9\,201$ and $4\,322$ orbits, respectively.

\paragraph{Nine labels.}
First consider deletions of a minimum point leaving at least nine
sets. The initial counts for sizes \(10\) through \(16\) are
\[
 1\,162,\quad 12\,380,\quad 49\,463,\quad 38\,541,\quad
 419,\quad 14,\quad 0 .
\]
The last two searches are exhaustive by averaging. For size
fourteen keep five of the 419 by positive records. If the minimum
is at least six, take a point as in Lemma~\ref{lem:eleven-weak}.
Its degree is six or seven, since a pair has at most six leaves
in its link. At seven, this point and its common neighbor exhaust
the two degree units above \(9\cdot6\).
The other point of the pair has degree six and all six occurrences
are in this star. That point is itself a degree-six pure star and can
serve as the marked point. For degree six place the permitted links over
the \(63\,608\) initial eight-set orbits. All \(1\,389\) resulting
orbits have positive records.

At size thirteen, positive records reduce the \(38\,541\) initial
orbits to 38. For minimum degree at least five use the point of
Lemma~\ref{lem:eleven-weak} with degree \(5,6\) or \(7\) over
\(4\,322,9\,201\) or \(4\,085\) bases, respectively. The point need
not have minimum degree. The $63\,608$ and $4\,085$ counts use
initial lists, whereas $4\,322$ and $9\,201$ use retained covers.
Using a larger list only adds cases to check. The link lists used here may include extra
shapes. The corresponding orbit counts are \(293\,540,178\,548,77\).
Require every eight-label restriction of size seven or eight to
belong to the corresponding retained cover. The union of the three
lists has \(11\,996\) remaining orbits, of which \(11\,994\)
have positive records. This gives \(38+2=40\).

At size twelve add to the \(49\,463\) initial orbits the cases of
minimum degree at least four. Now the marked point has degree
\(4,5,6\) or \(7\), with \(4\,322,9\,201,3\,843,610\) bases.
Test every eight-label restriction of size at least six against
the appropriate retained cover. Require the marked search to have
a point of degree four through seven with a common neighbor, and,
above degree four, a second neighbor in all but at most one set,
as required by Lemma~\ref{lem:eleven-weak}. After merging, positive
records cover \(392\,537\) of \(392\,797\) orbits.

\paragraph{Ten labels.}
First use minimum-degree deletion leaving at least thirteen sets.
In the following table the two rows for degree six at size nineteen
refer to the 38 and two bases at size thirteen, in the order just
obtained.
\[
\begin{array}{ccrrr}
 m & d & \text{bases} & \text{orbits} & \text{positive records}\\ \hline
 19&4&14&1\,514&1\,514\\
 19&5&5&120&116\\
 19&6&38&8\,193&8\,193\\
 19&6&2&1\,399&1\,399\\
 18&3,4,5&59&143\,111&143\,080
\end{array}
\]

For \(m=18,19\) and minimum degree at least seven,
Lemma~\ref{lem:eleven-weak} gives a point \(v\) of degree \(k=7\)
or \(8\). Write its sets as \(vabx\), with a possible exception
containing \(a,v\) but not \(b\). If deleting \(v\) leaves minimum
degree at least \(m-8-k\), then \(a,b\) originally have degrees at
least \(m-8,m-9\). The degree sum is at least
\(k+2m-17+7\cdot7>4m\). Thus a further deletion leaves at least
nine sets on eight labels. The initial lists on nine labels at
size \(m-k\) therefore suffice. Restore \(v\) using the seven-arm
star, the six-arm star with one exception (the missing leaf may or
may not be in that exception), or the seven-arm star with one
exception. All four searches for the pairs \((m,k)\) are empty.

There remains \(m=18\) with minimum degree six. Mark a point \(v\)
as in Lemma~\ref{lem:eleven-weak}. If its degree is six, choose it
as the deleted point. Over each of the 260 twelve-set bases try
every ordered pair \(a,b\) and choose six arms or five arms and
one exception. Otherwise \(v\) has degree seven or eight. Choose
a degree-six point \(u\). It cannot be \(a\). If it is \(b\),
there are exactly six arms and one exception, so \(b\) itself is
a degree-six star, already tried. In the other cases \(u\) is a
leaf. Deleting it removes at most one arm and at most one exception.
The retained degree at \(v\) lies between five and seven, with
at least five arms. Try every marking \(v,a,b\) on each base with
this property. Use the three possible final counts of arms and
exceptions, \((7,0),(6,1),(7,1)\). Allow every new edge avoiding
\(v\), and any missing arm or exception through \(v\) of the required
type. These searches together give \(40\,466\) orbits. None has
every degree-six deletion in the 260-row list.
\end{proof}

\paragraph{Reproduction.}
The replay uses Python 3.10 or later and a C++20 compiler.
In the \texttt{bases} directory run \verb|python -B check.py|. The driver checks the local data, builds the enumerator,
and supplies the compressed integer certificates. It checks
\(670\,910\) positive records and compares all nine input and
output tables with the corresponding tables in the adjacent
\texttt{replay} directory. The external classification inputs are
Liu's 309 nonempty representatives on seven labels and 68
representatives of sizes nine through eleven on eight labels,
together with their upper bounds on the sizes. The replay requires
neither an optimization solver nor a bound on the size of an
extension.

\section{The threshold on ten labels}\label{ten:sec:main}

\begin{theorem}[Computer-assisted]\label{ten:thm:main}
The threshold on ten labels is $F(10)=20$.
\end{theorem}
\begin{proof}[Upper bound]
Each of the four representatives of size nineteen in Lemma~\ref{lem:eleven-bases} has exactly two points of degree thirteen. By Lemma~\ref{lem:deleteone}, a non-FC family of twenty blocks would satisfy
\[
 40=7a_{13}+14a_{14}.
\]
The right hand side is divisible by seven, a contradiction.
\end{proof}

For other proofs see~\cite{earlier,tenpre}.

\subsection{Nineteen blocks with no abundant marked point}\label{ten:sec:lower}
Number the marked points \(0,\ldots,9\) and represent a set \(X\) by the
integer \(\sum_{j\in X}2^j\). The nineteen blocks in Liu's example
\cite[Appendix D]{liu}, \cite{release} are
\[
\begin{aligned}
\G=\{&15,23,27,39,43,71,75,135,139,240,\\
     &263,267,368,432,519,523,624,688,848\}.
\end{aligned}
\]
We construct the extension explicitly. Let \(V\) denote the ten marks and
let \(\C\) consist of the unions of subfamilies of \(\G\), including the
empty union. For \(i<4\) take \(K_i\) to be the sets of masks 7 and 11
that contain \(i\). For \(i\ge4\) let \(K_i\) consist of the blocks through
\(i\). Put
\[
 B_i=\{X\subseteq V:i\notin X\text{ or }K\subseteq X
                       \text{ for some }K\in K_i\}.
\]
Each \(B_i\) is union-closed. A row containing \(i\) retains its required
subset under union. The displayed blocks show that every block through
\(i\) contains a member of \(K_i\), so \(\C\subseteq B_i\).

For a family \(B\) on \(V\) set \(b_j(B)=2\abs{\{X\in B:j\in X\}}-\abs{B}\).
The table gives all inputs for the count. To reproduce it, start at
\(\{\varnothing\}\) and for each block \(g\) replace the current family
\(A\) by \(A\cup\{X\cup g:X\in A\}\) to obtain \(\C\).
For \(B_i\) use the defining test on masks 0 through 1023.

\begin{center}
\small
\setlength{\tabcolsep}{4.1pt}
\begin{tabular}{@{}crr*{10}{r}@{}}
\toprule
 & & &\multicolumn{10}{c}{\thdr{Balance at each marked point}}\\
\cmidrule(l){4-13}
\(B\)&\(\abs{B}\)&Copies&0&1&2&3&4&5&6&7&8&9\\
\midrule
\(\C\)&202&1&178&178&52&52&12&10&6&4&4&4\\
\(B_0\)&704&286&$-320$&192&64&64&0&0&0&0&0&0\\
\(B_1\)&704&286&192&$-320$&64&64&0&0&0&0&0&0\\
\(B_2\)&640&104&128&128&$-384$&0&0&0&0&0&0&0\\
\(B_3\)&640&104&128&128&0&$-384$&0&0&0&0&0&0\\
\(B_4\)&764&44&60&60&20&20&$-260$&104&78&52&52&52\\
\(B_5\)&738&32&66&66&22&22&130&$-286$&52&52&26&26\\
\(B_6\)&725&23&69&69&23&23&117&65&$-299$&13&39&39\\
\(B_7\)&699&16&75&75&25&25&91&91&13&$-325$&13&13\\
\(B_8\)&712&15&72&72&24&24&104&52&52&26&$-312$&26\\
\(B_9\)&712&15&72&72&24&24&104&52&52&26&26&$-312$\\
\bottomrule
\end{tabular}
\end{center}

Add thirteen fresh points. A \emph{tag} is the trace of a row on these
points. On the empty tag use \(\C\). Assign the 925 copies of the
\(B_i\) in the table to different tags of size eight, possible since
\(\binom{13}{8}=1287\). On each tag of size greater than eight use
all of \(2^V\). Use no other rows. Two distinct size-eight tags unite to
a larger tag. Equal tags use union closure of their slice, and an empty
tag acts on every slice since \(\C\subseteq B_i\). Thus the extension
is union-closed and contains \(\G\).

The 1,093 full cubes have zero balance. Including them gives \(1,761,693\)
rows. The vector of marked balances is
\[
 (-107,-107,-43,-43,-1,-55,-7,-165,-61,-61).
\]
The largest marked frequency is \(880,846\), strictly below half.
Consequently \(F(10)\ge20\). The auxiliary points play no role in this
inequality.

The script \files{checks/ten/lower.py} verifies the full table, counts and strict deficits.

\section{The unique extremal family on eleven labels}\label{sec:unique-eleven}

Partition \(V=\{0,\ldots,10\}\) into five classes
\[
 P=\{0,1\},\quad Q=\{2,3\},\quad R=\{4,5\},\quad
 S=\{6,7,8\},\quad T=\{9,10\}.
\]
Put \(W=R\cup S\cup T\).  Define
\begin{align*}
 \mathcal H={}&\{P\cup Q\}
 \ \cup\ \{P\cup\{q,w\}:q\in Q,\ w\in W\}\\
 &{}\cup\left\{T\cup D:D\in\binom{R\cup S}{2},\ D\ne R\right\}.
\end{align*}
The three parts have sizes \(1,14,9\).  The degrees on the five
classes, in order, are \(15,8,5,6,11\).

\begin{theorem}\label{thm:unique-eleven}
Up to relabeling, \(\mathcal H\) is the only non-FC family of
\(24\) distinct four-sets on eleven labels.  Moreover \(F(11)=25\).
\end{theorem}

\subsection*{A deficient extension}

Write \(b_j(\mathcal A)=2|\{A\in\mathcal A:j\in A\}|-|\mathcal A|\).
We construct a finite union-closed extension of \(\mathcal H\) with
\(b_j<0\) for every \(j\in V\).  Let \(\mathcal E\) consist of all
unions of members of \(\mathcal H\), including the empty union.  For
each \(i\in V\) put
\[
 \begin{aligned}
 \mathcal D_i&=
 \begin{cases}
  \{P\cup\{q\}:q\in Q\},& i\in P,\\
  \{P\cup\{i\}\},& i\in Q,\\
  \{H\in\mathcal H:i\in H\},& i\in W.
 \end{cases}\\
 \mathcal B_i&=2^{V\setminus\{i\}}\cup
 \{X\subseteq V:\exists D\in\mathcal D_i,\ D\subseteq X\}.
 \end{aligned}
\]
Each \(\mathcal B_i\) is union-closed.  Every member of \(\mathcal H\)
through \(i\) contains a member of \(\mathcal D_i\), so
\(\mathcal E\subseteq\mathcal B_i\).

Take thirteen auxiliary labels.  For \(i\) in class \(C\), assign
\(m_C\) distinct seven-subsets of the auxiliary labels to \(i\), with
no subset assigned twice.  The table gives \(m_C\), the size of an
individual \(\mathcal B_i\), and the five values of
\(\sum_{i\in C}b_j(\mathcal B_i)\) for \(j\) in the indicated column.
Permutations within each class preserve these sums.
\[
\begin{array}{c|r|r|rrrrr}
 C&m_C&|\mathcal B_i|&P&Q&R&S&T\\ \hline
 P&484&1408&-256&256&0&0&0\\
 Q&176&1280&512&-768&0&0&0\\
 R&12 &1398&300&100&-650&52&364\\
 S&20 &1411&441&147&39&-611&585\\
 T&89 &1541&234&78&78&130&-182
\end{array}
\]
These entries follow by testing membership on the \(2^{11}\)
subsets of \(V\).  Starting with \(\{\varnothing\}\) and replacing
the current family \(\mathcal A\) by
\(\mathcal A\cup\{X\cup H:X\in\mathcal A\}\) once for each
\(H\in\mathcal H\) gives \(|\mathcal E|=408\) and balances
\((356,102,4,6,26)\).

The assignment uses \(\sum_C |C|m_C=1582\le\binom{13}{7}=1716\)
subsets.  Over the empty auxiliary trace put \(\mathcal E\), over a
trace assigned to \(i\) put \(\mathcal B_i\), and over every trace
of size at least eight put \(2^V\).  All other layers are empty.
Distinct seven-element traces have union of size at least eight.
Together with \(\mathcal E\subseteq\mathcal B_i\) this proves union
closure.  The full cubes contribute zero balance.  Adding the balance
of \(\mathcal E\) to the sum of the last five entries of each table
row multiplied by \(m_C\) gives
\[
                 (-190,-80,-74,-20,-104).
\]
Thus all eleven original labels occur in strictly fewer than half of
the \(7\,080\,662\) members of this extension.

\subsection*{Failure at unit weights}

For a family \(\mathcal G\) on \(V\), put
\(L_i=\{G\setminus\{i\}:i\in G\in\mathcal G\}\).
Say that \(i\) is \emph{supported} at positive point weights \(w\)
if there are nonnegative masses \(p_A\) on \(L_i\), of positive
total mass, satisfying
\begin{equation}\label{eq:eleven-support}
 w_i\sum_{A\in L_i}p_A(2^{|Z\cap A|}-1)
 \ \le\ \left(\sum_{A\in L_i}p_A\right)\sum_{j\in Z}w_j
\end{equation}
for every \(Z\subseteq V\setminus\{i\}\) containing no \(A\in L_i\)
as a proper subset.  Lemma~\ref{lem:eleven-static} gives FC if all
points are supported at a common \(w\).  Support persists on adding
triples to a link, by assigning them zero mass.  It also persists
on increasing any weights other than \(w_i\).

Call \(i\) \emph{bad} if it lacks support at the all-ones vector.
The distinction between the fixed masses in
\eqref{eq:eleven-support} and the source-dependent test of
Lemma~\ref{lem:eleven-weak} matters here.  The argument below uses
the following fixed-mass assertion.

\begin{lemma}\label{lem:eleven-rigid}
If \(i\) is bad and \(|L_i|\ge7\), some pair lies in every member
of \(L_i\) with at most one exception.  An exception contains exactly
one point of the pair.
\end{lemma}

\begin{proof}
Write \(L=L_i\), \(m=|L|\), and normalize the masses to sum to one.
At unit weights the empty set and singleton tests are automatic.
Any \(Z\) of size at least three containing no member of \(L\)
has every coefficient at most three.  For a pair it suffices that
the total mass through the pair be at most \(1/2\), since the other
coefficients are at most one.  For \(A\in L\) the required test is
\begin{equation}\label{eq:eleven-triple}
 4p_A\ \le\
 2\sum_{B\in L:\,|B\cap A|=1}p_B+
 3\sum_{B\in L:\,B\cap A=\varnothing}p_B .
\end{equation}

Join two members of \(L\) in a graph if they meet in at most one
point.  Members through a given pair are independent.  On a cycle,
uniform mass on its vertices passes every pair test, and each vertex
has two neighbors to give \eqref{eq:eleven-triple}.  Thus the graph
is a forest.  A largest independent set \(I\) has size
\(k\ge\lceil m/2\rceil\ge4\).  Its triples meet pairwise in two
points.  Starting with \(abc,abd\), every further triple of \(I\)
contains \(ab\) or is \(acd\) or \(bcd\).  Either of the latter
precludes any \(abu\) with \(u\notin\{c,d\}\).  Hence \(I\) consists
of triples through a pair, called a star, or is the collection of
all four triples on four points.

Each triple outside \(I\) is adjacent to at least \(k-2\) members
of \(I\).  For a star, maximality rules out containing the pair, and
a triple meeting only one point of the pair can use at most two
leaves.  For the four triples on four points, an outsider contains
at most two of the four points, and any pair occurs twice.  Hence
\[
              (m-k)(k-2)\le m-1,\qquad
              (m-k)(k-3)\le k-1 .
\]
If \(k\ge6\) there is at most one outsider.  If it misses both
points of the pair, choose two star triples disjoint from it.
Use masses \(4,3,3\), respectively, divided by ten.  The core pair
has left side \(18/10\) in \eqref{eq:eleven-support}, every other
pair lies in mass at most \(4/10\), and \eqref{eq:eleven-triple}
holds by \(16\le18\) and \(12=12\).  This leaves only the claimed
possibilities.

For \(k=5\) the bounds force \(m=7\).  All six graph edges cross
from the two outsiders to \(I\), three per outsider.  Each outsider
therefore uses a core point and two star leaves.  Their pairs of
leaves must be disjoint, since otherwise they have two common
neighbors, forming a cycle.  But disjointness makes the outsiders
adjacent, a contradiction.

For \(k=4\) again \(m=7\).  There are six edges, all crossing from
the three outsiders to \(I\), two per outsider.  Suppressing the
degree-two outsiders in this tree gives a tree on \(I\).  Two
disjoint edges of that tree would give adjacent outsiders.  Indeed,
in the star case each outsider uses a core point and the leaves
complementary to the endpoints of its edge.  In the four-point case
label each triple of \(I\) by its omitted point.  Each outsider uses
its two endpoint labels and one exterior point.  In either case
disjoint edges give intersection of size at most one.

Thus the tree on \(I\) is a star.  Give its center mass three, the
other three vertices of \(I\) mass one each, and the three outsiders
mass two each, all divided by twelve.  At each vertex the neighbor
mass is twice its own, giving \eqref{eq:eleven-triple}.  An independent
set containing the center has mass at most \(6/12\).  One avoiding
the center has at most \(2/12\) from each outsider and its
corresponding leaf together.  This proves the pair tests and
contradicts badness.
\end{proof}

\subsection*{The finite checks}

Suppose \(\mathcal G\) is non-FC and consists of \(24\) four-sets
on \(V\).  Every subfamily is non-FC on its support, since the same
deficient extension works.  On deleting labels we retain just the
sets avoiding those labels.  In particular the tests below apply at
every partial construction, including restrictions with isolated
points.

The inputs from Lemma~\ref{lem:eleven-bases} are upper lists.  Only
coverage is required.  The first three tests expand each list under
all permutations of the indicated labels and check membership of
the entire restricted family.  A bit position stands for a four-set
in increasing order of its numerical mask.  Compressing a label set
to consecutive positions in increasing order preserves that order.
\[
\begin{array}{c|c|r}
 \text{labels}&\text{number of sets tested}&\text{labeled entries}\\ \hline
 7&\ge5 &665\,021\\
 8&\ge9 &468\,020\\
 9&\ge13&2\,618\,280
\end{array}
\]
The nine-label list used here has \(40,5,14\) representatives with
\(13,14,15\) sets, respectively.  In particular this proof does not
need the exact classification at those sizes.

Two further tests use an invariant.  For each member \(A\) of a
restriction, record the histogram of \(|A\cap B|\) as \(B\) varies
over the restriction.  A hash of the multiset of histograms must
occur among the corresponding hashes in the upper list.  We use
this test on eight labels at sizes seven and eight, with \(9201\)
and \(4322\) input rows, and on ten labels at sizes \(18\) and
\(19\), with \(31\) and four input rows.  A hash collision can only
retain extra cases.  On adding a four-set, the checker tests the
newly affected seven-, eight- and nine-label restrictions.  The
ten-label test is used at the end of the low-degree search.

Orbit comparisons use the full family.  Sort labels by degree and
then by the multiset of pairs consisting of a label's degree and its
codegree with the given label, including the diagonal.  Distinguish
marked labels individually and keep them fixed.  Within each tied
class permute the labels in all ways and minimize the sorted list of
four-set masks lexicographically.  Permuting unused labels among
themselves makes no change.  The classes are invariant under
isomorphism, and equality of the resulting lists exhibits an actual
relabeling.  When extending a marked family, every extension can be
carried along the permutation to its representative.

Several steps fill a prescribed number \(r\) of remaining positions
from a pool of four-sets.  Let the deficit of a label be the positive
part of its required degree minus its present degree.  Each deficit
must be at most \(r\), and their sum on a specified set of labels
at most \(cr\) if each available four-set meets it in at most \(c\)
places.  For \(r>0\), every label at deficit \(r\) must occur in
every choice.  Remove choices failing that requirement or a current
restriction test.  If some deficit is positive, order the remaining
pool with all choices through a label of largest deficit first.
Branch on each of these choices in turn, passing just the subsequent
pool to that branch.  With no deficit branch over the whole pool in
the same way.  Every completion has a first choice in this order,
necessarily in the initial group when a deficit is positive.  This
proves coverage even when the pool is reordered recursively.

\subsection*{Deleting a point of minimum degree}

By \(F(10)=20\) the minimum degree \(d\) is at least five.  For
\(d=5,6\), delete a point of degree \(d\) and start from each
ten-label representative of size \(24-d\).  Restore the deleted
point using \(d\) choices from the \(\binom{10}{3}=120\) triples on
the old labels.  Require final degree at least \(d\) there, with
\(c=3\) in the deficit bound.  The counts before and after testing
the remaining ten-label restrictions are
\[
\begin{array}{c|r|r|r|r}
 d&\text{bases}&\text{completions}&\text{passing}&\text{orbits}\\ \hline
 5&4&16&4&1\\
 6&31&5882&3838&760
\end{array}
\]
The single orbit is that of \(\mathcal H\).  For each of the \(760\)
other orbits the checker verifies a common positive weight vector and
masses satisfying \eqref{eq:eleven-support} at every point.  These
\(4\,634\,656\) inequalities prove FC by
Lemma~\ref{lem:eleven-static}.

\subsection*{Deleting a bad point and an anchor}

Assume from now on that \(d\ge7\).  There is a bad point \(x\) by
Lemma~\ref{lem:eleven-static}.  By Lemma~\ref{lem:eleven-rigid},
the four-sets through any such \(x\) have the form
\[
    \{x,a,b,j\}\quad(j\in J), \qquad
    \text{possibly also }\{x,a,y,z\}.
\]
Call \(a,b\) the anchors and the eight other labels outside
\(\{x,a,b\}\) the leaves.  The set \(J\) and the two distinct
exceptional labels \(y,z\) are drawn from the leaves.  They may
overlap.  Write \(e\in\{0,1\}\) for the number of exceptions,
\(s=|J|+e\) for the degree of \(x\).  Thus \(7\le s\le9\).

First suppose deleting some such \(x\) and either anchor retains
\(m\ge13\) sets.  Use each nine-label base of size \(m\), choose the
surviving anchor in all nine ways, and place all \(s\) sets through
\(x\).  Try every \(J\) of the required size.  With an exception
try both roles of the surviving anchor and all \(\binom82\) pairs
of leaves.  This gives
\[
       59\cdot9\left(\binom8s+56\binom8{s-1}\right)
\]
placements for each \(s\).  The remaining \(24-m-s\) sets must each
consist of the restored anchor and a triple of old labels.  Fill
them by the preceding search, imposing degree seven on the old
labels with \(c=3\).  Omitting any final degree test on the restored
anchor only enlarges the search.
\[
\begin{array}{c|r|r|r}
 s&\text{placements}&\text{passing at placement}&\text{completions}\\ \hline
 7&836\,856&18\,382&0\\
 8&238\,419&434&0\\
 9&29\,736&0&0
\end{array}
\]

It follows that for every bad \(x\), deleting \(x\) together
with either anchor retains at most twelve sets.  All sets through
\(x\) contain \(a\), and exactly \(e\) avoid \(b\).  Hence
\begin{equation}\label{eq:eleven-anchor}
                 d(a)\ge12,\qquad d(b)\ge12-e .
\end{equation}
In particular no anchor of a bad point is bad, since every bad
point has degree at most nine.

\subsection*{Combining changes of weights}

For a bad point \(x\) call a vector \(w\) a \emph{proposal} if it
is obtained from the unit weights by increasing only weights at
its anchors and if it supports \(x\) and every point whose weight
has been increased.  Suppose every bad point has a proposal.
Take the coordinatewise maximum of these proposals.  At any point
of increased weight use a proposal attaining the maximum there.
Its support persists since all other weights have only increased.
Every bad point still has weight one by \eqref{eq:eleven-anchor},
so it can use its own proposal.  Every remaining point retains its
unit support.  Lemma~\ref{lem:eleven-static} now contradicts the
choice of \(\mathcal G\).  Fix, therefore, a bad point \(x\)
admitting no proposal.

When \(e=0\), assigning both anchors weight \(3/2\) supports \(x\)
with equal masses on its \(s\) triples.  Indeed the pair \(ab\)
has coefficient three, each other pair belongs to at most one
triple, and on a link triple the mean coefficient is \(3+4/s\le4\).
All remaining tests follow as in Lemma~\ref{lem:eleven-rigid}.
At least one anchor fails at these weights.  Name such an anchor
\(a\).  When \(e=1\) retain the convention that \(a\) is the anchor
in the exception.

The next search uses a finite table of supports.  In each record
the checker verifies \eqref{eq:eleven-support} for one center among
\(a,b,x\), enumerating all admissible \(Z\).  After division by the
weight of \(x\), every leaf has weight one and both anchor weights
are at least one.  The key consists of the center, its incident
sets up to a permutation fixing \(a,b,x\), and the normalized
weights.  This is enough because the other sets play no role in
\eqref{eq:eleven-support}.  Different centers can use different
permutations of the leaves, all of which preserve the weight vector.

Discard a partial family if these records supply a proposal, using
one common choice of weights.  In the case \(e=0\) also discard
a partial family supporting \(a\) at the balanced weights \(3/2\)
on both anchors.  Every such exclusion persists on adding sets.
A missing record causes no exclusion.  In all, \(4602\) records
give \(2\,669\,336\) checked inequalities.

\subsection*{Completing the two anchor links}

Mark \(a,b,x\) individually.  Start with all sets through \(x\),
choosing \(J\) up to leaf permutations and trying every pair
\(y,z\) when \(e=1\).  Work in increasing order of family size,
retaining one representative per marked orbit.  Apply the support
tests and the restriction tests above.  Use degree targets from
\eqref{eq:eleven-anchor} at the anchors and seven elsewhere, with
\(c=4\) in the deficit bound.

First add arbitrary new four-sets containing \(a\) and avoiding
\(x\), one at a time.  At each step where \(d(a)\ge12\), record
the possibility that the link of \(a\) is complete.  Continue
the search from the same step as well.  Starting from each recorded
possibility, repeat with sets through \(b\) avoiding \(a,x\).
Whenever \(d(b)\ge12-e\) and at least thirteen sets have been
placed, record that this second link may be complete. Continue
trying further blocks through \(b\) as well. The size condition
is necessary since at most eleven sets lie on the eight leaves.

Each completed family decomposes into precisely the initial sets
through \(x\), the two successive groups just described, and the
sets on the leaves alone.  Recording all possible stopping points
therefore suffices.  The resulting numbers of marked orbits are
\[
\begin{array}{cc|r|r}
 e&s&\text{first link complete}&\text{both links complete}\\ \hline
 0&7&124&279\\
 0&8&30&42\\
 1&7&11&15\\
 1&8&6&8\\
 1&9&0&0
\end{array}
\]

For each of the \(344\) possibilities in the last column let \(h\)
be the number of sets still required.  If \(9\le h\le11\), try
every labeled eight-point catalogue entry of size \(h\).  There
are \(16\,559\,900\) assignments without an exception and
\(465\,360\) with one.  Only \(9256\) meet the degree bounds, all
in the first group, and all fail the restriction tests.  If \(h<9\),
fill the remaining positions from the \(\binom84=70\) four-sets of
leaves by the deficit search.  There are \(86\,260\) recursive
calls and no completion.  This excludes minimum degree at least
seven.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:unique-eleven}]
The searches leave only \(\mathcal H\) up to relabeling, and the
deficient extension proves it is non-FC.  If a family of size
\(25\) were non-FC, deleting any one member would give a copy of
\(\mathcal H\).  Since $\mathcal H$ has two points of degree eight, Lemma~\ref{lem:deleteone} would give
\[
          50=17a_8+9a_9.
\]
This forces $a_8\equiv4\pmod9$, although $a_8\le2$. This proves $F(11)=25$.
\end{proof}

\subsection*{Reproducing the finite checks}

In the eleven-label replay directory, with the supplied
\texttt{data} subdirectory, compile and run the standalone C++20
program, for example with
\begin{verbatim}
clang++ -std=c++20 -O3 verify.cpp -o verify.exe
.\verify.exe
\end{verbatim}
The small input lists require the coverage statement of
Lemma~\ref{lem:eleven-bases}.  The remaining inputs are checked in
this replay.  A subset \(A\) is encoded as \(\sum_{i\in A}2^i\).
The file \texttt{lift11.txt} records \(\mathcal H\).
In \texttt{positive.txt} each family is followed by its eleven
weights and the masses for each link in point order.  In
\texttt{local.txt} the center and the eleven weights precede the
family and the masses at that center.  Masses follow the order of
the incident sets in the record.  Both files use integer data.
For full certificates the weights and masses are at most \(10^6\).
For local certificates they are at most \(360\) and \(10^8\),
respectively.  In \eqref{eq:eleven-support} each side is bounded by
ten times the largest weight times the sum of at most \(24\) masses.
This is below \(2^{49}\) in either case.  The verification uses
signed 64-bit arithmetic for these inequalities and requires no
optimization software.

\section{Two reductions on twelve labels}
\subsection*{Deleting two labels}

\begin{lemma}\label{lem:twelve-pair}
Let \(\mathcal G\) be a non-FC family of \(29\) distinct four-sets
on twelve labels.  Every pair of labels meets at least \(12\)
members of \(\mathcal G\).
\end{lemma}

\begin{proof}
Choose labels \(z,y\) maximizing the number \(s\) of members avoiding
both.  Suppose \(s\ge18\).  Write \(V\) for the remaining ten labels
and \(\mathcal D\) for the \(s\) members contained in \(V\).  Every
subfamily is non-FC on its support, since an extension witnessing
non-FC for \(\mathcal G\) witnesses it for the subfamily as well.
Consequently \(s\le19\) by \(F(10)=20\).  Lemma~\ref{lem:eleven-bases}
allows us to choose \(\mathcal D\) from the \(31\) representatives of
size \(18\) or the four of size \(19\).  Also every degree is at least
five by Theorem~\ref{thm:unique-eleven}, since deleting a point of
smaller degree would leave at least \(25\) sets on eleven labels.

Write the remaining members as
\[
 \{z\}\cup T\quad(T\in A),\qquad
 \{y\}\cup T\quad(T\in B),\qquad
 \{z,y\}\cup P\quad(P\in C),
\]
where \(A,B\subseteq\binom V3\) and \(C\subseteq\binom V2\).
Thus \(|A|+|B|+|C|=29-s\).
We describe the exhaustive calculation in the accompanying verifier.

\smallskip\noindent
\emph{Restriction tests.}
For each partial family a rejection is allowed if a restriction
fails an upper list from Lemma~\ref{lem:eleven-bases}.
On seven, eight and nine labels the tests start at five, nine and
thirteen sets respectively.  Expanding the input rows under all
label permutations gives respectively \(665\,021\), \(468\,020\)
and \(2\,618\,280\) distinct labelled families.  In particular we use
all \(59\) representatives in the nine-label upper list.
For seven or eight sets on eight labels, compare with the respective
lists of \(9\,201\) and \(4\,322\) rows using the multiset
\[
 \left\{
   \bigl(|\{F\in\mathcal R:|E\cap F|=j\}|\bigr)_{j=0}^4
        : E\in\mathcal R
 \right\},
\]
where \(\mathcal R\) denotes the restriction.
The program stores a numerical function of this multiset.
Only absence permits rejection, so any collision is harmless.
A ten-label restriction has size at most \(s\) by maximality.
At size \(18\) or \(19\) we may again compare the invariant, or
test membership up to a permutation directly.
Only restrictions affected by a new member need to be updated.

\smallskip\noindent
\emph{One restored label.}
For \(A'\subseteq A\), let
\(\mathcal D_{A'}=\mathcal D\cup\{\{z\}\cup T:T\in A'\}\).
Then
\[
 |A'|\le24-s,\qquad
 d_{\mathcal D_{A'}}(v)\ge |A'|\quad(v\in V).
\]
The first bound follows from \(F(11)=25\).  For the second,
the members avoiding \(v\) belong to the restriction of
\(\mathcal G\) avoiding both \(v\) and \(y\), of size at most \(s\).
The same bounds hold with \(B,y,z\) in place of \(A,z,y\).

For each \(\mathcal D\) enumerate subsets of the \(120\) triples
in decreasing mask order subject to these bounds and the
restriction tests.  A rejected enlargement can be omitted from all
further enlargements of the same partial choice, by heredity.
Process the resulting lists in increasing size, starting with the
empty choice.  Retain a choice only if every immediate deletion was
retained.  Discard it if the family \(\mathcal D_{A'}\) has a verified
FC certificate.  Equal representatives after relabelling can share
a certificate.  Of \(1\,976\) distinct representatives tested in
this step, \(1\,567\) are certified FC.

\smallskip\noindent
\emph{Members through both labels.}
Form a graph with potential vertices the \(45\) pairs from \(V\).
For \(C'\subseteq\binom V2\) of size one or two, test
\[
 \mathcal D\cup\{\{z,y\}\cup P:P\in C'\}.
\]
Remove vertices with an FC certificate for the singleton test.
Join two surviving vertices unless the two-element test has an
FC certificate.  The search acts on pairs by the automorphisms
of \(\mathcal D\), verified by comparing the full permuted family.
For each orbit it tests the least mask and restores every image of
each retained choice.  The singleton and two-element stages together
test \(11\,511\) representatives and certify \(7\,845\) as FC.
By heredity \(C\) must be a clique in the resulting graph.

\smallskip\noindent
\emph{Completion.}
Try all unordered pairs of retained choices \(A,B\), with repetition,
since interchanging \(z,y\) exchanges the choices.
The required clique size is \(c=29-s-|A|-|B|\).  Require \(c\ge0\)
and \(c+\min(|A|,|B|)\ge5\), and apply the restriction tests
through both labels.  This leaves \(61\,467\) of \(74\,680\) pairs.

Extend each partial clique in increasing order, intersecting the
remaining pool with the neighbors of each new vertex.  If \(k>0\)
vertices are still needed, each candidate must have at least \(k-1\)
neighbors in the pool.  Set \(r_v=\max(0,5-d(v))\) for each \(v\in V\)
at its current degree.  We need \(r_v\le k\) and
\(\sum_{v\in V}r_v\le2k\), and every pair still to be added must
contain every label with \(r_v=k\).  Continue applying the restriction
tests to each addition.  The recursion visits \(904\,948\) states and
leaves \(28\) complete families.  Each has an FC certificate.

All FC certificates use Lemma~\ref{lem:eleven-static}.  For every
point the verifier checks the masses, positive point weights and
all admissible inequalities by integer arithmetic.  The numbers of
inequalities checked at the one-label, common-pair and final stages
are respectively \(11\,311\,633\), \(123\,106\,652\) and \(415\,108\).
Every certificate is matched to its full family.  A missing certificate
at either preliminary stage permits the choice to continue.
Since no completion remains at the final stage, \(s\ge18\) is
impossible.
\end{proof}

The \texttt{pair} directory contains the enumerator, tables and
integer records. With a C++20 compiler, run the following in
that directory.
\begin{verbatim}
clang++ -std=c++20 -O3 verify.cpp -o verify.exe
.\verify.exe
\end{verbatim}

\subsection*{Two stars with the same pair}

\begin{lemma}\label{lem:twelve-double}
Fix four distinct labels \(a,b,x,c\) among twelve and let \(Y\)
consist of the nine labels outside \(a,b,x\). Consider 29 distinct
four-sets consisting of
\begin{itemize}
 \item \(q\) of the 17 sets containing \(abx\) or \(abc\),
 \item \(r\in\{0,1\}\) sets through \(b\) avoiding \(a\) and
       meeting \(\{x,c\}\), and
 \item a family \(H\) of \(h=29-q-r\) sets in \(Y\).
\end{itemize}
This family is FC.
\end{lemma}

\begin{proof}
Suppose otherwise. By Lemma~\ref{lem:twelve-pair} each pair meets
at least twelve members. Every point has degree at least six.
Indeed, deleting a point of degree at most five would leave at
least 24 sets. By Theorem~\ref{thm:unique-eleven} this means exactly
24, with a further point of degree five, contrary to the pair bound.
By Lemma~\ref{lem:eleven-bases} we have \(h\le15\). Thus \(q\ge13\).
Each of \(abx,abc\) has at least \(q-8\ge5\) leaves.

We use the virtual triple rule proved in Section~\ref{sec:twelve},
with leaf condition \eqref{eq:twelve-leaves}. Give unit weight to
each point of \(Y\setminus\{c\}\). Call such a point covered if it
occurs in a selected star set. Each lies in at least three members
of \(H\), since at most two star sets and one other set use it.

First suppose all eight points are covered. Use the following
assignments on the four distinguished labels, whenever applicable.
The masses refer to incident generators before the center is
removed.

\begin{itemize}
\item For \(r=0\) and \(d_H(c)\ge3\), use weights
\((1,1,2/3,4/3)\) in order \(a,b,x,c\). At either anchor \(a,b\)
use \(1/3,2/3\) on \(abx,abc\), respectively. At \(x\) put all
its weight on \(abx\). At \(c\) put \(2/3\) on \(abc\) and
\(2/9\) on each of three incident members of \(H\). The virtual
pair \(ab\) there has disjoint support from the three triples.
The latter cost at most \(2/3\) on a singleton, 2 on a pair,
\(26/9\) on a selected triple and 2 on every other admissible
subset. The pair alone costs at most 2 on its full support and
\(2/3\) on either point. These bounds add on disjoint supports.
The tests at the other three points follow immediately on the
indicated pairs. Each virtual triple has price at most \(10/3\)
and has at least four unit leaves.

\item For \(r=1\), denote the extra member by \(R\). If
\(d_H(c)>0\), take any \(U\in H\) through \(c\). Use the four
generators \(abx,abc,R,U\). The intersection of \(R\) with the
four labels is \(bx,bc\) or \(bxc\). Its number of outside points
in common with \(U\) ranges from zero to two in the first two
cases, and from zero to one in the last. The eight allocations
in \texttt{prices.py} give \(w_a,w_b,w_x\ge1\), \(w_c\ge4/3\)
and \(w_a+w_b+\max(w_x,w_c)\le5\).

\item For \(r=1\) and \(d_H(c)=0\) we have \(h\le11\), so
\(h=11,q=17\) and both stars are full. Exchange \(x,c\) if
necessary so that \(R\) contains \(x\). The two remaining
allocations in \texttt{prices.py} use just \(abx,abc,R\) and give
\(w_a,w_b,w_x\ge1\), \(w_c\ge13/16\). Both triples cost at most
four and have eight unit leaves each.
\end{itemize}

At each covered point choose its \(abx\) arm if possible,
otherwise its \(abc\) arm. Put mass \(1/3\) on this arm and
\(2/9\) on each of three incident members of \(H\). In the first
case the supports are disjoint. The chosen arm costs at most
\(1/3,1,7/3\) on one, two, three of its points, respectively.
The preceding three-triple bounds apply on \(Y\), since a point
of weight below one there cannot occur in a selected \(H\)-link.
In the second case the only possible overlap is \(c\), of weight
at least \(4/3\). A pair through \(c\) and outside \(abc\)
costs at most \(1/3+2=7/3\). A pair in \(abc\) costs at most
\(1+2/3\). A selected triple in the tail costs at most
\(26/9+1/3\) if it contains \(c\), and \(26/9\) otherwise.
The arm triple costs at most \(7/3+2/3\). All remaining singleton,
pair and larger tests are bounded by one, two and three,
respectively. This proves the local exclusions.

For the finite complement, \(r=1\) with \(h\le12\) is already
covered, since at most one star set is missing. For \(r=0,h=12\)
the stars are full. If \(d_H(c)<3\), the sets avoiding \(c\)
in \(H\) form a ten- or eleven-set family on eight labels.
Use each such representative from Liu's list, then every choice
of the remaining one or two triples at \(c\).

For \(13\le h\le15\) use each of the \(40,5,14\) representatives
respectively from Lemma~\ref{lem:eleven-bases}. Mark \(c\) in
all nine ways and remove any \(h+r-12\) of the 17 star sets.
Retain the cases with an uncovered point or with \(r=0\) and
\(d_H(c)<3\). In every search require minimum degree six and
the pair bound. For \(r=1\) ask only that some allowed \(R\)
could meet both requirements, trying each \(b\) plus three points
of \(Y\cup\{x\}\) that include \(x\) or \(c\).
Then certify the 28-set subfamily without \(R\). The numbers of
positive records are
\[
\begin{array}{c|rrrr}
 &h=12&13&14&15\\ \hline
 r=0&3&0&22&707\\
 r=1&0&183&818&19\,499
\end{array}
\]
Every remaining family passes Lemma~\ref{lem:eleven-static}.
\end{proof}

From \texttt{stars} run \verb|python -B check.py| using Python
3.10 or later and a C++20 compiler. This verifies the ten local
assignments on four centers by 669 inequalities and all \(21\,232\)
positive records by \(298\,104\,041\) integer tests.

\section{The threshold on twelve labels}\label{sec:twelve}

\begin{theorem}[Computer-assisted]\label{thm:twelve}
The threshold on twelve labels is \(F(12)=29\).
\end{theorem}

\subsection*{The lower bound}

On \(\{0,\ldots,11\}\) use masks \(\sum_{j\in S}2^j\).
Take the block of mask \(15\), all sixteen blocks obtained by
extending either \(7\) or \(11\) by one of the last eight labels,
and the eleven masks
\[
  16t,\qquad t\in\{201,202,204,209,210,212,225,226,228,232,240\}.
\]
Write \(\mathcal C\) for their union closure including the empty set.
For each \(i\), take as triggers all blocks through \(i\) and the
additional masks in the table. Let \(\mathcal B_i\) consist of the
sets missing \(i\) and all supersets of a trigger. This family is
union-closed and contains \(\mathcal C\).
\[
\begin{array}{c|l|r}
 i&\text{additional masks}&m_i\\\hline
 0,1 & 7,11 &120840\\
 2 & 7 &43943\\
 3 & 11 &43943\\
 4,5,6 & \varnothing &192\\
 7,8 & \varnothing &4736\\
 9 &3584 &5032\\
 10,11 &3200,3328,3584 &28848
\end{array}
\]
For \(b_j(\mathcal A)=2|\{A\in\mathcal A:j\in A\}|-|\mathcal A|\),
counting on masks \(0,\ldots,4095\) gives
\(\sum_i m_i b_j(\mathcal B_i)=-3328\) for each \(j\).
Use \(\mathcal C\) at the empty auxiliary trace and \(\mathcal B_i\)
at \(2m_i\) distinct singleton traces, all disjointly assigned.
Use the full original cube at every larger trace. This is union-closed,
and all twelve balances are negative since \(2\cdot3328>4096\).
This proves \(F(12)\ge29\).

\subsection*{Support with virtual triples}

We describe the upper bound as a simultaneous assignment of point
weights. At \(i\), normalize fixed link masses to sum to \(w_i\) as
in Lemma~\ref{lem:eleven-static}. We may use any sublink in
\eqref{eq:eleven-masses}, since extra members only restrict admissibility.
It suffices to test on its support and to use lower bounds on the
neighbor weights. A triple \(T\) may also be used as a generator,
giving two-element link members, provided
\begin{equation}\label{eq:twelve-leaves}
  \sum_{j:\,T\cup\{j\}\in\mathcal G}w_j\ \ge\ w(T).
\end{equation}
Call such a triple virtual and the points \(j\) its leaves.

We give the needed specialization of the minimum-row argument. It also permits the
source-dependent rule in the proof of Lemma~\ref{lem:eleven-weak}
on actual sublinks. In \eqref{eq:eleven-source} use masses of sum
\(w_i\) at each eligible trace and replace the right side by
\(w(S)+\mathbf 1_{\{B\ne\varnothing\}}w_i\).

Enlarge the receivers in Lemma~\ref{lem:eleven-static} by adjoining
every union of an actual row and one virtual triple. Send to minimal
receivers in this enlarged list, always from actual lower endpoints.
At a receiver \(Y\), every actual subrow containing the center
contains the difference from the source, by minimality. Every actual
or virtual generator in \(Y\) containing that center also contains
the difference, since its union with the source was available.
Thus the same disjoint groups and admissibility argument apply.
In a group of \(b\ge2\) centers with difference union \(D\),
each center costs at most \(w(D)/b\), by the fixed-mass bound
\(w(D)/2^{b-1}\) or the weighted form of \eqref{eq:eleven-source}
on its own differences. At an actual receiver a lone center in its
group still uses only the other weights.

At an added receiver \(Y=X'\cup T\) every actual subrow omits
all arriving centers. Otherwise union with a source gives a smaller
actual receiver. All arrivals therefore form one group, its centers
lie in \(T\), and its differences are contained in \(T\). A lone
center \(i\) can now also have difference \(\{i\}\), at cost at most
\(w_i\), since this fixes the source. Thus \(w(T)\) suffices.
For each leaf \(j\) of this chosen cause, \(Y+j\) is actual,
\(j\notin Y\), and its upper endpoint at \(j\) identifies \(Y\).
This endpoint is free. An arrival at \(Y+j\) centered elsewhere
with \(j\) in its difference could have used \(Y\) itself as a
smaller receiver. Equation~\eqref{eq:twelve-leaves} now pays for
every added receiver. This proves the mixed support criterion.

\subsection*{Tips and anchors}

Suppose \(\mathcal G\) is a non-FC family of \(29\) blocks on
twelve labels. Every pair meets at
least twelve blocks by Lemma~\ref{lem:twelve-pair}. The minimum
degree is at least six. Indeed, deleting a point of degree at most
five leaves at least \(24\) blocks on eleven labels. By
Theorem~\ref{thm:unique-eleven} there must be exactly \(24\), with
a point of degree five. Deleting this point as well leaves \(19\)
blocks. The two deleted labels thus meet only \(29-19=10\),
contrary to Lemma~\ref{lem:twelve-pair}.

Use juxtaposition for sets of distinct labels. A \emph{tip} \(x\)
has \(k\) blocks \(xabj\), called arms, and at most one other
incident block, an exception meeting \(ab\) in exactly one point.
Write \(d\) for its degree. The tip is pure when \(d=k\).
Its \emph{anchors} \(a,b\) are partners of one another. We have
\(5\le k\le9\), \(d\le10\), and each anchor has degree at least
eleven since at most one \(x\)-block misses it. Tips and anchors
are disjoint. If three blocks through a tip contain a given pair
besides the tip, that pair must be its anchors, since two distinct
triples occur together in at most one block.

Fix \(x,a,b\). On the nine remaining labels \(L\), let \(H\)
be the graph with edges \(ij\) for \(abij\in\mathcal G\).
Write \(t=|H|\), let \(U,R\) be the triples on \(L\) occurring
with \(a,b\), respectively, and let \(h\) count blocks inside \(L\).
Then
\begin{equation}\label{eq:twelve-count}
 d+t+|U|\ge12,\qquad d+t+|U|+|R|+h=29,\qquad h\le15,
\end{equation}
using Lemma~\ref{lem:eleven-bases}. We write a \emph{graph triple}
at \(a\) for \(bij\) with \(ij\in H\), and interchange \(a,b\)
at the other anchor. All local checks cited below are specified in
\texttt{verify12.py} and use integer arithmetic.

\paragraph{Two preliminary exclusions.}
First suppose \(k=9,\ h\ge14,\ t\ge3\). The family on \(L\)
has minimum degree at least three by \(F(8)=12\).
Set \(w_a=w_b=42,\ w_x=28\) and use \(48\) on \(L\), with
one possible increase. Use virtual \(xab\), giving \(x\) mass
\(28\) on \(ab\). At \(a\) give \(bx\) mass \(14\).
For two disjoint graph edges, give their triples mass \(14\) each.
For a triangle use \(28/3\) on each of its three triples.
Otherwise \(H\) is a star with center \(c\). Increase \(w_c\)
to \(56\) and give \(bc\) mass \(28\), using virtual \(abc\)
paid by \(x\) and three leaves. At \(b\) interchange \(a,b\).
These three local tests pass.

At each point of \(L\) use three link triples inside \(L\)
of mass \(32/3\) each. Their singletons cost at most \(32\),
pairs at most \(96\), selected triples at most \(13\cdot32/3\),
and other admissible sets at most \(96\). On a disjoint support
add the actual link triple \(xab\) of mass \(16\), with singleton,
pair and triple costs \(16,48,112\). At a raised \(c\) add instead
virtual \(ab\) of mass \(24\). Thus the system is FC.

Next suppose every block meeting \(ab\) contains both points,
and all such blocks except one use one of two pure tips \(x,c\)
with anchors \(a,b\). There are at most \(18\) pair blocks
and at most \(11\) on the other eight points. Equality is forced
in both bounds, so all \(17\) arms of the two stars occur and
there is one extra \(abuv\). Set both tips at \(2\) and all
others at \(3\). Use virtual \(xab,cab\) with \(ab\) of mass
two at each tip. Use \(bx,bc,buv\) of unit mass at \(a\) and
symmetrically at \(b\), a checked test. Each of the other eight
points has at least two internal blocks, since it lies in at
most three pair blocks. Use \(xab,cab\) of mass \(3/5\) each
and two internal triples of mass \(9/10\) each. On these disjoint
supports the respective bounds on singleton, pair and selected
triple costs are \((1.2,3.6,6)\) and \((1.8,5.4,9)\).
All other admissible sets on each support cost at most three
times the mass there. This proves the second exclusion.

\subsection*{The simultaneous weights}

Give pure tips weight \(12\), exceptional tips \(15\), anchors
initially \(18\), and all other points \(16\). With \(x,a,b\)
as above, call \(a\) \emph{blocked} if every block through \(a\)
contains \(b\) and at least one of the following holds.
\begin{enumerate}
\item \(t\le4\), or \(t=5\) and \(k\le6\).
\item \(H\) is a star with center \(c\).
\item \(H\) is a star with center \(c\) plus one further edge,
and \(x,c\) are both pure tips with anchors \(a,b\).
\end{enumerate}
Block an anchor if any such choice exists, subject to the
modification below. Mark one choice at each blocked anchor, taking
the first case when available. Lower its weight to \(16\) and
raise its partner to \(20\).

A blocked anchor has only one partner since every associated
tip gives at least five arms through the anchor and all contain
its prescribed partner. Both partners cannot be blocked. Otherwise
every block touching either contains both. The first case allows
only \(9+4+15\) or \(6+5+15\) blocks. The second is excluded
by Lemma~\ref{lem:twelve-double} and the third by the second
preliminary exclusion. If several anchors raise the same partner
we may justify weight \(20\) using any one of them. Associated
anchors always total at least \(36\). The shared anchor of an
exception has weight at least \(18\), since a block through it
omits its partner.

\paragraph{Modification.}
In the first case with \(t=4,\ k=8,\ h=15\) and maximum graph
degree at most three, leave both anchors at \(18\). Each point
of \(L\) lies in at least four blocks inside \(L\), so any tip
there has both anchors in \(L\). Such a tip cannot occur in an
\(xab\) arm, which would miss both anchors. Hence only the omitted
point \(z\) can be a tip, and its anchors would be different from
\(a,b\). No other tip can affect the weights at \(a,b\), so
the modification is consistent. Also a tip in \(L\) can meet
at most one graph edge, as an exception. Thus all graph endpoints
have weight at least \(15\).

\paragraph{Tips.}
Introduce every \(xab\) virtually. Its at least five leaves
pay \(60\) or more against \(w(xab)\le55\). At pure \(x\)
put mass \(12\) on \(ab\). At exceptional \(x\) use masses
\(10.5\) on \(ab\) and \(4.5\) on the exception with \(x\)
removed. The two checked lower patterns for the anchors are
\((18,18)\) and \((20,16)\), listing the shared anchor first.

\paragraph{Ordinary points.}
At a point \(i\) which is neither tip nor anchor, call tips low
and weights at least \(18\) high. A pure tip occurs in the link
at most once, with both anchors. An exceptional tip occurs at
most twice. A repeated pair involving a low includes its shared
high anchor and therefore weighs at least \(33\).
Two lows together must use their exceptions with the same
high anchor. Thus every link triple weighs at least \(48\).

Choose five incident triples without the tip property. If every
five had it, the pair would be common by the single replacements
in the proof of Lemma~\ref{lem:eleven-weak}, making \(i\) a tip.
First suppose there is a fixed unit distribution on these triples
passing \eqref{eq:eleven-masses} at unit weights with each
probability at most \(4/11\). Scale by \(16\). In probability
units a low singleton costs at most \(8/11<12/16\).
A pair occurring once costs at most \(1+8/11<28/16\) and
weighs at least \(28\). Absent pairs cost at most one.
Repeated pairs weigh at least \(32\). Only nonmember triples
\(S\) of weight less than \(48\) still need checking, since a
larger admissible set costs at most three.

If \(S\) contains a pure tip, adding it to the remaining pair
increases the cost by at most \(8/11\), since its unique possible
triple differs from \(S\). According as the pair is absent, single
or repeated, this gives costs at most \(19/11,27/11,30/11\)
against weights at least \(36,40,44\), respectively, divided
by \(16\).
Otherwise \(S\) has only weights \(15,16\), including at least
one \(15\). Let \(P\) be the mass meeting it twice. The cost
is at most \(1+2P\). Fix an exceptional tip of \(S\), and write
\(u\) for the mass through the opposite pair in \(S\). If at
most one incidence of the tip meets \(S\) twice, call its mass
\(p\), taking \(p=0\) if absent. This triple meets the opposite
pair once, so its own unit test and that of the pair give
\[
 u+7p\le3,\qquad 3u+p\le2.
\]
The first is automatic for \(p=0\). Adding three times the second
to the first gives \(P=u+p\le9/10\), so the cost is at most
\(14/5<45/16\).
If both incidences meet \(S\) twice, the arm uses a lowered anchor
\(a\in S\) and its raised partner \(b\). The exception uses \(b\)
and the third point of \(S\). Every triple on the opposite pair
also contains \(b\). Thus there are at most three triples counted
in \(P\). For at most two, \(P\le8/11\). For three they meet
pairwise twice, so summing their unit tests gives \(13P\le9\).

Here are the remaining finite checks. Starting with one triple,
extend each unresolved link by a triple on old and up to three
fresh labels, using at most eleven neighbors. Identify types by
sorting incidence columns and minimizing over permutations of
the triples. At each step try normalized permutations of
\((3,4,2,2),(2,2,1,1)\) and vectors of ones of length at least
three, padding by zeros to the current length. Discard with
the preceding fixed test whenever one succeeds. At sizes
\(2,3,4,5\) the generated counts are \(3,12,50,111\), with
\(3,7,11,12\) unresolved. At size five four have the tip property.
For the other eight enumerate the five possible weights on
neighbors, requiring only triple weight at least \(48\), the low
occurrence bounds and the repeated-pair bound \(33\) for pairs
meeting a low. Among \(8101\) vectors, every one dominates a
verified vector for its link. The \(45\) source-dependent
certificates pass \(47\,458\) weighted tests
\eqref{eq:eleven-source} at center weight \(16\).
This finishes the ordinary points.

\subsection*{Anchors of weight eighteen}

We first consider the unmodified cases. At \(a\) with two
partners use two disjoint virtual pairs of mass nine each,
one per partner. Now suppose the only partner is \(b\), of
weight at least \(18\), and take an associated tip \(x\).
Write \(V=bx\) for the virtual link pair. An outside link triple
avoiding \(b\) weighs at least \(45\). Indeed a pure tip therein
needs both its anchors in the triple, since \(a\) has only
partner \(b\).

\paragraph{An outside triple is present.}
If \(|U|\ge2\), take \(V\) and two members of \(U\) with
masses \(10,4,4\). If \(U=\{P\}\) and a graph edge is not
contained in \(P\), take \(V,P\) and its graph triple with
masses \(8.5,5.5,4\). All overlap sizes pass.

Suppose \(U=\{P\}\) and all graph edges lie in \(P\).
Then \(1\le t\le3\) by \eqref{eq:twelve-count}. For three,
or two with exceptional \(x\), the local checks on \(V,P\)
and the graph triples use only \(w(P)\ge45\) and the weight
of \(x\). For two with pure \(x\), or one, the count forces
\(k=9\). Every \(y\in P\) then weighs at least \(16\).
If it were a tip, at least one of \(xaby,aP\) would be an
arm. The former forces anchors \(a,b\), requiring at least
four graph edges through \(y\). The latter would require \(a\)
as an anchor to allow \(xaby\) as exception, giving \(a\)
another partner. The local checks with these higher weights pass.

If \(U\) is empty and the exception through \(x\) uses \(a\),
write its link at \(a\) as \(xuv\). Both \(u,v\) weigh at least
\(15\), since a pure tip would need \(a\) with another partner.
Use \(V,xuv\) and any three graph triples. All five three-edge
graph types pass for every placement of \(u,v\).
If there are fewer edges, \(t=2,\ d=10\). Every graph position
weighs at least \(15\), since any pure tip on the full \(xab\)
star would force at least five graph edges there. Also \(u,v\)
weigh at least \(16\). For example, if \(u\) were a tip, an
arm among \(xabu,xauv\) would require anchors \(a,b\) or
\(a,v\), both impossible. These floors suffice for both adjacent
and disjoint graph edges with every placement of \(u,v\).

\paragraph{Graph allocations.}
Otherwise every block through \(a\) contains \(b\). Hence
\(t\ge5\), with \(k\ge7\) if \(t=5\), and \(H\) is not a star.
Give \(V\) mass six and selected graph triples masses \(r_{ij}\)
totaling twelve. With \(D_i=\sum_j r_{ij}\) it suffices that
\[
 2D_i\le w_i,\qquad
 2(D_i+D_j+r_{ij})\le w_i+w_j+(w_b-18)
\]
on the chosen vertices and edges. Indeed an admissible set on
the support containing \(b\) is \(V\) of cost \(30\), a selected
triple of cost \(18+2(D_i+D_j+r_{ij})\), or \(b\) with an
independent set of cost \(18+2\sum D_i\). Without \(b\) the cost
is at most \(3/2\) times the sum of incident masses plus six if
\(x\) is included.

Suppose \(H\) is not a star plus one edge. Choose four edges
of maximum selected degree two or less with mass three each.
To do so at maximum degree at least three, take two edges
missing a vertex of maximum degree and two arms at that vertex
avoiding their possible common endpoint. Otherwise any four
work. Only an edge interior at both endpoints requires more
than \(24\) on the right, namely \(30\). Nonpure endpoints
suffice. A pure \(y\) on \(yj\) with anchors other than \(a,b\)
must have anchors \(b,j\) since \(a\) has no other partner, so
\(w_y+w_j+(w_b-18)\ge30\).

If two pure graph vertices have anchors \(a,b\), both have
graph degree at least five. Use two arms at each with all six
vertices distinct, possible by choosing the first pair avoiding
the second center and then the second pair avoiding all three
vertices used. No edge is interior. If just one such \(y\)
occurs, give two edges missing \(y\) mass three each and three
arms at \(y\) mass two each, avoiding any common endpoint of the
first two edges. Then \(D_i\le6\). On an arm the degree sum
plus its mass is at most \(6+5+2=13\), and the other endpoint
is not pure, since it would need anchors \(a,b\) or \(b,y\).
On either other edge the bound is \(6+5+3=14\), covered by the
adjusted weight of at least \(30\).

\paragraph{A star plus one edge.}
Let the center be \(c\). Use virtual \(abc\), paid with five
leaves. If it has just four, \(t=5,\ k\ge7\), and \(c\) is
omitted from the \(xab\) leaves. A pure leaf of \(abc\) must
have anchors \(b,c\), since its graph degree is at most two
and \(a\) has no other partner. It too is omitted from \(xab\).
Thus at most one such leaf occurs. The four leaves pay at least
\(12+3\cdot15=57\), enough unless \(w_b=w_c=20\).
In this last case skip \(abc\), using mass seven on \(V\),
two on each arm and three on the extra graph triple. All
placements pass.

When using \(abc\), at least one of \(x,c\) is nonpure by
the blocking rule. The extra edge cannot have two pure
endpoints. A pure endpoint would need \(b\) and the other
endpoint as anchors. Give mass \(7.5\) to the virtual pair
using a nonpure end among \(x,c\), six to the other, and
\(4.5\) to the extra triple. The check uses lower bounds
\(12,15\) on the endpoints in suitable order.

\paragraph{The modified four-edge case.}
Use the same tests at both anchors and ignore all outside
triples. At maximum degree at most two the four edges of
mass three suffice. At degree three with center \(c\) occurring
in \(xabc\), virtual \(abc\) is paid by \(x\) and the three graph
leaves, giving at least \(57\) against at most \(56\). Use the
extra-edge test, since \(c\) is not a tip. If \(c\) is omitted
from \(xab\), no point of \(L\) is a tip since the only candidate
meets three graph edges. All positions therefore have weight at
least \(16\), and \(V\) with the four graph triples passes for
all placements of the extra edge.

\subsection*{Small blocked graphs}

Recall that the first blocking case means \(t\le4\), or
\(t=5,\ k\le6\), with every block through \(a\) containing
\(b\). The lowered weight \(16\) at \(a\) is supported by
\(V=bx\) and any three graph triples. With just two edges
\(d=10\), and the two graph types pass with \(w_x=15\).
For \(b\) at \(20\), if another partner \(z\) with tip \(y\)
exists, at most two graph edges meet \(y\), one to \(z\)
and a possible exception. When \(t=2\), \(xaby\) already
uses that exception. Select a graph edge missing \(y\).
At \(b\) its triple together with \(ax,yz\) passes whether
or not the edge meets \(z\).

Hence \(b\) has only partner \(a\). Put \(r=|R|\). Each
triple of \(R\) weighs at least \(45\). Each repeated pair
in \(R\) weighs at least \(32\). Indeed a pure tip needs both
its own anchors in its triple and occurs only once, while
an exceptional tip occurring twice repeats its high anchor.
Any triple with a repeated pair thus weighs at least \(47\),
since a third point of weight \(12\) needs two anchors
totaling at least \(36\).

If \(r\ge3\), give \(ax\) mass \(28/3\) and any three
triples of \(R\) mass \(32/9\) each. The pair \(ax\) costs
\(28\). On the other support a singleton costs at most
\(32/3\), a repeated pair at most \(32\) and any other
pair at most \(160/9\). A selected triple containing a repeated
pair costs at most \(416/9<47\). All other admissible sets
there cost at most \(32\). One point of \(ax\) costs \(28/3\).

\paragraph{Two outside triples and an exceptional tip.}
Suppose \(R=\{P,Q\}\) and \(w_x=15\). Give \(ax\) mass
ten, \(P,Q\) mass \(4.5\) each, and graph triples total
mass one. If neither \(P\) nor \(Q\) contains every graph
edge, give half to a triple whose graph edge is not contained
in \(P\) and half similarly for \(Q\), allowing coincidences.

Singletons cost at most eleven, \(ax\) costs \(31\), and
any other pair meeting \(ax\) costs at most \(22\). A pair
missing \(ax\) costs at most \(30\) if repeated in \(P,Q\),
otherwise at most \(21\). At \(P\) or \(Q\) the bound is
\(31.5+13.5+2=47\) if they meet twice, otherwise
\(31.5+4.5+2=38\). Each chosen graph triple costs at most
\(10+18+7=35\) since its edge is not contained in both.
Other admissible sets of size at least three cost at most
\(30\) missing \(ax\) and \(40\) meeting it once. For a
three-set meeting it once, a repeated remaining pair
weighs at least \(32\), and otherwise the cost is at most
\(10+21=31\).

If \(P\) contains every graph edge, then \(t=2\) or \(3\).
Give mass one to a graph triple whose edge is not contained in
\(Q\). Such an edge exists since distinct triples share at most
one pair. Only the bound at \(P\) needs increasing, to \(48\).
For \(t=2\), \(d=10,\ h=15\), so every point of \(L\) has both
four or more internal incidences and an \(xab\) arm. None is a tip.
For \(t=3\), either \(d=10,\ h=14\), excluded by the first
preliminary exclusion, or \(d=9,\ k=8,\ h=15\).
Any tip in \(L\) again has both anchors in \(L\), so meets
at most one graph edge. The triangle on \(P\) has degree two
everywhere, proving \(w(P)\ge48\).

\paragraph{The remaining counts.}
Use \(d+t\ge12,\ r\ge14-d-t\) from \eqref{eq:twelve-count}.
After removing \(r\ge3\) and \(r=2\) with exceptional \(x\),
nothing remains for \(t=2\) or \(t=5,\ k\le6\).
For \(t=3\) the remaining cases have \(k=9,\ h=15\),
already excluded. For \(t=4\) and \(k=9\) we have \(h\ge14\)
and the same exclusion. The only remaining tuples
\((d,k,r,h)\) are \((9,8,1,15)\) and \((8,8,2,15)\).
Maximum graph degree at most three was handled by the
modification. At degree four use the star argument below.
Its virtual \(abc\) is paid. If \(xabc\) occurs there are
five leaves. Otherwise the omitted point \(c\) is not a tip
since it meets four graph edges. Thus no point of \(L\) is
a tip, giving four leaves of weight at least \(16\).

\subsection*{Blocked stars}

We are left with \(H\) a star with center \(c\), or a star plus
one edge with \(x,c\) both pure. Use virtual \(abc\), paid by
at least five leaves or by the four-edge calculation above.
At \(a\) give \(bx,bc\) mass eight each. At \(b\) use \(ax,ac\).
If \(b\) has another partner \(z\) with tip \(y\), take also
\(yz\). This pair is disjoint from \(a,x,c\) unless \(z=c\),
since \(c\) could only be a tip with anchors \(a,b\).
In the overlap case \(w_c\ge16\). Both tests pass.

Otherwise every link triple at \(b\) avoiding \(a\) weighs
at least \(45\). If one misses \(x,c\), give it mass six
and \(ax,ac\) mass seven each. Now assume every such triple
meets \(x\) or \(c\). With the extra edge and both tips pure
there are no such triples, the second preliminary exclusion.
For a star with at most one such triple, all blocks through
\(a\) use \(xab\) or \(abc\), and all remaining blocks except
this possible one are on \(L\). This is exactly the case of
Lemma~\ref{lem:twelve-double}.

Take two such triples $E,F$. At most one contains $x$, which is then
exceptional. Label them so $c\in F$ and $x\notin F$. A tip at $c$
would have anchors $a,b$ by its arms on $abc$, so $w_c\ge15$ and
$w_c\ge16$ if $c\in E$ as well. Give links
\[
        (ax,ac,E,F)\qquad\text{masses}\qquad (22,18,7,13)/3 .
\]
Here is a direct check for every overlap. Multiply all costs and
budgets by three. The costs at $ax,ac$ are
$84+7\mathbf1_{x\in E}$ and $89+7\mathbf1_{c\in E}$.
Both fit since $w_a=16$ and $x\in E$ forces $w_x\ge15$.
At $E,F$ the costs are at most $128,130$, respectively, as
$|E\cap F|\le2$. Each budget is at least $135$.
Singletons $a,x,c,y$ cost at most $40,29,38,20$,
where $y,z$ denote other points. Pairs $xc,ay,xy,cy,yz$
cost at most $74,60,56,78,60$. These fit even at the lower
bounds above. Every other admissible set of size at least three
costs at most $22+18+3(7+13)=100$ against a budget of at least
$108$. This supports every point simultaneously, contradicting
non-FC and proving Theorem~\ref{thm:twelve}.

\paragraph{Local verification.}
The integer replay \texttt{verify12.py} checks the lower bound,
the ordinary-point calculation and \(268\) local certificates on
\(24\,017\) admissible subsets. The preceding direct computation covers
all two-triple overlaps, including any price vectors outside the
finite list. For the other tests the program generates the indicated links,
uses the lower bounds stated in each case and, for variable
neighbors, takes the coordinatewise minimal vectors from
\(\{12,15,16,18,20\}\) satisfying the required sum bounds.
The graph types on three edges are a star, a triangle, a path,
an adjacent pair with a disjoint edge, and a matching.
For an exception \(xuv\) it tries any two distinct positions
on the graph or up to two fresh points. For one extra graph
edge at a star it suffices to use zero, one or two endpoints
among the chosen leaves. Each fixed vector of masses is checked
on all admissible subsets by clearing the common denominator
in \eqref{eq:eleven-masses}. The proofs of
Lemmas~\ref{lem:twelve-pair} and~\ref{lem:twelve-double}
have their own replays.

\section{Three reductions for thirteen labels}\label{sec:thirteen-inputs}

\subsection*{A family with 34 members}

\begin{lemma}\label{lem:thirteen-lower}
There is a non-FC family of \(34\) four-sets on thirteen labels.
\end{lemma}

\begin{proof}
Use the labels \(V=\{0,\ldots,12\}\), grouped in order into
\[
 \{0,1\},\quad\{2,3\},\quad\{4,5\},\quad\{6,7\},
 \quad\{8,9,10,11\},\quad\{12\}.
\]
Encode a subset by the sum of the corresponding powers of two.
Take the blocks with masks \(15,240\). Extend each triple with
mask \(7\) or \(11\) by each label from \(4\) to \(12\), and each
with mask \(112\) or \(176\) by each label from \(8\) to \(12\).
Finally adjoin label \(12\) to each three-subset of \(\{8,9,10,11\}\). This gives \(2+18+10+4=34\) blocks.

Let \(\mathcal E\) be all unions of blocks, including the empty
union. For \(i\in V\) form \(\mathcal B_i\) from all sets missing
\(i\) and all supersets of a trigger containing \(i\), where the
triggers are the blocks and the four triples \(7,11,112,176\).
This gives union-closed families containing \(\mathcal E\).
For \(j\in V\) put
\(b_j(\mathcal A)=2|\{A\in\mathcal A:j\in A\}|-|\mathcal A|\).
The balance of \(\mathcal E\) at one point of each class is
\((1434,412,90,28,6,8)\).

For a point \(j\) in the row class, sum \(b_j(\mathcal B_i)\)
over all \(i\) in the column class. Direct counts on the \(2^{13}\)
sets, verified by running \verb|python -B verify.py| in
\texttt{lower}, give
\[
 M=\begin{pmatrix}
 -1024&2048&960&1152&1872&429\\
 1024&-3072&320&384&624&143\\
 0&0&-832&1664&1872&429\\
 0&0&832&-2496&624&143\\
 0&0&0&0&-1014&507\\
 0&0&0&0&2704&-1859
 \end{pmatrix}.
\]
On twelve additional labels assign to each point of the six
classes respectively \(159,58,27,10,2,3\) different six-subsets,
all distinct across the assignment. This uses
\(519\le\binom{12}{6}\) subsets. Put \(\mathcal E\) at the
empty trace, \(\mathcal B_i\) at every trace assigned to \(i\),
and \(2^V\) at every trace of size at least seven. Use no other
rows. Distinct six-subsets unite into a larger trace, so this is
a union-closed extension. The full cubes contribute zero balance.
Adding \(M(159,58,27,10,2,3)^{\mathsf T}\) to the initial
balances gives
\[
 (-127,-791,-703,-791,-501,-161).
\]
The extension has \(15\,891\,321\) rows, and every original point
occurs in strictly fewer than half of them.
\end{proof}

\subsection*{Deleting a tip and an anchor}

\begin{lemma}\label{lem:thirteen-pair}
Suppose a non-FC family of \(35\) distinct four-sets on thirteen
labels has a tip \(x\) with anchors \(a,b\). Thus its blocks
through \(x\) are \(k\) arms \(xabj\), with at most one
exception meeting \(ab\) in exactly one point. Then at least
\(12\) blocks meet \(\{x,a\}\), and likewise for \(\{x,b\}\).
\end{lemma}

\begin{proof}
Let \(d\) be the degree of \(x\), and \(s\) the number of
blocks through \(a\) avoiding \(x\). Every subfamily is non-FC
on its support, since the same deficient extension witnesses it.
Theorem~\ref{thm:twelve} gives minimum degree at least seven,
so \(6\le k\le10\). By Theorem~\ref{thm:unique-eleven},
\(d+s\ge11\). If equality holds, deleting \(x,a\) gives
the unique family \(\mathcal H\) of size \(24\) on the eleven
remaining labels \(W\). The initial FC tests below eliminate every marking
with \(k=9,10\). For each surviving marking, fewer than \(10-k\)
additions through \(a\) avoiding \(x\) remain possible, although
\[
 s=11-d\ge10-k.
\]

We give the exhaustive calculation. First mark \(b\in W\)
and a \(k\)-subset \(D\) of \(W\setminus\{b\}\). Form
\[
 \mathcal J=\mathcal H\cup\{xabj:j\in D\}.
\]
Only these blocks are needed at this stage, regardless of
the possible exception. Use the group of \(96\) independent
permutations within the five classes defining \(\mathcal H\)
in Theorem~\ref{thm:unique-eleven}. Each preserves the base.
To identify markings, minimize the joint image of \((b,D)\)
over this group in a fixed order. Equal minima give an
actual relabeling, so it suffices to retain one marking per orbit.
A positive record for \(\mathcal J\) certifies FC by
Lemma~\ref{lem:eleven-static}, ruling out the marking.
The counts are
\[
\begin{array}{c|rrrrr|r}
 k&6&7&8&9&10&\text{total}\\\hline
 \text{markings}&201&138&71&25&5&440\\
 \text{positive records}&180&130&69&25&5&409\\
 \text{remaining}&21&8&2&0&0&31
\end{array}
\]

For each remaining marking test all \(165\) additions
\(aU\) with \(U\in\binom W3\). Reject an addition if four
labels in \(W\) are avoided by it and by at least \(15\)
blocks of \(\mathcal J\). This would give at least \(16\)
blocks on nine labels, contrary to Lemma~\ref{lem:eleven-bases}.
This removes \(105\) of the \(5\,115\) additions.
The remaining additions give \(1\,833\) orbits under the
respective stabilizers of \(b,D\), with \(D\) fixed setwise.
Of these, \(1\,822\) have positive records for
\(\mathcal J\cup\{aU\}\). Counting all members of each
uncertified orbit gives \(14\) possible additions in total.
Six markings at \(k=6\) and one at \(k=7\) have two each,
and the remaining markings have none. Thus each surviving marking has
fewer than \(10-k\) possible additions. This is the required
contradiction, and either anchor can be named \(a\).

The accompanying integer verifier generates the marked families
and the additions. At each positive record it normalizes the
integer masses at every point to sum to its weight, and checks
\eqref{eq:eleven-masses} for every admissible subset by clearing
the denominator. The two stages check \(13\,054\,873\) and
\(56\,636\,937\) inequalities respectively.
\end{proof}

\subsection*{Two stars on thirteen labels}

\begin{lemma}\label{lem:thirteen-double}
Fix distinct \(a,b,x,c\) among thirteen labels and let \(L\)
consist of the ten labels outside \(a,b,x\). A family of 35
distinct four-sets of minimum degree at least seven is FC if
it consists of
\begin{itemize}
\item \(q\) of the 19 sets containing \(abx\) or \(abc\),
\item \(r\in\{0,1\}\) sets through \(b\) avoiding \(a\)
      and meeting \(\{x,c\}\), and
\item \(h=35-q-r\) sets forming a family \(H\) on \(L\).
\end{itemize}
\end{lemma}

\begin{proof}
Suppose otherwise. The ten-label threshold gives \(h\le19\),
so \(q\ge15\). Each of the virtual triples \(abx,abc\) has at
least \(q-9\ge6\) leaves. We use the allocation criterion of
Section~\ref{sec:twelve}, including \eqref{eq:twelve-leaves}.
Call a point of \(L-\{c\}\) covered if a chosen star set contains
it. An uncovered point requires two omissions among the 19
possible star sets and has \(H\)-degree at least six. A covered
point has \(H\)-degree at least four. Put \(k=d_H(c)\).
By the nine-label threshold, \(k\ge h-15\).

For use below, putting mass \(p\) on each of \(j\) distinct link
triples costs at most \(jp,3jp,(3j+4)p\) on a singleton, a pair
and a selected triple, respectively. Every other admissible
set costs at most \(3jp\). Separate allocations add when the
neighbor weights used by them add to at most the available weights.

\paragraph{The basic allocation.}
For \(k\ge3\) give \(a,b,x,c\) weights \(1,1,2/3,4/3\),
respectively, and all other points weight one. Give each of
\(a,b\) masses \(1/3,2/3\) on \(abx,abc\), respectively.
At \(x,c\) give the virtual pair \(ab\) mass \(2/3\).
At \(c\) add three \(H\)-links of mass \(2/9\) each.
At a covered point use an available arm of mass \(1/3\)
and three \(H\)-links of mass \(2/9\) each. For the arm
\(abc\) use only \(1/3\) of the weight of \(c\), leaving
one for the \(H\)-links. The arm then costs \(7/3\) on
its three positions, with at most one on any pair.
These tests handle every point except uncovered ones.

\paragraph{At least 18 sets in \(H\).}
Here \(k\ge3\). Ignore the possible extra set through \(b\).
The 31 and four ten-label representatives in
Lemma~\ref{lem:eleven-bases} have the following useful property.
Among the points of \(H\)-degree at least six there are exactly
two, say \(y,t\), whose incident sets in \(H\) have a common
triple. Their triples are \(yzd,tzd\) for the same pair \(z,d\).
At every other such point the link in \(H\) admits a unit
allocation. The replay checks the intersections and verifies
the 150 and 21 unit allocations directly by
\eqref{eq:eleven-masses}.

Thus uncovered points other than \(y,t\) already have allocations.
If one of \(y,t\) is uncovered call it \(y\). Introduce virtual
\(yzd,tzd\), each with at least six leaves in \(L\).
Raise the weights of \(z,d\) to sum to three. This pays for
the virtual pair \(zd\) alone at \(y\), and at \(t\) if it too
is uncovered. All unchanged points retain their allocations.
At \(z\) write \(V=yd,\ W=td\), and interchange \(z,d\)
for the allocation at \(d\).
\begin{itemize}
\item If \(c\) is one of \(z,d\), call it \(z\). Give \(z,d\)
weights \(5/3,4/3\). At \(z\) put \(7/12\) on each of \(V,W\)
and \(1/2\) on virtual \(ab\). At \(d\) use \(2/3\) on
each of its two virtual pairs.
\item Otherwise, if both are covered give each weight \(3/2\).
Use \(3/5\) on each of \(V,W\) and \(3/10\) on an available arm.
\item Otherwise one, say \(d\), is uncovered. Together \(y,d\)
account for all four possible omissions, so both arms occur at
\(z\). Use the same unequal weights and the same allocation at
\(d\) as in the first case. At \(z\) use \(7/12\) on each of
\(V,W\), \(1/5\) on \(xab\) and \(3/10\) on \(cab\).
\end{itemize}
Eight direct link checks include both choices of a single arm
and both possibilities \(c=t,\ c\ne t\) when \(c\notin\{z,d\}\).
The two outer triples cost at most \(11/3\) each with at least
six leaves of weight at least \(2/3\). The two inner triples
cost at most \(13/3\) each, with unit or heavier leaves.

\paragraph{At most 17 sets in \(H\), with \(r=0\).}
Here \(h=16,17\) and \(q=19,18\), respectively. All points
outside the four distinguished labels are covered, so the basic
allocation suffices for \(k\ge3\). Otherwise \(k=1,2\). Give
\(a,b,x,c\) weights \((9,9,6,12)/D\), with \(D=14\) for
\(k=1\) and \(D=10\) for \(k=2\). All other weights are one.
Keep the same one to two ratio at the anchors and use the
virtual pair \(ab\) of mass \(6/D\) at both \(x,c\).
At \(c\) supply the other \(6/D\) equally on its \(k\)
members of \(H\). For \(k=1\) the resulting single triple
costs three, and for \(k=2\) each selected triple again
costs at most three.

Each other point in \(L\) has at least five \(H\)-incidences,
so use three avoiding \(c\), of mass \(2/9\) each.
For \(k=1\) both stars are full since \(h=16\).
Use \(1/6\) on each arm. Each arm triple costs \(5/3\)
and the pair \(ab\) costs one. For \(k=2\) use \(1/3\) on
one available arm, costing \(7/3\) against weight at least
\(12/5\). The arm and chosen \(H\)-links have disjoint
supports. Each virtual triple has at least nine leaves,
of which at least eight have unit weight.

\paragraph{At most 17 sets in \(H\), with \(r=1\).}
Denote the extra set by \(R\). If \(k=0\) then \(h=15\)
and both stars are full. Swap \(x,c\) if necessary so that
\(R\) contains \(x\). The two assignments on \(abx,abc,R\)
from the proof of Lemma~\ref{lem:twelve-double} give
\(w_a,w_b,w_x\ge1,\ w_c\ge13/16\). They are repeated
in the replay. The virtual triples cost at most four
each with nine unit leaves each. At all other points use
the \(xab\) arm and three \(H\)-links as in the basic
allocation. These links avoid \(c\).

For \(k>0\) take \(U\in H\) through \(c\). Here \(q\ge17\),
so there is at most one uncovered point. Give it weight two
if present and all covered points weight three. For
\(a,b,x,c\) use the following masses in generator order
\(abx,abc,R,U\), skipping nonincident generators.
Divide each entry by \(D\), and use the mass sums
as the weights at the respective centers.
\[
\begin{array}{c|r|cccc}
R\cap\{b,x,c\}&D&a&b&x&c\\\hline
 bx&4&(8,9)&(6,9,4)&(10,4)&(12,4)\\
 bc&16&(26,36)&(26,28,16)&(44)&(41,9,14)\\
 bxc&3&(7,8)&(6,7,3)&(9,4)&(9,3,3)
\end{array}
\]
The replay distinguishes a point of weight two, using
an arbitrary covered point at this lower weight for these
four tests if all are covered. Its membership in \(R,U\)
and the overlap size on their other outside labels determine
all 26 types. The four weights are at least \(3,3,2,4\)
respectively. Each virtual triple costs at most 17 with at
least seven leaves of weight three.

If all points are covered use the basic allocation scaled by
three at each outside point. Otherwise both omissions are at
one point. At that point use \(2/3\) on each of three
\(H\)-links. Each other outside point has both arms. Use
\(3/4\) on each, using only \(3/2\) of the weight of \(c\)
for the arm tests. Supply the remaining \(3/2\) equally on
four \(H\)-links. The two lowest available neighbor weights
are at least \(2,5/2\), paying the pair cost \(9/2\).
Selected triples cost at most six. This completes all cases.
\end{proof}

Run \verb|python -B check.py| in \texttt{stars} with Python
3.10 or later. The replay uses only the two ten-label lists and
the standard library. It checks 301 allocations on \(24\,425\)
admissible subsets by integer arithmetic.

\section{The threshold on thirteen labels}\label{sec:thirteen}

\begin{theorem}[Computer-assisted]\label{thm:thirteen}
We have \(F(13)=35\).
\end{theorem}

The lower bound is Lemma~\ref{lem:thirteen-lower}. Suppose that a
non-FC family \(\mathcal G\) consists of \(35\) distinct
four-sets on thirteen labels. Every point has degree at least
seven by Theorem~\ref{thm:twelve}. Use the terminology of
Section~\ref{sec:twelve} and its mixed support criterion including
\eqref{eq:twelve-leaves}. All finite local tests here are replayed
by \texttt{verify13.py}.

At a tip \(x\) with anchors \(a,b\), write \(k\) for the number
of arms \(xabj\) and \(d\) for its degree. Thus \(6\le k\le10\)
and \(d=k\) or \(k+1\). The anchors are unique since distinct
triples through \(x\) occur together in at most one block.
On the ten remaining labels \(L\) take the graph \(H\) of
pairs \(ij\) with \(abij\in\mathcal G\). Put \(t=|H|\), let
\(U,R\) be the triples on \(L\) occurring with \(a,b\)
respectively, and let \(h\) count blocks in \(L\). The degree
of \(a\) after removing \(x\) is \(s=t+|U|\).
By Lemma~\ref{lem:thirteen-pair} and the ten-label bound,
\begin{equation}\label{eq:thirteen-count}
   d+s\ge12,\qquad 35=d+s+|R|+h,\qquad h\le19 .
\end{equation}
The same applies with the anchors interchanged.

\paragraph{Ordinary points with twelve neighbors.}
The ordinary-point calculation of Section~\ref{sec:twelve}
allows twelve neighbors. Its fixed probability argument does
not use the size of the support. Repeating the generation of
unresolved links with up to twelve positions still gives
\(3,12,50,111\) types at sizes \(2,3,4,5\), leaving the same
eight ordinary five-triple types for the weighted source tests.
Thus the same \(45\) certificates cover the same \(8101\)
weight vectors. We will also use this calculation at non-tips
when every neighbor can be given the lower bound \(16\), or
when just one neighbor has smaller weight, occurs once, and
its two companions have weights at least \(18,20\) respectively.
In the latter case use lower bounds \(12,18,20\) there and
\(16\) elsewhere. These satisfy all the incidence and weight
conditions of the ordinary-point calculation.

\subsection*{Full stars with small residual degree}

First take \(s=1\), forcing \(d=11,k=10\), or \(s=2,\ k=10\)
with \(x\) pure and \(U\ne\varnothing\). Here \(|R|\ge4\).
Every \(y\in L\) co-occurs at most twice with \(x\) and at most
four times with \(a\), too few to be anchored at either. If \(y\) is a tip,
its \(xaby\) is therefore its exception and its anchors are \(b,z\)
for \(z\in L\). Use virtual \(xab\) and all such \(ybz\).
In both assignments below each of these triples weighs at most
\(63\), covered by six leaves of weight at least \(13\) each.

For \(s=1\) give all points weight 16 except \(b\) of weight 20 and
\(a\) of weight 17 if the \(x\)-exception uses \(a\).

\begin{itemize}
\item At \(b\) take \(ax\) with mass 10 and three triples from \(R\)
  of mass \(10/3\) each. On the disjoint supports the pair costs
  30 and the three-triple bounds are \(10,30,130/3\) on a
  singleton, pair and selected triple. Other admissible sets cost
  at most 30 on those triples.
\item At \(x\) use \(ab\) and the exception with \(x\) removed.
  The two checks distinguish which anchor the exception uses.
  A tip \(y\in L\) uses \(bz\) and \(xab\), the same test with
  the shared anchor of weight \(20\).
\item If the exception uses \(b\), at \(a\) take \(bx\) with the one
  other triple. This is either the same center check if the triple
  uses \(b\), or the disjoint one-\(U\) check. Otherwise use
  \(bx\), the exceptional link \(xuv\), and the one other triple
  at \(a\). That triple uses \(b\) or not, and meets \(u,v\) in
  zero, one or two points, giving the six shared checks.
\item All other points have weight \(16\) with every neighbor at least \(16\).
  Use the ordinary-point test above. This permits tips also to
  be anchors.
\end{itemize}

For \(s=2,\ k=10\) with \(x\) pure and \(U\ne\varnothing\) give
\(x,a,b\) weights \(13,18,21\) and all others 16. Use \(ab\) at
\(x\), and at \(a\) take \(bx\) and one outside triple in \(U\).
Use \(bz,xab\) at each tip \(y\in L\). Both checks pass.
At \(b\) use \(ax\) with mass \(31/3\) and three triples of \(R\)
at \(32/9\) each. This costs 31 on \(ax\), and on the three triples
the previous bounds become \(32/3,32,416/9\).
At a remaining ordinary point the only weight below 16 is \(x\),
appearing just once with \(a,b\). The lower bounds in the
ordinary-point test above apply, as required.

\subsection*{The simultaneous weights}

Now \(s\ge2\) for every ordered choice \(x,a,b\). If \(a\) were
also a tip, its own triple would occur on at least five arms \(xabj\).
Thus that triple is \(xab\), forcing \(s\le1\). For
\(k=10,h\ge18,t\ge3\), use the full-star direct
exclusion in Section~\ref{sec:twelve}.
It needs a full star, three graph edges and three blocks inside
\(L\) through each leaf, available since \(h-15\ge3\).

Use the same weights of 12 for pure tips, 15 for other tips, 16
for ordinary points and initially 18 for anchors. Where every edge
through \(a\) contains \(b\), block \(a\) if one of these holds.

\begin{enumerate}
\item \(t\le4\), or \(t=5,\ k\le7\).
\item \(H\) is a star centered at \(c\).
\item \(H\) is a star centered at \(c\) plus one extra edge, and
   \(x,c\) are pure tips with anchors \(a,b\).

\end{enumerate}
Choose one such cause for each blocked anchor, giving Rule 1
priority. There is no four-edge modification here.
A blocked anchor has weight \(16\) with its
unique partner at 20. Uniqueness follows from at least six arms and
disjointness of anchors and tips. Two partners cannot both be blocked.
Otherwise every edge touching either contains both. Rule 1 gives at
most \(\max(10+4,7+5)+19=33\) edges. Rule 2 is excluded by
Lemma~\ref{lem:thirteen-double}. In Rule 3 there are at most 20 pair edges and 15 others,
so equality forces both stars full. The two-pure-tip exclusion of
Section~\ref{sec:twelve} applies since every
other point has at least two incidences on the remaining nine labels.
A raised partner may choose any one of its blocked anchors.

Every anchor pair weighs at least 36 and the shared anchor of an
exception at least 18. Six leaves at weight 12 pay any virtual \(xab\).
Thus the tip allocations of Section~\ref{sec:twelve} still work.
At each ordinary point a pure tip occurs once at most with
both its anchors. An exceptional tip occurs at most twice, any
repeated pair using it includes its high shared anchor, and two
tips in one triple must share a high anchor in their exceptions.
Every triple thus weighs at least \(48\). Every triple using a
lowered anchor contains its raised partner. These are exactly the
conditions of the ordinary-point calculation.

\subsection*{Anchors of weight eighteen}

If \(a\) has two partners take two disjoint virtual pairs of mass
nine. Otherwise let \(b\) be its unique partner of weight at least
18 and put \(V=bx\). An outside triple in \(U\) weighs at least 45
since any pure tip needs both its anchors in it. Two such triples,
or one and a graph edge not contained in it, work by
the local tests of Section~\ref{sec:twelve}. If there is one triple and
all graph edges are inside it, \(1\le t\le3\). For three edges,
or two with exceptional \(x\), use the local tests of Section~\ref{sec:twelve}.

\paragraph{One or two nested graph edges.}

There remain \(t=1\), and \(t=2\) with pure \(x\). In the
first \(d\ge10\) and \(x\) is exceptional by the earlier exclusion
of a full pure star with \(s=2\) and \(U\ne\varnothing\). In the second \(d=k\ge9\). Thus \(k\ge9\) in both.
Every actual \(xab\)-leaf \(j\) has codegrees at most two with \(x\)
and at most \(s+2\le5\) with \(a\). If a tip, its exception must
therefore be \(xabj\) and its shared partner \(b\). Thus no such
leaf in the triple of \(U\) is a tip. At most one omitted point is
left. Give that point weight floor 12 at \(t=1\). At \(t=2\) the
graph covers the triple, so an omitted point in it cannot be pure.
The only possible common anchor pair from its outside edge and
graph edge uses \(a\), impossible by codegree. Give it floor 15.
The two nested checks in \texttt{verify13.py} exhaust all
three placements.

\paragraph{No outside triple and the exception uses the anchor.}

Write \(xij\) for the exceptional link at \(a\). Neither \(i\) nor \(j\)
can be pure, since \(x\) cannot be an anchor and \(a\) has only
partner \(b\). At \(t\ge3\) use the local tests of Section~\ref{sec:twelve}.
At \(t=2\) we have \(d\ge10,\ k\ge9\). As above every actual
\(xab\)-leaf has weight at least 15, rising to 16 if in \(i,j\)
since its extra occurrence misses \(b\).

If an omitted point \(y\) belongs to \(ij\) and is a tip, its
\(xij\) incidence is exceptional. Neither \(x\) nor \(a\) can
be its anchor by codegree. Thus its other endpoint is its shared
high anchor worth at least 18. If \(y\) is elsewhere allow weight
12, with one refinement. When the two graph edges form a path
with endpoint \(y\), and the middle point \(v\) belongs to \(i,j\),
a pure \(y\) needs \(b,v\) as anchors. Then \(v\) cannot be blocked
since it occurs in \(axij\) without \(b\). Thus either \(y\) has
weight at least 15 or \(v\) at least 18. The 189 two-graph
exception tests try adjacent and disjoint edges, every placement
of \(i,j\) on old vertices and two fresh positions, and the
omitted point on those vertices or a new one.

\paragraph{Every block through \(a\) contains \(b\).}

We have \(t\ge5\) and \(k\ge8\) when \(t=5\). The graph is not
a star. Use the graph allocations in Section~\ref{sec:twelve}.
A pure graph vertex with anchors \(a,b\) has graph degree at least
six, so the arm selections there all apply. If \(H\) is a star
centered at \(c\) plus one extra edge, use the extra-edge case of
the same proof. Four leaves of \(abc\) arise only when \(t=5\)
and \(c\) is omitted from \(xab\). Then at most one other point
is omitted. A pure leaf of \(abc\) needs anchors \(b,c\) by the
unique partner at \(a\) and its graph degree at most two, so it
too is omitted. Payment is at least 57. If \(b,c\) both have
weight 20, skip the virtual triple and use the four-arm test of
Section~\ref{sec:twelve}. Otherwise payment suffices. The
other subcases have at least five leaves.

\subsection*{Blocked anchors and their partners}

Under Rule 1 use \(V=bx\) and any three graph triples at \(a\)
as in Section~\ref{sec:twelve}. With two edges and exceptional
\(x\), the adjacent and disjoint cases there still apply.
If \(t=2\) and \(x\) pure then \(k=10\) and all graph endpoints
have weight at least 15 by the codegree argument of the nested case.
The same two graph types at these new weights pass.

If \(b\) has another partner \(z\) with tip \(y\), at most two graph
edges touch \(y\), one using \(z\) and one exception. If any misses
\(y\), use its graph triple at \(b\) and the virtual pairs \(ax,yz\)
as at order twelve. Otherwise \(t=2\) with \(y\) exceptional. Also \(xaby\)
is absent since it too would be an exception for \(y\). Thus
\(k=9,d=10\) and \(x\) exceptional. Each disjoint pair weighs at
least 31 and may receive mass ten.

With no second partner put \(r=|R|\), so \(r\ge16-d-t\).
For \(r\ge3\) use the three-triple calculation of
Section~\ref{sec:twelve}.
The same weight floors hold, 45 on each triple, 32 on a repeated
pair and 47 on a triple containing such a pair.

\begin{itemize}
\item At \(t=2\) or \(t=5,\ k\le7\), we have \(d+t\le13\).
\item At \(t=3,\ r\le2\) necessarily \(d=11,\ h=19\), contrary to the
  full-star exclusion.
\item At \(t=4,\ r\le2\) we have \(d\ge10,\ h\ge18\), again excluding
  a full star. Only \(k=9,\ d=10,\ h=19,\ r=2\) remains.
  Use the two-triple test of Section~\ref{sec:twelve}
  with one graph edge escaping each outside triple. Four graph
  edges guarantee both choices, allowing them to coincide.

\end{itemize}
Under Rules 2 and 3 apply the blocked-star argument of
Section~\ref{sec:twelve}.
The virtual \(abc\) has at least five leaves, or is already a paid
tip triple. A second partner at \(b\) suffices, as does a \(b\)-only
edge missing \(x,c\). If all \(b\)-only edges touch \(x,c\), Rule 3
gives no such edges by purity, a case excluded above. In Rule 2,
Lemma~\ref{lem:thirteen-double} applies if there is at most one.
Otherwise take two and use the masses $(22,18,7,13)/3$ from
Section~\ref{sec:twelve}. The same price bounds hold. This supports every center simultaneously and proves
Theorem~\ref{thm:thirteen}.

\paragraph{Local verification.}
The offline checker \texttt{verify13.py} regenerates the ordinary
links with the neighbor cap raised to twelve and verifies the
\(47\,458\) source inequalities. It replays the \(268\) local
certificates from Section~\ref{sec:twelve}, including the tests
reused here. The \(209\) additional local certificates give
\(11\,640\) inequalities, each checked on every admissible
subset of the selected support by clearing the common denominator
in \eqref{eq:eleven-masses}. The added tests comprise nine for
\(s=1\), two for a full pure tip and \(s=2\), six for nested
graph edges, two for a lowered anchor with a pure tip, \(189\)
for an exception with two graph edges, and one for two exceptional
tips with distinct partners at the same raised anchor.

\clearpage
\section{A local criterion on thirteen or more labels}\label{sec:all}

The preceding small cases suggest a test using only the numbers
of blocks met by small sets of labels. The following version is
independent of the cardinality of the family and the catalogue inputs.

\begin{theorem}[Computer-assisted]\label{thm:density}
Let $\G$ be a family of distinct four-sets on $n\ge13$ labels.
Suppose every set of $i$ labels meets at least $D_i$ blocks, where
\begin{equation}\label{eq:all-target}
     (D_1,D_2,D_3,D_4)=(7,n-2,n+3,2n-6).
\end{equation}
Then $\G$ is FC.
\end{theorem}

Suppose for a contradiction that a non-FC family on a label set $V$
satisfies these four bounds. We use the mixed criterion of
Section~\ref{sec:twelve}. We call the weight of a label its price.
For fixed link masses the test is \eqref{eq:eleven-masses}.
We may use a virtual triple when its leaves pay for it
by \eqref{eq:twelve-leaves}. Only the fixed tests of Lemma~\ref{lem:pay} are needed in this section. Here is why the ordinary-point argument
works on arbitrarily many labels.

\subsection*{Ordinary links without a bound on the support}

\begin{lemma}\label{lem:all-ordinary}
At any non-tip of degree at least seven there is a fixed unit
allocation on the actual link with every probability at most
\(1/3\). Consequently the fixed-distribution argument for ordinary
points in Section~\ref{sec:twelve} applies on arbitrarily many
labels under the same incidence and weight conditions.
\end{lemma}

\begin{proof}
In the proof of Lemma~\ref{lem:eleven-rigid}, the cycle distribution
and the distribution on the subdivided claw have the stated bound.
The only remaining positive test in that proof has at least six
triples on a fixed pair and one outsider missing the pair. At
least three of the star triples miss the outsider. Give each of
three such triples mass \(2/9\) and the outsider mass \(1/3\).
The core pair costs two, since the outsider misses it. Every other
pair occurs on mass at most \(1/3\). In \eqref{eq:eleven-triple}
the two sides are \(8/9\) and \(1\) on each selected arm, and
\(4/3\) and \(2\) on the outsider. This proves the first assertion.

The ordinary-point argument of Section~\ref{sec:twelve} for a
fixed distribution uses just the unit inequalities, the bound
\(4/11\) on a single mass, and the stated restrictions on low
neighbors and lowered anchors. Apply it to the whole link using
\(1/3<4/11\). The separate source-dependent tests on five triples
are unnecessary here.
\end{proof}

Use tips and partners as defined in Section~\ref{sec:twelve}.
The arms of a tip \(x\) have the form \(xabj\), where \(a,b\)
are its anchors. With \(d=d(x)\) the degree and \(k\) the
number of arms, \(6\le k\le n-3\) and \(d=k\) or \(k+1\).
The exception, if present, uses exactly one anchor.
Three blocks on the same triple through a tip force that
triple to be its tip triple, since two distinct triples are
together in at most one block. A tip exists by
Lemma~\ref{lem:eleven-rigid}, since otherwise the test at
unit weights would support every center.

For each ordered choice \(x,a,b\) put \(L=V\setminus\{x,a,b\}\).
On \(L\) form the graph \(J\) of pairs \(ij\) with \(abij\)
present, and let \(U,R\) be the triples on \(L\) extended by
\(a,b\), respectively. Write \(h\) for the number of blocks
in \(L\), \(t=|J|\), and \(s=t+|U|\), the number of blocks
through \(a\) avoiding \(x\). Thus
\begin{equation}\label{eq:all-count}
       d+s\ge D_2,\qquad d+s+|R|\ge D_3 .
\end{equation}
We first rule out $s=0,1$ by separate allocations. We then construct
simultaneous weights for $s\ge2$. Two stars using the same pair
of anchors require care because their second center may also be
an anchor elsewhere.

\subsection*{An anchor confined to its tip}

\begin{lemma}\label{lem:all-zero}
For a tip $x$ with anchors $a,b$, some block through $a$
avoids $x$. Thus $s>0$.
\end{lemma}
\begin{proof}
Suppose $s=0$. By the pair bound all $d(x)=n-2$ possible
incidences are needed. Thus all $k=n-3$ arms $xabj$ are present,
as well as one exception, either $xauv$ or $xbuv$ with $u,v\in L$.

Call the blocks avoiding $x,a$ old. Write $H$ for those contained
in $L$, and $\mathcal R$ for the triples in $L$ that occur with $b$.
Every point of $L\cup\{b\}$ has at least $D_3-d(x)=5$ old
incidences by the three-label bound. In particular $r=|\mathcal R|\ge5$.
Use the support criterion of Section~\ref{sec:twelve}.
Make $xab$ virtual, and in one case also $bcd$. In the first
assignment the full star has more than enough leaves. In the
second, both triples used have at least five leaves of weight
at least 85, covering both $85+107+148$ and $148+126+126$.
All masses below sum to the weight at the center.

\paragraph{Exception \(xauv\).}
Give \(b\) weight 64 and every other point weight 48.
At \(x\) use \(ab,auv\) with masses \(32,16\), and at
\(a\) interchange \(x,a\). At \(b\) give \(ax\) mass 32
and each of three distinct members of \(\mathcal R\) mass
\(32/3\). The two supports are disjoint. The pair costs 96
and each of its singletons costs 32. On the three triples,
singletons cost at most 32, pairs at most 96, and a selected
triple at most \(13\cdot32/3<144\). Any other admissible set
of size at least three costs at most 96.

\paragraph{Exception \(xbuv\).}
Set
\[
 (w_a,w_x,w_b)=(85,107,148),\qquad w_i=112\quad(i\in L),
\]
with two possible increases below. At \(a\) give \(xb\)
mass 85. At \(x\) use \(ab,buv\) with masses \(63,44\).
At \(b\) put 64 on \(ax\), costing 192 on the pair.
We supply the remaining 84 on a disjoint support.

If $\mathcal R$ has no common pair, choose four members with
no common pair. Start with one triple, add a witness excluding
each nonuniversal point in it, and fill to four. Give each mass 21.
A singleton costs at most 84. A pair costs at most
$21(3\cdot3+1)=210\le224$, since at most three triples contain it.
A selected triple costs at most $21(7+3\cdot3)=336$.
All other admissible sets of size at least three cost at most 252.

If every member of $\mathcal R$ contains $cd$, then $r\le n-5$.
Applying the four-label bound to $x,a,b,c$ shows that $c$ has at least
$D_4-d(x)-r\ge (2n-6)-(n-2)-(n-5)=1$ incidence in $H$.
The same applies to $d$.
Raise both weights to 126. The triple \(bcd\) has at least
\(r\) leaves, so use it virtually. At \(b\) give \(cd\)
mass 84. At \(c\) use \(bd,xab,T\) with masses \(72,36,18\),
where \(T\) is any link triple from \(H\). The only two types
are determined by whether \(d\in T\). Interchange \(c,d\)
at the other point.

\paragraph{All remaining points of \(L\).}
At each such point use its arm link \(xab\) and any three
old link triples. Their supports can overlap only at \(b\).
For a test other than \(xab\), the arm trace is a proper subset
of \(xab\) by admissibility. Reserve the arm mass at \(b\)
for this part, leaving the balance at \(b\) for the old links.

For exception \(xauv\) take mass 16 on \(xab\) and \(32/3\)
on each old triple. The arm costs at most 16 on singletons
and 48 on pairs, fitting the weights \(48,48,16\).
The other tests use the three-triple calculation above at
neighbor weights at least 48. At \(xab\) itself the total
cost is at most \(7\cdot16+32=144\) against 160.

For exception \(xbuv\) take mass 38 on \(xab\) and \(74/3\)
on each old triple. The arm costs at most 38 on singletons
and 114 on pairs, fitting \(107,85,38\). On the other support
the remaining weight at \(b\) is 110 and all other weights
are at least 112. Singletons cost at most 74, pairs at most
\(222=110+112\), selected triples at most \(13\cdot74/3<334\),
and other admissible sets of size at least three at most 222.
At \(xab\) itself the total cost is at most \(7\cdot38+74=340\),
exactly its weight.

The six small checks at \(x\) in the first case and at
\(a,x,b,c\) in the second, including both positions of \(T\),
are reproduced by \verb|python -B check.py| in the accompanying
\texttt{zero} directory. It checks \eqref{eq:eleven-masses}
on all 164 admissible subsets of the indicated supports with
integer arithmetic. These assignments support every point
simultaneously, contradicting non-FC.
\end{proof}

\subsection*{An anchor with one further block}

\begin{lemma}\label{lem:all-one}
If $x$ is a tip with anchors $a,b$, then at least two blocks
through $a$ avoid $x$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:all-zero} it remains to exclude \(s=1\).
Call the sole block through \(a\) avoiding \(x\) the block \(A\).
Write \(d=d(x)\) and let \(k\) count the arms \(xabj\).
On \(L=V\setminus\{x,a,b\}\) let \(R\) consist of the triples
occurring with \(b\), and write \(r=|R|\).
By the two- and three-point deletion bounds,
\[
 n-3\le d\le n-2,\qquad k\ge n-4,\qquad
 d+1+r\ge D_3\ge n+3.
\]
Thus \(r\ge4\), and \(r\ge5\) if \(k=n-4\), since then
\(d=n-3\). In that case let \(y\) denote the unique point
of \(L\) missing its arm.

Call \(j\in L\) covered if \(xabj\) is present. Each point
of \(L\) occurs at most twice with \(x\) and at most three
times with \(a\). Neither can be an anchor of a tip in \(L\),
as every tip has at least six arms. In particular, for any
covered tip \(j\) the block \(xabj\) must be its exception.
Its anchors are \(b,p\) for some \(p\in L\).

Use the support criterion of Section~\ref{sec:twelve}, making
\(xab\) and the corresponding triples of all tips in \(L\)
virtual. In all assignments below every weight lies between
12 and 23. Thus six leaves pay each virtual triple by
\(6\cdot12>3\cdot23\). We give mass ratios in the order of the
listed link members, normalizing to the center weight. The
short local tests are checked at the end of the proof.

\paragraph{Pure \(x\).}
Here the star is full. If \(b\in A\), then \(a\) is a tip
with anchors \(x,b\) and exception \(A\). Every block through
\(x\) contains \(a\), contradicting Lemma~\ref{lem:all-zero}.
Otherwise use
\[
 (w_x,w_a,w_b)=(13,18,21),\qquad w_j=16\quad(j\in L).
\]
At \(x\) use \(ab\) alone, costing 39 on the pair.
At \(a\) take \(bx,A\setminus\{a\}\) in ratio \(5:3\).
At a tip in \(L\) take \(bp,xab\) in ratio \(5:3\).
At \(b\) put mass \(31/3\) on \(ax\) and \(32/9\) on
each of three distinct triples of \(R\). The pair costs
31, and the disjoint three-triple support costs at most
\(32/3,32,416/9\) on singletons, pairs and selected triples.
All other admissible tests on that support cost at most 32.
At the remaining points the only possible low neighbor is
\(x\), occurring once with \(a,b\). Use the ordinary-point
test of Lemma~\ref{lem:all-ordinary} with lower bounds
\(12,18,20\) on \(x,a,b\) and 16 elsewhere.

\paragraph{Exceptional \(x\).}
Write \(E\) for its exception. Give \(x\) weight 16 and
\(a\) weight 17 if \(a\in E\), otherwise 16. The table specifies
the remaining weights, with default 16. Named anchors \(z,t\)
of the omitted tip lie in \(L\) and are covered.
\[
\begin{array}{l|rrrr}
 \text{Omitted point }y & b&y&z&t\\\hline
 \text{No omission or not a tip}&20&16&16&16\\
 \text{Exceptional, anchors }b,z\text{ sharing }b&20&16&16&16\\
 \text{Exceptional, anchors }b,z\text{ sharing }z&21&16&17&16\\
 \text{Pure, anchors }b,z&23&12&16&16\\
 \text{Exceptional, anchors }z,t&20&15&18&18\\
 \text{Pure, anchors }z,t&20&12&18&18
\end{array}
\]
Here the shared anchor is the one occurring in the exception
of \(y\).

\paragraph{Support at \(x,a\).}
In a block containing two of \(x,a,b\) and two points of \(L\),
the latter pair has weights at least \(16,16\), with two possible
exceptions up to order.
\begin{itemize}
\item If \(y\) has anchors \(z,t\), such a block through \(y\)
must be its exception, giving bounds \(15,18\).
\item If \(y\) is pure with anchors \(b,z\), such a block
through \(y\) must contain \(b,z\), giving bounds \(12,16\)
with \(w_b=23\).
\end{itemize}
At \(x\) take \(ab,E\setminus\{x\}\). For \(a\in E\) the
second exception to the bounds is impossible and the ratio is
\(21:11\). For \(b\in E\) use \(5:3\) at either of the bounds
\(16,16\) or \(15,18\), and \(2:1\) at \(12,16\).

If \(a\notin E\), take \(bx,A\setminus\{a\}\) at \(a\).
When \(b\in A\) use the same ratios as for \(b\in E\) at \(x\),
according to the bounds for the two points of \(A\) in \(L\).
Otherwise take \(2:1\), using lower bounds \(12,16,16\) on
the triple disjoint from \(bx\).

If \(E=axuv\), use \(bx,xuv,A\setminus\{a\}\) at \(a\)
in ratio \(5:2:2\). For the lower bounds \(16,16\) at \(u,v\),
allow one further position of weight 12 and three fresh positions
of weight 16. The last triple uses any three of these four
positions and \(b,u,v\). For bounds \(15,18\) at \(u,v\),
it uses any three of \(b,u,v\) and three fresh positions of
weight 16. These \(\binom73+\binom63=55\) tests cover every
overlap and use \(w_b\ge20\).

\paragraph{Support at \(b\).}
For \(w_b=20\) give \(ax\) mass 10 and three triples of \(R\)
mass \(10/3\) each. Choose them missing \(y\) if \(w_y<16\).
In that case \(y\) has anchors \(z,t\) in \(L\). At most one
arm of \(y\) and at most one exception use \(b\), while \(r\ge5\).
The pair costs 30, and the three-triple bounds used for pure
\(x\) apply with smaller masses.

For \(w_b=21\) use \(ax,yz\) with masses \(32/3,31/3\).
The disjoint pairs cost 32 and 31 respectively, and the
singleton costs are at most \(32/3\).

For \(w_b=23\) the omitted \(y\) is pure with anchors \(b,z\).
All blocks inside \(L\) miss \(y\), so the four-point bound gives
\[
 r\ge D_4-(d+1)=(2n-6)-(n-2)=n-4.
\]
At most \(n-5\) members of \(R\) use \(y\), since each must
then contain \(yz\). Take \(T\in R\) missing \(y\) and use
\(ax,yz,T\) in ratio \(6:4:3\), testing both possibilities
for \(z\in T\).

\paragraph{Support at an omitted tip and its other anchors.}
For pure \(y\), use its virtual pair alone. It weighs at least
36, with each neighbor of weight at least 12. For exceptional
\(y\), use its virtual pair and the exception with \(y\) removed.
The ratio is \(5:3\) when the shared anchor is \(b\), by
the earlier test with \(b\) of weight 20. In the other two
exceptional cases use \(2:1\), with anchor weights \(17,21\)
or \(18,18\), shared anchor first.

Suppose the anchors are \(b,z\). If \(y\) shares \(b\) with
its exception, leave \(z\) to the covered-point rules below.
For an exception \(yzuv\) through \(z\), use \(by,xab,yuv\)
at \(z\) in ratio \(4:2:1\). The four checks distinguish
\(uv\cap ax\). For pure \(y\) use \(by,xab\) at \(z\) in
ratio \(19:13\).

For anchors \(z,t\) in \(L\), support \(z\) as follows and
interchange \(z,t\) to support \(t\).
If \(y\) is exceptional take \(yt,xab\) in ratio \(3:2\).
If \(y\) is pure, \(yztx\) is impossible because every block
through \(x\) meets \(ab\). Hence \(d(y)\le n-4\) and at
least two blocks through \(z\) miss \(y\) by the pair bound.
One is \(xabz\). From another take the link triple \(T\)
and use \(yt,xab,T\) in ratio \(3:2:1\). Test any triple
on \(a,b,x,t\) and three fresh positions except \(xab\)
itself, giving \(\binom73-1=34\) possibilities.

\paragraph{Remaining points.}
At a remaining covered tip \(j\) take \(bp,xab\) in ratio
\(5:3\). Indeed \(w_p\ge16\). Otherwise \(p=y\) would be
a low tip occurring with \(bj\) at least six times, forcing
its anchors to be \(b,j\). In the only low case with these
anchors, \(j=z\) has already been supported. Thus the test
with shared anchor \(b\) of weight 20 applies.

All remaining points are non-tips of weight 16. The only possible
low neighbor is \(y\). If pure it occurs at most once with both
anchors, using lower bounds \(12,16,20\) or \(12,18,18\).
If exceptional of weight 15 it occurs at most twice and both
anchors have weight 18. Any repeated pair involving it therefore
weighs at least 33 and each triple at least 48. In both cases
the anchors of a low \(y\) were treated separately. With lower
bounds 16 elsewhere these are the ordinary-point tests of
Lemma~\ref{lem:all-ordinary}.

\paragraph{Replay.}
Run \verb|python -B check.py| in the accompanying \texttt{one}
directory. For each ordered sublink \((A_i)\) at center \(v\)
with ratio vector \((q_i)\) the check is
\[
 w_v\sum_i q_i(2^{|S\cap A_i|}-1)
 \le \Bigl(\sum_i q_i\Bigr) w(S)
\]
for every subset \(S\) of the support properly containing no
\(A_i\). These are the integer tests of \eqref{eq:eleven-masses}.
All 107 local assignments pass all \(4359\) admissible tests.
Together with the bounds above they support every point
simultaneously, contradicting non-FC.
\end{proof}

\subsection*{Two stars with a common pair}
\begin{lemma}\label{lem:small-hubs}
Let \(n\ge13\), with distinguished points \(a,b,x,c\) and remaining
points \(W\). Start with \(abxc\) and the two arms \(abxi,abci\)
for each \(i\in W\), omitting \(\ell\) of these sets. Allow \(r=0,1\)
further sets, the one such set \(B\), when present, containing
\(b\), avoiding \(a\), and meeting \(\{x,c\}\). Add a family \(H\)
on \(W\cup\{c\}\). Suppose the resulting four-uniform family has
minimum degree at least seven and at least \(2n-6\) sets meeting
the four distinguished points. If it is non-FC then
\(d_H(c)\ge4-r\).
\end{lemma}

\begin{proof}
Put \(d=d_H(c)\). We have \(d\ge1+\ell-r\).
Suppose \(d\le3-r\), so \(\ell\le2\).
At most one point of \(W\) has neither arm. Call it uncovered.
Use the virtual triples \(abx,abc\), each with at least
\(n-4-\ell\ge7\) leaves in \(W\) priced at least 3, paying the triple
prices of at most 16 below. When mass \(M\) is divided uniformly
among \(k\) actual links the bounds on a singleton, a pair in
\(j\) links and a full link are
\(M,(1+2j/k)M,(3+4/k)M\), respectively. All other admissible
tests cost at most \(3M\).

First take \(r=0\). Price \(a,b,x,c\) at \(3,3,2,4\).
At each anchor give the virtual triples masses \(1,2\) in order.
At \(x,c\) give the respective virtual triple mass 2.
This leaves demand 2 at \(c\). A covered point of \(W\) can
use one arm of mass 1, reserving 1 at \(c\) if that arm uses
\(c\), or both of mass \(3/4\) each, reserving \(3/2\) at \(c\).
We subtract the reservation before the test on \(H\).
All splits among the selected \(H\)-links below are uniform.

For \(d=1\), all arms are present. Price \(W\) at \(14/3\).
The sole \(H\)-link at \(c\) costs 14 on its triple. At each
point in \(W\) use masses \(13/20,23/20\) on the \(x,c\) arms.
The triple costs are 8 and 10. Put the remaining \(43/15\)
on three links of \(H-c\), available by degree seven, on disjoint
support from the arms. Their pair and triple bounds are
\(43/5,559/45\).

For \(d=2\), price the at most one point with a single arm at
3 and all other points of \(W\) at \(7/2\). Use both \(H\)-links
at \(c\) for the remaining 2, with triple bound 10. Each point of
\(W\) uses its one or two arms as above and four \(H\)-links for
the remaining 2. The triple bound is 8. The only pair with
residual price below 6 consists of \(c\) and the single-arm point.
It occurs at most twice, so costs at most 4.

For \(d=3\) with every point covered, price \(W\) at 3, use
one arm per point and use three \(H\)-links for the remaining 2
at each point, including \(c\). The pair and triple bounds
are \(6,26/3\). If \(y\) is uncovered, give it weight \(12/5\)
and all others in \(W\) weight \(18/5\). Again use three \(H\)-links
at \(c\), since every pair has weight at least 6 and every
triple at least \(48/5\). At \(y\) use three \(H\)-links with
pair and triple bounds \(36/5,52/5\) and neighbors of weight
at least \(18/5\). Every other point in \(W\) has both arms
and uses them at masses \(13/20,23/20\) as for \(d=1\).
At least two of its five or more \(H\)-links avoid \(c\).
Give two such links mass \(9/10\) each. Their pair and triple
bounds are \(27/5,9\).

Now take \(r=1\). Price \(W\) at 3 except for an uncovered
point of price 2 if present. For \(d>0\) take any \(D\in H\)
containing \(c\). For \(d=0\), omit \(D\) and swap \(x,c\) if
necessary so that \(x\in B\), possible since \(H\) avoids both
and all arms are present. The table gives masses at each
distinguished point on \(abx,abc,B,D\) in order, omitting
nonincidences. Divide each row by the indicated denominator
\(m\). Prices are the sums of the masses.
\[
\begin{array}{ccr|cccc}
d&B\cap\{b,x,c\}&m&a&b&x&c\\ \hline
>0&bx &4 &(8,9)&(6,9,4)&(10,4)&(12,4)\\
>0&bc &16&(26,36)&(26,28,16)&44&(41,9,14)\\
>0&bxc&3 &(7,8)&(6,7,3)&(9,4)&(9,3,3)\\
0&bx &16&(30,24)&(21,24,18)&(33,18)&39\\
0&bxc&29&(51,51)&(42,42,27)&(60,33)&(60,33)
\end{array}
\]
The prices dominate \(3,3,2,4\) when \(d>0\), and \(3,3,2,2\)
otherwise. When every point is covered and \(d>0\), use one arm
and three \(H\)-links for the remaining 2 at each point in \(W\).
In all other cases each covered point has both arms, so use them
at \(3/4\) each, then four \(H\)-links for \(3/2\), available by
degree seven. The pair bound \(9/2\) fits even with an uncovered
point and the reservation at \(c\). When \(d=0\) no \(H\)-link
involves \(c\). The uncovered point, if present, uses three
\(H\)-links for its 2.

The companion \texttt{HubCases.py} checks the finite local tests
on arms and on the table, covering all overlaps of \(B,D\) outside
the distinguished points and all positions of the lower price.
It verifies 139 allocations and \(2\,474\) nonempty admissible
inequalities. This gives the required FC certificates.
\end{proof}

\begin{lemma}\label{lem:all-double}
Let a non-FC four-uniform family on \(n\ge13\) labels meet the
lower bounds \(7,n-2,n+3,2n-6\) on the numbers of blocks meeting
any one, two, three or four labels, respectively. Suppose no tip
is an anchor. Mark every pair \(a,b\) in the situation of
Lemma~\ref{lem:small-hubs}, retaining the corresponding \(x,c,H,r\).
Give pure and exceptional tips initial weights 12 and 15, respectively,
and all other points weights in \(\{16,18,20\}\). Assume each marked
pair has weights \(18,18\), each pair of partners totals at least 36,
and the shared anchor of each exceptional block has weight at least 18.

Weights can be increased, all remaining at most 24, so that every
marked anchor and every point whose weight increases has a valid
local allocation. All virtual triples used in these allocations
have sufficient leaf payments at the final weights.
\end{lemma}

\begin{proof}
In a marking \(a,b,x,c\) at least \(n+3-r\) blocks extend
\(abx\) or \(abc\), by the bound on blocks meeting \(a,b,x\).
Each of these triples has at least \(n+3-r-(n-4)\ge6\) leaves.
Any other triple meeting \(abx\) occurs at most once on each star,
and possibly on the extra block \(B\). Thus \(x\) is a tip with
anchors \(a,b\), and neither anchor can have another partner.
Also \(c\) cannot be a tip, since its defining triple would have
to be \(abc\), whereas \(d_H(c)\ge4-r\) by
Lemma~\ref{lem:small-hubs}. The marking at \(x\) is determined
up to exchange of \(a,b\) when \(r=0\), and different markings
have disjoint triples \(abx\). Their second hubs may coincide.

Each allocation below gives an offer at a point. Keep the largest
of its initial weight and all offers, using a maximizing allocation
when needed. In particular an offer equal to a marked anchor's initial
weight supplies support there. The right sides of all local tests
can only increase. We use \(abx,abc\) virtually, as well as defining
triples of tips as needed. Each has at least six leaves of weight
at least 12, covering the maximum triple weight 72.

For \(r=1\), offer \(18,20,20\) at \(a,b,c\) respectively.
At \(a\) give \(bx,bc\) masses \(7,11\).
At \(b\) give \(ax,ac,B-b\) masses \(13/2,9,9/2\),
independently of which hubs belong to \(B\).
At \(x\) the initial weight is 15 if \(x\in B\), and 12 otherwise.
At \(c\) give \(ab\) mass 12 and three \(H\)-links mass \(8/3\)
each. Their support is disjoint from \(ab\). The respective
bounds on singleton, pair and triple costs on these links
are \(8,24,104/3\), paid even at weights 12.

For \(r=0\), offer \(18,18,24\) at \(a,b,c\), respectively.
At each anchor give the virtual triples \(abx,abc\) masses
\(6,12\), respectively. At \(c\) give \(ab\) mass 12.
It remains to support 12 at \(c\) within \(H\).

Suppose first \(c\) anchors a tip \(y\) with other anchor \(z\).
If some \(H\)-link at \(c\) misses at least one of \(y,z\),
use mass 8 on \(yz\) and 4 on this link, valid for \(y,z\) of
weights at least \(12,16\). Otherwise all \(H\)-blocks through
\(c\) contain \(cyz\). Offer 15 to \(y\) and 21 to \(z\).
At \(c\) take mass 12 on \(yz\), at \(y\) mass 15 on \(cz\),
and at \(z\) mass 13 on \(cy\) and 4 on each of two actual links
missing \(c,y\). Indeed at most \(n-6\) blocks contain \(cyz\)
since the leaves avoid \(a,b,x\). At most one further block
contains \(y\), and only \(abcz\) can contain \(c,z\) but omit
\(y\). Thus the bound \(n-2\) for the pair \(y,z\) supplies
both required links. Each has weight at least 40. If it contains
a pure tip it also contains at least one of its anchors. Otherwise
each point costs at least 15. This pays the singleton, pair and
triple bounds \(8,24,40\).

Now suppose \(c\) is not an anchor. Each \(H\)-link at \(c\)
has weight at least 48. A pure tip needs both anchors in it.
An exceptional tip appears with both anchors or with its shared
high anchor. Two tips in a link must both use their exceptions
with the same high anchor, and three are impossible.
A tip occurs in at most two such links.

Choose four \(H\)-links at \(c\) and give each mass 3.
A singleton costs at most 12, a full link at most 48, and any
other test at most 36. A pair in \(j\) links costs at most
\(12+6j\). A pair containing a tip has \(j\le2\).
Thus only a pair shared by all four links could fail.
If the whole link has intersection of size at most one, choose
four with the same intersection by taking one triple and a
witness excluding each nonuniversal point in it, padding to
four if necessary.

Otherwise every \(H\)-link at \(c\) contains a common pair \(y,z\).
Neither point is a tip. Process all such pairs after the previous
offers. If the price sum is at least 36, the four-link test already
works. Otherwise \(y,z\) have weights in \(\{16,18\}\).
Offer 18 at both and use \(cyz\) virtually. This brings
\(w_y+w_z\) to 36, so the four links of mass three at \(c\) pass. No leaf can be a pure
tip, since then \(y,z\) would be its anchors and would already total
at least 36. Thus four leaves of weight at least 15 pay the final
triple weight 60, since this last stage raises points only to 18.

At \(y\), if a link avoids \(c,z\), use it with mass 4 and \(cz\)
with mass 14. Otherwise at least two links meet just one of
\(c,z\), since \(y\) is not a tip. Give these links mass 3 each
and \(cz\) mass 12. The same argument works at \(z\).
The local checks here use weights \(24,18\) on \(c\) and the other
point of the pair, and 12 elsewhere. The companion
\texttt{MonotoneStars.py} verifies the finite tests, including
all overlaps in the two-link choice, with 31 allocations and
475 nonempty admissible inequalities.
\end{proof}

\subsection*{Simultaneous support at the remaining centers}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:density}]
Retain the notation of
\eqref{eq:all-count}. We construct one assignment of weights
supporting every point by the mixed criterion of
Section~\ref{sec:twelve}. The argument must check both the local
costs and the leaf payments at the \emph{final} weights. In
particular, increasing a neighbor weight may help a link test
while increasing the amount due on a virtual triple.

Each tip \(x\) has \(6\le k\le n-3\) arms \(xabj\), with degree
\(d=k\) or \(k+1\). At either anchor \(a\) the residual degree
\(s=t+|U|\) is at least two by Lemmas~\ref{lem:all-zero}
and~\ref{lem:all-one}. Hence no tip is an anchor. Otherwise
at least five of these arms use the tip triple of \(a\),
which must itself be \(xab\), giving \(s\le1\).
As before, three blocks on a triple through a tip force that
triple to be its tip triple.

\paragraph{Two direct exclusions.}
The first preliminary exclusion of Section~\ref{sec:twelve}
applies when
\[
 k=n-3,\qquad t\ge3,\qquad d+s+|R|\le D_4-3 .
\]
Indeed each label $j\in L$ has at least $D_4-d-s-|R|\ge3$
incidences inside $L$, by applying the bound to $x,a,b,j$. The allocation with
weights \(42,42,28\) on \(a,b,x\), and \(48\) or \(56\)
elsewhere, requires only the full star, a matching of size
two, triangle or three-arm star in \(J\), and those three
incidences per point. All receipts are still paid.

The second preliminary exclusion applies if every block meeting
\(ab\) contains both points, and all pair blocks except one use
one of two pure tips \(x,c\) with anchors \(a,b\). There are at
most \(2n-6=D_4\) pair blocks. These are precisely the blocks meeting $a,b,x,c$, so there are at least $D_4$ of them.
Thus equality holds, both stars are full and every other point
has at least four internal incidences by minimum degree. This
more than supplies the two internal incidences used there.

\paragraph{Marked pairs and initial weights.}
Mark the anchor pairs in the two-star situation of
Lemma~\ref{lem:all-double}. Explicitly, for some associated tip
\(x\) and ordering \(a,b\), every block through \(a\) uses
\(xab\) or \(cab\), at most one further block through \(b\)
occurs and it meets \(x\) or \(c\). All remaining blocks lie
on \(L\), by the tip property. If \(q\) blocks contain the
pair then \(q\ge D_3-1\ge n+2\), so each triple has at least
\(q-(n-4)\ge6\) leaves. Neither anchor has a different partner,
since at most one block through either omits the other. Thus
distinct marked pairs are disjoint and share no anchor with
an unmarked pair of partners.

Give tips their usual weights \(12,15\) for pure and exceptional
respectively, anchors initially \(18\), and all other points
\(16\). Leave marked pairs at \(18,18\) for now. For unmarked
pairs only, block \(a\) if every block through \(a\) contains
\(b\) and some choice \(x,a,b\) satisfies one of the following.
\begin{enumerate}
\item \(t\le4\), or \(t=5\) and \(k\le n-6\).
\item \(J\) is a star with center \(c\).
\item \(J\) is such a star plus one edge and \(x,c\) are pure
tips with anchors \(a,b\).
\end{enumerate}
Lower every blocked anchor to \(16\) and raise its partner
to \(20\). Choose one cause of blocking, giving the first rule
priority. The blocked anchor has a unique partner since each tip
has at least six arms. Two partners cannot both be blocked. For
then every block touching either contains both, so Rule 1 gives
at most
\[
  \max\{(n-3)+4,(n-6)+5\}<D_3
\]
blocks meeting $x,a,b$, a contradiction. Rule 2 gives a marked pair and
Rule 3 the second direct exclusion.

We also raise \(b\) to \(20\), \emph{leaving \(a\) at \(18\)},
in the following two cases on unmarked pairs.
\begin{itemize}
\item \(U=\{P\}\), every graph edge lies in \(P\), and
either \(t=1\), or \(t=2\) with \(x\) pure.
\item \(U\) is empty, \(t=2\), and the exception at \(x\)
uses \(a\).
\end{itemize}
In both cases \(s\le3,\ d+s\le n\), so
\(|R|\ge D_3-d-s\ge3\). Since the codegree of \(a\) with
each \(y\in L\) is at most \(s+2\le5\), its only associated
tip is \(x\). It cannot be blocked since a block at \(a\)
misses \(b\). It cannot be raised from the other side either,
since \(b\) has outside triples and residual degree
\(t+|R|>3\) off \(x\). Nor can \(b\) be blocked, as it has
partner \(a\) and blocks missing \(a\). If several rules call
for the same increase at \(b\), any one suffices to justify it.

\paragraph{Passing to final weights.}
The initial assignment just made has every pair of partners
totaling at least \(36\), every shared anchor of an exception
at least \(18\), and every lowered anchor accompanied in each
of its blocks by its raised partner. Apply
Lemma~\ref{lem:all-double} to the marked pairs, retaining the
largest offer at each point. It supplies support at the marked
anchors and at every point whose weight increases in this step.
All final weights are between their initial values and \(24\).

We now need support only at unchanged points outside the marked
anchor pairs. All calculations there can use the initial
neighbor weights as lower bounds. Every tip triple is paid at
final weights by six leaves of weight at least \(12\) each.
Thus Section~\ref{sec:twelve} and Lemma~\ref{lem:all-ordinary}
supply support at all remaining tips and ordinary points.
The only additional virtual triples we shall request are
explicitly tested for payment at final weights. We use \(w\)
for those weights.

\paragraph{Anchors at eighteen.}
For two partners use two disjoint virtual pairs. For just one
partner \(b\), take an associated tip \(x\), with virtual
link \(V_x=bx\) at \(a\). A link triple avoiding \(b\) has weight
at least \(45\) since a pure tip needs both anchors within it.
Moreover, when \(s\le3\), a triple \(P\in U\) weighs at least
\(48\). No point of \(P\) can have \(a\) as anchor by the
codegree bound above. Thus a tip in a regular occurrence
brings both anchors. If only exceptional occurrences of tips
are present, each brings a shared high anchor within \(P\),
so the three weights are at least \(15,15,18\). With no tips
all three weigh at least \(16\).

For two or more members of \(U\), or one with a graph edge not
contained in it, use the tests in Section~\ref{sec:twelve}.
For \(U=\{P\}\) containing all \(t\) graph edges, \(1\le t\le3\).
Three, or two with exceptional \(x\), already pass there.
Otherwise the first additional raise gives \(w_b\ge20\).
Use masses \(10,6,2\) on \(V_x,P\) and one graph triple.
The local replay checks every initial price vector for \(P\)
of total at least \(48\).

For \(U\) empty with the \(x\)-exception using \(a\), write
\(xuv\) for its link. Both \(u,v\) weigh at least \(15\),
since a pure tip would require another partner of \(a\).
At \(t\ge3\) use the same five three-edge types as before.
At \(t=2\) the second additional raise gives \(w_b\ge20\).
On \(V_x,xuv\) and the graph triples take masses \(8.5,3.5,3,3\).
The replay checks the adjacent and disjoint cases with every
placement of \(u,v\), including up to two new positions.

Otherwise every block at \(a\) contains \(b\), so \(t\ge5\),
with \(k\ge n-5\) if \(t=5\). The graph is not a star. The
graph allocations of Section~\ref{sec:twelve} work unchanged
unless \(J\) is a star plus one edge. Indeed a pure graph
vertex with anchors \(a,b\) now has graph degree at least six,
sufficient for the arm selections there.

\paragraph{A star plus one edge at weight eighteen.}
Let \(c\) be the center. Every pure off-center endpoint must
have anchors \(b\) and its neighbor on the edge under
consideration. Indeed its graph degree is at most two, and
\(a\) has no other partner. In particular the extra edge has
endpoint weights totaling at least \(28\).

If \(c\) is a tip, its anchors are \(a,b\), so \(abc\) is
already paid. Use the extra-edge test of
Section~\ref{sec:twelve}, since \(x,c\) are not both pure
by Rule 3 and the extra edge has at most one pure endpoint.
If \(c\) is not a tip, avoid \(abc\) altogether. Select four
arms at \(c\) in the graph. Mark two of them, including
any whose leaf lies on the extra edge. Give \(V_x\) mass six,
the two marked graph triples one each, the other two three
each, and the extra graph triple four. For these graph masses
\(r_{ij}\) the incident mass \(p_i\) is eight at \(c\)
and at most five elsewhere. Each selected edge satisfies
\(p_i+p_j+r_{ij}\le14\), and its endpoints weigh at least
\(28\) in total, since \(w_c\ge16\). These are sufficient
by the graph calculation at twelve labels.

\paragraph{Small blocked graphs and additional raises.}
Under Rule 1 use \(V_x\) and any three graph triples at a lowered
\(a\) as before. For two graph edges use masses \(8,4,4\).
Each edge has endpoint weights totaling at least \(28\).
Indeed a pure endpoint would require \(b\) and the other
endpoint as anchors by its graph degree and the unique partner
at \(a\). The other endpoint then weighs at least \(16\).
Both graph types pass.

We next justify weight \(20\) at \(b\) under Rule 1 or one
of the additional raises. Suppose \(b\) has another partner
\(z\) with tip \(y\). At most two graph edges meet \(y\),
one to \(z\) and a possible exception. If an edge misses \(y\),
use its triple at \(b\) with the pairs \(ax,yz\) as at twelve.
Otherwise \(t=1\) or \(2\). With \(t=1\) the edge lies inside
\(P\) for the first additional raise. Then \(y\) occurs in
\(aP\) without \(b\), so is exceptional. The pairs \(ax,yz\)
weigh at least \(30\) each, since \(a\) was left at \(18\).
Give them mass ten each. With \(t=2\) one edge is \(yz\) and
the other, \(yu\), gives an exception. At \(b\) take
\(ax,yz,ayu\) with masses \(9,10,1\), respectively. This
passes at weights \(16,12,15,16,12\) on \(a,x,y,z,u\).

With only partner \(a\), each triple of \(R\) weighs at least
\(45\), a repeated pair at least \(32\) and a triple containing
one at least \(47\), exactly as at twelve. Indeed a pure tip
can occur only once, and a repeated low needs its shared high
anchor. For \(|R|\ge3\) use mass \(28/3\) on \(ax\) and
\(32/9\) on each of three triples. This settles both additional
raises. Under Rule 1, \(t=2\) or \(t=5,\ k\le n-6\) gives
\(d+t\le n\), so again \(|R|\ge3\).

For \(3\le t\le4,\ |R|\le2\), \eqref{eq:all-count} gives
\[
 d\ge D_3-t-2\ge n+1-t,\qquad
 D_4-d-t-|R|\ge (2n-6)-(n-2)-4-2=n-10 .
\]
Since \(n\ge13\), the first direct exclusion applies to any
full star. This disposes of \(t=3\). With \(t=4\) a nonfull
star forces \(d=n-3,\ k=n-4,\ |R|=2\). Use the two-triple
test of Section~\ref{sec:twelve} for exceptional \(x\).
Four graph edges guarantee one escaping each outside triple,
allowing the choices to coincide.

\paragraph{The remaining blocked stars.}
For Rule 3 the triple \(abc\) is a paid tip triple.
For Rule 2 there are at least five arms at \(c\) in \(J\).
Six leaves of \(abc\) suffice even at final weights.
If there are only five, then \(t=5,\ k\ge n-5\), and
\(c\) is omitted from the \(xab\) leaves. A pure graph
leaf must have anchors \(b,c\) by graph degree one and
the unique partner at \(a\). Thus it too is omitted.
At most one such leaf is possible, so these five leaves
pay at least \(12+4\cdot15=72\). This verifies the receipt
without any further change of weights.

At \(a\) give \(bx,bc\) mass eight each. At \(b\) use
\(ax,ac\). If \(b\) has another partner \(z\) with tip \(y\),
add \(yz\) as in Section~\ref{sec:twelve}. This pair either
misses \(a,x,c\) or has \(z=c\), when \(w_c\ge16\).
Otherwise each link triple at \(b\) missing \(a\) weighs at
least \(45\). If one avoids \(x,c\), give it mass six and
\(ax,ac\) mass seven each.

Suppose then that all such triples meet \(x\) or \(c\).
Under Rule 3 neither pure tip allows any such block, giving
the second direct exclusion. Under Rule 2 at least two such
triples exist since the pair is unmarked. Choose two.
Use the fixed masses $(22,18,7,13)/3$ in the order of
Section~\ref{sec:twelve}. The same pair, triple and singleton
bounds hold at the initial weights. This supports the last raised anchor.

Thus all points have support at the same final weights and
every virtual triple used is paid. The mixed criterion
contradicts the choice of the family.
\end{proof}

\paragraph{Local verification.}
In addition to the earlier calculations,
\texttt{check.py} tests \(195\) assignments on \(5\,174\)
admissible subsets. It tries every indicated initial price
vector for the nested triple and the two adjacent edges at
a lowered anchor, and all placements of the exception at two
graph edges up to permuting fresh points. Two further fixed
tests concern disjoint edges and a second partner.
All tests clear denominators in \eqref{eq:eleven-masses}.

\begin{corollary}\label{cor:fourthfloor}
For every \(n\ge13\) the last bound \(D_4=2n-6\) in
Theorem~\ref{thm:density} is sharp with the other three bounds
unchanged. There is a maximum non-FC family meeting the first
three bounds and attaining \(2n-7\) at the fourth.
\end{corollary}

\begin{proof}
Write \(\delta_i\) for the minimum number of blocks meeting
an \(i\)-set of labels, with \(\delta_0=0\).
On \(t=5,6,7,8\) labels use the following seeds.
At five take the four blocks through a fixed point.
At six and seven take \(123,124,125\), each extended by
every point outside it. At eight use the eleven masks \(t\)
in the lower bound of Theorem~\ref{thm:twelve}, before multiplication
by \(16\). Their counts are
\[
\begin{array}{c|r|rrrr}
 t & \text{blocks}&\delta_1&\delta_2&\delta_3&\delta_4\\ \hline
 5&4&3&4&4&4\\
 6&6&3&5&6&6\\
 7&9&3&6&8&9\\
 8&11&3&6&8&10
\end{array}
\]
All four seeds are non-FC. At five use the tests from the proof of
Lemma~\ref{lem:sharp} with all incident blocks as triggers, in
multiplicities three at the fixed point and two elsewhere.
The balances are \(-1\) there and \(-3\) elsewhere.
At six and seven the scores in Theorem~\ref{thm:paircover} are
\(2+24/25\) and \(2+48/25\), respectively.
At eight the seed is a subfamily of the twelve-point example
after relabeling.

Apply the four-point construction of Lemma~\ref{lem:stablifts}.
From \(t\) labels to \(t+4\) the new minima are exactly
\[
 \delta_i'=\min\{\delta_i+2i,\ t+i+\delta_{i-1},\ 2t+1\}
 \qquad (1\le i\le4).
\]
Indeed old labels gain two blocks each, with no overlap.
One new tip and \(i-1\) old labels meet \(t+i\) new blocks.
Every other choice containing a new point meets all \(2t+1\)
new blocks, attained without old blocks by using new points only.

Starting with \(t_0\) labels, after \(j\ge1\) steps at order
\(n=t_0+4j\) we obtain
\[
 \delta_i(n)=\delta_i(t_0)+2ij\quad(1\le i\le3),
 \qquad \delta_4(n)=2n-7.
\]
For \(i\le3\) the first candidate is minimal at the initial step
and its increment \(2i\) is at most the other increments
\(4+2(i-1)\) and \(8\). For \(i=4\) the third candidate starts
minimal and increases by \(8\), compared with \(8\) and \(10\).
This proves the formulas by induction. In particular the
eight-point seed gives \((3+2j,6+4j,8+6j,9+8j)\).
From the second step onward the first three bounds hold,
covering every order from thirteen onward. The examples
remain maximum by Theorem~\ref{thm:exact} and the increment
\(2t+1\). In particular the twice-extended five-point seed
has 34 blocks on thirteen labels and minima \((7,12,16,19)\).
\end{proof}

\section{The extremal families and their first four labels}
\label{sec:exactprefix}

Write \(m(n)=F(n)-1\). Call \(a,b,x,c\) a \emph{first block}
when the members meeting these four labels are precisely \(abxc\)
and both \(abxj,abcj\) for every other \(j\). The anchors
\(a,b\) and tips \(x,c\) are unordered within their pairs.

\subsection*{An ordered family after deletion of two labels}

\begin{lemma}\label{lem:paired-lift}
Let \(V\) have \(n\ge11\) labels. Fix distinct \(x,a,b\) and
four distinct labels \(u,v,y,t\) outside \(\{x,a\}\).
Suppose the family contains \(uvyt\) and all
\(uvyj,uvtj\) with \(j\) in the remaining set
\(W=V\setminus\{x,a,u,v,y,t\}\). Assume the restriction to
\(W\) has minimum degree at least three. The label \(b\)
belongs to \(\{u,v,y,t\}\cup W\).

Suppose all but at most two of the \(n-3\) arms \(xabj\)
are present. If \(b\) is an old tip and the two omitted arms
are at \(u,v\), assume in addition that the family has an
\(xapq\) or \(xbpq\), with \(p,q\) outside \(x,a,b\).
Then the family is FC.
\end{lemma}

\begin{proof}
Use the mixed support criterion of Section~\ref{sec:twelve}.
Make \(xab,uvy,uvt\) virtual. Every point of \(W\) other than
\(b\) has weight 60. We specify weights by giving the actual
masses at each center. We write \(P:m\) for mass \(m\) on
the link member \(P\).

At \(j\in W\) other than \(b\) use \(uvy:20\), with \(uvt\)
instead if \(b=y\). If \(b=u\), the notation \(uvy\) means
\(bvy\). Give \(40/3\) to each of three link triples in \(W\).
The old arm is disjoint from the union of these three triples.
It costs at most
\(20,60,140\) on singletons, pairs and its whole triple. Its
prices below have minimum 40 and sum at least 140. On the
three triples every price is at least 60. The corresponding
costs are at most \(40,120,13\cdot40/3\), and all other
admissible sets of size at least three cost at most 120.

Unless specified otherwise, at \(x,a\) use \(ab:45,xb:45\),
respectively. At \(b\) start with \(xa:30\) and add 60 as
specified below. Thus initially \(w_x=w_a=45,\ w_b=90\).

\paragraph{The point \(b\) lies in \(W\).}
At \(b\) add the same 60 as at the other points of \(W\).
At least two of \(u,v,y,t\) have their \(xab\)-arms. Choose
two, exchanging \(u,v\) or \(y,t\) as needed. Use the row
indexed by the chosen pair.
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|llll}
 &u&v&y&t\\\hline
 yt&vy:30,vt:30&uy:30,ut:30&uv:40,xab:20&uv:40,xab:20\\
 uv&vy:20,vt:20,xab:20&uy:20,ut:20,xab:20&uv:40&uv:40\\
 vt&vy:24,vt:30&uy:18,ut:24,xab:24&uv:40&uv:40,xab:20
\end{array}
\]
\endgroup

\paragraph{The point \(b\) is an old anchor.}
Take \(b=u\). At \(b\) add \(vy:30,vt:30\). Use
\(by:36,bt:36\) at \(v\) and \(bv:54\) at each of \(y,t\).
No arm of \(xab\) at a specified old point is needed.

\paragraph{The point \(b\) is an old tip.}
Take \(b=y\). If an old anchor has its arm, name it \(u\).
At \(b\) add \(uv:60\). At \(t\) use \(uv:60\). At \(u,v\)
use respectively
\[
 (vb:40,vt:35,xab:20),\qquad (ub:50,ut:35).
\]
These give \(u,v\) weights \(95,85\).

Otherwise both omitted arms have been accounted for, so
\(xabt\) is present. At \(u,v\) use \(vb:30,vt:30\) and
\(ub:30,ut:30\), respectively. At \(t\) use \(uv:40,xab:20\).
Override the initial prescriptions at \(x,a,b\) by the row
corresponding to the additional block.
\[
\begin{array}{c|lll}
 &x&a&b\\\hline
 xapq&ab:40,apq:20&xb:40,xpq:20&xa:40,uv:40\\
 xbpq&ab:30,bpq:20&xb:40&xa:30,uv:40
\end{array}
\]
The positions \(p,q\) have price 60 whether they belong to
\(W\) or to \(\{u,v,t\}\). Only at \(x\) and possibly \(a\)
do we use the extra block. The other link member chosen at
either such center avoids \(W\cup\{u,v,t\}\).
Thus the two rows apply to every placement.

In all seven rows the support inequalities on the indicated
links are verified by \texttt{paired.py} using 596 admissible
subsets and integer arithmetic. At \(b\in W\) the extra
\(40\) on three tail links uses the disjoint-support bound
above. All prices lie between 40 and 95. The \(n-5\) or more
leaves of \(xab\) pay at least \(6\cdot40=240\) against its
cost of at most 200. The leaves in \(W\) pay at least
\(5\cdot60=300\) for each old triple, against cost at most
\(3\cdot95=285\). This proves the assertion.
\end{proof}

\subsection*{The recursive step}

\begin{theorem}\label{thm:exactprefix}
Every maximum family at odd \(n\ge15\) or even \(n\ge18\)
has a unique first block. Deleting it leaves a maximum family.
Conversely the four-point construction on any maximum family
of order \(n-4\) gives such a family.
\end{theorem}

\begin{proof}
We use the exact formula of Theorem~\ref{thm:exact}. For every
set of \(i\) labels the number of members it meets is at least
\(m(n)-m(n-i)\), since the restriction is non-FC. In particular
we have the bounds
\[
                  7,\quad n-3,\quad n+3,\quad 2n-7
                  \qquad (i=1,2,3,4).
\]
The pair bound improves to \(n-2\) for \(n\equiv2,3\pmod4\).
If a four-set meets exactly \(2n-7\) members, the complementary
family is maximum of order \(n-4\), hence has minimum degree
at least \(m(n-4)-m(n-5)\ge5\).

We argue by induction over the indicated orders. Suppose there
is no first block. We follow the proof of Theorem~\ref{thm:density},
retaining its notation, and detail every change needed for the
two weaker bounds.

\paragraph{Pairs meeting only \(n-3\) members.}
For any ordered tip and anchors \(x,a,b\), suppose
\(s\le1\) and \(d(x)+s=n-3\). Here \(n\equiv0,1\pmod4\), so
\(n-2\) is again an indicated order, starting at 15 or 18.
The restriction off \(x,a\) is maximum, hence has a first
block by induction. Removing that block leaves a maximum on
\(n-6\ge11\) points, of minimum degree at least three.
Since \(d(x)\le k+1\), at most two arms of \(xab\) are missing. If two are missing
then \(k=n-5\), so \(s=1\) and \(x\) has an exception, of the form \(xapq\) or \(xbpq\).
Lemma~\ref{lem:paired-lift} gives FC. Thus the old pair bound
\(d(x)+s\ge n-2\) still holds whenever \(s\le1\).

\paragraph{No residual block.}
In Lemma~\ref{lem:all-zero} the only change is for \(xbuv\)
when every triple of \(\mathcal R\) contains \(cd\).
If \(c,d\) each have an incidence in \(H\), use that proof.
Otherwise suppose \(c\) has none. Then \(r=n-5\), since
\(x,a,b,c\) meet \(n-2+r\) blocks. By equality, \(d\) has
at least five incidences in \(H\), all avoiding \(c\).
Retain the weights of that proof with \(w_c=112,\ w_d=140\).
The sum on \(cd\) stays 252, so the allocation at \(b\) still
works. At \(c\) give \(bd,xab\) masses \(76,36\). At \(d\)
give \(bc,xab\) masses \(68,32\) and distribute 40 equally
over three \(H\)-links on a disjoint support. Every remaining
point of \(L\) still has all old neighbor prices at least 112
except for the same reservation at \(b\). Both virtual triples
are paid as before.

\paragraph{One residual block.}
In Lemma~\ref{lem:all-one} a pure omitted tip \(y\) with
anchors \(z,t\) still has at least two blocks through \(z\)
missing \(y\). Indeed \(d(y)\le n-4\), so otherwise the
improved pair bound for residual degree at most one would
fail. The only other change arises for pure \(y\) with anchors
\(b,z\) when all of \(R\) uses \(y\). Then \(x,a,b,y\)
meet \(n-2+r\) blocks, forcing \(r=n-5\). Again equality
gives at least five incidences through \(z\) off these four
points. Set \(w_b=21,\ w_y=12,\ w_z=19\) and retain the
other prices. At \(b\) give \(ax,yz\) masses \(32/3,31/3\).
At \(z\) use \(by\) with mass 10 and three of the indicated
links with mass 3 each. At \(y\) use \(bz\) alone.
Where the proof uses the special low pair \(12,16\) at
\(x\) or \(a\), now use \(ab,byz\) with masses \(21/2,11/2\)
at \(x\), and interchange \(x,a\) at \(a\).
All other tests use only the earlier lower bounds.

\paragraph{Two stars.}
In Lemma~\ref{lem:small-hubs} we now have \(d\ge\ell-r\).
If \(d\ge1+\ell-r\) use the original proof. Suppose
\(d=\ell-r\) and \(d\le3-r\). The four distinguished points
meet exactly \(2n-7\) blocks. Thus every point of \(W\) has
at least five links entirely inside \(W\). There are at most
three missing arms, so at most one point of \(W\) is uncovered.
All virtual triples below are paid, since each has at least
\(n-4-\ell\ge8\) leaves in \(W\) of weight at least two,
and the triple prices are at most 16.

For \(r=1\) keep the table and prices of that lemma.
When \(d=0\) we may again interchange the hubs to put \(x\)
in \(B\), and all points of \(W\) are covered. At each use
one arm with mass 1 and three internal links of total mass 2.
When \(d>0\) give an uncovered point three internal links of
total mass 2. At every covered point use one arm with mass
\(4/3\) and three internal links of total mass \(5/3\).
Indeed the table then gives both anchors at least \(31/8\)
and each hub at least \(11/4\). The internal links have
neighbor price at least three except at the uncovered point,
whose weight is two. All splits on internal links are uniform.

For \(r=0\), the case \(d=0\) is precisely a first block.
Otherwise give \(a,b,x,c\) weights \(3,3,2,4\) and use the
original virtual masses. At \(c\) split the remaining 2
uniformly on its \(d\) links in \(H\). For \(d=3\) with every
point covered use price three on \(W\), one arm of mass 1
and three internal links of total mass 2. In the other cases
use the following prices. A point with just one designated
arm must have that arm present. We may designate only one arm
at a doubly covered point to fill the indicated places.
\[
\begin{array}{c|ccc}
d&\text{uncovered }p&\text{one arm}&\text{two arms}\\\hline
1& &13/3&29/6\\
2& &13/4\ \text{(two points)}&7/2\\
2&5/2&&15/4\\
3,\ p\text{ missing from some }H\text{-link at }c
    &13/6&3&7/2\\
3,\ p\text{ in every }H\text{-link at }c
    &11/4&13/4&19/5
\end{array}
\]
Use mass \(8/7\) on a single arm and masses \(13/20,23/20\)
on both arms in the order \(x,c\). Split the remaining demand
uniformly on three internal links. The exception is \(p\)
in the last row. Use six links there, three internal and
the three through \(c\). A pair not containing \(c\) occurs
in at most one of the latter three links, so every pair has
multiplicity at most four among the six.

For clarity, on \(k\) distinct triples of total uniform mass
\(m\), a singleton costs at most \(m\), a pair of multiplicity
\(j\) at most \(m(1+2j/k)\), and a selected triple at most
\(m(3+4/k)\). Other admissible tests cost at most \(3m\).
These bounds fit the smallest available neighbor prices in
each row. At \(c\) in the fourth row only pairs through \(p\)
can cost more than their price using the crude bound \(3m\),
and those have \(j\le2\).

\paragraph{Simultaneous offers.}
The proof of Lemma~\ref{lem:all-double} works with the preceding
modification for small hubs. Its pair count for the offer
\(w_z=21\) needs one further adjustment. In that case every
\(H\)-block containing \(c\) contains \(cyz\), and
\(d(y)\le n-5\). Thus at least two blocks through \(z\)
miss \(y\). If two miss both \(c,y\), keep the original allocation.
Otherwise one is \(abcz\). In that case use \(cy,abc,T\) at \(z\) with masses \(57/5,24/5,24/5\),
where \(T\) is the link of the other block missing \(c,y\).
Either \(T=abx\) or it is disjoint from \(a,b,c,x,y\).
Both tests pass at the offered weights.

\paragraph{Remaining cases.}
The second direct exclusion in the conclusion of
Theorem~\ref{thm:density} now allows one missing arm in
addition to the extra \(abuv\). Every exterior point still
has at least one arm and at least four internal incidences.
Keep the prices and tests at the four distinguished points.
At each exterior point use one arm with mass 1 and three
internal links of total uniform mass 2, as above. These supports are disjoint, with the arm costing at most seven against a triple price of eight.
In the small blocked graph argument with \(t\le4,\ |R|\le2\)
the lower bound for internal incidences becomes
\((2n-7)-(n-2)-4-2=n-11\ge3\), sufficient for the first
direct exclusion. All remaining arguments use the unchanged
single and triple bounds. This supplies the simultaneous
support contradicting non-FC.

We have proved existence. In a family with a first block the
only triples with \(n-3\) leaves are \(abx,abc\). Triples
entirely outside it have no leaf in it, mixed triples have at
most two leaves, and the other two triples on the first block
have just one. Thus the block and both pairs are intrinsic.
Its \(2n-7\) incidences give a maximum restriction. The
converse follows from the four-point construction and
\(m(n)-m(n-4)=2n-7\).
\end{proof}

The additional tests in \texttt{check\_prefix.py} verify
15 allocations on 209 nonempty admissible subsets and 22
uniform split bounds using exact arithmetic.

\subsection{Completing the reduction at thirteen, fourteen and sixteen}

\begin{corollary}\label{cor:shortprefix}
The first-block description of Theorem~\ref{thm:exactprefix}
holds for every \(n\ge13\). Thus the remaining orders are \(9,10,11,12\).
\end{corollary}

\begin{proof}
It remains to handle \(13,14,16\), in that order. We give the
changes to the preceding argument. The four lower bounds are
\[
\begin{array}{c|rrrr}
n& D_1&D_2&D_3&D_4\\\hline
13&6&10&15&19\\
14&6&12&16&21\\
16&6&13&19&25
\end{array}
\]
In all three cases \(m(n-4)-m(n-5)=4\). Thus an exact four-set
deletion guarantees four internal incidences per remaining point.

\paragraph{Ordinary points.}
The ordinary calculation of Section~\ref{sec:twelve} applies
also at degree six with these larger ground sets. Choose five link
triples without the tip property at a non-tip, as there.
If three of the five meet pairwise in at most one point, mass
\(1/3\) each meets the fixed unit tests. Otherwise take a maximal
subcollection with that intersection property. It has at most
two triples and each other triple adds at most one point to
their union. Hence the support has size at most nine, within
the original verification. Consequently a tip exists and
every tip has at least five arms.

\paragraph{At most one residual block.}
A pair with \(s\le1\) meeting \(n-3\) blocks is possible
only at 13 or 16. Use Lemma~\ref{lem:paired-lift} as before.
At 13 the restriction is the unique eleven-label family of
Theorem~\ref{thm:unique-eleven}, whose displayed description
has a first block. At 16 use the case 14 just proved.
The tails of orders seven and ten have minimum degree at
least three and four respectively.

For \(s=0\) the minimum old degree is at least
\(D_3-(n-2)\ge4\). This suffices in Lemma~\ref{lem:all-zero}
and its modification in Theorem~\ref{thm:exactprefix}.
In particular four leaves priced at least 112 pay 400 on
\(bcd\), and the modification requires only three incidences
inside the four-point complement.

For \(s=1\) we have \(r\ge3\), and \(r\ge4\) if a leaf
is omitted. The codegrees two and three with \(x,a\)
still prevent their use as anchors by a tip of \(L\).
At \(b\) of weight 20 the three triples of total mass ten
may use prices at least 15 throughout. A pure omitted \(y\)
with both anchors in \(L\) occurs in at most one triple of
\(R\), so three missing \(y\) are available. For pure \(y\)
with anchor \(b\), use the previous alternatives, again
needing just three incidences in the four-point complement.
Five leaves at price at least 12 pay every tip triple used
in this case. Indeed the indicated triples have weight at
most \(16+23+20=59\). This completes both exclusions.

\paragraph{Small hubs.}
Return to \(a,b,x,c,W,H,\ell,r,d\) of Lemma~\ref{lem:small-hubs}.
Write \(K\) for the restriction to \(W\). For \(d\le3-r\)
we have
\[
 \ell\le d+r,\qquad
 |K|=m(n-4)+\ell-d-r,\qquad
 \delta(K)\ge4+\ell-d-r.
\]
The case \(d=r=0\) gives a first block. Use the modified
allocations in Theorem~\ref{thm:exactprefix} for the other
cases, now allowing fewer than \(d+r\) omissions.
When \(r=0,\ d=1,2\), designate extra single-arm points
as needed. The only shortfall of internal links can be at
\(d=2,\ell=0\). There give every point of \(W\) weight
\(7/2\), use both arms as in the table and divide the
remaining \(17/10\) equally between two links in \(K\).
The pair and selected triple bounds are \(51/10,17/2\).

For \(r=0,d=3\) or \(r=1,d>0\) with an uncovered point,
\(\ell\ge2\) gives \(\delta(K)\ge3\), as required by
the earlier allocations. When all points are covered in these
cases, use price three on \(W\). Take one arm of mass one
and three \(H\)-links of total uniform mass two at every
point of \(W\). There are at least \(6-2-r\ge3\) such links.
If the arm uses \(c\), reserve one at \(c\) for proper
traces of the arm. At least three remain there for the
\(H\)-links. The whole arm costs at most \(7+2\le10\)
when it uses \(c\) and just seven otherwise.
For \(r=1,d=0\) all points are covered and
\(\delta(K)\ge3\), so the former test applies directly.
In each case the two virtual triples have at least
\(n-4-\ell\ge6\) leaves in \(W\), all covered and priced
at least three, paying every cost up to 16.

\paragraph{Marked pairs and receipts.}
Since \(s\ge2\) throughout, tips and anchors are disjoint.
In a marked pair there are at least \(D_3-r\ge n+2-r\)
pair blocks. Thus both outer triples have at least \(6-r\)
leaves. The other triples meeting \(a,b,x\) have at most
three occurrences. As before \(c\) cannot be a tip since
\(d\ge4-r\), and neither anchor can have another partner.
An exterior leaf on either outer triple cannot be pure.
Such a leaf would need at least one of \(a,b\) as an anchor,
whereas its own triple would have at least five occurrences.
So even five leaves pay \(12+4\cdot15=72\).
The offers of Lemma~\ref{lem:all-double}, including the
modified test at \(z\), now apply. Its four-leaf inner
test still works, since the two common points are non-tips.

In these offers no tip finishes above 15. At the end raise
each pure tip whose anchors total at least 45 to price 15,
using its virtual pair alone. Every five-arm tip now has
sufficient receipts. Indeed if its anchors total at most
45, the cost is at most 60. Otherwise every pure leaf
shares those same anchors, since the tip cannot itself be
an anchor. Thus all five leaves pay at least 15 each.
This final increase preserves all lower bounds, and a
six-arm tip still costs at most \(15+24+24\).

\paragraph{Unmarked pairs.}
In the second direct exclusion three internal links suffice
and are available by minimum degree six. Double blocking by
Rule 1 still gives at most \(n+1<D_3\) blocks.
When \(s\le3\), no second tip can use \(a\) as an anchor.
Of its five or more arms at most one could contain \(x\),
which is itself a tip. This supplies the uniqueness used
for the extra raises and the price 48 on a nested triple.
A pure graph point with anchors \(a,b\) has graph degree at
least five, sufficient in Section~\ref{sec:twelve}.
These observations cover the remaining cases at 16, where
\(D_3=n+3\).

At 13 and 14 put \(r=|R|\) in the unmarked calculation.
Whenever \(h=m(n-3)\), every point of \(L\) has at least
four internal incidences. A tip in \(L\) must therefore have
both anchors there. In particular no covered point is a tip,
and an incidence with a graph edge must be an exception,
with the shared high anchor at its other endpoint. Thus
every graph edge has endpoint sum at least 32.

For either additional raise, \(r\le2\) forces
\(d+s=n,\ r=2,\ h=m(n-3)\). In each of its three cases
the star is full. Leave both anchors at 18 and use the
nested or two-edge tests at full stars from
Section~\ref{sec:twelve}. Indeed all points of \(L\)
cost at least 16, no other tip uses either anchor,
and each anchor has a block missing the other.

Under Rule 1 suppose \(r\le2\). Put \(e=d-k\),
\(j=n-3-k\). Then
\[
 m(n-3)-h=t+e+r-j-5\ge0,\qquad
 2\le t\le5,\qquad t=5\ \Longrightarrow\ j\ge3 .
\]
Discard full stars with \(t\ge3\) and deficiency at most
one, since three internal incidences per point remain for
the first direct exclusion. For \(e=1,r=2\) use the
two-triple test of Section~\ref{sec:twelve}. Each triple
misses some edge if \(t\ge4\). At \(t=2,3\) we have
\(j=t-2,\ h=m(n-3)\). A triple containing every edge
weighs at least 48, since at \(t=2\) the star is full,
and at \(t=3\) the edges form a triangle whose vertices
cannot be tips.

Otherwise \(e+r\le2\), so \(t=3,4\) and \(j\le t-3\).
The full-star exclusion leaves only
\(t=4,\ j=1,\ e+r=2,\ h=m(n-3)\).
No other tip uses either anchor. If the maximum graph
degree is at most three, leave both anchors at 18.
Use mass six on the virtual pair at each. For maximum
degree at most two give each graph triple mass three. At degree
three mark two arms of the center \(c\), including every
arm touching the extra edge away from \(c\). Give these
two mass two each and the other edges mass four each.
In the graph test the center has incident mass eight and
is not a tip. Other incident masses are at most six and
\(D_i+D_j+r_{ij}\le16\) on every edge, sufficient by the
endpoint sums.

For a four-edge star keep the initial prices \(16,20\)
and use the blocked-star tests. If \(xabc\) occurs,
the five leaves of \(abc\) pay at least
\(12+15+3\cdot16=75\), since only one point of \(L\)
is uncovered. Otherwise \(c\) is that point and all four
leaves have price at least 16. Their 64 suffice whenever \(a\)
stays at 16. If both anchor prices increase, neither
needs this virtual triple. If \(b\) stays at 20, then
\(a\) cannot increase. Indeed every triple through \(a\)
with two or more extensions contains \(b\), since every
block through \(a\) does. For \(a\) to be a marked second
center would thus make \(b\) a marked anchor. A common-pair
increase at \(a\) would require \(b\) to be the hub, then
priced 24, or the other endpoint, already totaling 36
with \(a\). This accounts for the last receipt.

The same simultaneous support contradiction now proves
existence. Uniqueness and deletion
follow as before.
\end{proof}

The supplementary \texttt{check\_short.py} checks the
deletion arithmetic, 15 count profiles, the three degree-three
graph patterns, five local allocations and three uniform
split bounds.

\section{The equality cases on five through twelve labels}\label{sec:classification}

The reduction to a first block is now known from thirteen labels
onward. To see where the recursion ends, we classify the families
on five through nine labels and check the remaining three steps.
The eleven-label step was proved in Section~\ref{sec:unique-eleven}.

\subsection{Maximum families on five through nine labels}
\label{sec:smallmaxima}

Number the labels from $0$ to $n-1$ and write a set $S$ as its
decimal mask $\sum_{i\in S}2^i$. Let $L_n$ be the four-point
construction on the last four labels with the last two as the
common pair, counting only its new sets. Thus $L_n$ contains
the last four labels as one block and both triples through the
common pair on these labels extended by every earlier label.

\begin{theorem}\label{thm:smallmaxima}
Up to relabeling, the maximum non-FC families on five through nine
labels are exactly the following ten families. A string of digits
in the group column denotes the full symmetric group on those
labels, with independent factors separated by spaces. The entry
for $6b$ instead gives the generator of a group of order two.
Write $H$ for the automorphism group.
\begingroup
\small
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|l|c|r|r}
 &\text{masks}&H& |H| & n!/|H|\\ \hline
5 & 23,27,29,30 & 0123&24&5\\
6a& 45,46,53,54,57,58&01\ \ 234&12&60\\
6b& 39,45,54,57,58,60&(01)(34)&2&360\\
6c& 43,53,54,57,58,60&01&2&360\\
6d& 51,53,54,57,58,60&0123\ \ 45&48&15\\
7 & 101,102,105,106,108,113,114,116,120&01\ \ 234\ \ 56&24&210\\
8a& L_8\cup\{15,46\}&123\ \ 67&12&3360\\
8b& L_8\cup\{202,204\}&12\ \ 45\ \ 67&8&5040\\
8c& (L_8\setminus\{216\})\cup\{201,202,204\}&012\ \ 34\ \ 67&24&1680\\
9 & L_9\cup\{23,27,29,30\}&0123\ \ 56\ \ 78&96&3780
\end{array}
\]
\endgroup
The labeled counts are $5$, $795$, $210$, $10\,080$, $3\,780$, respectively.
Only the last row is a four-point lift. Its first block is unique.
\end{theorem}

\begin{proof}
An unused label does not affect FC. Restrict Liu's seven-label
list~\cite{liu,release} to rows supported on at most $n$ labels,
for $n=5,6,7$, and use the eight-label list from size nine for
$n=8$. The largest sizes are $4,6,9,11$, with $1,4,1,3$
rows respectively.

On nine labels Lemma~\ref{lem:eleven-bases} gives an upper list of
fourteen candidates of size fifteen and rules out size sixteen.
One deletion per candidate suffices. For a family with degrees $d_i$
put $Q=\sum_i\binom{d_i}{2}$. On the five rows of
\texttt{roots14.txt} the set of values is
$\{165,166,178,229\}$. Remove the largest decimal mask from each
row of \texttt{roots15.txt}. The resulting values in file order are
\[
157,157,168,158,157,207,168,168,165,167,158,157,158,225 .
\]
Every subfamily of a non-FC family is non-FC. Since $Q$ is
invariant under relabeling, only row nine remains possible.

To obtain the displayed representatives, put the labels in increasing
order of degree, allowing every order within ties. Choose the
lexicographically least sorted list of masks. This gives the same list
exactly for isomorphic families. On each representative the orders
recovering that list are precisely the automorphisms, giving the
groups in the table. Orbit-stabilizer gives the last column.

Let $E$ denote the union closure of a row in the table, including
the empty set. For each label $i$ form a test family $B_i$ by taking
all sets missing $i$ and all supersets of the blocks through $i$.
Include supersets of the following additional masks in the indicated
tests, using the same type of test as in~\cite{release}.
For both $8a$ and $8b$ add $208$ at $4$, $224$ at $5$, and both
$208,224$ at $6$ and $7$. For $8c$ add $224$ at $5$ and
$200,208,224$ at $6$ and $7$. Each $B_i$ is union-closed and
contains $E$.

Let $b_j(B)$ be the number of sets of $B$ containing $j$ minus
the number omitting it. For each seed the following multiplicities
make every entry of the vector $b(E)+\sum_i m_i b(B_i)$ strictly
negative. The last column gives its largest entry, by direct
counting on at most 256 subsets.
\begin{equation}\label{eq:seed-balances}
\begin{array}{c|l|r}
  & (m_0,\ldots,m_{n-1}) & \text{largest balance}\\\hline
5 & 3,3,3,3,5 & -1 \\
6a & 244,244,352,352,352,671 & -1 \\
6b & 3520,3520,5248,5392,5392,10031 & -1 \\
6c & 34,34,36,53,73,101 & -1 \\
6d & 3,3,3,3,10,10 & -4 \\
7 & 28,28,47,47,47,209,209 & -3 \\
8a & 5,21,21,21,63,76,172,172 & -6 \\
8b & 0,26,26,77,131,131,610,610 & -2 \\
8c & 20,20,20,497,497,528,3028,3028 & -1 \\
\end{array}
\end{equation}
To realize these sums, put $E$ at the empty auxiliary trace, one
copy of a test at each of $\sum_i m_i$ distinct singleton traces,
and the full original cube at all larger traces. Unions of rows
with different singleton traces land in a full cube. This proves
non-FC. The nine-label row now follows by Lemma~\ref{lem:stablifts}.

Finally, every row uses all its labels. At $n=5,6,7,8$ the largest
possible sizes of a four-point lift are $3,5,7,10$, respectively.
In row $9$ the only triples extending to every possible fourth point
are $416$ and $448$. Their union recovers the block of four and their
intersection the common pair. Deleting this block leaves row $5$.
Although $8a$ and $8b$ each contain $L_8$, they have additional
sets meeting its four labels.

The integer checks in \texttt{small\_maxima.py} use just the two
Liu tables and the two upper lists in \texttt{checks/bases/data}.
\end{proof}

\subsection{Ten and eleven labels}
\begin{corollary}\label{thm:ordered19}
The four maximum non-FC families on ten points, up to isomorphism,
are precisely the four-point lifts of the six-point maxima.
There are \(1\,001\,700\) labeled families.
\end{corollary}
\begin{proof}
Apply the construction in Lemma~\ref{lem:stablifts} to each six-point
row of Theorem~\ref{thm:smallmaxima}. Adjoin \(abcd\) and
\(abcx,abdx\) for each old point \(x\). Each lift is non-FC with
\(6+13=19\) blocks. Its new points \(a,b\) are the only points of
degree thirteen. Removing them from the thirteen blocks through them
gives a graph whose two degree-seven points are \(c,d\).
Thus both pairs are intrinsic and the six remaining blocks recover
the tail. The four lifts are distinct, exhausting the upper list of
Lemma~\ref{lem:eleven-bases}.

Equivalently the six tail blocks share a point \(f\) and have minimum
degree at least three. Indeed, on the other five points let \(J\) consist
of the four pairs which are not complements of tail blocks within the
six points. A point \(i\ne f\) has tail degree \(2+\deg_J(i)\).
Thus \(J\) has no isolated point. It is one of the three trees on five
vertices or a triangle and a separate edge. These give the four small
rows, with either choice of \(f\) giving a star in the sole case of
two common points.

There are \(125\) labeled trees and ten choices of the separate edge.
The star counts each of its fifteen tails twice. Hence the number of
labeled lifts is
\[
             \binom{10}{2}\binom82\big(6(125+10)-15\big)
               =1\,001\,700 .
\]
\end{proof}

On eleven labels the sets $P,Q$ of Theorem~\ref{thm:unique-eleven}
are exactly the anchors and tips. The nine other blocks form the
seven-label seed. This leaves the transition from eight to twelve.

\subsection{The last transition}
The twelve-label upper bound ruled out 29 blocks. We now work at
28, where there are genuine examples. In the pair deletion we
have to recognize the ordered examples among the completions.
Then the allocation argument has one less unit of slack.

\begin{lemma}\label{lem:twelve-equality-pair}
A non-FC family of \(28\) distinct four-sets on twelve labels
either has a first block or every pair meets at least eleven
members. In the latter case the minimum degree is at least five.
\end{lemma}
\begin{proof}
The minimum degree is at least four by \(F(11)=25\).
If a point has degree four, deleting it leaves the unique
eleven-label maximum of Theorem~\ref{thm:unique-eleven}.
A point of degree five in that restriction forms a pair
meeting just nine members together with the deleted point.

Suppose some pair meets at most ten members. Choose a pair
meeting as few as possible. Its complement contains \(s=18\)
or \(19\) members, by \(F(10)=20\). Use the restoration
in Lemma~\ref{lem:twelve-pair}. The same ten-label
representatives, single-label choices \(A,B\), and graphs
of possible common pairs apply. Indeed their tests use only
the upper lists, the maximum \(s\) on ten labels, the maximum
24 on eleven labels and verified FC obstructions. Require
\[
   c=28-s-|A|-|B|\ge0,\qquad c+\min(|A|,|B|)\ge4,
\]
and replace five by four in the degree tests of the recursion.

The replay visits \(1\,412\,626\) states and reaches \(3\,586\)
completions. For each, first test for two triples with all nine
leaves each and two points in common, such that every member
meeting their union contains one of the triples. These give a
first block. For every remaining completion, compare the full
relabeled family with one of 124 certified FC families. The
comparison orders points by the multisets of incident color
patterns, refining ties and trying individualizations until
all colors are distinct. It always compares actual lists of
members after permutations. The final certificates pass
\(1\,754\,688\) integer inequalities in \eqref{eq:eleven-masses}.
This proves the lemma. The files \texttt{eq28.cpp} and
\texttt{hits28.proofs} accompany the earlier pair verifier.
\end{proof}

\subsection*{Maximum families on twelve labels}

We show that every non-FC family of 28 four-sets on twelve labels
has a first block. By Lemma~\ref{lem:twelve-equality-pair} it
suffices to treat families without a first block in which each
point has degree at least five and every pair meets at least
eleven blocks. At most one point can have degree five.
The thresholds at orders nine and eight imply that every
three or four labels meet at least thirteen or seventeen blocks,
respectively.

Use the tips and partners of Section~\ref{sec:twelve} and the
notation of Section~\ref{sec:all}. For an ordered choice of tip
\(x\) and anchors \(a,b\), let \(L\) be the other nine labels.
There are \(k\) arms \(xabj\), with degree \(d=k\) or \(k+1\).
In particular \(4\le k\le9\). Write \(J\) for the graph of
the \(t\) pairs \(ij\) in \(L\) with \(abij\) present, and
\(U,R\) for the triples in \(L\) occurring with \(a,b\),
respectively. Write \(s=t+|U|,\ r=|R|\) and \(h\) for the
number of blocks in \(L\). Thus
\[
       d+s\ge11,\qquad 13\le d+s+r=28-h .
\]
We use the mixed support criterion of Section~\ref{sec:twelve},
including \eqref{eq:twelve-leaves}. The next three lemmas give
the local exclusions needed for the simultaneous weights.

\begin{lemma}\label{lem:equal-twelve-one}
Let $\mathcal G$ be a non-FC family of 28 four-sets on twelve
labels. Assume every pair meets at least eleven blocks.
For a tip $x$ with anchors $a,b$, at least two blocks through
$a$ avoid $x$.
\end{lemma}
\begin{proof}
Suppose at most one such block exists. A tip has at most nine
arms and one exception. The pair bound forces all nine arms,
one exception, and one further block through $a$ avoiding $x$.
Make $xab$ virtual. Each of $x,a$ has at least one incident
block other than its arms. Choose one such extra at each.
Call the seventeen blocks avoiding $x,a$ old. By the bounds
of fifteen and eleven blocks on nine and eight points,
respectively, each old point meets at least two old blocks,
and each pair of old points meets at least six. If some point
has old degree two, all other old points have at least four
old incidences avoiding it.

Use equal mass on any indicated number $l$ of old link triples
at a center. For total old mass $P$ the costs on a singleton,
a pair and a chosen triple are at most $P,3P,(3+4/l)P$.
All other admissible tests cost at most $3P$.

If $b$ has old degree two, give $x,a,b$ weights $24,24,34$,
and every other point $30$. Each of $x,a$ puts $17$ on its
virtual pair and $7$ on its extra link. At $b$ put $16$ on
$xa$ and $18$ on the two old links. Each other point gives
$10$ to $xab$ and $20$ to three old links avoiding $b$.
These last supports are disjoint.

Otherwise give $x,a,b$ weights $13,13,18$ and every other
point $14$, except for a possible old degree-two point $u$
of weight $11$. Each of $x,a$ gives $9$ to its virtual pair
and $4$ to its extra link. At $b$ give $26/3$ to $xa$ and
$28/3$ to three old links avoiding $u$ if present.
At an ordinary arm leaf put $5$ on $xab$ and $9$ on three
old links avoiding $u$ if present. At $u$ put $3$ on $xab$
and $8$ on its two old links.
For either arm mass $p$, the test $xab$ itself costs at most
$7p+P\le44$. For any other admissible test reserve $p$ at
$b$ for the arm. This covers its partial tests since $2p\le13$.
The old links retain at least $13$ at $b$ and $14$ elsewhere,
enough by the bounds above.

The only extra-link tests at $x,a$, up to interchange, use
$ab$ together with $aui,bui$ or $uij$ at $x$, allowing the
lowest available weight at $u$. All pass in both assignments,
as checked by \texttt{EqTwelve.py}. The virtual triple is paid
by at least eight regular leaves in either case. Thus every point has
support, contradicting non-FC.
\end{proof}

\subsection*{Double stars at equality on twelve labels}

\begin{lemma}\label{lem:equality-double-twelve}
Let a non-FC family of 28 four-sets on twelve labels have
minimum degree at least five. Suppose it consists of \(q\)
sets containing \(abx\) or \(abc\), at most one further set
through \(b\) avoiding \(a\) and meeting \(\{x,c\}\), and sets
on the complement of \(a,b,x\). Then \(a,b,x,c\) form a first
block.
\end{lemma}

\begin{proof}
Write \(d=17-q\) for the number of omissions, counting \(abxc\)
once, and \(r=0,1\) for the number of further sets through \(b\).
Let \(H\) be the restriction off \(a,b,x\), and \(K\) its
restriction to the eight exterior points off \(a,b,x,c\).
Put \(p=d_H(c)\). Then
\[
             h=|H|=11+d-r\le15,\qquad |K|=h-p\le11 .
\]
An exterior point is covered if it has at least one of the two
arms. The uncovered set \(U\) has size at most \(\lfloor d/2\rfloor\).
We use the local allocation test with \(abx,abc\) virtual.
Mass splits on the restrictions use the following small calculation.

For a restriction \(J\), prescribe credits \(g_i\) and seek
prices \(v_i\) with the usual local inequalities in \(J\),
but with the mass at \(i\) summing to \(v_i-g_i\).
Use at most four distinct incident links at each point, splitting
that mass equally among the selected links. For a selection
\(\mathcal L\) and admissible test \(S\) the required comparison is
\[
 (v_i-g_i)\sum_{L\in\mathcal L}(2^{|S\cap L|}-1)
                 \le |\mathcal L|v(S).
\]
Here admissibility uses all links of \(J\), including links of
zero mass. In the finite calculation start every price at
its stated upper bound. Simultaneously decrease each to the
largest value on the stated grid no greater than its current
price supported in this way against the current neighbors.
Zero residual mass is allowed. This terminates on the finite
grid. We check the lower bounds throughout. At a fixed point
each selected split passes all tests. We use the eight-label
lists assumed in Lemma~\ref{lem:eleven-bases} and the
nine-label lists it gives.

\paragraph{At least thirteen sets in \(H\).}
Use \(J=H\), with credit one off \(U\) including at \(c\),
and zero on \(U\). On the grid of sixths the upper bound is
four and the lower bound is three off \(U\), two on \(U\).
This succeeds on each nine-label list for every choice of
\(U\) of size at most \(\lfloor(h-10)/2\rfloor\) with each
of its points of \(H\)-degree at least three. Indeed in our
application \(d=h-11+r\) and an uncovered point has at least
four such incidences. The calculation needs no mark for \(c\).
The numbers tested are
\[
\begin{array}{c|rrr}
h& |U|=0&|U|=1&|U|=2\\ \hline
13&40&349&0\\
14&5&45&180\\
15&14&126&504
\end{array}
\]
Give \(a,b,x\) prices \(3,3,2\), and keep the calculated
prices on \(H\) except for increasing \(c\) to \(v_c+1\).
At each anchor use masses one and two on \(abx,abc\),
respectively. At \(x,c\) use mass two on the virtual pair
\(ab\). The mass at \(c\) now sums to \(v_c+1\) as required.
Each covered exterior point uses mass one on any available
arm. If it uses \(abc\), reserve one unit at \(c\) for this
arm, leaving \(v_c\) for \(H\). On \(abc\) itself the arm
contributes seven and the \(H\)-links contribute at most
\(v_c\) by their singleton test, for a total at most
\(7+v_c=w_a+w_b+w_c\). Each outer triple has
at least \(9-d\ge4\) leaves. At most one is interior.
Exterior leaves have price at least three and an interior leaf,
if present, has price at least two. Each sum is at least eleven.

\paragraph{At most twelve sets in \(H\) and no extra set.}
Here \(d\le1\), so every exterior point is covered.
If \(p=0\) then \(d=0\), giving the first block.
If \(p\ge3\), give \(a,b,x,c\) prices \(3,3,2,4\) and
the exterior points price three. Use the same anchor and arm
allocations as above, and at \(c\) and each exterior point use
mass \(2/3\) on each of three \(H\)-links. These exist by
minimum degree and the assumption on \(p\). The available
prices in \(H\) are at least three, paying six on a pair
and at most \(26/3\) on a selected triple.

For \(p=1,2\) use the prices \((9,9,6,12)/D\) at \(a,b,x,c\),
with \(D=14,10\) respectively. At both anchors use masses
\(3/D,6/D\) on \(abx,abc\), and at \(x,c\) use \(6/D\)
on \(ab\). Distribute the other \(6/D\) at \(c\) equally
over its \(p\) links in \(H\). As in
Lemma~\ref{lem:thirteen-double}, these fit with exterior
prices at least one.

Use the finite calculation on \(J=K\) with prices from one
to three in steps of \(1/18\). All points have positive
\(K\)-degree, since at most \(2+p\le4\) sets through one of
them lie outside \(K\). For \(p=2\) take credit \(1/3\) at
every point and use it on any available arm. For \(p=1\) take
credit \(1/3\) split equally between both arms. If \(p=d=1\),
mark the point having only one arm, choosing any point if
necessary. At the mark use credit \(2/9\) on one arm.
These arm tests use no label of \(K\).
In order \((p,d)=(1,0),(1,1),(2,0),(2,1)\) the calculation
succeeds on all \(13,24,51,13\) inputs respectively, including
all eight choices of the mark when it is used. Each outer
triple has at least seven exterior leaves of price at least
one, more than sufficient.

\paragraph{At most twelve sets in \(H\) and one extra set.}
Now \(d\le2\), and an exterior point with \(j\) arms has
\(H\)-degree at least \(4-j\).
If \(p=0\), then \(d\le1\). Orient \(x,c\) so the extra set
uses \(x\). Use the two no-incidence assignments of
Lemma~\ref{lem:thirteen-double}, with exterior price one.
An exterior point with one arm uses \(1/3\) on it and
\(2/9\) on each of three \(H\)-links. With two arms use
\(1/5\) each and \(3/10\) on each of two \(H\)-links.
The latter two cost at most three on a selected triple.
The supports are disjoint and the outer prices are at least
\(1,1,1,13/16\), respectively.

If \(p>0\), use the table with one extra set and one incidence
through \(c\) in Lemma~\ref{lem:thirteen-double}, pricing the
possible uncovered point at two and all other exterior points
at three. The outer prices are at least \(3,3,2,4\),
respectively. Each virtual triple has at least six exterior
leaves of price three, enough for its cost of at most 17.
An uncovered point uses \(2/3\) on each of three \(H\)-links.
A point with one arm implies there is no uncovered point.
Use one unit on that arm and \(2/3\) on each of three
\(H\)-links as before. With two arms put \(3/4\) on each
using only \(3/2\) of the price of \(c\) for the arm tests.
Put \(3/4\) on each of two \(H\)-links. For the latter the
two smallest possible neighbor prices are \(2,5/2\), paying
the pair cost \(9/2\). The selected triple cost is at most
\(15/2\), paid by \(2+5/2+3\).
All constructions except the first block thus give FC.
\end{proof}

Run \texttt{python -B Double12.py} with the path to
\texttt{checks/bases/data} as argument. The replay uses
only integer comparisons and the standard library, with
101 eight-label tests and 1,263 nine-label tests.

\subsection*{Eight arms on twelve labels}

\begin{lemma}\label{lem:eight-arm}
Let \(L\) have nine labels and let \(x,a,b\) be distinct labels
outside \(L\). A four-uniform family on \(L\cup\{x,a,b\}\) is FC
if it contains
at least thirteen blocks on \(L\), at least eight arms \(xabj\)
with \(j\in L\), and at least two blocks through each
of \(a,b\) avoiding \(x\).
\end{lemma}

\begin{proof}
Retain thirteen blocks on \(L\), eight arms and the indicated
blocks through the anchors. Suppose this family is non-FC. Its restriction to
\(L\) must appear up to relabelling among the forty thirteen-block
rows of Lemma~\ref{lem:eleven-bases}. There are nine choices of
the point omitted by the arms. The anchor links will be handled
independently of these choices.

Set \(w_a=w_b=21\) and \(w_x=14\). Use the same finite calculation
as in Lemma~\ref{lem:equality-double-twelve} on the thirteen
blocks of \(L\). Give the omitted point credit zero and the
eight covered points credit eight each. Take the grid with
step \(4/3\), lower bound 28 and upper bound 64.
For all \(40\cdot9\) choices of old row and omitted point,
\texttt{Double12.py} obtains prices \(w_j\ge28\) on \(L\).
The smallest price obtained is \(88/3\).
Their old link masses sum to \(w_j-8\) at a covered point
and \(w_j\) otherwise.

At a covered \(j\) put the remaining eight on its actual link
\(xab\). This costs at most \(8,24,56\) on one, two and three
points, respectively. These costs add to those of the old
links on disjoint supports. The virtual triple \(xab\) is
paid by \eqref{eq:twelve-leaves}. At \(x\) give \(ab\) mass
fourteen. If fewer than two graph blocks \(abij\) with
\(i,j\in L\) are present, each anchor has a block with three
points of \(L\). At \(a\) put mass eleven on \(bx\) and ten
on such an outside triple. The costs on the pair and triple
are 33 and 70, covered by 35 and at least 84, respectively.
The supports are disjoint and the same argument applies at \(b\).

Otherwise choose distinct graph blocks \(abuv,abwz\).
At \(a\) give \(bx,buv,bwz\) mass seven each, and
interchange \(a,b\) for the other anchor. These tests need only
the price floor \(28\) on \(L\). For instance the graph triples
cost at most \(7(7+3+1)=77\), and a pair through \(b\) on both
graph triples costs \(7(3+3+1)=49\).
The checker verifies the two graph types at the anchor, the
virtual pair at \(x\), and the arm allocation at \(j\) on
\(76\) nonempty admissible subsets in all. Every point now has
support, a contradiction.
\end{proof}

\begin{proposition}\label{prop:first-twelve}
Every maximum family on twelve labels has a unique first block.
Its removal gives a maximum family on eight labels. Conversely
every four-point construction on such an eight-label family
gives a maximum on twelve labels.
\end{proposition}

\begin{proof}
Suppose that a non-FC family of 28 blocks has no first block.
We are in the situation above. At every tip in both orders,
\(s\ge2\) by Lemma~\ref{lem:equal-twelve-one}.
No tip can be an anchor. Indeed if \(a\) were a tip, at least
three of the arms of \(x\) would be arms of \(a\). Two distinct
triples can lie together in at most one block, so the defining
triples must agree. This would give \(s\le1\). No marked pair
from Theorem~\ref{thm:density} occurs, by
Lemma~\ref{lem:equality-double-twelve}. Consequently the marked
weight increases are unnecessary. Also
\[
             h\ge13\quad\Longrightarrow\quad k\le7
\]
by Lemma~\ref{lem:eight-arm}, since both anchors have at least
two blocks avoiding \(x\).

\paragraph{Choosing the weights.}
We follow the simultaneous assignment of Theorem~\ref{thm:density}.
Give pure and exceptional tips prices \(12,15\), respectively,
ordinary points \(16\) and anchors initially \(18\).
Retain the two additional raises and Rules 2 and 3 of that proof.
A blocked anchor has a unique partner, since all its blocks
contain that partner and any other associated tip would require
at least four arms. Give a blocked anchor price \(16\) and its
partner price \(20\), using Rule 1 first where applicable.

Take Rule 1 to mean \(t\le4\), with the following modification.
Where every block through \(a\) contains \(b\), write \(r=|R|\)
and suppose
\[
             t=4,\qquad r\le2,\qquad h\ge13.
\]
If the graph is a star use Rule 2 instead. Otherwise leave both
anchors at \(18\). To justify this, every point of \(L\) lies in
at least \(h-11\ge2\) blocks internal to \(L\), by the eight-label
threshold. Thus any tip in \(L\) has both anchors in \(L\).
Consequently neither \(a\) nor \(b\) has an associated tip other
than \(x\). There is no competing additional raise, since the
residual degrees at both anchors are at least four. If the reverse
orientation also has every block through its first anchor containing
its partner, \(x\) is pure and \(r=0\), so the modification agrees
in both orders.

In this four-edge configuration each graph edge has endpoint
price sum at least \(32\). Indeed,
an endpoint that is a tip must use the graph block as an exception,
with the other endpoint its shared high anchor. In particular a
point of graph degree at least two is not a tip. For a nonstar,
at either anchor give the virtual link through \(x\) mass six.
For maximum degree at most two give each graph triple mass three.
At degree three take a center \(c\), and mark two of its arms,
including all arms touched by the extra edge. Give the marked
arms mass two each, the third arm four and the extra edge four.
The incident graph mass is eight at \(c\) and at most six elsewhere.
For every edge the two incident masses plus its own mass total
at most sixteen. Both graph inequalities of
Section~\ref{sec:twelve} follow. In the star case \(abc\) has
four nonpure graph leaves, paying at least \(60\) against a price
of at most \(16+20+20\). Thus the usual blocked-star argument
applies. The same payment is automatic for stars on five or
more graph edges, regardless of \(k\).

\paragraph{Consistency.}
Two partners cannot both be blocked. Otherwise every block
through either contains both, and \(x\) is pure. A cause under
Rule 1 gives \(13\le k+t\le9+4\), so \(k=9,\ t=4,\ h=15\),
contrary to Lemma~\ref{lem:eight-arm}. Rule 2 gives a marked
pair. Under Rule 3 the two pure tips and the extra edge account
for every block meeting the four distinguished labels. There
are at least seventeen such blocks, so at most one of the
seventeen possible star blocks is absent. Use the second
preliminary exclusion of Section~\ref{sec:twelve}, with both
tips at two and all other points at three. Every outside point
on two arms has at least two internal incidences as required.
A point on just one arm has at least three internal incidences,
since it occurs on at most one extra edge. Use mass one on its
arm and \(2/3\) on each of three internal links. These disjoint
supports pass. Both virtual tip triples have at least eight
leaves, so both are paid.

For either additional raise at \(b\) with \(a\) unchanged we
have \(s=2\), or \(s=3,\ t=2\) with \(x\) pure. In either
case \(d+s\ge11\) forces \(k\ge8\), while \(d+s\le12\).
Thus \(h\le12\) by the eight-arm exclusion, giving
\(r=28-h-d-s\ge4\). There is no other associated tip at \(a\).
Such a tip needs at least four arms, at most one through \(x\)
since \(x\) is not an anchor. This would force \(s=3\)
and the use of an arm through \(x\). Since \(x\) is then
pure, that arm must contain \(a,b\), so the remaining three
give at least three graph edges instead of two.

As in Theorem~\ref{thm:density}, neither anchor can be blocked
in these cases, since each has blocks missing the other.
The increase cannot run in reverse since \(t+r>3\).
Together with the modification at \(t=4\), this ensures
consistency. Each partner pair totals at least 36, every
lowered anchor brings its raised partner into every incident
block, and each shared anchor of an exception weighs at least 18.

\paragraph{Payment for four leaves.}
Five leaves pay at least 60, enough for any tip triple.
If \(x\) has only four leaves, its degree is five and it is
exceptional. No other point has degree five by the pair bound.
Each of the four leaves has degree at least seven, since the
pair consisting of that leaf and \(x\) meets at least eleven
blocks. A pure leaf must have anchors \(a,b\).

Three pure leaves are impossible. Retain just the arms of three
such tips. Give the anchors weight three each, the three tips two
each and every other label of this subfamily \(8/7\). Each
projected tip triple has at least seven leaves paying its weight
eight. At either anchor give its three virtual pairs mass one
each. A selected pair costs five, the common anchor three, and
sets missing that anchor cost at most their size. At the tips
give \(ab\) mass two. At each other label use a single actual
arm link with mass \(8/7\), costing at most \(8/7,24/7,8\)
on one, two and three points. This would make the subfamily FC.

Hence the four leaves pay at least \(2\cdot12+2\cdot15=54\).
Only two pure leaves and two anchors both of weight 20 could
leave a deficit. In that case raise one pure leaf to 13 and
give its virtual link \(ab\) all 13 units, since \(39\le40\).
Its own triple is paid by at least seven leaves, and the four
leaves now pay at least 55. Any requested virtual triple through
the raised pure tip has at least three leaves and therefore
coincides with its defining triple. The other local tests can
still use 12 as a lower bound at this point.

\paragraph{Tips, ordinary points and unchanged anchors.}
Support each remaining tip as in Section~\ref{sec:twelve}.
At an ordinary point use that section's five-link argument,
including its source-dependent tests when needed. It applies
at degree five as well. The full link is then the selected
five and lacks the tip property. For larger degrees use the
same single replacements to obtain five without the tip
property. The neighbor restrictions hold at the original
prices, with a pure tip costing at least 12.

At an anchor priced 18 use the allocations of
Theorem~\ref{thm:density}, except in the modified four-edge
case already treated. In particular, in the first additional
raise the outside triple \(P\in U\) weighs at least 48.
A regular occurrence of a tip brings both its anchors since
\(x\) is the only associated tip at \(a\). An exceptional
occurrence brings its shared high anchor. With only such
exceptional occurrences the price is at least
\(15+15+18\), and with no tips it is at least \(3\cdot16\).
At the increased \(b\) in either additional raise, the
second-partner test or the three-outside-triple test
applies since \(r\ge4\).

\paragraph{Remaining blocked and graph cases.}
For the remaining instances of Rule 1 use the usual support at
the lowered \(a\) in Theorem~\ref{thm:density}. Even for \(t=2\)
the endpoint sums are at least \(28\), since a pure endpoint
cannot have graph degree high enough for anchors \(a,b\) and
therefore needs the other endpoint as anchor. At \(b\) the same
proof applies with a second partner or with \(r\ge3\). In the
second-partner argument at most two graph edges meet its tip
\(y\), one to the second partner and one possible exception,
as before.

Suppose \(r\le2\). Now \(s=t\), and
\[
 d+t\ge11,\quad 13\le d+t+r=28-h,\quad d\le10 .
\]
If \(t=4\), the modification leaves only \(h\le12\), forcing
\(d=10,\ r=2,\ h=12\). Thus \(x\) is exceptional. Each of the
two outside triples misses some graph edge, by \(t=4\).
Use the two-triple calculation of Section~\ref{sec:twelve}.

If \(t=2,3\), we have \(h\ge13\), so Lemma~\ref{lem:eight-arm}
gives \(k\le7\). The displayed counts force
\(t=3,\ k=7,\ d=8,\ r=2,\ h=15\).
Again \(x\) is exceptional and the same two-triple calculation
applies. If one outside triple contains every graph edge,
the graph on it is a triangle. No vertex of this triangle
is a tip, by the internal degree argument above. Hence that
triple has price at least \(48\), precisely the stronger bound
needed in this case.

All graphs with \(t\ge5\) now follow the argument in
Theorem~\ref{thm:density}. In particular its star plus one edge
test for a non-tip center uses four graph arms and the extra
edge without using virtual \(abc\), so imposes no lower bound
on \(k\) when \(t=5\). In the graph selections of
Section~\ref{sec:twelve}, a pure vertex with anchors \(a,b\)
has graph degree at least four. At most one such vertex can
have degree four, since it would have total degree five and
two points of degree five violate the pair bound. When two
pure centers are used, take two arms at the smaller-degree
center avoiding the other center, then two at the latter
avoiding the three already chosen vertices. For one pure
center, four arms suffice to choose three avoiding the possible
common endpoint of two edges off the center. All required
selections therefore remain available.

This supplies all the simultaneous allocations, including when
there is no tip and every point uses the ordinary test. Every
virtual triple used is either a paid tip triple or one of the
paid star triples \(abc\). The mixed criterion now contradicts
non-FC. Thus a first block exists. It meets exactly 17 blocks,
leaving a non-FC family of eleven blocks on eight labels,
which is maximum. Conversely the four-point construction
of Lemma~\ref{lem:stablifts} attains 28 blocks from each such
family. The only triples having all nine leaves are the two
of the first block. No old triple has a new leaf, a mixed triple
has at most two leaves, and every other triple inside the block
has one. Thus the block and its common pair are unique.
\end{proof}

\section{How many auxiliary labels does a witness need?}\label{sec:witness}

For a non-FC family $\G$ on its support, call a finite union-closed
extension a \emph{witness} if each point of $\bigcup\G$ occurs in
strictly fewer than half its members. Write $q(\G)$ for the least
number of labels outside $\bigcup\G$ used by such an extension.
The number of sets in a witness is a second measure of its size.

\begin{theorem}[Auxiliary labels]\label{thm:witness}
For every maximum non-FC family on $n\ge5$ labels,
\[
                         q(\G)\le17.
\]
Equality holds precisely for the six-label family $6b$ of
Theorem~\ref{thm:smallmaxima}, up to relabeling. Every other maximum
has a witness with at most sixteen auxiliary labels.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:classification} it suffices to handle nine
small families and their iterated four-point lifts.
In the table~\eqref{eq:seed-balances}, all rows except $6b$ use
at most $7\,638$ tests, counting multiplicity. Put the union
closure at the empty auxiliary trace. Put the copies on distinct
eight-element subsets of sixteen auxiliary labels, since
$\binom{16}8=12\,870$. Use full cubes at larger traces and
leave all other traces vacant. This realizes the tabulated balances.
Theorem~\ref{thm:seventeen-lower} handles $6b$ and
Proposition~\ref{prop:sixteen} handles all positive numbers
of lifts, including those starting from $6b$.
\end{proof}

For family $6b$ the two measures of size lead to different witnesses.
Seventeen auxiliary labels suffice, whereas a witness with the
fewest sets requires at least 77. We first show why
a large number of different traces is compulsory.

\subsection{A six-label family requiring seventeen auxiliary labels}
\label{sec:seventeen-lower}

\begin{theorem}\label{thm:seventeen-lower}
Every union-closed extension of row $6b$ in which all six prescribed
labels are strictly deficient uses at least seventeen auxiliary
labels. This bound is attained.
\end{theorem}

\begin{proof}
Write $G=\{39,45,54,57,58,60\}$ in decimal masks on labels
$0,\ldots,5$, and let $E$ be its union closure including the empty
row. For each $i$ put
\[
 C_i=\{X:i\notin X\text{ or some }g\in G\text{ has }i\in g\subseteq X\}.
\]
These six union-closed families contain $E$. Their intersection
is exactly $E$, since membership in all six means that each present
label is covered by a generator inside the row. Write $b(B)$ for the
vector of balances $2|\{X\in B:j\in X\}|-|B|$.

We use a small integer check. A test $B$ is any union-closed family
on the six labels stable under union with each generator, including
the possibility that $B$ is empty or lacks the empty row. Put
\[
 \begin{aligned}
 m&=(3520,3520,5248,5392,5392,10031),\\
 a&=(1086,1086,6,1086,1086,6).
 \end{aligned}
\]
The following rows $w_i$ are positive.
\[
 \begin{pmatrix}
 86358&86316&93939&94574&94571&119460\\
 86316&86358&93939&94571&94574&119460\\
 711&711&774&779&779&984\\
 132222&132219&143895&144910&144871&182991\\
 132219&132222&143895&144871&144910&182991\\
 1359&1359&1479&1489&1489&1881
 \end{pmatrix}
\]
They satisfy
\[
 w_i\cdot b(C_j)=-a_i\mathbf1_{\{i=j\}},\qquad
 w_i\cdot(b(E)+\mathbf1)=a_i m_i,\qquad
 w_i\cdot b(B)\ge0\quad\text{for every test } B\ne C_i.       \tag{*}
\]
Here is the full verification rule for the last assertion.
Give each row $X$ cost $c(X)=2w_i(X)-w_i([6])$, where $[6]$
here denotes the six prescribed labels. Exactly 32 costs are
negative and every positive cost exceeds $a_i$. No cost vanishes.
A negative test contains the closure $P$ of its negative rows under
union and adjoining generators. We enumerate these closures first. Once their minimum is seen
to be $-a_i$, any additional row has cost greater than $a_i$
and makes the total positive.

Process the negative rows in increasing cost order, breaking ties
by mask. Start with $P=\varnothing$. At a row $X$ already in $P$
advance. Otherwise branch on exclusion or inclusion. Inclusion
replaces $P$ by
\[
                   P\cup\{X\cup Y:Y\in P\cup E\}.
\]
This is the exact new closure, since $P\cup E$ is union-closed.
No later choice can force an earlier excluded row, since every
strict superset has larger cost. Prune if the sum of the costs in
$P$ plus all still undecided negative costs outside $P$ is
nonnegative. The numbers of visited nodes, including pruned nodes,
are $4988,4988,5048,5050,5050,5058$. For each $i$ the only
negative leaf is $C_i$, with cost $-a_i$. This verifies $(*)$.
The integer replay is \texttt{seventeen.py}.

Slice a deficient extension by its exact auxiliary traces.
Every slice is a test. Since each $w_i$ is strictly positive,
$(*)$ forces every $C_i$ to occur. Each $C_i$ contains the empty
row, so union with that row forces the slice on the empty
auxiliary trace to lie in every $C_i$. It is therefore $E$ or
$E\setminus\{\varnothing\}$, as all nonempty unions of generators
are compulsory. Its $w_i$-cost is at least $w_i\cdot b(E)$.
Write $\mathcal W$ for the extension and $N_i$ for the number
of its traces carrying $C_i$. Every original balance is an integer
at most $-1$. Summing $(*)$ over the slices therefore gives
\[
 -w_i\cdot\mathbf1\ \ge\ w_i\cdot b(\mathcal W)
       \ \ge\ w_i\cdot b(E)-a_i N_i .
\]
Hence $a_iN_i\ge w_i\cdot(b(E)+\mathbf1)=a_im_i$.

Traces carrying distinct types $C_i,C_j$ are incomparable.
Otherwise union with the empty row in the larger trace would force
one type to contain the other, contradicted by a singleton.
Group the traces of types $2,5$ into $\mathcal A$ and those of
the four remaining types into $\mathcal B$. Their sizes are at
least $15279$ and $17824$. For uniform measure on $q$ auxiliary
bits put $u=\mu(\uparrow\mathcal A)$ and $d=\mu(\downarrow\mathcal A)$.
By Harris's inequality for an increasing and a decreasing event,
\[
 \mu(\mathcal A)\le ud,\qquad
 \mu(\mathcal B)\le(1-u)(1-d).
\]
Indeed $\mathcal B$ avoids both closures. To see the inequality,
condition on the last bit in a product of fair bits. By induction
an increasing and a decreasing event have joint probability at
most the product of their probabilities on each slice. The mean
of these products is at most the product of the means, since
the two conditional probabilities move in opposite directions.
Apply this argument also to the complements of the two closures. Hence $|\mathcal A||\mathcal B|\le 2^{2q}/16$, whereas
$15279\cdot17824=272332896>2^{28}$. This proves $q\ge17$.

For attainment, $b(E)+\sum_i m_i b(C_i)=-\mathbf1$.
Split each multiplicity into batches of at most $2048$, requiring
$2,2,3,3,3,5$ batches respectively. Assign these to distinct triples
of six selector labels. Use eleven further labels to give a batch
of size $r$ the last $r$ binary masks, with its indicated $C_i$
over each. Use $E$ at the completely empty trace and a full cube
over every trace with at least four selectors. All other fibers are
empty. Masks within a batch are closed under union, distinct
selector triples unite to a larger trace, and $E\subseteq C_i$.
This gives the required union-closed extension.
\end{proof}

\begin{corollary}\label{cor:seventeen-rows}
Among all deficient extensions of $6b$ the minimum number of rows
is $1\,380\,353$. Among extensions attaining this minimum the
smallest number of auxiliary labels is $77$.
\end{corollary}

\begin{proof}
A trace of type $C_i$ and one of type $C_j$, $i\ne j$, unite
to a trace carrying the full six-cube. Indeed any prescribed
row $X$ is the union of $X\setminus\{i\}\in C_i$ and
$X\cap\{i\}\in C_j$. Thus the forced traces above require
at least
\[
 |E|+64+\sum_i m_i|C_i|
 =13+64+(40,40,41,41,41,44)\cdot m=1\,380\,353
\]
rows. Omitting the empty row from $E$ strictly increases
its cost for every $w_i$, forcing more than $m_i$ traces of
each type and more than compensating for that one row.

Equality requires precisely one full trace $U$. All pairs
of different types must unite to $U$. Consequently every
type trace is a proper subset of $U$, and its nonempty
complement within $U$ is disjoint from all complements of
other types. The six types therefore need disjoint supports
for their complements, of sizes at least
$\lceil\log_2(m_i+1)\rceil$, respectively. These are
$12,12,13,13,13,14$, with sum $77$.

Conversely partition $U$ into six parts of those sizes.
For type $i$ use the traces $U\setminus W$, where $W$
runs over masks $1,\ldots,m_i$ within its part. An intersection
of two masks from one part is either another listed mask or
empty. Masks on different parts meet in the empty set.
Put the full cube at $U$ and $E$ at the empty trace.
Use no other rows. This gives a union-closed extension with
exactly the asserted counts and all six balances $-1$.
\end{proof}

\subsection{What erasing labels must cost}\label{sec:erasure}

The preceding obstruction shows that a projection onto the six
original labels and sixteen others cannot still be a witness.
How many distinct sets must the projection lose? The question
comes from the loss counts in the projection argument
of~\cite{erasure}. We use only the forced slices just proved,
with no minimality assumption on the extension.

\begin{corollary}\label{cor:erase321}
Let $\mathcal W$ be any witness for $6b$. Let $\pi$ erase
auxiliary labels, retaining all six original labels and at most
sixteen others. Counting projected sets without repetition,
\[
                   |\mathcal W|-|\pi\mathcal W|\ge 12\,840 .
\]
\end{corollary}

\begin{proof}
Select exactly $m_i$ auxiliary traces carrying $C_i$ for
each $i$ as in Theorem~\ref{thm:seventeen-lower}. Put types
$2,3,4$ in group $A$ and types $0,1,5$ in group $B$.
The selected counts are $a=16\,032$ and $b=17\,071$.

Make all comparisons using the original selections. If selected
traces $S,T$ of different types satisfy $\pi(T)\subseteq\pi(S)=Y$,
discard every selection over $Y$.
Otherwise retain just one selection there if any are present.
Write $a',b'$ for the numbers retained. We claim that
\[
 |\mathcal W|-|\pi\mathcal W|\ge40\big((a-a')+(b-b')\big).
\]
In the first case the union of the two original traces also
projects to $Y$ and already carries a full cube by the proof of
Corollary~\ref{cor:seventeen-rows}. This full trace is distinct
from every selection. It duplicates the projected rows of all
the discarded selections. In the second case all selections at
$Y$ have the same type, so the retained copy suffices. Thus deleting all discarded slices
leaves the projection unchanged. These slices are disjoint and
each contains at least $40$ sets.

The retained projected traces in opposite groups are incomparable
by the discard rule. On $s\le16$ remaining auxiliary labels, let
$u,d$ be the measures of the upward and downward closures of the
retained group $A$. The two Harris bounds used above and
Cauchy--Schwarz give
\[
 \frac{\sqrt{a'}+\sqrt{b'}}{2^{s/2}}
     \le \sqrt{ud}+\sqrt{(1-u)(1-d)}\le1.
\]
If at most $320$ selections were discarded, then
\[
 256\ \ge\ \sqrt{a'}+\sqrt{b'}
       \ \ge\ \sqrt{15\,712}+\sqrt{17\,071}\ >\ 256 .
\]
Indeed concavity puts the minimum at an endpoint, and removing
all $320$ from the smaller group gives the smaller sum. The
strict inequality follows by squaring twice, since
$4(15\,712)(17\,071)>(65\,536-15\,712-17\,071)^2$.
Hence at least $321$ selections are discarded, costing at least
$40\cdot321$ distinct sets.
\end{proof}

\subsection{Sixteen auxiliary labels after a positive number of lifts}
\label{sec:sixteen-tags}

\begin{proposition}\label{prop:sixteen}
Take any one of the nine seeds on five through eight labels
in the small maximum table. Every positive number of iterated
four-point lifts of this seed has a deficient extension using
at most sixteen auxiliary labels.
\end{proposition}

\begin{proof}
We must keep the number of auxiliary labels bounded as we add
four-label blocks. The idea is to reuse a trace for several tests.
We arrange that their missing rows are disjoint, so that the
balances add even when the tests use the same trace.

Use $E,B_i,m_i$ from \eqref{eq:seed-balances}. For a seed on $t$ labels let $m_i=13u_i+r_i$ with
$0\le r_i<13$, $p_i=1-|B_i|/2^t$, $H=\sum u_i p_i$ and
$J=\sum r_i p_i$. Counting on at most $256$ subsets gives
\[
 \sum_i(u_i+r_i)\le2599,\qquad
 13H+J\le11600,\qquad 3H+J\le2700,\qquad H+J\le920 .
\]

List the new blocks from last added to first added. Within each,
$1,2$ are anchors and $3,4$ tips. The suffix of a block consists of the
later blocks in this list and the seed labels. The active traces are
$123,124,1234$. Over the empty auxiliary trace take $E$ with
all blocks blank and every row whose first nonblank block
is active, with arbitrary suffix. This gives a union-closed
family containing all required generators.

For each $i$ take $u_i$ tests retaining $B_i$ if the last
block in this list is inactive and all earlier ones are blank.
Also take $r_i$ tests retaining $B_i$ when all blocks are blank.
Use the full seed cube elsewhere. Both tests are union-closed
and contain the empty-trace family, since the full-cube
conditions are increasing and hold for every active block.
Their combined balances at each seed label are those of the
$m_i$ copies.

Use a block test at position $i$ forbidding precisely the rows
where the block contains $i$ and is inactive, its predecessor
if present is inactive, and all blocks still earlier are blank.
This is a positive bit intersected with a down-set, so its
complement is union-closed. Each test contains the empty-trace
family. Use $x$ copies per anchor and $y$ per tip, taking
\[
\begin{array}{c|rr|rr}
 & x& y&\text{anchor deficit}&\text{tip deficit}\\ \hline
 \text{only block}&4992&1820&2704&936\\
 \text{front of two or more}&4992&1920&2304&1536\\
 \text{each later block}&432&164&2704&1560
\end{array}
\]
Here all balances at a block are divided by the size of its
full suffix cube, $2^{t+4r}$ when $r$ blocks follow it.
Counting the sixteen local traces gives deficits
$2x-4y$ and $6y-2x$, multiplied by $13$ if a predecessor is
present. No earlier block test contributes at a later label.

The empty trace costs at most $(3,1)$ per anchor and tip.
At the last block the seed tests cost $(3H+J,H+J)$, since
inactive traces have balances $(-3,-1)$. This gives combined
costs at most $(2703,921)$. At any earlier block the seed
tests cost at most $(13H+J)/16$ per label, so together with
the empty trace the costs are at most $730$ each.
Each later block has $10x+12y=6288$ missing local traces with
multiplicity. The next block thus costs $6288(3,1)/16$.
More distant blocks cost at most
$6288\cdot13\sum_{j\ge2}16^{-j}=6288\cdot13/240$ per label,
since those missing rows are blank here. Altogether the earlier
costs are at most $(11248/5,7318/5)$. These comparisons prove
strict deficits at all blocks. The block tests do not affect
the seed labels.

It remains to place the copies on actual auxiliary traces.
Reserve two groups among the subsets of $\{1,\ldots,16\}$.
\begin{itemize}
\item For the first front anchor take all subsets of
$\{1,\ldots,14\}$ of size at least eight omitting at least one
of $12,13,14$. There are $4990$, including $2541$ of size eight.
\item For the second front anchor take $\{15,16\}$ together
with either seven of the first twelve labels or $13$ and six
of the first ten labels. Include also all eight-subsets of
these $1002$ nine-subsets. There are $3180$ distinct eight-subsets,
giving $4182$ traces.
\end{itemize}
The groups are disjoint, and each carries only the indicated
front test, identical throughout the group. Every subset of a
group member having size at least eight is in that same group.

There remain $\binom{16}8-2541-3180=7149$ ordinary eight-subsets.
For one block the remaining front tests use $4452$ of them and
the seed tests use at most $2599$ more. With at least two blocks
the remaining front tests use $4652$. Number the blocks from one.
Reserve a fixed $1192$ of these $4652$ positions for reuse by
each subsequent odd block. For every even block reuse a second group of $1192$
positions chosen outside all $4652$ front positions. Place
the seed tests at distinct ordinary positions avoiding the
$1192$ used by the last block. This is possible since
$7149-1192>2599$.

Within each ordinary position take the intersection of its
assigned tests, with the full cube for an unused position.
Missing rows of the assigned tests are pairwise disjoint.
A missing block row is nonblank on its own block and blank
two or more positions earlier. Missing seed rows are blank
on all blocks except possibly the last. Thus intersection
adds the balances exactly, by subtracting disjoint complements
from the full cube. It also preserves closure and containment
of the empty-trace family.

Use full cubes on all remaining traces of size greater than
eight, and no rows on sizes one through seven. If a union enters
a reserved group, each nonempty input trace must already lie
in that same group. Every other union is allowed by closure
within its trace, the action of the empty trace or a full cube.
This constructs the desired extension. All tabulated arithmetic
is checked in \texttt{sixteen.py}.
\end{proof}

\section{Triples alongside a maximum family of four-sets}
\label{sec:mixed-max}

Call two collections compatible if their union is non-FC.
Write \(M_4(n)=F(n)-1\), and call \(abx,abc\) the two cores
of a first block on \(a,b,x,c\). We use the four-set classification
above, including the first-block reduction at every order \(n\ge9\).
Number mask bits from zero. In this section we ask how many
actual triples a family can contain without giving up any four-sets.
The next subsection gives the full tradeoff.

\begin{theorem}[Computer-assisted]\label{thm:mixed-max-triples}
For \(n\ge5\) the largest possible number of triples compatible
with \(M_4(n)\) distinct four-sets on the same labels is
\[
 \left\lfloor n/2\right\rfloor-1-\mathbf 1_{\{4\mid n\}} .
\]
Every smaller nonnegative number occurs. In particular the maximum
number of four-sets remains \(M_4(n)\) if one prescribed triple
is required.

More precisely, peel off the successive first blocks until five
to eight labels remain. At each step one may independently take
any subset of the two cores. All other triples must lie entirely
in the remaining family. On the terminal labels the following
table gives the four-sets and a largest compatible collection
\(T\) of triples. The allowed collections are exactly all subsets
of images of \(T\) under automorphisms of that row of four-sets.
The representatives at orders five and six use different labelings
from Theorem~\ref{thm:smallmaxima}. We include order four for completeness.
{\small
\[
\begin{array}{c|c|l|l}
 \text{row}&n&\text{four-sets}&T\\\hline
 0&4&15&7,11\\
 1&5&15,23,27,29&7\\
 2&6&23,29,30,51,58,60&\varnothing\\
 3&6&27,29,30,53,58,60&\varnothing\\
 4&6&15,23,30,39,46,54&7,14\\
 5&6&23,30,39,46,53,60&\varnothing\\
 6&7&101,102,105,106,108,113,114,116,120&100,104\\
 7&8&15,46,209,210,212,216,225,226,228,232,240&208,224\\
 8&8&202,204,209,210,212,216,225,226,228,232,240&208,224\\
 9&8&201,202,204,209,210,212,225,226,228,232,240&200,224
\end{array}
\]}
\end{theorem}

\begin{proof}
A family of generators with support \(N\) is non-FC if and only if a
multiset of stable families on \(N\) has strictly negative
total balance in every coordinate. Here a stable family is
union-closed and closed under adjoining each generator.
For the forward implication take slices of a deficient extension
at each outside trace. Conversely use the union closure of the
generators at the empty trace, assign a distinct singleton trace
to each copy of each stable family, and put the full cube at all
larger traces. Repeat the multiset sufficiently often to dominate
the empty trace.

\paragraph{Lifting with both cores.}
For a new block \(a,b,x,c\), lift an old stable family by using
it over every trace on the new block except \(abx,abc,abxc\),
where the full old cube is used. This is stable under both new
cores, all their one-point extensions and every old generator,
including old triples. Each old balance is multiplied by thirteen.
For each new point \(i\) add a stable family using the full
old cube over all new traces missing \(i\) and all traces
containing a core through \(i\), with no other rows. These
families have zero old balances. In order \(a,b,x,c\) their
new balances divided by the old cube size satisfy
\[
 (5,5,2,2)
 \begin{pmatrix}
 -5&3&1&1\\3&-5&1&1\\2&2&-6&0\\2&2&0&-6
 \end{pmatrix}
 =(-2,-2,-2,-2).
\]
Enough copies in these proportions make every new balance
negative. Thus each choice of permitted triples on the old labels
lifts together with both cores.

\paragraph{A triple meeting the new block.}
Conversely, take any triple meeting that block other than its
two cores, and retain only the first block with its extensions
to five outside labels, including all outside labels of the
triple. Relabel \(a,b,x,c\) as bits \(0,1,2,3\).
Swapping within each pair and permuting the five outside labels
gives the six masks \(t\) in the table below. Apply Lemma~\ref{lem:pay} to the two virtual triples
\(abx,abc\), the actual triple \(t\) and the actual four-sets.
Each virtual triple has all six points off it as leaves.

Each digit of the price string gives one price in bit order.
The remaining points have price \(3/2\). At a point of the
first block the three digits of its allocation are mass ratios
on \(abx,abc,t\). At an outside point \(j\) they are ratios
on \(abxj,abcj,t\). Remove the center, omit zero entries and
normalize to its price. All unlisted outside points use \(110\).
\[
\begin{array}{c|c|cccccc}
 t&\text{prices}&a&b&x&c&4&5\\\hline
 13&3333&110&110&101&011&&\\
 19&33222&111&111&100&010&001&\\
 21&43323&345&110&101&010&012&\\
 28&33333&110&110&201&021&112&\\
 49&432233&314&110&100&010&112&112\\
 52&334233&210&210&101&010&012&012
\end{array}
\]
Each core has every point off it as a leaf, so the payment test
is twice its price at most the total price. The checker verifies
both payments and \(602\) nonempty admissible inequalities
\eqref{eq:alloc} across these six rows. Thus every
other triple meeting the first block gives an FC subfamily.
Deleting that block preserves non-FC, so this proves the reduction.

\paragraph{The terminal calculation.}
At order four the only four-set is the entire ground set.
For orders five through eight, \texttt{mixed.py} compares the
nine rows with Theorem~\ref{thm:smallmaxima} up to relabeling.
For each of the ten rows use the displayed triples and take,
at each point \(i\), the stable family consisting of sets
missing \(i\) and supersets of any generator through \(i\).
In row 9 also use mask \(208\) as a trigger at bits 6 and 7.
The positive integer multiplicities in \texttt{mixed.py} give
largest total balance in each row, respectively,
\[
 -2,-12,-3,-3276,-52,-4,-104,-13552,-5408,-48 .
\]
The checker verifies stability and these strict inequalities
by enumerating masks. Relabeling and taking subsets proves
compatibility for all the stated choices.

Enumerate the automorphisms directly, then list the
inclusion-minimal collections outside this downward-closed
list. They have size at most \(1+|T|\). Up to those same
automorphisms the numbers in row order are
\[
                  1,3,12,14,3,6,8,17,21,13 .
\]
For each of the \(98\) resulting families the record in
\texttt{positive.json} gives nonnegative integer weights \(w_i\)
of positive sum. We verify that every stable family has
nonnegative share, the sum of \(c(S)=2w(S)-w(N)\) over its
members. This suffices by the multiset criterion.

Here are details of the exact verification. Use a vertex for
every \(S\subseteq N\), and put \(D=\sum_S\max(0,-c(S))\).
For negative costs add an arc from the source of capacity
\(-c(S)\), and for positive costs an arc to the sink of
capacity \(c(S)\). Every implication \(S\Rightarrow S\cup G\)
for a generator \(G\) is enforced by an arc of capacity \(D\).
A family of negative share respecting the implications would
give a cut of capacity less than \(D\), with the family on the
source side. Thus a flow of value \(D\) excludes that branch.
Otherwise, if two masks on the reachable side have union outside
it, branch on the membership of one such mask \(A\).
Rejection adds an arc from \(A\) to the sink of capacity \(D\).
Acceptance forces \(A\) from the source and adds all implications
\(S\Rightarrow S\cup A\), again with capacity \(D\).
This covers every union-closed possibility. The integer replay
in \texttt{mixed\_flow.cpp} visits \(92\,182\) nodes and closes
every branch by flow.

The largest terminal counts at orders five through eight are
\(1,2,2,2\). Each preceding block contributes two, giving the
claimed formula. Subsets give all smaller counts, and any chosen
single triple can be moved to a prescribed one by relabeling.
No mixed family can have more four-sets than the four-set bound
because non-FC passes to subfamilies.
\end{proof}

\subsection{The full tradeoff between triples and four-sets}
\label{sec:mixed-profile}

Write \(m_n=M_4(n)=F(n)-1\), \(T_n=\lfloor n/2\rfloor\) and
\(r=n\bmod 4\). The shortfall in triples is \(s=T_n-t\).
Both ranks count distinct generators.
Triples are members of the family, irrespective of how many
four-sets contain them.

\begin{theorem}\label{thm:mixed-profile}
For \(n\ge5\), a non-FC family of \(t\) triples and \(q\)
four-sets on \(n\) labels exists exactly when
\(0\le t\le T_n\) and \(0\le q\le m_n-L_r(T_n-t)\),
where
\[
\begin{array}{c|rrr}
r&L_r(0)&L_r(1)&L_r(s),\ s\ge2\\ \hline
0&1&1&0\\
1&1&0&0\\
2&4&0&0\\
3&2&0&0
\end{array}
\]
In particular, put \(a=(2,1,1,1)\), \(b=(1,1,4,2)\)
with indices starting at zero. For each real \(\lambda\ge0\),
\[
 \max_{\text{non-FC}}(q+\lambda t)
   = m_n+\lambda T_n-\min\{a_r\lambda,b_r\}.
\]
\end{theorem}

\begin{proof}
Set \(T=T_n\). By Long's classification~\cite{longtriples},
as in Corollary~\ref{cor:forest}, the triples alone have
components \(P_j,D_j\), with isolated labels counted as \(P_0\).
Thus \(t\le T\). Theorem~\ref{thm:mixed-max-triples} gives
\(q=m_n\) for every \(t\le T-a_r\), and rules out this value
for all larger \(t\).

Suppose \(n\) is even and \(t=T\). Every component must then
be a \(D_j\), since every path uses one label more than twice
its number of triples. Write their triple counts as \(j_i\).
The proof of Lemma~\ref{lem:double} applies directly to these
components. Indeed its finite exclusions use only the designated
triples and actual four-sets. Here all those triples are present,
so Lemma~\ref{lem:pay} applies with no missing rows. No other
triples need be designated. With \(R\) empty the bound for
members meeting component \(i\) is
\(2j_i(T-j_i)+u_{2j_i}\), where \((u_4,u_6,u_8)=(1,2,1)\).
Apply the same bound after deleting that component, successively
until none remain. This uses the local exclusions also at orders
below nine, where they require no external leaves. It gives
\[
 q\le\sum_i u_{2j_i}+2\sum_{i<k} j_i j_k
     = T^2-\sum_i(j_i^2-u_{2j_i}).
\]
For \(j=2,3,4\), the cost \(j^2-u_{2j}\) exceeds \(3j/2\)
by \(0,5/2,9\), respectively. If \(T\) is odd at least one
\(j_i\) equals three. Substitution of the exact formula for
\(m_n\) gives \(q\le m_n-1\) for \(r=0\) and
\(q\le m_n-4\) for \(r=2\).

For \(r=3\) we use one fresh label. In any non-FC family of
the two ranks one can retain all generators and add \(A+z\)
for every triple \(A\), with \(z\) new. Indeed, take a witnessing
extension \(\mathcal W\) containing the empty set and avoiding
\(z\), and form
\[
  \{\varnothing\}\ \cup\
  \{X\cup J:X\in\mathcal W,\ X\ne\varnothing,\
                            J\subseteq\{z\}\}.
\]
This family is union-closed. If \(|\mathcal W|=m+1\), each
original support point belongs to at most \(m/2\) nonempty
rows of \(\mathcal W\). Each original point and \(z\) thus
occurs at most \(m\) times among \(2m+1\) rows. For \(t=T\)
the enlarged family of generators has \(q+T\) four-sets and
still has \(T=T_{n+1}-1\) triples. Since \(n+1\) is divisible
by four, Theorem~\ref{thm:mixed-max-triples} gives
\(q+T\le m_{n+1}-1\). Now \(m_{n+1}-m_n=T-1\),
so \(q\le m_n-2\).

To attain every stated bound at \(t=T\), use the following
initial families. We now concatenate labels starting at one,
so \(123=\{1,2,3\}\). Apply the four-label construction of
Lemma~\ref{lem:stablifts} as many times as needed. At each step
keep all old generators and include both cores of the new block.
\[
\begin{array}{c|c|l|l}
r&\text{initial order}&\text{triples}&\text{four-sets}\\ \hline
0&4&123,124&1234\\
1&1&\varnothing&\varnothing\\
2&6&123,124,356&1234,3456\\
3&3&123&\varnothing
\end{array}
\]
The same test construction proves non-completeness with the
triples present. In the tests lifted from the old labels,
every trace containing a listed triple carries the full old
cube. The tests at new labels are already stable under the
listed triples. The old generators may have either rank.
For the initial orders \(3,4,6\), take the corresponding row of
that lemma on no old labels. At order one start with the empty set
as the only row, so the unused label has negative balance. Each four-label step from order
\(v\) adds \(2\) triples and \(2v+1\) four-sets. These counts
give exactly \(m_n-b_r\) at all \(n\ge5\).
Deleting one triple also attains \(m_n-1\) for \(r=0,\ t=T-1\).

Deletion preserves non-completeness, giving every smaller
\(q\). For the weighted assertion only the two endpoints
\(t=T-a_r,T\) need comparison, since in the sole intermediate
case \(r=0,\ t=T-1\), the same four-set count is attained at
\(T\). This proves the formula.
\end{proof}

\begin{corollary}\label{cor:mixed-even}
For \(n\ge5\) even, among non-FC families with \(n/2\)
triples and the most possible four-sets, the numbers of
isomorphism types and labeled families are
\[
\begin{array}{c|cc}
n&\text{types}&\text{labeled families}\\ \hline
4m&1& n!/4^m\\
4m+2&3m&5m\, n!/4^m
\end{array}
\]
\end{corollary}

\begin{proof}
Equality in the cost comparison gives only \(D_2\) components
for \(4m\), and one \(D_3\) and \(m-1\) copies of \(D_2\)
for \(4m+2\). Choose any component as the first deletion.
Its incident bound in Lemma~\ref{lem:double} must be tight.
In that proof any positive sum of pair deficits \(z_{AD}\)
would give strict inequality. Hence all internal counts are
attained, each pair has exactly one full direction, and no
other four-sets occur. A full direction extends every triple
of one component by every label of the other.
The tournament is acyclic by the cycle allocation in the proof
of Theorem~\ref{thm:orderedprefix}. It uses only the initial
two triples of each component on a cycle and actual extensions
from the predecessor, so applies at every order here.
The components thus have an intrinsic total order.

Inside \(D_2\) the sole four-set is forced. In \(D_3\) write
the triples as \(123,124,356\). One of the two four-sets
must be \(1234\), since that union of generators could otherwise
be added without changing the extensions. The triple system
admits the two independent swaps of \(1,2\) and \(5,6\).
Modulo these, the second four-set \(E\) has seven possibilities.
Here are incidence masses on the four excluded cases in
increasing point order, with zero on \(1234\).
\[
\begin{array}{c|cccc}
 E&123&124&356&E\\ \hline
 1345&(4,4,5)&(3,4,5)&(2,3,3)&(2,2,2,2)\\
 1256&(2,2,2)&(0,0,0)&(2,2,2)&(1,1,1,1)\\
 1356&(8,10,12)&(7,7,12)&(6,9,9)&(4,0,0,0)\\
 1456&(2,2,2)&(1,1,2)&(2,2,2)&(1,1,1,1)
\end{array}
\]
For \(1256\), label 4 receives zero mass. Lemma~\ref{lem:pay}
allows zero weights with positive total, so the same test applies.
For each remaining \(E\), form the tests of Lemma~\ref{lem:stablifts}
anew. At \(i\) take the sets omitting \(i\) together with the
supersets of any of \(123,124,356,1234,E\) containing \(i\).
The following multiplicities give the displayed balances.
\[
\begin{array}{c|c|c}
 E&\text{multiplicities}&\text{balances}\\ \hline
1235&(29,29,22,10,9,8)&(-2,-2,-10,-8,-2,-6)\\
1245&(55,55,37,21,16,14)&(-2,-2,-2,-16,-2,-2)\\
3456&(34,34,30,13,14,14)&(-1,-1,-5,-1,-5,-5)
\end{array}
\]
Running \texttt{python -B MixedProfile.py} verifies all seven
orbits, the 546 admissible tests of the first table and the
three balance vectors of the second. Every allowed internal
member contains a listed triple, so the same construction
extends each case over any later components. Build the
components in reverse order.

Every automorphism respects the total order. The choices on
distinct components are independent, since all forward
extensions occur. Each \(D_2\) has four automorphisms, and
the three allowed \(D_3\) cases have respectively \(2,2,4\).
There are \(m\) positions for the latter component when it
occurs. The counts follow by orbit-stabilizer.
\end{proof}

\clearpage

\let\normalsize\paperbody
\normalsize
\fancyhead[R]{\small\sffamily\color{accent}Extremal set theory}
\phantomsection\label{sec:refs}

\end{document}